\documentclass[12pt,letterpaper]{article}
\usepackage[letterpaper,left=1.03in,right=1.03in,top=1.02in,bottom=1.04in,
  headheight=16pt,headsep=17pt,footskip=27pt]{geometry}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools}
\usepackage{booktabs,array,enumitem,microtype,fancyhdr,needspace}
\usepackage[hidelinks,bookmarksnumbered=true,bookmarksdepth=2,linktoc=all,
  pdftitle={Central orders of quadratic twists and the generalised Goldfeld conjecture},
  pdfauthor={Jamie Martin},
  pdfsubject={Number theory. Modular forms, Selmer groups and derivatives of L-functions.},
  pdfkeywords={quadratic twists, Goldfeld conjecture, analytic rank, Hecke newforms, periods}]{hyperref}
\ifdefined\pdfgentounicode
  \input glyphtounicode
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenleftex}{239C}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenrightex}{239F}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{bracketlefttp}{23A1}
  \pdfglyphtounicode{bracketleftex}{23A2}
  \pdfglyphtounicode{bracketleftbt}{23A3}
  \pdfglyphtounicode{bracketrighttp}{23A4}
  \pdfglyphtounicode{bracketrightex}{23A5}
  \pdfglyphtounicode{bracketrightbt}{23A6}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{braceex}{23AA}
  \pdfglyphtounicode{bracerighttp}{23AB}
  \pdfglyphtounicode{bracerightmid}{23AC}
  \pdfglyphtounicode{bracerightbt}{23AD}
  \pdfglyphtounicode{arrowvertex}{23D0}
  \pdfglyphtounicode{arrowhorizex}{23AF}
  \pdfglyphtounicode{integralex}{23AE}
\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi

\newcommand{\runningtitle}[1]{\fancyhead[L]{\small\itshape #1}}
\runningtitle{Central orders of quadratic twists}
\setlist{nosep,leftmargin=1.7em}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\hdr}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{{\mathbb F_2}}
\newcommand{\D}{\mathcal D}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Fr}{\operatorname{Fr}}
\newcommand{\Hf}{H^1_f}
\newcommand{\YY}{\mathcal Y}
\newcommand{\op}{\operatorname}
\newcommand{\OO}{\mathcal O}
\newcommand{\kk}{\kappa}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\ZS}{\operatorname{zs}}
\newcommand{\TI}{\operatorname{Ti}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Zt}{\mathbb Z_2}
\newcommand{\Qt}{\mathbb Q_2}
\newcommand{\leng}{\operatorname{length}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\mm}{\mathfrak m}
\newcommand{\eps}{\epsilon}
\newcommand{\vp}{\varpi}
\newcommand{\ct}{\mathsf C}
\newcommand{\MM}{\mathbb M}
\newcommand{\TT}{\mathbb T}
\newcommand{\VV}{\mathbb V}
\newcommand{\alf}{\mathsf a}
\newcommand{\BS}{B_*}
\newcommand{\alt}{\mathrm{a}}
\newcommand{\vr}{\mathrm{r}}
\newcommand{\st}{\mathrm{s}}
\newcommand{\Gr}{\mathrm{Gr}}

\newcommand{\SU}{\operatorname{SU}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\ur}{\mathrm{ur}}

\newcommand{\kp}{\mathsf k}
\newcommand{\Fil}{\mathrm{Fil}}
\newcommand{\cris}{\mathrm{cris}}
\newcommand{\pst}{\mathrm{pst}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\HHH}{\mathcal H}
\newcommand{\cmp}{\mathbf C_2}
\newcommand{\pl}{\mathfrak l}
\newcommand{\PD}{\mathcal P}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\HGr}{H^1_{\Gr}}
\newcommand{\Qb}{\overline{\Q}}

\newcommand{\AJt}{\operatorname{AJ}_2}
\newcommand{\E}{\mathbb E}
\newcommand{\e}{\mathrm e}
\newcommand{\LL}{\mathcal L}
\newcommand{\cl}{\op{Cl}}
\newcommand{\Nm}{\op{N}}
\newcommand{\im}{\op{im}}
\newcommand{\ol}{\overline}
\newcommand{\A}{\mathcal A}
\newcommand{\HH}{\mathcal H}
\newcommand{\B}{\mathcal B}
\newcommand{\QQ}{\mathfrak q}
\newcommand{\FF}{\mathfrak f}
\newcommand{\PPp}{\mathfrak p}
\newcommand{\KK}{\widetilde K}
\newcommand{\ta}{\tau}
\newcommand{\qf}{\mathsf q}
\newcommand{\hzero}{H^1_{P}}
\newcommand{\coef}{\overline{\Q}_2}
\newcommand{\AJ}{\op{AJ}_2}
\newcommand{\PPf}{\mathsf P_f}
\newcommand{\Gk}{G_{N,k}}

\newcommand{\HA}{h_\infty}

\newcommand{\CCP}{\mathsf C}
\newcommand{\pr}{\partial}
\newcommand{\br}{\bar\partial}
\newcommand{\ddc}{dd^c}
\newcommand{\Cl}{\op{Cl}}

\newcommand{\Prob}{\mathbb P}
\newcommand{\GLt}{\operatorname{GL}_2}
\newcommand{\Af}{\mathbb A_F}
\newcommand{\td}{\operatorname{diag}}
\newcommand{\cE}{\mathcal E}
\newcommand{\cM}{\mathcal M}
\newcommand{\cN}{\mathcal N}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cU}{\mathfrak U}
\newcommand{\Xtor}{X^{\rm tor}}
\newcommand{\clo}{\widehat{C}'}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\sz}{\operatorname{size}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Supp}{\operatorname{supp}}
\newcommand{\bQ}{\overline{\mathbb Q}}
\newcommand{\CJ}{\mathcal J}
\newcommand{\Cr}{\mathcal C}
\newcommand{\ind}{\mathbf1}
\newcommand{\diag}{\op{diag}}
\newcommand{\CalC}{\mathcal C}
\newcommand{\ad}{\operatorname{adj}}
\newcommand{\bs}{\overline\Sigma}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Ao}{\mathbb A^1}
\newcommand{\pY}{\mathfrak Y}
\newcommand{\pX}{\mathfrak X}
\newcommand{\pZ}{\mathfrak Z}
\newcommand{\fib}{\operatorname{fib}}
\newcommand{\N}{\mathcal N}
\newcommand{\rr}{\mathcal R}
\newcommand{\ph}{\varphi}
\newcommand{\de}{\mathrm d}
\newcommand{\pc}{\mathbb P}
\newcommand{\HK}{\mathrm{HK}}

\begin{document}
\addtocontents{toc}{\protect\setcounter{tocdepth}{2}}
\thispagestyle{plain}
\begin{center}
{\LARGE Central orders of quadratic twists\\[4pt]
and the generalised Goldfeld conjecture\par}
\vspace{13pt}
{\large Jamie Martin\par}
\vspace{5pt}
22 December 2026
\end{center}

\begin{abstract}
\noindent
For a weight-two holomorphic newform $f$ of trivial character, we
prove that only $O_f(X/\log\log X)$ fundamental discriminants
$|D|\le X$ give primitive quadratic twists of central order at
least two. Orders zero and one each have density $1/2$ and the mean
tends to $1/2$. In higher weights we assume period comparison. For
distinct such forms of sign $-1$, we prove algebraic independence
of the central derivatives over a period field. This assumes flag
and period comparison for tensors in every weight and zero strict
Selmer kernels at all dyadic places. One place suffices in higher
weight if the spans of row orbits are rational. In weight two, one
place or a simple zero suffices.
\end{abstract}

\section{The density question}\label{question}

Let $f$ be a normalised primitive holomorphic cuspidal newform over $\Q$
of weight $2k\ge2$, level $N$ and trivial character. For a fundamental
discriminant $D$, let $f_D$ be the primitive newform attached to the
twist by $\chi_D$. We include $D=1$ and allow $D$ to have common prime
factors with $2N$. Put
\[
 \D(X)=\{D\text{ fundamental}:0<|D|\le X\},\qquad
 r_D=\ord_{s=k}L(f_D,s).
\]
Let $w_D=w(f_D)$ be the root number. The functional equation gives
$(-1)^{r_D}=w_D$. Thus the minimum allowed order is
$b_D=(1-w_D)/2$. An order exceeds its minimum precisely when it is
at least two.

\begin{theorem}[Full signed family]\label{gold}
Fix $f$ as above. If $k\ge2$, assume the period comparison of
\S\ref{inputs} for the systems attached to the primitive twists $f_D$.
In weight two no such hypothesis is needed. As $X\to\infty$,
\begin{equation}\label{headline}
 B_f(X):=\#\{D\in\D(X):r_D\ge2\}\ll_f \frac{X}{\log\log X}.
\end{equation}
For $j=0,1$ it follows that
\begin{equation}\label{halves}
 \#\{D\in\D(X):r_D=j\}
    =\frac{3}{\pi^2}X+O_f\!\left(\frac{X}{\log\log X}\right).
\end{equation}
\end{theorem}

\noindent
There is no restriction on the Hecke field or the residual image.
The proof combines a Selmer count with a test for the order of a
single twist (\S\ref{reduction}). We complete it in \S\ref{completion}.

\subsection{What the two halves count}\label{firstlook}

A negative root number forces a zero. How often is it simple?
A positive root number permits a nonzero value. How often does the
value vanish anyway? These are different questions from the balance
of root numbers.

\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$w_D$ & Possible orders & Test for the minimum & First failure\\
\midrule
$+1$ & $0,2,4,\ldots$ & $L(f_D,k)\ne0$ & $2$\\
$-1$ & $1,3,5,\ldots$ & $L'(f_D,k)\ne0$ & $3$\\
\bottomrule
\end{tabular}
\end{center}
Let $N_\pm$ count the two signs and $E_\pm$ count the exceptions
within each sign, all at the same height $X$. Then
\begin{equation}\label{bookkeeping}
 \#\{r_D=0\}=N_+-E_+,\quad
 \#\{r_D=1\}=N_--E_-,\quad E_++E_-=B_f(X).
\end{equation}
The two signs each occur $3X/\pi^2+O_f(\sqrt X)$ times
(\S\ref{sec:local}). Thus all the arithmetic work in
\eqref{halves} lies in bounding $E_++E_-$. Even $B_f(X)=o(X)$ gives
both limiting proportions $1/2$.

\hdr{A first example}
For $\Delta(z)=q\prod_{n\ge1}(1-q^n)^{24}$, $q=e^{2\pi\ii z}$,
the weight is twelve and the level is one. Thus $w_D=\sgn(D)$.
At $X=12$ there are nine fundamental discriminants.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
$D$ & $w_D$ & Minimum order at $s=6$\\
\midrule
$1,5,8,12$ & $+1$ & $0$\\
$-3,-4,-7,-8,-11$ & $-1$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
For $D=-7$ the value is zero. To distinguish order one from order
three or higher one needs information about the derivative.
The table records only what symmetry forces. Under the comparison
hypothesis, Theorem~\ref{gold} gives a nonzero value for almost every
positive discriminant and a simple zero for almost every negative one.

\hdr{Fixed local conditions}
Let $\mathcal C$ specify the sign of $D$ and its square classes at
finitely many primes, including all primes dividing $2N$. It has
positive density and fixes $w_D$. If its root number is $+1$, then
\[
 \#\{D\in\mathcal C\cap\D(X):L(f_D,k)\ne0\}
   =\#(\mathcal C\cap\D(X))+O_f(X/\log\log X).
\]
For root number $-1$ the same assertion holds with $L'$ in place
of $L$. This follows simply by restricting the global exceptional
set. Fixing only the finite classes leaves the two signs balanced.

\hdr{Why the primitive form matters}
For the level-$16$ oldform
$H(z)=\Delta(z)-2^{13}\Delta(4z)+2^{24}\Delta(16z)$,
twisting the Fourier coefficients gives
\[
 L_D(H,s)=L(\Delta_D,s)\bigl(1-\chi_D(4)\,2^{2(6-s)}\bigr)^2.
\]
For odd $D$ the bracket has a simple zero at six. For even $D$
it equals one. Thus every odd $D$ gains two orders, with no change
of parity. Such discriminants have limiting share $2/3$.
For a primitive newform the inverse roots at any prime $p$ have
absolute value strictly below $p^k$, so removing finitely many
Euler factors leaves the central order unchanged.

\clearpage
\subsection{Relation to earlier work}\label{history}

Goldfeld's original question concerns the mean analytic rank of the
quadratic twists of an elliptic curve \cite[Conjecture B]{G}.
There are three distinct quantitative questions here. How large a
family of nonvanishing twists can one exhibit? How often does a twist
fail the test for its sign? How much do those failures contribute to
the mean? It is possible to answer the first question without an
answer to the second, and the second without the third.

\hdr{From nonvanishing to an exceptional set}
For even weight and trivial character, Ono and Skinner
\cite[Corollary 3]{OS} give a lower bound $\gg X/\log X$ for
nonzero central values, allowing their prescribed local character
conditions. They record the positive-proportion prediction on
p.~653. Under the hypotheses of Theorem~\ref{gold},
Corollary~\ref{OS-class} gives an asymptotic in their family,
with the same main term for simple zeros. For squarefree
fundamental discriminants without further prescriptions,
the main term is $2X/\pi^2$ for each order.
This does not answer the separate question about twists by
\emph{primes}. A set of size $O(X/\log\log X)$ could contain
every prime up to $X$.

There are more precise results in particular families. For instance,
Wang \cite[Theorem 1.4]{Wang} gives an explicit positive lower
proportion in suitable classes at levels $2$ and $6$, uniformly
as the even weight varies. The constants here depend on the
individual form. For derivatives in the elliptic curve case,
Perelli and Pomyka\l a \cite[Theorem 1]{PP} obtained a lower bound
$\gg_\varepsilon X^{1-\varepsilon}$ for nonvanishing in their twist
family. The analytic argument in Part~\ref{analytic-part} gives a
linear lower bound for simple zeros in each fixed class of root
number $-1$ without using the strict Selmer count.

\hdr{Elliptic curves and higher weight}
Smith \cite{SCor} establishes the distribution of
$2^\infty$-Selmer coranks for twists of elliptic curves over $\Q$.
Burungale and Tian \cite{BTtwo} deduce the analytic rank-zero half
using a rank-zero converse. The OpenAI preprints \cite{OAdens,mean}
give arguments for the density and mean assertions for elliptic
curves ordered by absolute squarefree parameter. These statements
involve different quantities. A Selmer corank by itself does not
identify the analytic order.

Here the form can have arbitrary even weight and Hecke field.
In weight two with rational coefficients this recovers the
analytic density and mean predictions for elliptic curves, with
rates of convergence. We do not assume either prediction.
For a general Hecke field we count strict kernels separately
at each place above two. The comparison with a derivative uses
a point on a modular Jacobian in weight two and a projected
cycle in higher weight.

\hdr{A stronger question about derivatives}
Even if one knows that two derivatives are nonzero, their ratio
might be algebraic. Part~\ref{independence-part} asks whether a
polynomial relation among finitely many such derivatives can exist.
Under the inputs specified there the answer is negative for the
distinct negative-sign forms in the good family, even with
coefficients in a field of periods. The density argument uses
no algebraic independence conclusion.

\hdr{The role of analytic estimates}
Part~\ref{analytic-part} uses the method of Li \cite{li} for
second moments with fixed local factors removed and one additional
quadratic symbol. For the upper tail we use a range of derivatives
of the same parity, extending an idea in \cite{mean}. This separates
the estimate for unusually large orders from the problem of showing
that order two itself is rare.

\clearpage
\subsection{The two arithmetic steps}\label{reduction}
Write $A_f$ for the Hecke field. At a place $\lambda\mid2$ let
$E_\lambda$ be its completion. Fix an embedding
$\overline{\Q}\hookrightarrow\overline{\Q}_2$ inducing this place.
Use the central representation $V_\lambda=V_{E_\lambda}(f)(k)$ in
the cohomological convention of \cite{Ka}, with determinant
$E_\lambda(1)$. Put $V_{D,\lambda}=V_\lambda\otimes\chi_D$.
For one fixed place we omit $\lambda$ and write $E,V,V_D$.
At any number field $\Hf$ denotes Bloch--Kato cohomology.

The object to count is the strict kernel
\[
 S^\st(\Q,V_{D,\lambda})
    =\ker\!\left(\Hf(\Q,V_{D,\lambda})
            \xrightarrow{\ \mathrm{loc}_2\ } H^1(\Qt,V_{D,\lambda})\right).
\]
A global Selmer line with nonzero localisation has zero strict
kernel. This is why the same test is useful for both signs.
Set $\mathcal B_\lambda(X)=
\{D\in\D(X):S^\st(\Q,V_{D,\lambda})\ne0\}$.

\begin{theorem}[Strict density]\label{strict}
For each fixed $f$ and $\lambda\mid 2$,
\begin{equation}\label{strictcount}\tag{C}
         \#\mathcal B_\lambda(X)\ll_{f,\lambda} X/\log\log X.
\end{equation}
\end{theorem}
\begin{theorem}[Pointwise detection]\label{ptw}
For a single primitive form as above, using the period comparison
of \S\ref{inputs} when $2k\ge4$, one has
\begin{equation}\label{point}\tag{P}
 \big(S^\st(\Q,V_\lambda)=0\ \text{for every }\lambda\mid2\big)
     \quad\Longrightarrow\quad
 \ord_{s=k}L(f,s)=\frac{1-w(f)}2 .
\end{equation}
\end{theorem}
\begin{proof}[Deduction of Theorem~\ref{gold}]
Apply Theorem~\ref{ptw} to each \emph{primitive} twist.
Outside $2ND$ its eigenvalues are those of $f$ multiplied by
rational signs. Strong multiplicity one identifies the Hecke fields
by comparing the automorphisms fixing all these eigenvalues.
Frobenius comparison and semisimplicity then identify the central
representations. Thus
\begin{equation}\label{union}
 \{D\in\D(X):r_D\ge2\}
              \subseteq\bigcup_{\lambda\mid2}\mathcal B_\lambda(X).
\end{equation}
Sum Theorem~\ref{strict} over the finitely many places of the
\emph{fixed} form. We need no uniformity in the levels of the twists.
Equation~\eqref{bookkeeping} and the count below give \eqref{halves}.
\end{proof}

The two steps have different roles. To prove \eqref{point}
for one form, we use the density-zero consequence of
\eqref{strictcount} to choose auxiliary twists
(Corollary~\ref{fields}). To pass from \eqref{point} to
\eqref{headline}, we use the full rate in \eqref{strictcount}
only for the original form.

For two places the bound in \eqref{union} uses a union.
If vanishing at either place alone suffices, the exceptional
set lies in the intersection. This stronger implication is
discussed in \S\ref{inputs}. No independence of the two sets
is assumed.

\hdr{Two depths, two rates}
Put $L=\log\log X$. The count in \S\ref{loss} gives
$\#\mathcal B_\lambda(X)\ll_{f,\lambda} X(L^{-1}+2^{-n})$
after $n$ stages of a lifting test. For a sufficiently small
constant $c>0$, the shorter argument takes
$n=\lfloor\log_4(cL)\rfloor$. This gives $O_f(X/\sqrt L)$,
enough for both limiting proportions and, with the tail estimate,
for the limiting mean. Taking $n=\lfloor\log_2(cL)\rfloor$
gives \eqref{strictcount}. The extra step is to control a
smaller character field (\S\S\ref{lf:collapse}--\ref{lf:fixing}).

\clearpage
\subsection{The count at discriminant height}\label{sec:local}

For a signed squarefree integer $d\ne0$ take $D(d)=d$ if
$d\equiv1\bmod4$ and $D(d)=4d$ otherwise. This is a bijection
onto the fundamental discriminants and preserves all square classes.
But opposite parameters can have different heights. For instance
$5$ and $-5$ give $5$ and $-20$.

Fix a finite set $P$ of primes containing every prime dividing $2N$
and put $q=16\prod_{p\in P,\ p>2}p^2$. Fix a sign and a residue $a\bmod q$
with $p^2\nmid a$ for $p\in P$. The number of such $d$ with
$0<|d|\le Y$ and $d\equiv a\bmod q$ is
\[
 \frac Yq\prod_{p\notin P}(1-p^{-2})+O_q(\sqrt Y).
\]
Indeed insert $\sum_{m^2\mid d}\mu(m)$. Only $m$ coprime to $q$
occur. The progression count for each $m\le\sqrt Y$ is
$Y/(qm^2)+O(1)$, and extending the main term costs $O_q(\sqrt Y)$.

For odd $p\in P$ each unit square class has mass $p/(2p+2)$ and
each class of valuation one has mass $1/(2p+2)$. At two we obtain
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
$d$ at two & Residues mod $16$ & Cutoff on $|d|$ & Mass per class\\
\midrule
$1,5\bmod8$ & $4$ & $X$   & $1/3$\\
$3,7\bmod8$ & $4$ & $X/4$ & $1/12$\\
$2,6,10,14\bmod16$ & $4$ & $X/4$ & $1/24$\\
\bottomrule
\end{tabular}
\end{center}
The total weight is $4+4/4+4/4=6$. The class $1\bmod8$ has
two residues of full weight, giving $2/6$. Averaging the cutoff
gives $6/12=1/2$, so
\begin{equation}\label{mass}
 \#\D(X)=X/\zeta(2)+O(\sqrt X)=6X/\pi^2+O(\sqrt X).
\end{equation}
Every fixed tuple of finite square classes has positive mass,
equal on the two real signs. The squarefree and discriminant
orderings have the same negligible sets since
$|d|\le |D(d)|\le4|d|$.

Let $\pi$ be the unitary representation of $f$ and $\chi_{D,v}$
the local quadratic character. Outside $P$ the two inverse
inducing characters of the unramified principal series give
epsilon product $\chi_{D,p}(-1)$ after twisting. The product
formula for $\chi_D(-1)$ and invariance of the archimedean
discrete series under sign twist give
\begin{equation}\label{eq:sign}
 w(f_D)=(-1)^k\sgn(D)
  \prod_{p\in P}\varepsilon(1/2,\pi_p\otimes\chi_{D,p},\psi_p)\chi_{D,p}(-1),
\end{equation}
where $\psi$ is the standard adelic additive character. Each finite
factor depends only on the square class of $D$ at $p$, by the
Hilbert symbol description. The opposite real signs therefore
give opposite root numbers within each tuple. In particular
\begin{equation}\label{eq:balance}
 \#\{D\in\D(X):w(f_D)=\pm1\}=\tfrac12\#\D(X)+O_f(\sqrt X).
\end{equation}
For $(D,N)=1$ one has $w(f_D)=w(f)\chi_D(-N)$.
The progression $\mathcal F_X$ of positive squarefree multipliers
defined in \S\ref{analytic-setup} preserves each of the prescribed
local classes.

\clearpage
\subsection{Ono--Skinner and Fourier coefficients}\label{applications}

The exceptional count gives a main term in the family
of Ono and Skinner \cite[pp.~652--654]{OS}. The restriction to
squarefree fundamental discriminants matters for the constant.

\begin{corollary}[Prescribed quadratic character values]\label{OS-class}
Under the hypotheses of Theorem~\ref{gold}, fix a finite set
$S$ of primes and signs
$\varepsilon_p\in\{1,-1\}$ for $p\in S$. Put
\[
 \mathcal U(X)=\{D\in\D(X):D\text{ squarefree},\
                   \chi_D(p)=\varepsilon_p\ (p\in S)\}.
\]
For $j=0,1$ we have
\begin{equation}\label{OS-count}
 \#\{D\in\mathcal U(X):r_D=j\}
  =c_S X+O_{f,S}\!\left(\frac{X}{\log\log X}\right),
\end{equation}
where
\[
 c_S=\frac{2}{\pi^2}\prod_{p\in S}\delta_p,\qquad
 \delta_2=\frac12,\qquad \delta_p=\frac{p}{2(p+1)}\quad (p>2).
\]
\end{corollary}
\begin{proof}
A fundamental discriminant is squarefree exactly when it is odd.
Thus the first row of the table in \S\ref{sec:local} contributes
mass $2/3$. A prescription at $2$ retains just one of its two classes.
At an odd $p\in S$ the prescription selects one unit square class
of mass $p/(2p+2)$. Refine by all finite classes at $2N$.
In each resulting tuple the two real signs have equal main terms
and opposite root numbers. Each sign of the functional equation
therefore occurs $c_SX+O_{f,S}(\sqrt X)$ times. Remove the
exceptions using \eqref{headline}.
\end{proof}

\hdr{Example modulo 24}
The conditions $\chi_D(2)=1$ and $\chi_D(3)=-1$ on squarefree
fundamental discriminants say exactly $D\equiv17\bmod24$.
At $X=100$ the positive members are $17,41,65,89$ and the
negative ones $-7,-31,-55,-79$. In this progression
\[
 c_{\{2,3\}}=\frac{2}{\pi^2}\cdot\frac12\cdot\frac38
            =\frac{3}{8\pi^2}.
\]
The condition at two halves the mass of odd discriminants.
The condition at three removes multiples of three and halves
the remaining mass.

\begin{corollary}[Fourier coefficients at fundamental discriminants]\label{KZ-count}
Let $g=\sum_{n\ge1}c(n)q^n$ be a nonzero Hecke eigenform in
Kohnen's plus space of cusp forms of level $4$ and weight
$k+1/2$, $k\ge2$. Assume the comparison in Theorem~\ref{gold}
for its normalised level-one Shimura lift $f$. Then
\[
 \#\{D\in\D(X):(-1)^kD>0,\ c(|D|)\ne0\}
     =\frac{3X}{\pi^2}+O_f\!\left(\frac{X}{\log\log X}\right).
\]
\end{corollary}
\begin{proof}
The formula of Kohnen and Zagier \cite[Theorem 1]{KZ} identifies
$|c(|D|)|^2$ on these discriminants with
$C_g |D|^{k-1/2} L(f_D,k)$ for a constant $C_g>0$.
At level one $w_D=(-1)^k\sgn(D)$. Thus the admissible
discriminants are exactly the twists with root number $+1$,
and the count is the case $j=0$ of \eqref{halves}.
\end{proof}

The conclusion concerns the support of the coefficients.
For their signs, Lester and Radziwi\l\l\ \cite[Theorem 1]{LR}
show under the generalised Riemann hypothesis that each sign
occurs with positive proportion for real coefficients. The square
in the formula above loses this information.

\clearpage
\subsection{The mean and the size of the exceptions}\label{mean-intro}\label{moment-proof}

Write $\E_X$ for uniform averaging on $\D(X)$ and put
$L=\log\log X$ for large $X$. Merely bounding the number of
exceptions does not control the mean. For example, among $m$
equally likely orders of prescribed parity, increasing one order
by $2m$ raises the mean by two and changes the exceptional
proportion by at most $1/m$. We therefore prove a separate
uniform estimate for large orders in Part~\ref{analytic-part}.

\begin{theorem}[Moments]\label{moments}
Under the hypotheses of Theorem~\ref{gold}, for each fixed real $t>0$,
\begin{equation}\label{moment-rate}
 \E_X r_D^t=\frac12+O_{f,t}\!\left(\frac{(1+\log L)^t}{L}\right).
\end{equation}
In particular the mean analytic order tends to $1/2$.
\end{theorem}

Theorem~\ref{thm:high} in Part~\ref{analytic-part} gives, for some $c_f>0$, all $X\ge2$ and all integers $m\ge1$,
\begin{equation}\tag{T}\label{tail-front}
     \#\{D\in\D(X):r_D\ge m\}\ll_f Xe^{-c_fm}.
\end{equation}
This estimate is independent of the Selmer argument. By itself
it allows a fixed mass at order two.

\begin{proof}[Proof of Theorem~\ref{moments}]
Put $p=B_f(X)/\#\D(X)$. Since $b_D^t=b_D$, the difference
$r_D^t-b_D$ is nonnegative and supported on the exceptional set.
For $p>0$ take $M=\lceil 1+c_f^{-1}\log(1/p)\rceil$ with
$c_f$ as in \eqref{tail-front}. Orders at most $M$ contribute
at most $pM^t$ to the average difference. For the rest,
\eqref{tail-front} and \eqref{mass} give
\[
 \begin{aligned}
 \sum_{m>M}m^t\Pr_X(r_D=m)
 &\ll_f \sum_{j\ge1}(M+j)^t e^{-c_f(M+j)}\\
 &\le M^t e^{-c_fM}\sum_{j\ge1}(1+j)^t e^{-c_f j}
 \ll_{f,t} pM^t .
 \end{aligned}
\]
Here $\Pr_X$ is uniform probability on $\D(X)$. Thus
\[
 0\le \E_X(r_D^t-b_D)\ll_{f,t}p\big(1+\log(1/p)\big)^t ,
\]
with the right side interpreted as zero when $p=0$. This
function of $p$ is increasing near zero. By \eqref{headline},
$p\ll_f 1/L$ for $L=\log\log X$. Equation~\eqref{eq:balance}
gives $\E_X b_D=1/2+O_f(X^{-1/2})$, proving \eqref{moment-rate}.
\end{proof}

\hdr{The converse}
Every exception adds at least two to its minimum order. Thus
$2 B_f(X)/\#\D(X)\le \E_X r_D-\E_X b_D$.
The mean limit implies density zero of the exceptions using only
the sign count. For the reverse direction even a qualitative
bound $p=o(1)$ suffices once the exponential estimate is available.

\hdr{Ordering by squarefree parameter}
The same limits and rates hold for signed squarefree $d$ with
$0<|d|\le X$. Using cutoff $X$ in all three rows of the table
in \S\ref{sec:local} gives $6X/\pi^2+O_f(\sqrt X)$ per root
number. Since $|D(d)|\le4X$, both \eqref{headline} and
\eqref{tail-front} transfer by using height $4X$ on the right.
The preceding moment argument now applies unchanged.
\clearpage
\subsection{Several forms at the same discriminant}\label{simultaneous}

How often can two central values be nonzero at once? The signs
can force one of the two to vanish at every discriminant, even
when each value separately is nonzero half the time. For any
fixed list, the exceptional count reduces this question to a
finite calculation with root numbers. Diaconu \cite{Di} makes
this deduction for elliptic curves from the density conjecture,
using squarefree parameters.

Fix $f_1,\ldots,f_h$ as in Theorem~\ref{gold}, of possibly
different weights and levels. Write $r_i(D)$ and $w_i(D)$ for
their twisted central orders and signs. Take a finite set $P$
containing all primes dividing twice the product of the levels.
For a tuple $u$ of local square classes at $P$, let $\mu(u)$ be
the product of the masses in \S\ref{sec:local}. Write
$w_i(\sigma,u)$ for the sign in \eqref{eq:sign} when
$\sgn(D)=\sigma$ and $D$ has tuple $u$.

\begin{corollary}[Simultaneous orders]\label{simultaneous-count}
Suppose each $f_i$ satisfies the hypotheses of Theorem~\ref{gold}.
Given
$\boldsymbol j=(j_1,\ldots,j_h)\in\{0,1\}^h$, put
\[
 m(\boldsymbol j)=\frac12\sum_{\sigma=\pm1}\ \sum_u
      \mu(u)\prod_{i=1}^h\one_{\{w_i(\sigma,u)=(-1)^{j_i}\}}.
\]
Then
\[
 \#\{D\in\D(X):r_i(D)=j_i\ \text{for every }i\}
  =\frac{6}{\pi^2}m(\boldsymbol j)X
      +O_{f_1,\ldots,f_h,P}\!\left(\frac{X}{\log\log X}\right).
\]
If $m(\boldsymbol j)=0$ this set is empty for every $X$.
\end{corollary}
\begin{proof}
The count of discriminants with the required signs has the
displayed main term and error $O_P(\sqrt X)$. Each tuple has
positive mass, so zero mass excludes the pattern entirely.
Within the sign count we lose at most $\sum_i B_{f_i}(X)$
discriminants. This proves the assertion.
\end{proof}

\hdr{An example in three weights}
Take $\Delta,E_4\Delta,E_6\Delta$, where $E_4,E_6$ are the
normalised Eisenstein series of level one. These are the
normalised eigenforms in the one-dimensional cusp spaces of
weights $12,16,18$. At level one the sign is $(-1)^k\sgn(D)$.
\begin{center}
\begin{tabular}{@{}lllc@{}}
\toprule
 & Root numbers & Minimum orders & Mass\\
\midrule
$D>0$ & $(+,+,-)$ & $(0,0,1)$ & $1/2$\\
$D<0$ & $(-,-,+)$ & $(1,1,0)$ & $1/2$\\
\bottomrule
\end{tabular}
\end{center}
Under the comparison hypothesis the first two values are nonzero
together for almost all positive discriminants. The first and third can never be
nonzero together. Each form has balanced signs,
yet only two of the eight patterns in $\{0,1\}^3$ can occur.

The list stays fixed here. Wang \cite[Theorem 1.5]{Wang} produces
common sets of positive lower density for certain infinite
families at levels two and six. The finite sum of errors above
gives no such uniformity.
\clearpage
\subsection{Comparison inputs and further consequences}\label{inputs}

\hdr{Density and moments}
The count of strict kernels (Part~\ref{density-part}) adapts the
Selmer methods of Smith \cite{I,II}. For the pointwise implication
we extend the theta congruence method of \cite{OA} to the prime two.
In weight two the Heegner point argument of \S\ref{logcompare}
proves the implication without a period comparison hypothesis.
For $k\ge2$ we assume the flag calculus and period comparison at
a point of \cite[Theorems 5.2 and 5.5]{O} for the geometric systems
in Theorem~\ref{arch}, for each form to which we apply \eqref{point}.
Lemma~\ref{row} gives the precise consequence used in \S\ref{derivative}
to pass from a cycle class to a nonzero derivative.

\hdr{Algebraic independence}
Let $\mathcal P$ be the period field in \S\ref{ind:coeff}.
Among its elements are the algebraic numbers, pure periods from
the systems specified there, logarithms of positive rationals and
convergent multiple zeta values. Theorem~\ref{ind:thm} treats
derivatives of distinct primitive forms of negative root number
and their coefficient conjugates. The twist consequence can be
stated quantitatively. Put
\[
 \mathcal F_f^-(X)=\{f_D:D\in\D(X),\ w_D=-1\},
 \qquad
 K_f(X)=\mathcal P\big(L'(g,k):g\in\mathcal F_f^-(X)\big).
\]
The set counts each primitive form once, even if it has several
discriminant labels. Under the comparison hypothesis of
\S\ref{ind:coeff}, in every weight, we obtain
\begin{equation}\label{trdeg-intro}
 0\le \#\mathcal F_f^-(X)-\operatorname{trdeg}_{\mathcal P} K_f(X)
       \ll_f X/\log\log X .
\end{equation}
In the absence of a nontrivial quadratic self-twist the
transcendence degree is therefore $3X/\pi^2+O_f(X/\log\log X)$.

Here is the point of counting forms. Suppose $\xi$ is a nontrivial
quadratic character with $f\otimes\xi\simeq f$ and
$\chi_{D'}=\chi_D\xi$. The primitive forms $f_D$ and $f_{D'}$
coincide, and so do their derivatives. The polynomial $X_1-X_2$
already gives a relation if we count that derivative twice.
Both discriminants still count towards the density theorem.
Corollary~\ref{ind:distinct} computes the correction. For the
curve $y^2=x^3-x$ the leading term changes from $3X/\pi^2$
to $9X/(4\pi^2)$.

\hdr{The additional hypotheses}
Even in weight two we now assume flag and period comparison for
the coefficient and height systems and their tensor products.
The remaining conditions on a form are alternatives.
\begin{itemize}[leftmargin=1.5em,itemsep=3pt,topsep=4pt]
\item Strict vanishing at every dyadic place supplies every
coefficient projection needed in the argument. Discarding the
union in \eqref{union} suffices for \eqref{trdeg-intro}.
\item One place suffices in weight two because the rational Heegner
class survives at every coefficient embedding. In higher
weight the argument from one place assumes rationality of
the orbit spans of fixed Betti rows (\S\ref{ind:rationality}).
\item In weight two, a form already known to have analytic order
one supplies a nonzero Heegner projection by a height formula.
This case uses no strict count or theta congruence.
\end{itemize}

The distinction affects even a list of length one. In the last
case the conditional conclusion is transcendence of $L'(g,1)$
over $\mathcal P$. For two distinct eligible negative-sign forms,
even the ratio of their derivatives is transcendental over this
field. Clearing denominators in an algebraic equation for the
ratio would produce a forbidden homogeneous relation.
\clearpage
\subsection{A guide to the proof}\label{plan}

There are two paths to follow. The first counts strict Selmer
classes and then tests a single twist. The second controls the
sizes of the exceptional orders. The paths meet only in the
moment estimate. Part~\ref{independence-part} is a further
application of the period argument.

\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}L{.16\linewidth}L{.47\linewidth}L{.29\linewidth}@{}}
\toprule
Parts & Task & Conclusion\\
\midrule
\ref{density-part}
 & Count reductions of pairs of classes which continue to lift.
 & Theorem~\ref{strict}, one place at a time.\\
\ref{relative-part}
 & Choose two auxiliary fields and compute relative parity.
 & The one-sided vanishing in Corollary~\ref{fields}.\\
\ref{theta-part}--\ref{extensionpart}
 & Turn a zero CM sum into a nonzero class in the space just shown to vanish.
 & The CM sum is nonzero (Proposition~\ref{goal}).\\
\ref{cm-part}
 & Use a Heegner point in weight two and period comparison in higher weight.
 & Proposition~\ref{heightgoal}, hence Theorem~\ref{ptw}.\\
\ref{analytic-part}
 & Bound large orders by testing completed derivatives of matching parity.
 & Theorem~\ref{thm:high}, hence Theorem~\ref{moments}.\\
\ref{independence-part}
 & Use comparison on tensor products in every weight.
 & Theorem~\ref{ind:thm} and \eqref{trdeg-intro}.\\
\bottomrule
\end{tabular}
\end{center}

\hdr{Why a pair of classes appears}
Fix a place and let $s$ be the dimension of the strict kernel.
The two isotropic local lines at two give Selmer spaces of
dimensions $s$ and $s+1$ in some order. If the strict kernel is
nonzero, one of these spaces contains a rational plane. Testing
both choices avoids deciding which is larger.

A useful count records the reduction modulo four of a pair of
classes, once for each distinct label. A pair admitting many
lifts is still counted once. At level $j$ the pairing gives
a value $q_j$ killed by four. Count labels satisfying $2q_j=0$
by $a_j$, and those satisfying $q_j=0$ by $h_j^0$.
For a cyclic value group of order four the test has the form
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Value of $q_j$ & $0$ & $1$ & $2$ & $3$\\
\midrule
Contribution to $a_j$ & $1$ & $0$ & $1$ & $0$\\
Contribution to $h_j^0$ & $1$ & $0$ & $0$ & $0$\\
Contribution to $2h_j^0-a_j$ & $1$ & $0$ & $-1$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
A label surviving at level $j+1$ must have value zero at level $j$.
The last row shows what it costs to save a factor of two on
average. One must compare zero with a specified nonzero value of
order two.

\hdr{Where the saving comes from}
The hard inequality is the second one in Proposition~\ref{step}.
With $L=\log\log X$ it gives, on each retained class,
\[
  2\E a_{j+1}\le 2\E h_j^0\le \E a_j+\exp(-\exp(L/9)).
\]
One compares pairing values by varying prime factors of a twist.
The problem is that changing a prime can change the set of
admissible pairs. Lemma~\ref{closed} determines a missing corner
of a cube of choices from the other corners. This removes one
indicator before taking a character sum. The last prime is then
used to test the pairing. Iterating the resulting inequality
requires no independence across levels.

For the density limit alone, take the smaller depth in
\eqref{parameters}. One can pay for the entire compositum of the
auxiliary fields and use the cyclic subgroup generated by the
last Frobenius. This gives $O_f(X/\sqrt{\log\log X})$. For the
stronger error, the comparison of components in
\S\ref{lf:collapse}, the common space calculation in
\S\ref{lf:common} and the small index argument in \S\ref{lf:fixing}
reduce the field degree entering the prime estimate. Both counts
also require bounds on the initial number of labels and the
discarded mass (\S\ref{loss}).

\hdr{Why four twists appear}
Let $g$ be the form being tested, with root number $w$ and strict
kernel zero at all dyadic places. Choose negative auxiliary
discriminants $A,B$ successively as in Corollary~\ref{fields}.
Theorem~\ref{strict} lets us require strict vanishing for the other
three twists as well. At a fixed place let $s$ now denote the
dimension of the \emph{full} Selmer group for $g$. Relative parity
gives the following square. Each pair records the root number and
the Selmer dimension.
\[
 \begin{array}{ccc}
 g\quad(w,s)&\xrightarrow{\quad\chi_A\quad}&g_A\quad(-w,1-s)\\[3pt]
 {\scriptstyle\chi_B}\big\downarrow &&{\scriptstyle\chi_B}\big\downarrow\\[3pt]
 g_B\quad(-w,1-s)&\xrightarrow{\quad\chi_A\quad}&g_{AB}\quad(w,s)
 \end{array}
\]
Each row has total dimension one, whether $s=0$ or $1$.
The same discriminants must work at every dyadic place, even
when $s$ varies with the place.

Over $K=\Q(\sqrt A)$ the two rows give two lines. Over
$\Q(\sqrt A,\sqrt B)$ the crucial assertion is that a class
finite away from two, trivial over one chosen place of $K$ above
two and unrestricted over the other must vanish.

\hdr{Two implications involving one sum}
The rest of the pointwise proof revolves around the CM sum in
\eqref{psum}. If it vanished, theta congruences would produce a
nonzero class with exactly these forbidden local conditions.
This is the argument of Parts~\ref{theta-part}--\ref{extensionpart}.
The independent implication in Part~\ref{cm-part} takes a
nonzero sum to a simple zero over $K$. In higher weight, under
the comparison assumption, one Frobenius splitting for two signed extensions gives a rational
row that detects the archimedean pairing and kills the
logarithmic terms. The final equality is
\[
 1=\ord_{s=k}L(g/K,s)
   =\ord_{s=k}L(g,s)+\ord_{s=k}L(g_A,s).
\]
The signs are opposite, so both orders are minimal.

\hdr{Beyond nonvanishing}
A nonzero derivative can still be algebraic. To rule out a
polynomial relation, Part~\ref{independence-part} treats a finite
list of forms at once. A commutator acts by translation on their
height coordinates and trivially on the coefficient periods.
A polynomial of total degree $d$ can then be differentiated $d$
times in a suitable direction. The result is a nonzero constant,
incompatible with the original period relation. The proof has to
realise these differentiations by rational rows on one system.
This is where the restriction on the period field enters.

\clearpage
\begingroup
\small
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{1.0em}{2.4em}}
\renewcommand*\l@subsection{\@dottedtocline{2}{2.5em}{3.2em}}
\makeatother
\tableofcontents
\endgroup
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}

\clearpage\runningtitle{The strict Selmer group}
\clearpage
\part{The strict group in the twist family}\label{density-part}
\section{Two rational conditions and their integral models}\label{models}
Let $\OO,\vp,\kk$ be the integers, a uniformizer and the
residue field of $E$. Write $e=v_\vp(2)$, $\F$ for the
two-element field and $G=G_\Q$. We use the standard facts
about the Deligne representation, in particular absolute
irreducibility, oddness, the de Rham property and the
good Frobenius polynomials \cite{Ka}.
For each quadratic local character at two, take $W=V_D$ locally
with that character. There are no invariants. Indeed a local
character extends to a global quadratic character. For the
primitive twist the inverse roots of the classical local
polynomial have absolute value strictly below $2^k$.
Apply \cite[(14.10.3)--(14.10.5)]{Ka} at the central twist,
using crystalline periods at two. An invariant would give
an inverse root $2^k$. At an odd finite place the
corresponding assertion holds for the same reason. By duality
and the Euler characteristic,
\[
   H=H^1(\Qt,W)\quad\text{has dimension two over } E ,
   \qquad H^1(\Q_p,V_D)=0\quad (p\ne2).
\]
The local Tate form $B$ on $H$ with the determinant pairing is
perfect symmetric. The line $L=\Hf(\Qt,W)$ is self-annihilating by
\cite[(3.8)]{BK}. There is exactly one other isotropic line
$L^\alt$. In fact, choose $x$ spanning $L$ and $B(x,y)=1$.
Then $y-B(y,y)x/2$ spans $L^\alt$. This construction takes place
over $E$. We never assume that a dyadic lattice is the sum of
its intersections with the two lines.

For a rational local subspace $J$ at two, write $S_D(J)$
for rational global cohomology with the usual finite conditions
elsewhere and this condition at two. Put $S_D^\st=S_D(0)$ and
$S_D^\vr=S_D(H)$. The image of $S_D^\vr$ in $H$ is its own
annihilator by Poitou--Tate duality, since the conditions away
from two are self-dual. Equivalently apply the exact sequence
for relaxing the zero condition, whose dual at two is the
full condition. The map from $H$ to the dual of the relaxed
global space is adjoint to localization. The image is
therefore one of $L,L^\alt$, and
\begin{equation}\label{otherline}
 \big\{\dim_E S_D(L),\ \dim_E S_D(L^\alt)\big\}
     =\big\{\dim_E S_D^\st,\ 1+\dim_E S_D^\st\big\}.
\end{equation}
This is pointwise in $D$. In particular the maximum controls
the strict dimension independently of parity.

\begin{proposition}\label{boundJ}
For every choice, for each local quadratic character
at two, of $J$ equal to one of these two lines,
the number of $D\in\D(X)$ with $\dim_E S_D(J)\ge2$
satisfies the bound on the right of \eqref{headline},
with constants depending on $f,E$.
\end{proposition}

\noindent
By applying this twice, \eqref{otherline} gives
Theorem~\ref{strict}. We now prove Proposition~\ref{boundJ}.
The same rational choice is used for every stable lattice.
No comparison of the integral reductions of the two lines
is needed.

\subsection{Local conditions at finite exponent}
For a stable $\OO$-lattice $T\subset V$ write
\[
 A=V/T,\qquad R=\OO/2,\qquad U=T/2T=A[2],\qquad
                          M=T/\vp T=A[\vp] .
\]
Use a superscript $\chi$ for quadratic twisting.
Fix an identification $\bigwedge^2T\simeq\OO(1)$.
Write $[x,y]$ for the determinant in this identification
and on the reductions. It works equally for any twist.
On $U$ the form is invariant since the cyclotomic character
is trivial modulo two.

Use on $A^\chi$ the images of the rational conditions, on
$A^\chi[a]$ the inverse images of these conditions, where
$a$ is a nonzero nonunit of $\OO$. These define Selmer
groups $S_T(\chi)$ and, when $a=2^j$, $S_{T,j}(\chi)$.
Use $T/2^jT$ coordinates, so multiplication down the
tower is reduction in the coordinates. We record the
properties used below.
\begin{enumerate}
\item For every $a$, the inverse image is the reduction
of the integral condition on $T^\chi$ obtained as the inverse
image of the rational subspace. Indeed for a class mapping
to the image of a rational class $z$ in the subspace,
$az$ lifts integrally. Subtract the reduction of the lift
using $T/aT\simeq a^{-1}T/T$. The remaining Kummer boundary
from $H^0(\Q_v,A^\chi)/a$ is itself such a reduction.
The assertion works for actual cocycles by lifting
coboundaries.
\item The finite conditions are self-annihilating. At a
finite place the integral inverse image has rank $\one_{v=2}$
and torsion $H^0(\Q_v,A^\chi)$. Its image modulo $a$ has
length
\[
 v_\vp(a)\one_{v=2}+\leng_\OO H^0(\Q_v,A^\chi[a]),
\]
half the local length by local duality and Euler
characteristic. Here the inverse image is saturated.
Integral cups vanish in the torsion-free $H^2(\Q_v,\OO(1))$
by rational isotropy. At infinity write $c$ for twisted
conjugation. If the two eigenlattices together have
index of length $d_0$, the image of either projector
contains its eigenlattice with quotient of length $d_0$.
Integral $H^1$ is the negative eigenlattice modulo
$(1-c)T$, cyclic of length $e-d_0$. Integral $H^2$ is
likewise cyclic of the same length using the positive line.
Thus the image in $H^1$ modulo $a$ has half the full length,
by the cohomology sequence. Isotropy follows on the negative
line. These arguments apply to all $e$.
\item At a good odd prime unramified in $\chi$ the finite
condition is unramified cohomology. Integral cocycles in the
condition are unramified by torsion freeness on inertia,
and any value at Frobenius lifts unramified. At a good odd
prime ramified in $\chi$ they are boundaries of elements
of $\tfrac12 T$, since the rational condition is zero and
twisted inertia acts by sign. The value on a chosen tame
generator $\TI_p$ in the pro-two quotient determines such
a boundary. If Frobenius acts trivially on $U$, agreement
on this value modulo $2^j$ also gives agreement of the
local cocycles modulo $2^j$. Indeed changing the primitive
by $2^{j-1}T$ does not change its boundary modulo $2^j$.
At \emph{any} such ramified prime a level-one cocycle with
zero inertia has zero local class, by dividing the even
inertia of a local integral lift by two.
\end{enumerate}

\subsection{Global integral classes and the pairing}

The finite Selmer groups are finite by bounded
ramification and Hermite--Minkowski. There are exact
sequences
\begin{equation}\label{kum}
0\to(A^\chi)^G/2^j(A^\chi)^G\to S_{T,j}(\chi)
                          \to S_T(\chi)[2^j]\to0.
\end{equation}
Thus $S_T(\chi)$ is cofinitely generated. Its Tate module
$B_T$ identifies with the lattice in the rational Selmer
group given by the image of integral cohomology intersected
with that group. In detail, work unramified outside a finite
set including infinity, $2$, the level and the ramification
of $\chi$. At the remaining places the conditions are
unramified. Take inverse limits under doubling. The Kummer
kernels have limit the finite torsion image of the invariants
since the latter are finite by irreducibility and compactness.
The inverse limit of the middle terms is the corresponding
integral Selmer group since the conditions lift locally
and the degree-zero terms are finite. One may equivalently
test the inverse images of the rational conditions in the
limit, by compactness of integral local cohomology.
Inverting two therefore gives precisely the rational space.

For the determinant pairing over $\OO$ use the scalar
trace $t(a)=\tr_{E/\Qt}(\delta a)$ with a generator $\delta$
of the inverse different. This gives perfect duality over
$\Zt$. We use the Cassels--Tate pairing $\CT_\chi$ on
$S_T(\chi)$, with values in $E/\OO$ and radical its
divisible subgroup. In this notation the trace of a value
against $a\in\OO$ is the ordinary pairing for $t$ with the
first argument multiplied by $a$. Existence and uniqueness
follow from trace duality. It is balanced over $\OO$ by
naturality since scalars are self-adjoint. The construction,
duality and finite-level formula are those of
\cite[Theorem 1.3 and \S\S3--4]{MS}. In particular the
value on classes represented at exponents $2^j$ and $4$
is obtained from the finite sequence
\begin{equation}\label{4seq}
 0\to A^\chi[4]\to A^\chi[2^{j+2}]
                   \xrightarrow{4} A^\chi[2^j]\to0 .
\end{equation}
The local conditions restrict and project as required by
the image definition and the integral lifts. Explicitly,
pull back the rational sequence $T^\chi\to V^\chi\to A^\chi$
to $A^\chi[2^j]$. The middle lattice becomes $2^{-j}T^\chi$.
Pushing out by reduction of the kernel modulo four gives
\eqref{4seq}, identifying the new middle by division by
four modulo $T^\chi$. On the dual of the kernel this uses
the inclusion of the $4$-torsion. Apply naturality as in
\cite[\S4.2, Example 4.12]{MS}. Alternation
of this linking pairing is unnecessary for the density
argument.

We shall represent members of $B_T$ by integral cocycles
satisfying the inverse images of the rational conditions.
Two such representatives of the same member differ by
the boundary of a rational vector whose boundary is
integral. In particular
\begin{equation}\label{primitive}
 \begin{gathered}
 \text{if an integral Selmer cocycle reduces modulo $\vp$
 to a coboundary,}\\
 \text{its image in $B_T$ belongs to $\vp B_T$.}
 \end{gathered}
\end{equation}
Lift the coboundary, subtract it, then divide the integral
cocycle by $\vp$. All the rational conditions are subspaces.
\section{Lattices at a given twist height}\label{lattices}

The homothety classes of stable lattices form a nonempty
finite subtree of the Bruhat--Tits tree. Indeed every fixed
class is fixed integrally by the unit determinant condition,
and paths between fixed vertices are fixed. An infinite
locally finite subtree would have a ray, giving nested
sublattices with cyclic quotients of increasing length,
each containing a primitive vector of the first lattice.
By compactness the intersection would span an invariant
line in $V$. Neighbors of $T$ correspond to invariant
$\kk$-lines in $M$. The associated lattice $T'$ is
obtained by adjoining the $\vp$-divisions of the line
and $A'=A/L$. The two maps of Selmer lattices $B_T,B_{T'}$
induced by inclusion and multiplication by $\vp$ compose
to multiplication by $\vp$.

For Part~\ref{density-part} fix a finite Galois extension
$K/\Q$ containing $\sqrt{-1}$ and trivializing the
$4$-torsion of $A$ at every vertex. Choose a finite
set $P$ of places containing infinity, the prime divisors
of $2N$, the ramification of $K$ and the auxiliary
primes of Section~\ref{sections}. Write
$\Delta=\Gal(K/\Q)$ and $\KK=K(P)$ for the maximal
elementary abelian two-extension of $K$ unramified
outside $P$. It is finite by Kummer theory and Galois
over $\Q$. Order by
\[
            h(\chi)=\prod_{p\notin P,\ \chi\
                          {\rm ramified\ at}\ p}p\le H .
\]
We have $h\le |D|\ll_P h$ and boundedly many twists
per squarefree height. Hence an upper bound up to
$H=X$ suffices. Put
\begin{equation}\label{parameters}
 \begin{gathered}
 L=\log\log H,\qquad
  n=\left\lfloor\log_2(cL)\right\rfloor
   \quad\text{or}\quad
  n=\left\lfloor\log_4(cL)\right\rfloor,
     \qquad m=2,\qquad B_0=L^{1/4}.
 \end{gathered}
\end{equation}
Here $n$ counts the stages of the lifting test.
The larger depth gives \eqref{strictcount}. The smaller depth
already gives a density-zero exceptional set for the strict kernel.
Use a sufficiently small fixed $c>0$ depending on the
fixed data and on the starting level $j_0$ specified in
Section~\ref{loss}. It suffices to meet the degree bounds
of Sections~\ref{blocks} and~\ref{lf:estimate}.
We take $H$ sufficiently large. At either depth a cube
uses $m=2$ slots per direction, and only the first two
moments of the initial count will be used.
All implied constants in this part may
depend on the fixed representation and coefficient field.
The notation for fields and parameters in
Parts~\ref{relative-part} onward will be local to
those arguments.

\subsection{Deficits at any vertex}\label{sec:defect}
Let $N_0$ be the number of vertices, $b=[\kk:\F]$ and put
\[
 A_T=V/T,\qquad U_T=A_T[2],\qquad M_T=A_T[\vp],
                        \qquad u=\dim_{\F}U_T=2eb .
\]
Let $S$ index the prime divisors of the height and let
$\sigma_s\in\Delta$ be their untwisted Frobenius elements,
using any lifts to $K$.

For $A=\bigoplus_{i=1}^t A_{T_i}$ and a stable additive
subgroup $Q\subseteq A[2]$ put $B=A/Q$ and
\[
 g_B(\sigma)=\dim_{\F} B[2]^\sigma,\qquad
 F(B)=\sum_{s\in S}g_B(\sigma_s).
\]
The maximum and the deficit are
\[
             F_*=\max_T F(A_T),\qquad r(B)=tF_*-F(B).
\]
Use subscripts $T$ for $A_T$. Note that $B[2]$ is a subquotient of $A[4]$, so the fixed
dimension function is well defined on $\Delta$.

\begin{lemma}\label{super}
The deficit $r(B)$ is nonnegative for \emph{all} such tuples.
For the $\OO$-span $J=\OO Q$ we have
\begin{equation}\label{span}
            r(A/J)\le C_0 r(A/Q),\qquad C_0=\#(\OO/2)^\times .
\end{equation}
\end{lemma}

\begin{proof}
Indeed $F(A/Q)$
is supermodular in $Q$, by applying two-torsion and fixed
points to
\[
 0\to A/(Q\cap Q')\to A/Q\oplus A/Q'\to A/(Q+Q')\to0 .
\]
For a single vertex, the sum of all maximizers is then a
maximizer, stable under units and hence under $\OO$.
The quotient corresponds to a stable lattice. For a tuple
filter by the summands. The successive quotients are
single modules modulo additive subgroups of two-torsion,
so subadditivity proves the assertion.

To see \eqref{span} sum the unit translates one by one and use the
nonnegativity of the deficit at each intersection. Units suffice because
a nonunit is the sum of two units in a local ring.
\end{proof}

For a vertex maximizing $F$ we obtain the smallest
first moment bound below. We will move a bounded distance from such
a vertex as we test a rational plane. Keeping small
positive deficits in the estimates avoids any loss from
ties of distinct fixed dimension functions.
\section{Ramification sections and the local test}\label{sections}

In the prime calculations we write the characters
additively, with values in $\F$. In the cochain
calculations we use the corresponding signs. Allow
$A,U,T$ also to denote finite direct sums of the
modules, with a common twist.

\subsection{Choosing one cocycle per prime}

For each cyclic subgroup $C\subset\Delta$ write $F=K^C$.
Include in $P$ enough rational primes that the primes of
each such $F$ above $P$ generate $\cl_F/2\cl_F$.
For each rational prime $p\notin P$ and each prime above
it in $\KK$ fix one extension of the prime to $\ol\Q$.
Use the associated decomposition group, a lift $\Fr_p$
of arithmetic Frobenius, and a tame inertia element $\TI_p$
which generates the pro-two tame quotient. The notation
$p$ will include this choice where needed. Put
$\sigma_p=\Fr_p|_K$, $\ta_p=\Fr_p|_{\KK}$.
Set $C=\langle\sigma_p\rangle$, $F=K^C$.
The prime $\PPp$ of $F$ underneath the chosen lift has
degree one. Choose $\alpha_p\in F^\times$ with odd valuation
at $\PPp$ and even valuations at every other prime away
from $P$. This is possible by the choice of $P$.

For fixed $\ta_p$ we can and do make the local
squareclasses of $\alpha_p$ at all places above $P$
constant. Indeed take a ray modulus there, including
real places, deep enough that ray units congruent to
one are local squares. The elementary two-quotient of the
ray class group corresponds by class field theory to
an extension contained in $\KK$, since its compositum
with $K$ is elementary abelian over $K$ unramified off
$P$. Equality of $\ta_p$ fixes the Frobenius there,
using the degree-one property. Relative to a reference
prime $\PPp_0$ the ideal $\PPp/\PPp_0$ is therefore a
square times a principal ray ideal. Multiply the reference
$\alpha_{p_0}$ by a generator of the latter satisfying
the ray conditions.

Use the permutation module $M_p=\F[\Delta/C]$, with
basis vector $e_p$ at $C$. Take a representative
$\B_p\in Z^1(G,M_p)$ of the class corresponding to the
Kummer character of $\alpha_p$ by Shapiro's lemma. In
particular the $e_p$-coordinate on $G_F$ is this character.
It is unramified off $P,p$ and
\[
                          \B_p(\TI_p)=e_p .
\]
Indeed the coordinates on inertia are the Kummer
characters at the primes obtained by translating the lift.
The orbit of $e_p$ under the decomposition group is a
singleton and only this prime has odd valuation over $p$.
Inertia acts trivially on the module. At each place $v$ of
$P$ the \emph{cohomology class} of the restriction is fixed
by $\ta_p$. To see this, decompose the permutation module
into decomposition-group orbits. Evaluation at one
representative per orbit on its stabilizer gives by
Shapiro precisely the corresponding local Kummer classes.
This assertion allows arbitrary coboundaries in the
chosen representatives.

For any $\F[\Delta]$-module $U$ and $n\in U^{\sigma_p}$
write $B_p(n)$ for the image of $\B_p$ under the
equivariant map $e_p\mapsto n$. Use $B_p^\vee(r)$ for
the same construction with the dual $U^\vee$.
The augmentation $\chi_p$ is a quadratic character
ramified at $p$, unramified outside $P,p$.

\subsection{Parameters and Frobenius values}

For a fixed choice of the lifts of the distinct height primes,
the twists of this height are parametrized without repetition by
\[
                      \chi=\chi_0+\sum_{s\in S}\chi_{p_s},
\]
where $\chi_0$ runs through all characters unramified
outside $P$. These base choices are finite and independent
of the primes. Every class in $H^1(\Q,U)$ unramified
outside the union of $P$ and the height primes has a
unique expression
\begin{equation}\label{pars}
           \phi=\phi_0+\sum_{s\in S} B_{p_s}(n_s),
  \qquad \phi_0\in\hzero(\Q,U),\quad n_s\in U^{\sigma_s},
\end{equation}
read on cohomology. Here $\hzero$ allows ramification only
in $P$ and $\sigma_s=\sigma_{p_s}$. Indeed $n_s$ is the
value on $\TI_{p_s}$, fixed by Frobenius by the tame
relation. Subtracting the indicated classes removes all
ramification there. Each cocycle representing $\phi_0$
factors through $\Gal(\KK/\Q)$ since on $G_K$ it becomes
an additive homomorphism unramified off $P$. In particular
$\hzero$ is finite. Both \eqref{pars} and its projections
to inertia commute with direct sums and maps of modules.

At a height prime $p=p_s$, abbreviate $\sigma=\sigma_s$
and $n=n_s$. The local condition of Section~\ref{models} says
exactly
\begin{equation}\label{local}
 \phi(\Fr_p)=\partial_\sigma n+\chi(\Fr_p)n
     \quad\text{in } U/(\sigma-1)U,\qquad
 \partial_\sigma n=\frac{(\rho(\Fr_p)-1)\tilde n}{2}\bmod2 .
\end{equation}
Here $\tilde n$ lifts $n$ to the direct sum of the
lattices, $\rho$ is the untwisted action, and the right
side is read in coinvariants. It is fixed by $n,\sigma$
and the indicated bit. To verify this, the local integral
cocycle is a twisted boundary of a vector in $\tfrac12 T$,
where the notation includes sums. Take that vector to be
$\tilde n/2$. Its inertia value reduces to $n$ and its
Frobenius value gives \eqref{local}. Changing the lift
adds an unramified boundary modulo two. Conversely the
difference with a cocycle satisfying \eqref{local} is an
unramified boundary. At $P$ the tests on \eqref{pars}
are fixed by the $\ta_{p_s}$, since both the quadratic
characters and the cohomology classes there are fixed.
We can omit those tests in upper bounds.

For $S\ne\varnothing$ set
\begin{equation}\label{aff}
 Q=\langle g n_s+g' n_t:s,t\in S,\ g,g'\in\Delta\rangle_\F,
 \qquad \A=n_{s_0}+Q,\quad s_0\in S .
\end{equation}
In $U/Q$ the common image $\bar n$ is invariant and each
$B_{p_t}(n_t)$ becomes $\chi_{p_t}\bar n$. Projecting
\eqref{local} thus gives the necessary condition
\begin{equation}\label{proj}
        \bar\phi_0(\Fr_p)
       =\overline{\partial_\sigma n}+\chi_0(\Fr_p)\bar n
              \quad\text{in }(U/Q)/(\sigma-1)(U/Q).
\end{equation}
Fix $Q,\A,\phi_0,\chi_0$ and the $\ta_{p_s}$. At each
position the choices of $n_s$ satisfying \eqref{proj}
in $\A\cap U^{\sigma_s}$ form an empty set or a translate of
\[
 \im\left(((A/Q)[2])^{\sigma_s}\longrightarrow Q^{\sigma_s}\right)
       \quad\text{of size}\quad
     C_s=\frac{\#((A/Q)[2])^{\sigma_s}}{\#(U/Q)^{\sigma_s}} .
\]
Indeed multiplication by two gives the exact sequence with
middle term $(A/Q)[2]$, kernel $U/Q$ and quotient $Q$.
The obstruction to a fixed lift of a difference in
$Q^{\sigma_s}$ is precisely its $\partial_{\sigma_s}$
projected to the indicated coinvariants. When $\sigma_s=1$
one may use the whole coset, of size $\#Q$.
\section{Two reciprocity calculations}\label{recip}

\subsection{Distinct primes}
At two different positions let
\[
 s_p(q)=\B_p(\Fr_q)\bmod(\sigma_q-1)M_p,
              \qquad
 s_p(p)=\B_p(\Fr_p)\bmod(\sigma_p-1)M_p .
\]
Call these the pair and diagonal symbols respectively.
Use the chosen Frobenius lift throughout, including on the
diagonal. At fixed $\ta_p,\ta_q$, prescribing $s_p(q)$
fixes $s_q(p)$ and conversely. The underlying reciprocity
identity for any $n\in U^{\sigma_p}$,
$r\in(U^\vee)^{\sigma_q}$ is
\begin{equation}\label{cup}
    r\big(B_p(n)(\Fr_q)\big)
     + B_q^\vee(r)(\Fr_p)(n)=c_P .
\end{equation}
The bit $c_P$ depends only on the indicated vectors,
module and Frobenius elements on $\KK$. In fact cup the two
cocycles with the evaluation pairing into $\F=\mu_2$
and sum the local invariants, read in $\F$. Away from
$P,p,q$ both entries are unramified. At $p$ and $q$ the
cup of an unramified class with the other entry is
evaluation of its Frobenius value against the other
inertia value. This follows also from the tame residue
map to $H^1$ of the residue field, since the coefficient
modules are unramified. At $P$ the classes are fixed.
Global reciprocity gives \eqref{cup}. Taking $U=M_p$
and $n=e_p$ tests every coordinate of $s_p(q)$ by duality.
The reversed choice tests every coordinate of $s_q(p)$.
For the one-dimensional trivial module this also compares
$\chi_p(\Fr_q)$ and $\chi_q(\Fr_p)$.

Thus fixing the diagonal and one symbol per unordered pair,
with the $\ta_p$'s and the base character fixed, defines
a \emph{class} with a common level-one parameter space by
\eqref{pars}--\eqref{local}. At $P$ the twists agree.
At a selected height prime they agree locally on the
slice selecting that lift, since the other characters
are unramified and their Frobenius values agree by
augmentation. This includes the external primes of a
box and its test prime. In particular changing just the
test prime within the class gives a single change of
twist trivial at all the active primes of the box.

\subsection{The diagonal at a repeated pair}
On $U\oplus U^\vee$ put
\[
         \qf(n,r)=r(n).
\]
Call $a,b$ compatible if $\qf(a+g b)=0$ for every
$g\in\Delta$, acting by the given and contragredient
actions. This relation is symmetric and can fail even
when $a=b$.

\begin{lemma}\label{spin}
Suppose $a=(n,r)$ is fixed by $\sigma_p$ and compatible
with itself. Then
\[
            r(B_p(n)(\Fr_p))+\qf(a)\chi_p(\Fr_p)
\]
is constant for fixed $a,\ta_p$.
\end{lemma}

\begin{proof}
Write $e=e_p$. On the permutation basis of $M_p$ form
the invariant matrix
\[
             b(g e,h e)=(g r)(h n)+r(n).
\]
It is well defined, has diagonal zero and is symmetric.
Indeed symmetry is exactly $r(t n)+r(t^{-1} n)=0$
for every $t$, the self-compatibility condition.
The desired bit is $b(e,\B_p(\Fr_p))$.

Take the central extension of $M_p$ by $\F$ with one
involution $x_v$ per basis vector, a central involution
$z$, and $[x_v,x_w]=z^{b(v,w)}$. These relations give
the claimed extension. Ordering the generators gives
normal forms with one central bit, and their multiplication
is associative since the correction in that bit is the
bilinear form given by the strict triangular part of $b$.
The permutation action lifts by permuting the generators.
Form the semidirect product with $\Delta$ and pull its
central extension of $M_p\rtimes\Delta$ back along
\[
                 g\longmapsto(\B_p(g),g|_K).
\]
The resulting element of $H^2(\Q,\mu_2)$ is unramified
off $P,p$, with fixed local invariants at $P$.
Indeed adding a coboundary to $\B_p$ conjugates the
homomorphism by a vector, which lifts to the extension.

At $p$ the tame inertia generator maps to $(e,1)$
and can be lifted to $x_e$. Since $\sigma_p$ fixes $e$,
any lift of Frobenius conjugates $x_e$ to
$x_e z^{b(e,\B_p(\Fr_p))}$. The tame relation requires
$x_e^p=x_e$. The two choices of lift of inertia give
the same obstruction, and wild inertia has no nontrivial
map to the central kernel. The tame presentation thus
gives a local lift exactly when the bit is zero.
The local invariant is this bit since the local
two-torsion Brauer group has order two. The sum of
invariants is zero, proving the assertion.
\end{proof}
\section{What is needed from the first layer}\label{massgoal}

In the variable $\log\log p$, put $w=L/(32(n+1))$.
Use $3n+1$ ranges of length $w$ starting at
$L/4+2kw$ for $0\le k\le3n$. They end below $L/2$.
Use the final range of length $w$ starting at $5L/8$
for the test prime. Thus successive gaps between active
ranges are $\gg L/n$, while there is always a gap of
at least $L/8$ before the final range.
Within any product of prime sets below
the exact $\ta_{p_s}$ and the base twist are fixed.
On a class $\YY$ with prescribed symbols as in
Section~\ref{recip}, use $V_{2,T}$ for the common
parameter space of $S_{T,1}(\chi)$ and
$d_T=\dim_\F V_{2,T}$. We count cohomology classes
at this stage. In later stages we count actual cocycles.
For tuples write $n_s$ for the joint inertia value in
the direct sum, and use \eqref{aff} on this sum.

Set $C_{i+1}=C_0(2C_i+1)$ starting with \eqref{span}, and
\[
  \mathcal V_i=\{T:r_T\le C_i B_0\}
        \quad(0\le i\le N_0+1),\qquad \theta=2^{-2u-1}.
\]
Every maximizing vertex belongs to $\mathcal V_0$.

\begin{lemma}\label{gridmass}
Up to $O(H/L)$ twists we can partition weighted
copies of the twists into products of prime sets with
the uniform measures of Section~\ref{grids}.
The copies of each twist have total weight one.
On each product the deficits are fixed and
each range has $\gg L/n$ positions for each conjugacy
class on $\KK$. For any maximizing vertex $T_*$ we have
\[
             \E\,2^{2d_{T_*}}\ll_f 1
\]
before fixing a class $\YY$.

After discarding further copies of total weight
$O(H/L)$ all remaining classes have relative size at
least $\exp(-L^6)$ on their products and satisfy the
following properties.
\begin{enumerate}
\item For $0\le i\le N_0$ and any tuple of one or two
level-one classes at vertices in $\mathcal V_i$,
allowing repetitions, $r(A/\OO Q)\le C_{i+1}B_0$ for
the sum $A$ and the joint $Q$ of \eqref{aff}.
\item For each such tuple in each range, every member
of the original additive coset $\A$ occurs at least
a fraction $\theta$ of the time among the positions
split in $\KK$.
\item At every $T\in\mathcal V_{N_0}$ we have $d_T\le L^{1/3}$.
\item At any vertex, a level-one Selmer cocycle with zero
inertia at all height primes factors through the group
acting on $U_T$, and its class restricts to zero on each
cyclic subgroup of that group.
\end{enumerate}
\end{lemma}

The proof uses the strategy of \cite{I,II} specialized
to quadratic twists over $\Q$. At the first layer we
test repeated pairs of an inertia value and a Fourier
variable. Lemma~\ref{spin} will remove the diagonal
term when we average against the small primes.
We give the estimates including the discard of
one possible exceptional quadratic field.
\section{One possible exceptional field}\label{cheb}

Call primes below $\exp(L^8)$ small. A small-prime set
$S_0$ consists of the small divisors of the height.
Consider only $\#S_0\le L^{1/5}$. For a fixed bound on
the degree, any Galois field $W/\Q$ unramified outside
$P\cup S_0$ has
\[
              \log|\Delta_W|\ll 1+L^{8+1/5}<L^{12}
\]
for large $H$, by the local different bound. Here
$\Delta_W$ denotes the discriminant.

\begin{lemma}\label{excZero}
At cost $O(HL^{-4})$ heights, imposed solely on $S_0$,
one has the following uniform assertion for all these
fields. Put $\delta=\exp(-L^3)$. For
$Y\ge\exp(L^{100})$, Chebotarev on
$[Y,(1+\delta)Y)$ has absolute error
$O(Y\exp(-L^6))$ for each conjugacy class, with the
usual logarithmic-integral main term.
\end{lemma}

\begin{proof}
Write $Z=\exp(L^{12})$. For an absolute sufficiently small
$c_0>0$ there is at most one fundamental quadratic
discriminant $D_*$ with $1<|D_*|\le Z$ whose quadratic
zeta function has a real zero above $1-c_0/\log Z$
and below $1$. Indeed two such fields give a biquadratic
compositum of discriminant at most $Z^4$ by the
conductor-discriminant formula. Its zeta function would
have two zeros counting multiplicity in the simple-zero
region of \cite[Theorem~1.3]{LO}, by the abelian
factorization. Also any such real zero of $\zeta_W$
comes from a quadratic subfield by \cite[Lemma~8]{St},
using normality. Its discriminant is at most $Z$ in
absolute value by the discriminant tower formula.

For clarity, $|D_*|>L^4$ for large $H$. Otherwise,
writing $d=|D_*|$, the Dirichlet class number formula
gives $L(1,\chi_{D_*})\gg d^{-1/2}$. The real quadratic
regulator is bounded below by an absolute constant.
On the real segment $[1-c_0/\log Z,1]$ the derivative
of the Dirichlet function is $O(\log^2(2d))$, by
summing to $d$ and partial summation with the trivial
period bound $d$ for the tail, since $d^{c_0/\log Z}\ll1$.
This contradicts a zero on that segment for $d\le L^4$.

If the exceptional field exists discard the small-prime
sets containing all prime divisors of $D_*$ outside $P$.
They force divisibility of the height by an integer
$\gg_P |D_*|$, since the odd part of a fundamental
discriminant is squarefree and its two-part is bounded.
If any required prime is not small this discard is empty.
Thus the loss is $O(HL^{-4})$ and no remaining $W$
contains that quadratic field. Apply
\cite[Theorem~1.3]{LO} at the two endpoints. The bound
on $\log|\Delta_W|$ and the degree bound give the required
range of validity. The two possible errors are
\[
         \ll Y\exp(-c_1\sqrt{\log Y})
                 +Y\exp(-c_0\log Y/\log Z).
\]
The rational field uses just the ordinary prime number
theorem with its classical error. This proves the lemma.
\end{proof}

\subsection{Exact Frobenius and a quadratic character}

A lifted prime at a nonsmall position runs through
\emph{all} primes in $\KK$ above each candidate rational
prime, extended once and for all to $\ol\Q$ as in
Section~\ref{sections}. We specify $\ta=\Fr_q|_{\KK}$
exactly. Write $\sigma=\ta|_K$, $F=K^{\langle\sigma\rangle}$.
Let $\lambda:G_F\to\F$ be a character unramified
off $P\cup S_0$ and ramified above at least one
$p\in S_0$ outside $P$. Suppose that its value on
Frobenius elements above $\ta$ is unchanged under
conjugation by $G_{\KK}$. This holds in particular for a
sum of evaluations of $U$-cocycles by $\sigma$-fixed
functionals and quadratic characters on $G$, since such
conjugation changes a cocycle value by an element of
$(\sigma-1)U$. On $G_F$ those evaluations are characters.
The same reasoning applies to dual modules.

In an interval as in Lemma~\ref{excZero}, with a retained
$S_0$, the mean of $(-1)^{\lambda(\Fr_q)}$ among the
specified lifts has magnitude $\le\exp(-L^5)$ for
$Y\le H$. Indeed take for $W$ the compositum of $\KK$
and all conjugates of the quadratic extension of $F$.
Its degree is bounded independently of $S_0$, since
$F$ lies in the fixed $K$ and at most $[F:\Q]$ quadratic
extensions need to be composed over $\KK$.
The sign is nontrivial on $\Gal(W/\KK)$ by ramification,
so its sum on the fiber over $\ta$ is zero.

To see the exact averaging, average first over the primes
of $W$ above a rational prime, keeping the indicator of
$\ta$ and the sign. This is the average over a conjugacy
class in $\Gal(W/\Q)$, since each Frobenius representative
has the same multiplicity. The result is equally the
average over the primes of $\KK$ by the conjugation
hypothesis. On the rational Frobenius class in $\KK$
containing $\ta$ the number of such primes before the
indicator is constant, and the other classes contribute
nothing. Hence the main term vanishes for the lifted sum
too. The count without the sign is $\gg \delta Y/\log Y$
by the same argument or fixed-field Chebotarev, which
absorbs the error. This calculation explains the use of
all lifts before fixing classes of primes.
\section{Constructing the products of prime sets}\label{grids}

Use consecutive half-open intervals of ratio $1+\delta$
starting at $\exp(L^8)$. Call an interval large if its
left endpoint is at least $\exp(L^{100})$. Assign the other
nonsmall intervals to the intermediate range. The small
primes are fixed individually, with just one lift each.
At each remaining position fix an interval and a rational
Frobenius conjugacy class in $\Gal(\KK/\Q)$. We exclude
repeated intervals and use increasing order. Discard any
such product whose upper endpoints, times the small part,
have product exceeding $H$. On the remaining products
refine to exact Frobenius representatives $\ta_s$ as above.
Take one base character at a time. No condition on the
pair or diagonal symbols is yet imposed.

Within an unrefined product the number of choices of
lifts per rational tuple is constant, by the conjugacy
conditions. Even the number giving any specified list of
representatives inside those classes is constant and
positive. Indeed for each rational prime the denominator
of the orbit count is the common order of its Frobenius.
At each list of lifts the base characters give exactly
the twists of this height. Thus take uniform measures
on the refinements, weighting each lifted twist by the
reciprocal of the total lift multiplicity for its
unrefined product. This counts each original twist once.
At any nonsmall position with upper endpoint $Y$ the
number of candidates with prescribed $\ta_s$ is
\begin{equation}\label{interval}
        \asymp\delta Y/\log Y\ \ge Y\exp(-2L^3).
\end{equation}
This uses fixed-field Chebotarev, since
$\sqrt{\log Y}\ge L^4$.

\subsection{Restrictions on the prime sets}

Impose the following conditions on whole products.
\begin{enumerate}
\item $L/2\le\#S\le4L$, at most $L^{1/5}$ positions
are outside large intervals, and at least $c_3 L$
large positions split in $\KK$.
\item Every range in Section~\ref{massgoal}
contains $\gg L/n$ positions of each conjugacy class
in $\Gal(\KK/\Q)$. Count only intervals wholly in
the range.
\item For nonsmall positions, writing $Y_s$ for upper
endpoints, there are at most $L^{3/4}$ positions with
$\log\log Y_s$ in any interval of length $4\log L$.
\end{enumerate}
Here $c_3>0$ is fixed sufficiently small.

We give details of the costs, relative to all integers
up to $H$. For the first count, take prime divisors
outside $P$ up to $H^{1/4}$. Their count has mean
$L+O(1)$ and variance $O(L)$ from the one- and two-prime
divisibility counts. The omitted larger prime divisors
number at most four. The mean number of prime divisors
below $(1+\delta)\exp(L^{100})$ is $O(\log L)$,
and its sixth falling factorial moment is
$O((\log L)^6)$ by summing reciprocal products of
distinct primes. The threshold $L^{1/5}$ therefore
costs $O(L^{-6/5}(\log L)^6)$.
For the global split count use the same variance estimate
on $[L/4,3L/4]$ in the variable $\log\log p$. Here the
primes are $H^{o(1)}$ and the mean is $\gg L$ by
fixed-field Chebotarev and partial summation.

For (2) fix one range and conjugacy class. Let $M$ count
the corresponding prime divisors of a uniform integer
from $1$ to $\lfloor H\rfloor$, using intervals entirely
within the range. Then $\mu=\sum_p 1/p\asymp L/n$
over this set, since omitting the endpoint strips costs
$o(1)$ in the mean. Compare to independent Bernoulli
variables $B_p$ of means $1/p$. We have
\[
 \E(M-\mu)^4
   =\E\left(\sum_p (B_p-1/p)\right)^4+O(H^{-1+o(1)})
   \ll\mu+\mu^2 .
\]
Each monomial uses the divisibility probability for the
product of its distinct primes with error $O(1/H)$.
The sum of the absolute coefficients is $H^{o(1)}$.
In the independent moment only quadruples and pairs of
pairs remain. A shortage below half the mean therefore
has probability $O(n^2/L^2)$, costing $O(Hn^3/L^2)=O(H/L)$
over all ranges and classes.

For (3) use $O(1+L/\log L)$ covering
intervals of length $O(\log L)$ enlarged to include
the entire prime intervals. The fourth falling factorial
moment of the divisor count in each is $O((\log L)^4)$
by summing $1/(p_1p_2p_3p_4)$ for distinct primes.
This suffices after a union bound.

Two distinct prime divisors in the same nonsmall
interval cost $O(H\delta L)$, by summing $H/(pq)$
over primes $p<q<(1+\delta)p$ and using even the
integer count for $q$. After the upper bound on $\#S$,
the endpoint product discard concerns only integers
in $[H(1+\delta)^{-4L},H]$, at cost $O(HL\delta+1)$.
Including Lemma~\ref{excZero}, the total
cost is $O(H/L)$. In particular, among the height
primes each conjugacy class of $\Delta$ occurs $\gg L$
times, by (2) summed over the ranges. The restrictions depend on
individual small primes, intervals and conjugacy classes
alone. This last fact is needed when we average over a
single position of a retained product.
\section{A bilinear estimate between separated sizes}\label{ideals}

Here $F$ can vary. The estimate uses all ideals of $F$
to bound a second moment, so it requires no zero-free
region over fields of growing degree.

\begin{lemma}\label{bilin}
Let $d_F=[F:\Q]\le d$. Let $\mathcal P$ be a collection
of lifted rational primes $p\le Y$ and $\mathcal Q$ one
of lifted rational primes $q\le Z$, $3\le Y<Z$, with
disjoint underlying primes. Each rational prime has at
most $B$ lifts in its collection. At $q$ use a prime
$\QQ$ of $F$ of norm $q$. Let $P'$ be a set of $b$
rational primes disjoint from the collections.
For each $p$ let $\lambda_p$ be a quadratic Hecke
character of $F$, evaluated at unramified primes by its
Frobenius sign, unramified outside $P'$ and $p$, and
ramified somewhere above $p$. Suppose that for distinct
underlying primes $p,p'$ the product character is
unramified at the primes over $P'$ and at most tamely
ramified elsewhere. For weights of magnitude at most one,
\begin{align}
 \frac{1}{YZ}
 \left|\sum_{p\in\mathcal P,\,q\in\mathcal Q}
           a_p b_q\,\lambda_p(\QQ)\right|
  \ll B^2\bigg(&Y^{-1/2}(C\log Z)^{d/2}\notag\\
          &+Z^{-1/4}\exp(Cd(\log(2d)+b))
                         |\Delta_F|^C Y^{Cd}\bigg)
                                            \label{bi}
\end{align}
for an absolute $C$.
\end{lemma}

\begin{proof}
For integral ideals $\mathfrak a$ extend each character by
zero on ideals not coprime to all primes over $P'$ and
its own $p$. Apply Cauchy--Schwarz in $q$ and majorize
the resulting unweighted second moment using
$\e\exp(-\Nm\mathfrak a/Z)$ on all nonzero integral
ideals. The square of the unnormalized sum is at most
\[
  \e B^2 Z\sum_{\mathfrak a}
       \exp(-\Nm\mathfrak a/Z)
       \left|\sum_{p\in\mathcal P}a_p\lambda_p(\mathfrak a)\right|^2 .
\]
Indeed each ideal used for $q$ occurs at most $B$ times.
At equal underlying rational primes use the absolute
bound $O(Z(C\log Z)^d)$ on the ideal sum. This follows
from $\zeta_F(s)\le\zeta(s)^d$ at $s=1+1/\log Z$
and $\exp(-x)\ll x^{-s}$.

At distinct rational primes the underlying primitive
product character $\lambda$ is nontrivial by ramification
and its finite conductor has norm at most $(pp')^d$.
Its series in the ideal sum omits at most $d(b+2)$
Euler factors. For completeness put
$D=|\Delta_F|\Nm\FF_\lambda$. The classical functional
equation and order bound for primitive Hecke characters
\cite[(5.2)--(5.8)]{LO} give
\[
       |L(s,\lambda)|\le C^d D\, |2+s|^{2d}
           \qquad (-1/4\le\Re s\le5/4).
\]
In fact on the right boundary use $\zeta(5/4)^d$.
On the left the conductor costs $D^{3/4}$, and the
gamma ratio costs at most $C^d(1+|\Im s|)^d$ by
Stirling for the two real gamma shifts $0,1$.
Apply the strip maximum principle to the quotient
by $(2+s)^{2d}$, using finite order and entireness.
On $\Re s\ge1/2$ the omissions cost at most $2^{d(b+2)}$.
Mellin inversion with $\Gamma(s)Z^s$ and a shift from
$5/4$ to $1/2$ give the bound
\[
 Z^{1/2}\exp(Cd(\log(2d)+b))\,|\Delta_F|\,Y^{2d}
\]
on the ideal sum for this pair. The factor involving
$d\log(2d)$ bounds the integral of
$|\Gamma(1/2+\ii t)|(3+|t|)^{2d}$.
There are at most $B^2 Y$ diagonal and $B^2Y^2$
other ordered pairs in the square. Substitution gives
\eqref{bi}.
\end{proof}

We will use this first in fixed degree for two nonsmall
positions with upper endpoints $Y,Z$ and
$\log Z\ge L\log Y$. For bounded $B,b,|\Delta_F|,d$ the
bound after normalizing by the actual sizes in
\eqref{interval} is then $\le\exp(-L^5)$. Indeed
$\log Y\ge L^8$ and $\log\log Z\le L+1$. In this first
use one may have different restrictions of the individual
characters above $P$. Partition the $p$'s by these
restrictions if necessary. There are boundedly many by
local squareclass finiteness, and the product within
each part is unramified there. No lower bound on a
part's size is needed for \eqref{bi}.
\section{Which Fourier terms can contribute?}\label{fourier}

Fix one product with exact Frobenius representatives
and fixed $\chi_0$. Take any tuple of the allowed length
and work with its direct sum $U$. Fix parameters as in
\eqref{pars} satisfying \eqref{proj}. Expand the indicator
of \eqref{local} at all height primes by additive characters.
The variables and normalization are
\[
    r_s\in(U^\vee)^{\sigma_s},\qquad
    \left(\prod_s\# U^{\sigma_s}\right)^{-1}.
\]
Indeed the dual of the coinvariants has this invariant
description and the sizes of invariants and coinvariants
coincide for an endomorphism minus the identity.
Put $a_s=(n_s,r_s)$. The exponent of the sign is a sum
of a constant, the diagonal terms of Lemma~\ref{spin}
(without yet assuming compatibility), and the pair terms.
The constant uses $\phi_0,\chi_0,\partial_\sigma$.

For positions $i,j$ write $p=p_j$ and $q=p_i$.
The pair exponent is
\begin{align*}
      &r_i\big(B_p(n_j)(\Fr_q)\big)+
                r_j\big(B_q(n_i)(\Fr_p)\big)\\
      &\hspace{15mm}+\qf(a_i)\chi_p(\Fr_q)+
                                    \qf(a_j)\chi_q(\Fr_p).
\end{align*}
By \eqref{cup} this is a constant plus evaluation on
$\Fr_q$ of the following character of $G_{F_i}$,
$F_i=K^{\langle\sigma_i\rangle}$.
\begin{equation}\label{kappa}
 \lambda_{p,i}=r_i B_p(n_j)+B_p^\vee(r_j)(n_i)
                            +(\qf(a_i)+\qf(a_j))\chi_p .
\end{equation}
Here composition in the first term and evaluation in
the second are applied to cocycle values. Both are
additive on that subgroup by invariance of $a_i$.
The constant is independent of both primes. At the
conjugate $g\TI_p g^{-1}$ the character has value
\[
 r_i(g n_j)+(g r_j)(n_i)+\qf(a_i)+\qf(a_j)
                                        =\qf(a_i+g a_j) .
\]
All these inertia elements belong to $G_K$.
Thus incompatibility gives ramification over $p$.
In the compatible case the character is unramified
off $P$, and factors through $\KK$ over $F_i$.
In that case the pair exponent, for fixed $p$, is
constant as $q$ varies.

Call a value $a$ \emph{frequent} if it occurs in at
least $L^{7/8}$ large positions of this Fourier term.
There are at most $(\#U)^2=2^{2ut}=O_f(1)$
different values for $1\le t\le2$. At most
$L^{1/5}+2^{2ut}L^{7/8}=L^{7/8+o(1)}$ positions
have an infrequent value.

\begin{lemma}\label{conflict}
If a frequent value is incompatible with any value present,
the magnitude of the mean of the Fourier sign is at most
$\exp(-L^5)$ for all sufficiently large $H$.
\end{lemma}

\begin{proof}
First suppose there are incompatible values at nonsmall
positions with $\log Z\ge L\log Y$, using $Y,Z$ for their
upper endpoints in increasing order. Fix every other prime
and use the smaller position for $p$ in \eqref{kappa}.
All remaining factors, including both diagonal terms,
are separate weights in $p$ and $q$. The larger prime gives
a degree-one prime of $F_i$ and \eqref{kappa} supplies
the Hecke character by class field theory, ramified above
$p$. Lemma~\ref{bilin} and its fixed-field consequence
apply, since primes outside $P$ are odd and $\KK$ gives
bounded lift multiplicities.

Otherwise each frequent value is compatible with every
nonsmall value, including itself. Indeed against any
given nonsmall position there is an occurrence with
$\log\log$ endpoint at distance greater than $\log L$
by restriction (3) of Section~\ref{grids}. These two
positions have the separation just considered.
If a frequent value conflicts with a small position,
choose any large occurrence $i$ of it and fix the primes
at all other positions. Its diagonal term is constant by
Lemma~\ref{spin}. All its pairs with nonsmall positions
are constant in $q$. The remaining sign up to a fixed
factor is evaluation of
\[
                       \lambda=\sum_{p\in S_0}\lambda_{p,i}
\]
at $\Fr_q$, in the notation of \eqref{kappa}. One
summand is ramified above its own $p$ and no other
summand can cancel that ramification. The exact
Frobenius calculation of Section~\ref{cheb} applies,
since $i$ is large and the value is unchanged under
conjugation by $G_{\KK}$. This proves the bound uniformly in $t$. Indeed only
one quadratic character over a subfield of the fixed $K$
was used in either estimate. Its number of possible
restrictions over $P$ and the degree of the field
composed from its conjugates are bounded independently
of $t$.
\end{proof}
\section{Counting compatible tuples}\label{count}

For $1\le t\le 2$ take any tuple $T_1,\ldots,T_t$ of
vertices, including repetitions. Put $U=A[2]$ as in
Section~\ref{sec:defect} and $R_0=\sum_i r_{T_i}$.
Let $N_Q$ count the tuples of level-one classes yielding
a given $Q$ in \eqref{aff}.

\begin{lemma}\label{lem:moment}
Uniformly on each retained product,
\begin{align}
 \E N_Q &\le 2^{C t^2+R_0-r(A/Q)}+e^{-L^4},\label{mark}\\
 \E\,2^{\sum_i d_{T_i}}&\le 2^{C' t^2+R_0}.\label{moment}
\end{align}
For $t\le2$, let $N_Q^{\rm thin}$ count the tuples above
violating the frequency requirement of
Lemma~\ref{gridmass}(2), with no restriction on vertices.
Then
\[
         \E N_Q^{\rm thin}\ll
          2^{R_0-r(A/Q)} e^{-cL/n}+e^{-L^4}.
\]
All constants depend only on the fixed data.
\end{lemma}

\begin{proof}
Use Sections~\ref{sections}, \ref{recip}
and~\ref{fourier}. Fix $Q,\A$ and the class
$\phi_0$ unramified outside $P$. There are at most
$2^{O_f(t^2)}$ choices even with $Q$ varying, by the
dimension bound on $U$ and the direct sum description
of $\phi_0$. At each position use the affine restriction
from \eqref{proj}. In particular the whole coset may be
used at split positions. The total error from Fourier
terms discarded by Lemma~\ref{conflict} is
$\exp(O_f(tL+t^2)-L^5)\le e^{-L^4}$ even without
the normalization. Restrictions by $Q$, by the coset
and by the counts of occurrences of specified inertia
values are all independent of the varying primes.

\subsection*{Recording two spans}

By Lemma~\ref{conflict} we can assume that every frequent
value is compatible with every value present. There is at
least one frequent value by the bound before that lemma.
It is important to avoid enumerating all subsets of
the alphabet. Associate to $(v,r)$ the vector
\[
        \widetilde a=(v,r,\qf(v,r),1)\in
                         U\oplus U^\vee\oplus\F^2 .
\]
The compatibility test against $g$ is bilinear on
two such augmented vectors, with value
\[
 r(gv')+(gr')(v)+z t'+z't
 \quad\text{on }(v,r,z,t),(v',r',z',t').
\]
Record the spans of the augmented vectors of all pairs
and of the frequent pairs. There are $2^{O_f(t^2)}$
possibilities for these two subspaces. Compatibility
with each of the two sets is exactly compatibility with
its span. The translates of the first coordinates,
taken with even total parity as read in the final
coordinate, generate $Q$ and its frequent analogue $Q_1$,
respectively. Those of odd parity give the cosets
$\A,\A_1$. These data are therefore fixed by the
two spans.

\subsection*{Counting the remaining choices}

Put
\[
   D_s=\#U^{\sigma_s},\quad E_s(I)=\#(U/I)^{\sigma_s},
   \quad C_s=\#((A/Q)[2])^{\sigma_s}/E_s(Q).
\]
For fixed $n_s$ there are at most $E_s(Q_1)$ choices of
$r_s$, or $E_s(Q)$ if $a_s$ is frequent. Indeed subtracting
two compatibility tests against the fixed span shows
that the difference of the two rows kills every
$n_s+gv$ for a tested first coordinate $v$ and $g\in\Delta$.
It therefore kills their pairwise differences. Count
invariant functionals by the cardinality of coinvariants.
This argument works when the other entries of the two
lists differ, since the tested span is fixed.

If $Q_1=Q$, the product bound with the Fourier normalization is
\begin{equation}\label{ratio}
     \prod_s\frac{C_s E_s(Q)}{D_s}=2^{R_0-r(A/Q)}.
\end{equation}
It holds multiplied by the fraction of any restricted set
of the allowed inertia parameters, using the full coset at
split positions. If a factor has no possible choice there
is no contribution. For $t\le2$ take
$\theta=2^{-2u-1}$. At each split position the uniform
product probability for a specified coset value is
$1/\#Q\ge2\theta$. A binomial lower-tail bound and the
union over $O(n)$ ranges give the factor $e^{-cL/n}$.

If $Q_1\subsetneq Q$, mark the positions whose pair
is infrequent. There are at most
$O(L^{1/5})+2^{2ut}L^{7/8}=L^{7/8+o(1)}$ of them.
The number of possible markings and the cost of using
$E_s(Q_1)$ in place of $E_s(Q)$ together are
$\exp(o(L))$, since each ratio is at most $2^{ut}$.
At each unmarked split position one uses only $\A_1$,
losing at least a factor two. There are $\gg L$ such
positions, so this case costs $e^{-c'L}$ times
\eqref{ratio}. Summation proves \eqref{mark} and the
thin estimate. Sum over $Q$ and use nonnegative deficits
to obtain \eqref{moment}.
\end{proof}

\begin{proof}[Conclusion of the proof of Lemma~\ref{gridmass}]
The construction and first discard are given in
Section~\ref{grids}. The claimed moment follows from
\eqref{moment} at two copies of $T_*$. For (1) apply
\eqref{mark} at $r(A/Q)>(2C_i+1)B_0$
and use \eqref{span}. The cost per product is $O(2^{-B_0})$.
For (2) the thin estimate costs $O(\exp(O(B_0)-cL/n))$.
For (3) apply \eqref{moment} at $t=1$ and Markov's
inequality. There are boundedly many vertices, pairs
and indices.

For (4), a level-one class with zero height inertia is represented
by $\phi_0$. Any nonzero restriction on a cyclic subgroup
of $\Gal(\KK/\Q)$ would be visible at a height prime,
since one has each conjugacy class and the class of the
Frobenius value in coinvariants detects that restriction.
This contradicts \eqref{local} for $n_s=0$. Also the
cocycle vanishes on the kernel of the action on $U$,
by applying this same assertion to each element in
that kernel. Thus it factors through the group acting
on $U$ and is cyclically trivial there.

All these tests are constant on the classes of
Section~\ref{recip}. The alphabets for both kinds
of symbols have bounded size, hence there are at most
$\exp(O(L^2))$ classes per refined product. Dropping
those of relative size below $\exp(-L^6)$ has negligible
cost. These estimates sum with the
original weights of the products, proving the lemma.
\end{proof}
\section{A rational plane gives a finite list of tests}\label{plane}

Work at a point on a retained class of Lemma~\ref{gridmass}.
Suppose $\dim_E S_D(J)\ge2$. Choose a rational plane,
meaning a two-dimensional subspace of this group. We
use the same plane at all vertices we test. In this
section $L$ as a subspace of $M$ denotes a line, distinct
from the size parameter in \eqref{parameters}.

For an integral Selmer representative $u$ of an element
of $B_T$, use $u(\TI_s)$ on the chosen tame generators
to lift the projections $n_s(u)$. Adding a boundary
of a rational vector $t$ has value $-2t$ at every
such generator and $2t$ is invariant modulo $2T$.
Indeed $(\rho^\chi(g)-1)t\in T$ for all $g$.
Consequently \eqref{aff} gives well-defined differences
for the elements of $B_T$ independently of those choices.
The coset itself can translate by an invariant.
The descended differences depend only on $B_T/2B_T$,
and commute with maps of lattices.

Intersect this plane with each
$B_T$, giving a rank-two direct summand $B$ there.
Choose a basis $u_1,u_2$ of $B$, represented by integral
cocycles, in elementary-divisor form for the linear map
to the full list of differences in \eqref{aff} over $R$.
Thus the column depths $0\le a_1\le a_2\le e$ are the
truncated minimum valuations and the lists
\begin{equation}\label{col}
     q\longmapsto q_i/\vp^{a_i}\bmod\vp\quad(q\in Q),
                                             \qquad a_i<e,
\end{equation}
are linearly independent over $\kk$. This follows by using
all the generators as coordinates of the map. Depth $e$
means the entire list is zero. We allow a specified member
of a basis to occupy the zero column when it is primitive
and has depth $e$.

Choose an origin $n_i^0\in T$ lifting the value of column
$i$ at one position. Define a new integral cocycle by
\begin{equation}\label{z}
       \psi_i=(2/\vp^{a_i})u_i+
                 d_{\chi}(n_i^0/\vp^{a_i}),\qquad
                  z_i=\psi_i\bmod2 ,
\end{equation}
where $d_\chi(t)(g)=(\rho^\chi(g)-1)t$. The origin is
invariant modulo $\vp^{a_i}$, so integrality holds. The
rational boundary preserves all conditions. At a height
position
\begin{equation}\label{h}
  \psi_i(\TI_s)=2\,\frac{u_i(\TI_s)-n_i^0}{\vp^{a_i}},
       \qquad H_{s,i}:=\psi_i(\TI_s)/2\bmod2\ \in U .
\end{equation}
Hence $Z=(z_1,z_2)$ is a pair as in
Lemma~\ref{gridmass}(4). This also works
when $a_i=0$. The level-one class can be zero, with
information retained in $H_{s,i}$.

The following distinction modulo $\vp$ will be important.
If a combination of $\bar z_1,\bar z_2$ is a coboundary
on $G$ with coefficients in $M$, all its coefficients
on the depth-$e$ columns vanish. In fact lift the coefficients
to $\OO$ and apply \eqref{primitive} to \eqref{z}. Only the
depth-$e$ columns contribute in $B_T/\vp B_T$, with a unit
factor and independent images. Here and below the bar
means reduction modulo $\vp$.

\subsection{The testing record}

Reserve a bounded number of initial active positions
split in $\KK$, one in each of the first required
ranges. For the chosen pair use the joint coset
$\A$ of its level-one classes. At the last step of
the argument we will instead use a mixed tuple at
adjacent vertices and its joint coset, which projects
to the one needed for the test.

Assign $4\#(U^2)+1$ consecutive ranges to each
joint member in a fixed order. In each such range use
a most frequent $H_s=(H_{s,1},H_{s,2})$ of \eqref{h}
among split positions realizing the member. At least
a $\theta/\#(U^2)$ fraction of all split positions in
the range realize both by Lemma~\ref{gridmass}(2).
Choose one such position. Record $H_s$ at all these
positions, and $a_1,a_2,Z$ at the tested vertex.
The list of positions has length at most
$R_*=(4\cdot 2^{2u}+1)2^{2u}$, independent of $H$
and smaller than $n$ for $H$ sufficiently large.

For each member choose one pair $H_s$ occurring at
least four times among its reserved positions.
Keep a separate choice for each joint member even
if two members have the same projection to this
vertex. Write $\mathcal H$ for the list so obtained.
Use $H$ for an entry when there is no risk of
confusion with the height cutoff. Put
\[
     \alf_g(H)=gH+Z(g),\qquad
     \mathcal W=\{\alf_g(H):H\in\mathcal H,\ g\in G\},
     \qquad
     D_*=\langle u+v:u,v\in\mathcal W\rangle_R\subset U^2 .
\]
The affine action $\alf$ factors through the group acting on
$U$, and its linear part preserves $D_*$. View pairs as
matrices with the two given columns. Use on $U^2$ the perfect
alternating form
\[
              \BS(x,y)=[x_1,y_2]+[x_2,y_1].
\]
For each $\sigma$ acting on $U$ write
$Z(\sigma)=(\sigma-1)Y_\sigma$ by Lemma~\ref{gridmass}(4).

\begin{proposition}[One test must fail]\label{offset}
For every such rational plane, at some $T\in\mathcal V_{N_0}$
with the indicated data, possibly using a mixed tuple
at two adjacent vertices, at least one of the following
identities fails.
\begin{align}
      &\BS(D_*,D_*)=0, \label{isot}\\
      &\BS(H+Y_\sigma,w)=0
        \quad\text{if }H\in\mathcal H,\quad
         w=u+v,\ u,v\in\mathcal W,\ w\in(\sigma-1)U^2.
                                                        \label{extra}
\end{align}
In \eqref{extra} one may use any $\sigma$ acting
on $U$, and the result is independent of the choice of
$Y_\sigma$.
\end{proposition}

\noindent
We prove this in Section~\ref{elimination} by supposing
the identities hold for every test we make. The first
identity will be tested using a split prime. The second
will use a specified Frobenius. Its image condition
is over the entire ring $R$.

Fix one testing record violating an identity. For every
$j\ge4$ at least two beyond the length of its reserved
list let $E_j\subset\YY$ be the event that $z_1,z_2$
lift as actual cocycles to level-$j$ Selmer cocycles
with those prescribed first divided inertias at all the
initial positions. The $E_j$ are nested and the point
giving the record lies in every $E_j$ by \eqref{z}.
For fixed initial positions a numerical record specifies
the vertex, depths, actual $Z$, list length and the
$H_s$, together with witnessing entries and group
elements for the violation. There are boundedly many
such records, since $Z$ factors through a fixed group.
The underlying tuple and its coset do not enter $E_j$.
The record can be tested on a class even without a
choice of rational plane at every point. We shall bound
the probability of these liftings and sum over the records.
\section{Comparing two bounds at once}\label{sec:rigid}

Let $B$ be a quotient of two modules as in Section~\ref{sec:defect}
with $r(B)=O_f(B_0)$. Suppose that for every $\sigma\in\Delta$
its fixed dimension is at most each of
\begin{equation}\label{comp}
                  g_{T_1}+g_{T_2},\qquad g_{T_3}+g_{T_4}
\end{equation}
evaluated at $\sigma$, for any four fixed vertices, allowing
repetitions. Then the two bounds and $g_B$ agree
\emph{pointwise}. Indeed each nonnegative difference has
sum over $S$ at most $r(B)$, since $F(A_{T_i})\le F_*$.
One positive value costs $\gg L$ by the conjugacy counts.
This is impossible for large $H$. In using this observation
we get each bound from an exact sequence by projection.
For a subgroup $J$ of a sum of two modules, projection
onto one factor gives that factor modulo the projection
of $J$. Its kernel is the other factor modulo the
intersection with $J$.

Write $c$ for real conjugation, $p_\pm=(1\pm c)/2$.
A vertex is split if both projectors preserve the lattice.
Put $h(T)=\leng_\OO p_-T/(T\cap V_-)$. Then
\[
                  g_T(c)=2eb-b h(T).
\]
Indeed $(c-1)T=-2p_-T$, giving the indicated length
of the image modulo two. At a split vertex the two
neighbors obtained along the two residual eigenlines
are split, with the same $g(c)$, whenever those lines
are stable. Every other neighbor has smaller $g(c)$.
This follows by adjoining the $\vp$-division of a lift
of the edge line. At a nonsplit vertex the eigenlines
reduce to the same line $L_c$. An enlargement along
$L_c$ increases the denominator length by one and leaves
the numerator unchanged, so $g(c)$ increases by $b$.
Every other enlargement decreases it by $b$, since
the map $T/\vp T\to p_-T/\vp p_-T$ has kernel $L_c$.
In particular adjacent vertices with equal $g(c)$
are split.

The same length formula in a sum of $m$ copies of $V$
gives $2meb-bh$ with $h$ the corresponding length.
Consequently equality to $2meb$ forces the lattice to
split. If both it and the original lattice split, the
projectors descend on their finite quotient. In particular if two adjacent
vertices split, the line of the edge is the reduction
of one eigenline and the reverse edge uses the other.
Indeed the enlarged lattice is the sum of its two
eigenlattices and just one is enlarged by length one.

\section{Isotropic pairs at one vertex}\label{sec:pair}

In $M=M_T$ choose a determinant pairing $[\, ,\, ]$.
On $M^2$ put
\[
              \BS(v,w)=[v_1,w_2]+[v_2,w_1].
\]
\begin{lemma}\label{lem:pair}
Let $J\subseteq M^2$ be a stable isotropic $\kk$-subspace
whose two projections to $M$ are independent as linear maps.
If $r(A_T^2/J)=O_f(B_0)$, then $J=L_1\oplus L_1$
for a single stable line $L_1$ in $M$.
\end{lemma}

\begin{proof}
We have $1\le\dim J\le2$. Suppose first that $\dim J=1$.
A generator consists of two independent vectors. The group
acts by scalars on $M$, so every line is stable. By changing
the two columns over $\kk$ and lifting the change to $\OO$,
we can project onto any prescribed line $L_1$. The kernel
on $J$ is zero. Write $T_{L_1}$ for the neighbor along that
line. Projection gives the pointwise upper bound
$g_T+g_{T_{L_1}}$ on $g_{A_T^2/J}$. These bounds cannot
all agree at $c$ by Section~\ref{sec:rigid}, since $\#\kk+1\ge3$.

If $\dim J=2$ and both images are lines, $J$ is their
product. Isotropy makes them equal. Otherwise exchange
columns if needed and write $J$ as the graph of an
endomorphism $C$ of $M$. It is nonscalar by independence
and has trace zero by isotropy. Over the finite field of
characteristic two it has one repeated eigenvalue. Subtract
this times the first column from the second. The new
endomorphism has rank one with image and kernel the same
stable line $L_1$. Projection onto the first and second
columns now gives the bounds $2g_T$ and $2g_{T_{L_1}}$,
using $A_T/M\simeq A_T$ for the first. Thus $T$ and
$T_{L_1}$ are split, and the enlarged lattice for $J$
is split too by equality at $c$. Both projectors must
then preserve $J$. The endomorphism commutes with the
two residual eigenprojections. A diagonal nilpotent is
zero, a contradiction.
\end{proof}
\section{Eliminating the plane}\label{elimination}
We prove Proposition~\ref{offset}. Assume both identities
for all the following tests.
\subsection{One residual line}

Reduce $D_*$ in $M^2$ and denote the image by $\bar D_*$.
It has dimension at most two by \eqref{isot} and the
perfect alternating pairing $\BS$ on $M^2$. By \eqref{h},
differences of the repeated values from two members of
the coset give precisely \eqref{col} on the columns of
depth $<e$. Indeed the difference of the two inertia
values is known modulo $2$ and division costs at most
$e-1$ uniformizers. Every member of $Q$ is such a
difference of members of $\mathcal A$.

For $H\in\mathcal H$ set $Z_H(g)=Z(g)+(g-1)H$.
All these pairs belong to $D_*$. The two column
functions on $\bar D_*$ are independent over $\kk$.
Indeed a relation would, on the pairs $\bar Z_H(g)$,
give a combination of the $\bar z_i$ which is a
coboundary. Its coefficients on the depth-$e$ columns
are zero by Section~\ref{plane}. The remaining ones
are zero by \eqref{col} on differences of repeated
pairs.

Here is the elementary row argument we use. Suppose
a subspace with independent columns in $M^2$ is isotropic
and preserved by the projectors onto two distinct lines
of $M$, possibly after extending the field. In a basis of
these lines the rows separate. Every upper and lower
row have determinant zero by \eqref{isot}. Together
the rows span the whole space of rows by independence
of the columns. Hence one row is identically zero and
the other row ranges over all rows. In particular
the common line of the images descends to $\kk$, being
the span of the column values.

If there is an element of nonzero trace on $M$, its
eigenvalues are distinct over a splitting field. Its
two projectors preserve $\bar D_*$ by stability.
Thus the row argument applies. If instead all traces
vanish on $M$, the residual group has exponent dividing
two, since the determinant is one. It is trivial or
conjugate to a group of upper unipotents. In fact the
unique fixed line of any nonidentity element is
preserved by the others as they commute, and all
diagonal entries are one.

\begin{lemma}\label{line}
At $T\in\mathcal V_i$, $0\le i\le N_0-1$, suppose
at least one $a_l<e$. Then there is one stable line
$L\subset M$ containing the values of all the functions
\eqref{col}. The neighbor given by $L$ belongs to
$\mathcal V_{i+1}$.
\end{lemma}
\begin{proof}
Suppose first that both $a_l<e$. Let $J$ be the $\kk$-span
of the paired values \eqref{col}. This is a subspace
of $\bar D_*$ with independent columns. To bound the
deficit, multiply each of the original Selmer classes
by $\vp^{e-1-a_l}$ in its own column. The $\OO$-span
of the resulting difference space is $J$ under
$M\simeq\vp^{e-1}U$. The identification via $A[\vp]$
can differ by the common unit $2/\vp^e$, which preserves
each $\kk$-subspace. Lemma~\ref{gridmass}(1) on this
scaled pair gives $r(A_T^2/J)\le C_{i+1}B_0$.
Lemma~\ref{lem:pair} gives the common stable line.

Suppose next that $a_1<e=a_2$. For nonzero trace
somewhere the result on $\bar D_*$ gives the required
line. If all traces vanish, fix $H\in\mathcal H$.
The columns of $\bar Z_H(g)$ are on the residual
unipotent fixed line $L$ by cyclic triviality. The
residual group cannot be trivial since the second
column is not a coboundary. The span of these pairs
contains a nonzero pair of the form $(0,y)$ with $y\in L$.
Otherwise the second column would be proportional to
the first as a function of $g$, contrary to the
distinction after \eqref{h}. Isotropy puts the first
column of $\bar D_*$ in $L$.

In either case apply Lemma~\ref{gridmass}(1) to a
single scaled class with nonzero values in \eqref{col}.
Its differences span the indicated line over $\kk$.
The bound on the quotient is exactly the required bound
on the deficit of the neighbor.
\end{proof}

For later use the conclusion applies to every element
of the plane with some nonzero inertia difference modulo
two. Indeed in a linear combination the minimum of
$a_i$ plus the corresponding coefficient valuations,
when less than $e$, is the depth of its difference list.
There is no cancellation of all the leading values by
independence in \eqref{col}. In coordinates with $L$
first, the first coordinate thus has strictly smaller
minimum valuation than the second, with both valuations
truncated at $e$.

\subsection{When all inertia differences vanish modulo two}

Suppose $a_1=a_2=e$. For fixed $H\in\mathcal H$ the
columns of $\bar Z_H$ are independent modulo coboundaries.
Then $\bar D_*$ consists of one full row, in a suitable basis.
Indeed if there is nonzero residual trace somewhere this
was proved above. Otherwise the group is nontrivial
unipotent as before, so all the values of $\bar Z_H$ are
on its fixed line by cyclic triviality and their pairs
span the full upper row by independence. Isotropy gives
the assertion in this case too.

The common line is invariant by stability of $\bar D_*$.
Thus on $M$ we have, in a basis normalized to
determinant one,
\[
     \bar\rho(g)=
        \begin{pmatrix}\omega(g)&*\\0&\omega(g)^{-1}\end{pmatrix},
  \qquad
     \bar Z_H(g)=\begin{pmatrix}h(g)\\0\end{pmatrix}.
\]
It suffices to consider $g\in\ker\omega$. The index is
odd so restriction on $H^1(G,M)$ is injective by
corestriction. Thus the rows $h(g)$ on this subgroup
still span $\kk^2$. In particular we can choose two
independent rows with unipotent residual action.

Over $R$ it follows that
\begin{equation}\label{graph}
               D_*=\left\{\begin{pmatrix}x\\xC\end{pmatrix}
                                  :x\in R^{1\times 2}\right\},
                        \qquad \tr C=0 .
\end{equation}
Indeed two elements with independent upper rows generate
an isotropic free direct summand of rank two, equal to
its annihilator for $\BS$. This follows by perfectness,
or by solving the two equations with the invertible
upper-row matrix. It therefore contains all of $D_*$.
The trace identity follows by pairing the two elements
with upper rows $(1,0),(0,1)$.

Take any $\sigma\in\ker\omega$ with $h(\sigma)\ne0$, acting on $U$.
Choose $Y=Y_\sigma+H$ so that
$Z_H(\sigma)=(\sigma-1)Y$ columnwise. Let
$t=\tr(\sigma)\in R$. We claim $t=0$ in $R$.
Indeed, by Cayley--Hamilton and the stability of $D_*$,
\[
                    tY=(1+\sigma^{-1})Z_H(\sigma)\in D_* .
\]
If $t\ne0$, \eqref{graph} forces $\bar Y$ to lie in
$\bar D_*$. The error in the lower-row equation is
annihilated by $t$, and its annihilator ideal is contained
in the maximal ideal. But $\bar\sigma-1$ kills the upper
line, contradicting $h(\sigma)\ne0$.

Consequently $(\sigma-1)^2=0$ on $U$. The reduction is
a nonzero upper nilpotent, with upper right entry a unit.
Hence $(\sigma-1)U$ is a free line with generator
$(1,\lambda_\sigma)^t$, where the superscript denotes
transpose. For example the determinant is zero and the
unit entry gives this assertion by elimination.
The upper row $x_\sigma$ of $Z_H(\sigma)$ is primitive,
and
\[
                     x_\sigma C=\lambda_\sigma x_\sigma .
\]
Take $\sigma,\tau\in\ker\omega$ with independent $h(\sigma),h(\tau)$.
The two upper rows form a basis over $R$ and $\tr C=0$.
Since $R$ has characteristic two this gives
$\lambda_\sigma=\lambda_\tau$ and $C$ is scalar.

Now $w=Z_H(\tau)$ is the difference of two entries of
$\mathcal W$ and lies in $(\sigma-1)U^2$. Apply
\eqref{extra}. Write $b\ne0$ for the upper right entry
of $\bar\sigma$. Then
\[
       0=\BS(Y_\sigma+H,Z_H(\tau))\bmod\vp
              =\det\begin{pmatrix}h(\sigma)/b\\h(\tau)\end{pmatrix},
\]
since the second row of $\bar Y$ is $h(\sigma)/b$.
This contradicts independence. In particular the test
uses the full image condition over $R$ before reducing
the final determinant to the field.

\subsection{An edge selected in both directions}

Start at a maximizing vertex in $\mathcal V_0$.
The all-zero case just excluded means that
Lemma~\ref{line} gives an arrow to a neighbor in
$\mathcal V_1$. Continue, using the same plane, until
the first repetition. This takes at most $N_0$ transitions.
The first repetition is an edge $T,T'$ traversed in both
directions, by the tree property. We have tested only
vertices in $\mathcal V_{N_0}$. Use bases
$(b_1,b_2)$ at $T$ and $(b_1/\vp,b_2)$ at $T'$ adapted
to this edge, where the first arrow is along $b_1$ and
the reverse along $b_2$. There is no assumption yet on
conjugation. The maps of
planes, induced respectively by inclusion of lattices
and multiplication by $\vp$, act on cocycles by
\[
      \alpha=\operatorname{diag}(\vp,1),\qquad
      \beta=\operatorname{diag}(1,\vp).
\]
They preserve the chosen rational two-dimensional
subspace.

At $T'$ take any element with nonzero differences of
depth $a<e$. Its second coordinate has depth $a$ and
its first has depth at least $a+1$, by Lemma~\ref{line}
and its consequence. If $a+1<e$, the image under $\beta$
has second coordinate of depth $a+1$ and first of
depth at least $a+1$, impossible at $T$. Thus every
nonzero difference list at either vertex has depth
$e-1$. In particular the images of both maps on the
reduced planes have zero differences. Neither map on
reduction is surjective. Their ranks sum to two because
the maps compose to multiplication by $\vp$ and the
planes are free of rank two. Hence both ranks are one,
and the image of one is the kernel of the other on
reduction.

Take $v'$ at $T'$ with nonzero differences. Its image
$v=\beta v'$ is primitive at $T$, since $v'$ cannot
belong on reduction to the image of $\alpha$. It has
zero difference list. Take $u$ at $T$ with nonzero
differences. Then $u,v$ form a basis, already of the
form used in Section~\ref{plane} with $a_1=e-1,\ a_2=e$.
Represent $v$ by the cocycle $\beta v'$ itself.

Test the same identities at $T$, now reserving
the positions for the joint tuple $(u,v')$ at both
vertices. Write its space in \eqref{aff} as $Q'$. By the
two arrows, $J'=\OO Q'$ lies in the sum of the two
edge lines in $M_T\oplus M_{T'}$ and has nonzero
projection onto both. For each element of $Q'$ take
the difference of the repeated $H$ values from two coset
members realizing it, as in Section~\ref{plane}. For any such difference
$X\in D_*$ this gives
\[
 \bar X_{11}=\overline{q_{u,1}/\vp^{e-1}},\qquad
 \bar X_{21}=0,\qquad
 \bar X_{22}=\overline{q_{v',2}/\vp^{e-1}} .
\]
Here $q_{u,1},q_{v',2}$ are the indicated coordinates
of the member of $Q'$. The last equality uses
$v_2=\vp v'_2$ in integral coordinates and division by
$\vp^e$ in \eqref{h}. The origins cancel. The remaining
entry $\bar X_{12}$ need not be controlled. Write $s,t$ for the two
indicated edge coordinates divided by $\vp^{e-1}$ and
reduced. Isotropy implies $st'+s't=0$ on any two such
pairs. This persists on the $\kk$-span, so $J'$ is a
graph between the edge lines.

The quotient $(A_T\oplus A_{T'})/J'$ has deficit $O_f(B_0)$
by Lemma~\ref{gridmass}(1) on the mixed tuple. Projecting
to $T$ gives the upper bound $2g_{T'}$ on its fixed
dimension function, since the kernel is $A_{T'}$ and
the quotient of $A_T$ by its edge line is isomorphic
to $A_{T'}$ too. The other projection gives $2g_T$.
They agree pointwise by Section~\ref{sec:rigid}.
Hence both vertices are split at $c$, with the two
edge lines of opposite signs, and the joint enlargement
is split as well. Its integral eigenprojections preserve
$J'$. This is impossible for a graph with two nonzero
projections to opposite eigenlines.

This contradiction proves Proposition~\ref{offset}. \hfill$\square$

\paragraph{Choosing the positions independently of the point.}
For each point with a plane take one violating list as
above. Different vertices may have used different lists.
Now choose one position uniformly from the split positions
in each of the first $R_*$ ranges, independently of the
point and independently between ranges. With probability
at least $(\theta/2^{2u})^{R_*}$ the required prefix of
these positions realizes the same numerical list as for
this point. Indeed the values at each position were
chosen by frequency after fixing the representatives and
origins. The choice of the violations depends only on
these values, $Z$ and the group action. Thus for the
sampled positions the same point still supplies a lift
at every level. We will average in the other order in
Section~\ref{loss}.
\section{The lifting test on a binary cube}\label{boxes}

Fix a record violating \eqref{isot} or \eqref{extra}
and a stage $j$ as in Section~\ref{plane}, $j\le j_0+n$.
Here $j_0$ is fixed, at least four and at least
two beyond the maximal initial length.
We may enlarge $j_0$ by a fixed amount in
Section~\ref{loss}. At the tested vertex
$d_T\le L^{1/3}$ by Lemma~\ref{gridmass}. The
probability measure on the class $\YY$ is uniform.
We prove a contraction at each stage
(Proposition~\ref{step}) using two successive
layers of a pairing. We test binary cubes contained
in the class. They arise from Cauchy--Schwarz,
so we need neither a typical cube nor independence
of a random pairing from the existence of a lift.

Recall the convention \eqref{parameters}. We now
write quadratic twists multiplicatively and keep
their exponents in $\F$. Put $u=\dim_\F U$ at the
tested vertex $T$.
\subsection{Witnesses}
Use the $j$ active positions $1,\ldots,j$ split in $\KK$,
including the initial ones, followed by a test position $b$
in the final range of Section~\ref{massgoal}.
Use one active position per range starting with
the first $j$ ranges. After the given prefix,
choose the additional split positions by a fixed rule
on the refined product. Use a split test position
for \eqref{isot} and the required Frobenius class
for \eqref{extra}, again by a fixed rule. Also write $b$ for its
prime. Only the active positions vary on a box
$X=\prod_{i=1}^j X_i$ contained in the grid class, where we
use $X_i$ for an ordered pair of slots at that
position, the first the base slot. Identify the cube
with $\{0,1\}^j$ in this order. The underlying primes
are distinct. The other positions besides the active and test
positions are external. Write $V_1$ for their primes.
First fix the external choices. We then impose conditions
on pairs in the cube and on the test prime.

The twists agree on $G_v$ at $P,V_1$ and at $b$. At an
active prime $p$ they agree on the slice selecting $p$.
Here $G_v$ denotes the decomposition group for the chosen lift.
These assertions follow from the assigned
Frobenius elements and symbols by Section~\ref{recip}. In particular, fixing the external primes,
the local characters at $P,V_1$ are fixed even before
choosing the blocks and test prime. After choosing the
blocks, changing $b$ multiplies all twists by a single
character, trivial also at every active prime since there
is a slice selecting it.

For each external choice occurring in the class,
take a set $\Sigma\subset G$ detecting the $U$-cocycles
unramified outside $P\cup V_1$ and satisfying the residual
local conditions there. This means evaluation on $\Sigma$
is injective. It can be fixed given just the external choices.
We may take $\#\Sigma\le d_T+(j+2)u$. Indeed at any
one point with these external choices, imposing the missing
$j+1$ local conditions gives a subspace of $V_{2,T}$ on
cohomology, at a cost of at most $(j+1)\dim_\F U$
conditions on the unramified values. Add $\dim_\F U$
for coboundaries and choose evaluations successively.

At a point $x\in E_j$ use a pair $\phi_x,\nu_x$ of
level-$j$ Selmer cocycles with exact reductions $z_1,z_2$
and the specified divided inertia values. A \emph{signature}
is the list of values of both cocycles on $\Sigma$, on
$\TI_b$, and on $\TI_{x_i}$ for the selected prime
in each active position. It records one value per direction
for each cocycle, without naming the slot.
Call
\[
        \ell=2^{j-2}(\phi_x,\nu_x)\quad\text{in }A_T^\chi[4]^2
\]
the \emph{label} of this pair. This is a pair of actual
cocycles at the point. It is intrinsic when $\Sigma$ or
the active positions change. At fixed external choices
its numerical signature is obtained by reducing the
full signature modulo four. The numerical reduction
determines the label at a point by the detection argument
of Section~\ref{signatures}.
For the pair, in $T/2^jT$ coordinates put
\[
    (h_i,h'_i)=\tfrac12\big(\phi_x(\TI_{x_i}),
                          \nu_x(\TI_{x_i})\big)\bmod2
                       \ \in U^2 .
\]
This is defined since $Z$ is unramified there, and agrees
with the fixed $H_i$ for the initial directions. In particular $h_i,h'_i$ are
fixed by the numerical reduction modulo four.
Every possible signature has
$O_f(1+L^{1/3}+j)$ values, each with $O_f(j)$ bits.

\subsection{The leading cocycles}
Use the graded algebra
\[
 \Lambda=\bigotimes_{i=1}^j(\F\oplus W_i),\qquad
 W_i=\{g:X_i\to\F:g(\mathrm{base})=0\},\qquad W_i^2=0 .
\]
As a vector space this is the space of functions on $X$.
The component in all directions, called the top, is
spanned by the indicators of tuples of non-base slots.
Multiplication is the indicated square-zero multiplication.
Let $x^0$ be the tuple of base slots. Write $d_i:G\to W_i$
for the additive character differences in direction $i$, so
\[
        \chi(x)/\chi(x^0)=(-1)^{\sum_i d_i(\cdot)(x_i)} .
\]
Write $U_\Lambda=U\otimes_\F\Lambda$ with action on the
coefficient factor by $\rho\bmod2$, multiplied by
$\prod_i(1+d_i)$. The determinant extended using
$\Lambda$ multiplication is invariant as each factor
squares to one. Denote it again by brackets, with values
in $R\otimes_\F\Lambda$.

Fix \emph{one} numerical pair signature satisfying
the reductions and initial prescriptions. Its
$h_i,h'_i$ are now fixed. We explain the requirements
on an admissible cube for this choice. We construct
cocycles $\Psi,\Xi$ valued in $U_\Lambda$ and a
cochain $F$ of degree one in the top of
$R\otimes_\F\Lambda$ with trivial action, satisfying
the following conditions.
\begin{enumerate}[label=(\roman*)]
\item The constant components of $\Psi,\Xi$ are $z_1,z_2$.
All other components vanish on $\Sigma$ and on each
$G_v$ at $P,V_1$.
\item All three are unramified off $P$ and the active
primes. At $p\in X_i$,
\[
   (\Psi(\TI_p),\Xi(\TI_p))=d_i(\TI_p)(h_i,h'_i).
\]
On $G_p$ only components involving $i$ occur in the two
cocycles. The other $d_l$ vanish on this group.
\item With the top component taken in the indicated algebra,
\begin{equation}\label{prim}
                 dF=[\Psi\cup\Xi]_{\rm top}.
\end{equation}
Here the brackets in a cup denote the determinant pairing
with the usual action on the second entry.
\item At $b$ all $d_i$ vanish locally and the two cocycles
are local coboundaries. With $\sigma=\Fr_b$ choose
$Y_\Psi$ such that $\Psi(\sigma)=(\sigma-1)Y_\Psi$.
The local response
\begin{equation}\label{Rtest}
          R_b=F(\sigma)+[Y_\Psi,\Xi(\sigma)]_{\rm top}
\end{equation}
is read in $R$, identifying a top component with
its coefficient at the unique non-base tuple.
It is independent of the choice of local primitive
by invariance. We will exhibit a regular symbol whose
response is a prescribed nonzero $\lambda\in R$ and use
it to test the full range of responses.
\end{enumerate}

\noindent
Conditions (i)--(ii) depend only on the bottom pair and
the first divided inertia values. The same leading
cocycles work for all pair signatures with the chosen
reduction modulo four. This will suffice when we test
several signatures on one cube.
All governing cochains are functions of the
external data and the ordered pairs, independent of
the choice of completing test prime $b$. The restrictions
making a cube admissible are specified next, and their
cost in Cauchy--Schwarz is estimated in
Section~\ref{double}.
\section{Producing the test array}\label{secblocks}
\subsection{Adjoining a direction}
We give the construction before the distribution argument. Fix all
external primes in $V_1$. The positions $1,\ldots,j,b$ will be
treated in that order, with $b$ left as a single prime. At an
intermediate stage let $P_*$ be the set of already selected
directions, and write $\Lambda_*$ for their algebra. We maintain
two cocycles $C_h$ on $U_{\Lambda_*}$, one for each
column of our chosen pair signature. For the first
column start with $z=z_1$ and use the given $h_i$,
and for the second start with $z=z_2$ and use $h'_i$
in place of $h_i$. We describe the common rule for a
column. Write $\LL$ for the Galois field obtained
by adjoining to $K$ all the character differences of the selected
blocks and the kernels of the cocycles $C_h$ over that compositum.
Equivalently take the extension cutting out the actions on all
the modules
\[
 U_h=U_{\Lambda_*}\oplus\F,\qquad
       \sigma(n,t)=(\sigma n+t C_h(\sigma),t)
\]
together with $K$ and the character differences.
All remaining active candidates are required to split
in $\LL$. The only possible ramification is at $P$ and
the already selected primes.

For each candidate $p$ in the next direction $i$ use
a cocycle $B_p^{\LL}$ in the regular module $\F[\Gamma]$,
where $\Gamma=\Gal(\LL/\Q)$, as in
Section~\ref{sections} for the trivial cyclic subgroup.
The auxiliary set $P_{\LL}$ contains $P$ and the previously
selected primes, and will be bounded in
Section~\ref{blocks}. The cocycle is unramified
off $P_{\LL}\cup\{p\}$ and has value $1$ on $\TI_p$.
Require a pair of candidates, including a base point $p^0$,
for which the cocycles agree on $\Sigma$ and on the decomposition
groups at $P_{\LL}\cup V_1$. Also require their differences to project
under augmentation to the corresponding quadratic differences
$d_i(\cdot)(p)$. We justify all these selections below. Put
\[
  B_p^{\LL}-B_{p^0}^{\LL} \longmapsto (D_p,\delta_p)\quad\text{in }U_h
\]
using the equivariant map from the regular module sending $1$ to
$(h_i,1)$, embedding $h_i$ as a constant in $U_{\Lambda_*}$.
Here $\delta_p=d_i(\cdot)(p)$, and $D_{p^0}=\delta_{p^0}=0$.
Define the new cocycle in
$U_{\Lambda_*}\otimes(\F\oplus W_i)$ by adjoining to $C_h$ the
$W_i$-component with values
\begin{equation}\label{newc}
                    D_p(\sigma)+\delta_p(\sigma) C_h(\sigma)
                      \quad(p\in X_i).
\end{equation}
Indeed $dD_p(\sigma,\tau)=C_h(\sigma)\delta_p(\tau)$ using the
old module action. The coboundary of \eqref{newc} is
$\delta_p(\sigma)\sigma C_h(\tau)$, as required by the new action.

All choices of regular sections are made by a fixed
rule on the preceding ordered blocks and the candidate,
independently of later positions. For any such rule the operation involves
the chosen column only through its constant term and
the entries $h_i$ for the directions already treated,
including the new direction.

The correction vanishes at the fixed places and on $\Sigma$.
It vanishes on decomposition groups at the earlier primes.
At each prime in the new block the old cocycle vanishes since
the prime splits in $\LL$. Thus the component condition in (ii) holds there, and the inertia
rule in (ii) follows by evaluating $B_p^{\LL}-B_{p^0}^{\LL}$. No auxiliary
ramification remains, which proves the field bound inductively.
At a later candidate $q$ splitting in $\LL$ write
\[
                  s_p^{\LL}(q)=B_p^{\LL}(\Fr_q)\in\F[\Gamma] .
\]
For $i<j$ impose at every later active candidate $q$ the equality
\begin{equation}\label{clean}
                      s_p^{\LL}(q)=s_{p^0}^{\LL}(q)
                                   \quad\text{for all }p\in X_i .
\end{equation}
The differences, including their augmentations, are then zero on
$G_q$, so $q$ splits in the new field. This proves the required
induction for the first $j-1$ blocks.

At the test prime, allowed to be nonsplit, $\sigma$ also
denotes Frobenius in $\Gamma$. Use the regular symbol
\[
     s_p^{\LL}(b)=B_p^{\LL}(\Fr_b)\bmod(\sigma-1)\F[\Gamma] .
\]
Require the same zero differences \eqref{clean} here for
$i<j$, now in coinvariants. This preserves the local
coboundary condition for the chosen pair, which holds
initially for $Z$.
Indeed if $C_h(\sigma)$ is in $(\sigma-1)U_{\Lambda_*}$
then projection of the regular difference to $U_h$
gives augmentation zero and first coordinate in
$(\sigma-1)U_{\Lambda_*}$. In particular the corresponding
$d_i$ vanishes locally. We shall use specified differences,
called offsets, only in the last direction and only against
the test prime.

\subsection{A primitive in the last direction}

Write $C,C'$ for the two old cocycles just before the last
direction. In each last slot the two differences are $(D,\delta)$
and $(D',\delta)$ as in \eqref{newc}. Use $[x,y]$
with $\Lambda_*$ multiplication. The pairing is invariant since
each $1+d_i$ squares to one. Enlarge the joint module of the
two differences by a final coordinate in $R\otimes\Lambda_*$
with the following action, writing $g$ also for its old action
on $U_{\Lambda_*}$.
\begin{align*}
 (x,x',r,t)\longmapsto\big(&gx+rC(g),gx'+rC'(g),r,\\
             &t+[C(g),gx']+[C'(g),gx]+r[C(g),C'(g)]\big).
\end{align*}
Here $r\in\F$. This is a representation by expanding the cocycle
identities for $C,C'$ and using invariance. In particular it is
defined over the same field $\LL$. Map the regular section
difference into this module by sending $1$ to $(h_j,h'_j,1,0)$.
Call the last coordinate of the resulting cocycle $J$. Set
\begin{equation}\label{pf}
                 F=\big[J+[D,C']\big]_{\rm top}
\end{equation}
with the bracket of cochains on the right taken pointwise, using
the slot values as a new $W_j$-component. This is unramified
outside $P$ and the active primes. To check the primitive identity,
at $(g,l)$ its differential before top projection is
\[
       [D(g),g C'(l)]+[C(g),gD'(l)]
                             +\delta(l)[C(g),gC'(l)].
\]
Indeed $dJ$ contributes
$[C(g),gD'(l)]+[C'(g),gD(l)]+\delta(l)[C(g),C'(g)]$,
and one expands the second term of \eqref{pf} using
$dD(g,l)=C(g)\delta(l)$. The displayed result is exactly the
last-direction component of $\Psi\cup\Xi$, by \eqref{newc}. Hence \eqref{prim} holds.

\subsection{The linear response at the test prime}

Let the regular difference at $b$ in the last slot be
specified by the class of an element of $\F[\Gamma]$.
Use representatives of augmentation zero. In the four
coordinates of the preceding construction suppose their
images are $(D,D',0,J)$ with
$D,D'\in(\sigma-1)U_{\Lambda_*}$. This ensures the
remaining coboundary and character assertions in (iv).
Write $C=C(\sigma), C'=C'(\sigma)$ in this calculation,
and set $C=(\sigma-1)Y_1,\ C'=(\sigma-1)Y_2$.
The contribution of \eqref{pf} is $J+[D,C']$ before top
projection, and that of the removal term in \eqref{Rtest} is
\[
              [Y_1,D']+[Y_D,C'],\qquad D=(\sigma-1)Y_D .
\]
Since $[D+Y_D,C']=[D,Y_2]$ by invariance, the sum is
\begin{equation}\label{response}
                     J+[Y_1,D']+[Y_2,D].
\end{equation}
It is independent of the representative. Adding
$(\sigma-1)(x,x',r,t)$ changes the vector coordinates by
$((\sigma-1)x+rC,(\sigma-1)x'+rC')$ and the central one by
$[C,\sigma x']+[C',\sigma x]+r[C,C']$.
Substitution gives zero change. Thus if the vector and
central outputs have a single top indicator with coefficients
$w\in(\sigma-1)U^2$ and $J_0\in R$, the coefficient of
\eqref{Rtest} is simply
\begin{equation}\label{test}
                       J_0+\BS(Y_\sigma,w).
\end{equation}
Only the constant terms of the two local primitives enter
this last formula. The calculation in coinvariants uses
the full primitives before top projection.

\subsection{Offsets using conjugated inertia}

Fix a tuple of non-base slots. Write $H_i=(h_i,h'_i)$
for each first divided inertia pair. Put
$\mathcal C=(C,C')$ for the old cocycles.
In the last group ring
write $I_i=\TI_{p_i}-1$ for the selected old slots and
$I_i(g)=gI_i g^{-1}$, using any lift of $g$ to the old
field group. Each projects to zero over $K$. Write
$\eta_i$ for the slot indicator, a square-zero element
in the old algebra. The old action of $\TI_{p_i}$ is
$1+\eta_i$ on the coefficient module, and the old pair
of cocycles $\mathcal C$ takes value $\eta_i H_i$ there,
where $H_i$ is the pair of first divided inertias.
Thus, with $\gamma=g\TI_{p_i}g^{-1}$, one has
\[
       \gamma=1+\eta_i \ \text{on the coefficient module},
     \qquad
       \mathcal C(\gamma)=\eta_i(gH_i+\mathcal C(g)).
\]
Here $g$ on the right includes the old character factors.
After removing $\eta_i$ the constant coefficient of the
parenthesis is $\alf_g(H_i)$.

Take a product with exactly one factor for every old
index, putting $I_i(g)$ on the right, $I_k(l)$ on the
left, and using the ordinary $I$'s in between, with
$i\ne k$. In the module with vector, augmentation and
central coordinates above start at
$(H_j,1,0)$. The rightmost operation gives augmentation
zero and vector equal to $\eta_i$ times a vector with
constant term $H_j+\alf_g(H_i)$. Subsequently every
factor multiplies the vector by its slot indicator.
With zero augmentation the central action of $\gamma-1$
is
\[
     (x,0,t)\longmapsto
           ((\gamma-1)x,0,\BS(\mathcal C(\gamma),\gamma x)).
\]
In particular the leftmost factor kills the previous
central value. Its own indicator kills all terms already
containing that direction. Thus the output, after removing
the tuple indicator, is
\[
            w=H_j+\alf_g(H_i),\qquad
            J_0=\BS(\alf_l(H_k),w).
\]
This computation explains why the ordering of the
two end factors matters even when their actions on
the coefficient module commute.

Add two products with the same left end and different
prescribed right entries $u,v$. This cancels $H_j$ and
gives $w=u+v$, $J_0=\BS(\alf_l(H_k),w)$. Each product
uses each old index exactly once. Taking the left entry to be $H$ gives
the left side of \eqref{extra} by \eqref{test} when the
image condition holds. Adding two such sums, keeping
$u,v$ and changing the left entry, gives vector zero
and the pairing of any two differences in $\mathcal W$
as central value. Thus a failure of \eqref{isot} gives
a nonzero value in \eqref{test} with vector zero, by
bilinearity. We can use a split test position in this case.
The repeated initial values allow all four ends to be
assigned to distinct indices if necessary. In particular
the outputs do not depend on the rest of the signature.

In case of a failure of \eqref{extra} choose the test
position with the indicated conjugacy class on $U$.
To transport an offset to a conjugate by $l$, left multiply
the group ring element by a lift of $l$. The output is
\[
              (lw,J_0+\BS(Z(l),lw)).
\]
Indeed all higher terms disappear against the top
indicator. One can use $lY_\sigma+Z(l)$ as primitive,
so that the tested value is unchanged. Replacing the
Frobenius on $U$ by another generator of the same cyclic
group leaves both the image of generator minus one and
the primitive condition unchanged. This handles the
actual prime class in a refinement.

Use the resulting group ring element in the last
non-base slot and let $\Omega$ be its class in
$\F[\Gamma]/(\sigma-1)\F[\Gamma]$. Its projection to
the original coinvariants for $K$ is zero because
every product has a factor from an old inertia.
The response \eqref{test} is a fixed $\lambda\ne0$,
so $\Omega\ne0$. For each value of $\sigma$ choose the
representatives by a fixed rule. This choice depends
on the earlier pairs, the chosen signature and the
test Frobenius in $\Gamma$, independently of the two
actual primes in the last block. Write $p_0,p$ for
those primes. We keep the full response to their
symbol difference. The following subsection specifies
the matching condition in the last direction.

One property will be important when comparing several
such fields. A representative of $\Omega$ is a sum of
products each containing, possibly after conjugation,
one inertia difference at the non-base prime in
\emph{each} old direction. A left translation as used
above preserves this property.
\subsection{Keeping the entire central response}
For the last step it will be convenient to write joint
coordinates for the two columns. In this calculation use
$M$ for their joint module and $\mathsf A$ for the
regular module.
Put $r=j-1$ and write
\[
   \Lambda_*=\F[\eta_1,\ldots,\eta_r]/(\eta_i^2:1\le i\le r),
 \qquad M=(U\oplus U)\otimes_\F\Lambda_* .
\]
Use $[\,]_{\rm top}$ for the coefficient of
$\eta_1\cdots\eta_r$. Define on $M$
\[
     q(x)=[x_1,x_2],\qquad
     \beta(x,y)=[x_1,y_2]+[x_2,y_1],
\]
with determinants extended by multiplication in $\Lambda_*$.
The old action through $U$ times $\prod_i(1+d_i\eta_i)$
preserves $q$ and its polarization $\beta$. Here each
$d_i$ is the binary difference character of an earlier
pair.

Let $\LL$ be the field immediately before the last pair,
$\Gamma=\Gal(\LL/\Q)$ and $\CalC$ the pair of old leading
cocycles for our signature. Set $\mathsf A=\F[\Gamma]$.
Use the $\Gamma$-equivariant map
\begin{equation}\label{lf:map}
 (D,\delta,J):\mathsf A\longrightarrow M\oplus\F\oplus(R\otimes\Lambda_*)
\end{equation}
sending $1$ to $(H_j,1,0)$, with $H_j$ the fixed pair of first
divided inertias in direction $j$. The action is
\begin{equation}\label{lf:action}
  (x,s,t)\longmapsto
  \big(gx+s\CalC(g),\,s,\,
  t+\beta(\CalC(g),gx)+s q(\CalC(g))\big).
\end{equation}
Here $D$ now denotes the two vector coordinates together.
The action is the one used above to define $J$ in
the primitive.

For each candidate pair take the cocycle
$B_p^{\LL}-B_{p_0}^{\LL}$ with values in $\mathsf A$.
The new last component of the leading pair is $D+\delta\CalC$
on this difference, with the product taken pointwise.
Write $\pi:\mathsf A\to\F[\Delta]$ for projection.

Let $\sigma\in\Gamma$ be Frobenius at $b$. The earlier
matches at $b$ ensure $d_i(\sigma)=0$ for $1\le i\le r$
and $\CalC(\sigma)=(\sigma-1)Y$ for some $Y\in M$.
Choose such a $Y$ for each possible $\sigma$. Define
a linear constraint and a linear response on $\mathsf A$
\begin{align}
  L_\sigma(v)&=\big(\pi v\bmod(\sigma-1),\,
                           Dv\bmod(\sigma-1)M\big),\label{lf:constraint}\\
  \mathcal T_\sigma(v)&=[Jv+\beta(Y,Dv)]_{\rm top}.
                                                     \label{lf:central}
\end{align}
Both kill $(\sigma-1)\mathsf A$. For the vector condition
use $\CalC(\sigma)\in(\sigma-1)M$. For the second use
\[
  \beta(\CalC(\sigma),\sigma x)=\beta(Y,(\sigma-1)x),
                 \qquad q(\CalC(\sigma))=\beta(Y,\CalC(\sigma)).
\]
Thus both can be read on coinvariants.

Use the symbol difference
\[
        v=(B_p^{\LL}-B_{p_0}^{\LL})(\Fr_b).
\]
For the last direction require
\begin{equation}\label{binary}
                         L_\sigma(v)=0 .
\end{equation}
The projection to $\F[\Delta]$ in coinvariants imposes
the original class interaction with $b$ by the colors
of Section~\ref{blocks}. It also gives $\delta v=0$.
The vector part gives the coboundary condition for both
leading cocycles at $b$. This proves (iv). Equation
\eqref{response} identifies the actual local value as
$R_b=\mathcal T_\sigma(v)$. On the kernel of $L_\sigma$
this is independent of the choice of $Y$, as in
\eqref{Rtest}. There is no constraint on $Jv$.
By construction the offset satisfies
\begin{equation}\label{lf:offset}
                L_\sigma(\Omega)=0,\qquad
       \mathcal T_\sigma(\Omega)=\lambda\ne0 .
\end{equation}
The offset and the mask are calculated for each
allowed $\sigma$. The value $\lambda$ is common to
all these choices.
\section{The prime pairs in the lifting argument}\label{blocks}

We specify the matching data for two prime choices
and bound their number independently of the sizes of the
preceding primes. The resulting cancellation estimate
will use several fields at the same time.

\subsection{Earlier fields and individual conditions}

Use $j\le j_0+n$ active positions, in order, followed by
one test position. The active ones are split in $\KK$.
The test position may have a prescribed conjugacy
class on $K$. One position comes from each required
range. The other primes are fixed as in Section~\ref{boxes},
giving the set $V_1$. Before imposing pair conditions
between the remaining positions one has individual
sets incorporating each diagonal and all interactions
with $V_1$. This follows from Section~\ref{recip}.
On each remaining edge with smaller prime $p$ the
original pair condition is just a prescribed value
of $s_p(q)$ in the coinvariants of $\F[\Delta]$,
because $p$ splits in $K$. In particular the alphabet
has bounded size. No claim on the distribution of the
diagonal by itself is necessary.

Write $Y_l$ for the interval upper endpoints, $y_l=\log Y_l$
and $y_0=1$. Take the intervals inside the prescribed
ranges. We have
\begin{equation}\label{sep}
        y_1\ge\exp(L/4),\qquad
        y_l/(1+y_{l-1})\ge\exp(c_7 L/n)
                                           \quad(l\ge1).
\end{equation}
Here $c_7$ is a fixed positive constant. For the
final gap, $y_{j+1}/(1+y_j)\ge\exp(L/9)$ by the
separate test range of Section~\ref{massgoal}.
At step $i$ let $\LL$ be the field of the earlier
ordered pairs of Section~\ref{secblocks}, with
$\Gamma=\Gal(\LL/\Q)$, $d=\#\Gamma$. Then
\begin{equation}\label{deg}
       \Gal(\LL/K)\text{ is a two-group},\qquad
       \log d\le\log\#\Delta+(j+2u\,2^j)\log 2\le L/1000.
\end{equation}
Indeed, over $K$ adjoin the at most $j$ quadratic
differences. The earlier cocycles are additive
homomorphisms over this compositum, each of binary
dimension at most $2^j u$, and there are only two
of them. Choose $c$ in \eqref{parameters} sufficiently
small, using $2^j\le 2^{j_0}cL$ for large $H$. The joint kernel is normal by
the cocycle identity. The only possible ramification
is at $P$ and earlier primes, as established in
Section~\ref{secblocks}. The local different bound gives
\[
     \log|\Delta_{\LL}|\ll d(1+j)(1+\log d+y_{i-1}),
\]
since the exponent at a rational prime $p$ is at
most $d(1+\log d/\log p)$ by a uniformizer polynomial
over the unramified part.

\subsection{A ramification bound without a discriminant cost}

Let $S'$ consist of $P$ and the earlier primes.
Writing $G_{M,S'}$ for the Galois group over $M$ with
ramification allowed only over $S'$, we have
\begin{equation}\label{shapiro}
  \dim_\F H^1(G_{\LL,S'},\F)
      \le [\LL:K]\dim_\F H^1(G_{K,S'},\F)
      \ll_K d(1+j).
\end{equation}
The maximal extension of $K$ unramified outside $S'$
is also that of $\LL$ with this condition. Apply
Shapiro to the regular representation of
$\Gal(\LL/K)$. It has a filtration by trivial
one-dimensional modules in characteristic two,
so use subadditivity of the dimension of $H^1$.
The last bound follows by Kummer theory over the
fixed field $K$. It follows also from class field
theory that $\dim_\F\cl_{\LL}/2\cl_{\LL}\ll_K d(1+j)$.

Choose $P_{\LL}$ by adjoining to $S'$ enough rational
primes to generate this class quotient by the prime
ideals above them. Thus $\#P_{\LL}\ll_K d(1+j)$, with
no size restriction on the auxiliary primes. Omit
from all remaining positions candidates over $P_{\LL}$.

\subsection{Colors and admissibility}

For the next active prime $p$ use Section~\ref{sections}
over $\LL$ with the trivial subgroup of $\Gamma$.
We need only the first choice of a Kummer generator.
We obtain $B_p^{\LL}$ with values in $\F[\Gamma]$ and inertia
the basis vector $1$ at the chosen lift. It is unramified
outside $P_{\LL},p$. Let $\pi$ be the map to $\F[\Delta]$.
The following are individual colors, each formed before
the new pair is matched.
\begin{enumerate}
\item At every remaining position use an index among
the boundedly many lifts of the rational prime and
the actual Frobenius element in $\Gal(\LL(P_{\LL})/\Q)$
at the fixed lift. Here $\LL(P_{\LL})$ is defined as for $\KK$.
\item For $p$ record also the cohomology class of
$\pi B_p^{\LL}-\B_p$, unramified outside $P_{\LL}$ by equality
of the two inertia values at $p$.
\item For $p$ record the actual values of $B_p^{\LL}$
on $\Sigma$ of Section~\ref{boxes}, and its actual cocycles
on each decomposition group at $P_{\LL}\cup V_1$.
Also include the restrictions at one reference
decomposition group above every place in $P_{\LL}$,
chosen independently of all the cubes. We will need
a common inertia group when comparing several fields.
\end{enumerate}

Only the active prime $p$ needs to be matched with
another candidate. Use equality of its color in the
three items above, including a fixed index to ensure
one lift per rational prime in each color. Then
\begin{equation}\label{colors}
 \log(\#\text{colors})\ll_{K,U}
          d^2(1+j)+d(1+L+n).
\end{equation}
For the first item apply \eqref{shapiro} with $P_{\LL}$
in place of $S'$, giving log order $O_K(d^2(1+j))$.
For the second use the same estimate over $K$ and
inflation-restriction. For the third the log is
$O(d(1+\#P_{\LL}+\#V_1+\#\Sigma))$ by local duality
and Euler characteristics over the rational completions,
including coboundaries. Here $\#V_1\le4L$ and
$\#\Sigma\ll_U1+j+L^{1/3}$ by Section~\ref{boxes}.
The reference restrictions at most double the log cost
of the local data.

Within one color the regular cocycles thus agree on
the required groups and on $\Sigma$. Their differences
project under augmentation to the original character
differences, since the discrepancy in (2) has constant
class and the augmentation of any coboundary is zero.
For a later position $l>i$ put $\gamma=\Fr_q|_{\LL}$ and
\[
       s_p^{\LL}(q)=B_p^{\LL}(\Fr_q)\bmod(\gamma-1)\F[\Gamma].
\]
Then $\pi s_p^{\LL}(q)-s_p(q)$ is determined by the two
colors, because the discrepancy class has representatives
factoring through $K(P_{\LL})\subset \LL(P_{\LL})$, and boundaries
vanish in coinvariants. The map $\pi$ on coinvariants
is onto, with equal fiber sizes.

This gives the regular cocycles required in
Section~\ref{secblocks}. At the first step $\LL=K$ and the active
primes split there. At each subsequent step, differences
of regular cocycles introduce no extra ramification at
the auxiliary primes by agreement in (3). Equality of
their symbols at a later active prime already split in
$\LL$ gives equality on its decomposition group. Thus
the corresponding character differences vanish there
and the new cocycles still vanish there, so the prime
splits in the next field. This uses the induction with
the initial cocycles $z_i$ factoring through $K$.
At a nonsplit test prime use the indicated coinvariants.

Call the completed cube \emph{admissible} if every
corner belongs to the class, all the omissions above
are respected, each ordered pair consists of distinct
underlying primes with matching colors, and
\eqref{clean} and \eqref{binary} hold, using
coinvariants at the test prime. For \eqref{clean}
take all choices at each later position, including
the test prime before the last step. This implements
all conditions in Sections~\ref{boxes}--\ref{secblocks}.
When another candidate in the last direction has
the color of $p_0$, condition \eqref{binary} implies
the original pair condition with $b$ if $p_0$ satisfies
it. In fact their symbol difference projects to zero,
and their discrepancies in item (2) are cohomologous.
\section{Difference modules on the cube}\label{differencemodules}

We record the part of the difference calculus of
\cite[\S7]{I} we need. Coefficients in relations are
$2$-adic integers. This matters for values of order four
and higher.

For $Y\subset X$ put $A(Y)=\bigoplus_{x\in Y}A^{\chi(x)}$ and
use the underlying identifications with $A$ to contract a tuple
against $a\in\Z_2^Y$. Let $\ZS(I,X)$ denote the module of
coefficients having sum zero on every line in every direction in
$I$, and $\ZS(Y)$ those supported on $Y$ with this property for
all directions. For $r\ge0$ define
\[
 \mathcal R_r(Y)=\Z_2^Y\cap
       \sum_{|I|\le r}2^{r-|I|}\ZS(I,X),\qquad
 D_r(Y)=\{n\in A(Y):a\cdot n=0\ (a\in\mathcal R_r(Y))\}.
\]
These are the difference modules in \cite[\S7]{I}, using the ideal
of subsets of size at most $r$. One may use a smaller downward
closed ideal $\mathcal J$ in both definitions, indicated by a
superscript $\mathcal J$.

We verify the needed facts. Restriction
from $X$ to $Y$ is onto for any such ideal. To extend by
one point, take a relation in the enlarged relation module
with minimal valuation of the coefficient there, and solve
it by divisibility of $A$. Subtraction of multiples reduces
all other relations to ones supported on $Y$. For the full
ideal of subsets of size at most $r$, a function on $X$
belongs to $D_r(X)$ exactly when its component in the
directions $I$ has values in $A[2^{r-|I|}]$, read as zero
for $|I|\ge r$. Indeed use the expansion into functions of
subsets of the variables vanishing on their own base
slices. Taking mixed differences at the base point gives
the conditions for $|I|\le r$, and relations in any $r$
of the indicated directions kill the higher components
as well. Conversely these conditions imply all the relations.
Equivalently, in $T/2^rT$ coordinates, the component in
directions $I$ must be divisible by $2^{|I|}$. Thus
\[
 2D_{r+1}(Y)=D_r(Y),\qquad
           D_{r+1}(X)/D_r(X)\simeq U_\Lambda\quad(r\ge j).
\]
The isomorphism on each component divides the integral
coordinates by $2^{|I|}$ and reduces modulo two. The
pointwise twist factors differ from the base twist by
products of $1-2d_i$. In the quotient the terms where a
direction is repeated disappear, and the action is the
stated multiplication by $\prod_i(1+d_i)$.

The modules for each ideal are $G$-stable. Moreover when
a new subset is adjoined with its proper subsets already
in the ideal, contraction against a relation for the enlarged
ideal gives an equivariant map from the previous module to
$U$, as in \cite[Propositions 7.15, 7.17]{I}. For clarity, start
with the ideal $\{\varnothing\}$. Multiplying a relation
$2^{r-|I|}a_I$ with $a_I\in\ZS(I,X)$ by a character factor
minus one in direction $i$ introduces a factor two and
can lose only the zero-sum condition in direction $i$.
Thus the relation stays in the same module, and for the
new subset it goes into the previous relation module,
dropping any one index if $i$ is absent. The same is
true of multiplying a new relation by two. Summation and
intersection with the supported arrays prove the assertions.
If a tuple is a cocycle only modulo $D_r(Y)$, the same
contractions are cocycles since the relations kill $D_r(Y)$.

For our binary cube set
\[
                 a(x)=(-1)^{x_1+\cdots+x_j}.
\]
This array sums to zero on each line. Thus for $r\le j$
it kills $D_r(X)$, and if any one entry of a tuple in
$D_r(X)$ is omitted, the others determine it. In particular
restriction to $X$ minus one point is then an isomorphism
of $G$-modules. This is an integral relation even for
values of order four and higher.
\section{Recovering the missing corner}\label{signatures}

A given signature at a point determines the actual
Selmer cocycles. Indeed a nonzero difference with
zero recorded values would give a nonzero $U$-valued
cocycle by multiplying by a power of two in the
discrete module. It is unramified outside $P,V_1$,
since all active and test inertia values are zero,
satisfies the propagated residual conditions there
and vanishes on $\Sigma$. This contradicts detection.
This applies also at level two, so two signatures
occurring at the same point give the same label if
and only if they agree modulo four. Indeed multiplication
by $2^{j-2}$ preserves the propagated local conditions.

Use a cube admissible for the signature selected in
Section~\ref{boxes}. Consider on it \emph{any} fixed
numerical pair signature with that same reduction modulo
four. Let $\phi$ be one column and $z$ its bottom reduction. Write $\Psi$ in
this section for its corresponding leading cocycle
with constant $z$ and the indicated first divided
inertias. Only (i)--(ii) without the primitive $F$
are needed.

\begin{lemma}\label{closed}
If the signature occurs at all corners except possibly
one, it occurs everywhere. On any subset $Y$ where it
occurs, the corresponding tuple satisfies, value by value,
\begin{equation}\label{lead}
       \phi\in D_j(Y),\qquad
       \phi=4\widetilde\Psi|_Y\pmod {D_{j-1}(Y)},
\end{equation}
where $\widetilde\Psi$ is any cochain lifting $\Psi$ to
$D_{j+2}(X)$. Each assertion applies also to the
second witness of a pair.
\end{lemma}

\begin{proof}
Adjoin subsets in order of
increasing size for $r=j$, starting with
$\{\varnothing\}$, for which the inclusion is automatic.
At each step the testing contractions give cocycles in
$U$ by the preceding calculation. Every testing relation
has total sum divisible by $2^r$, and the sum over a
slice $x_i=p$ is divisible by $2^{r-1}$. Indeed a
zero-sum condition in any other direction already kills
the slice sum. On $\Sigma$ and on inertia at $b$ the
contraction vanishes by the common signature. At an active
prime the inertia value in the selected slice is even and
constant, hence killed by the slice sum. It vanishes on
unselected slices. At $P,V_1$ the contraction satisfies
the level-one local conditions since all twists agree
locally and the conditions are propagated from $A$.
It is unramified everywhere else outside $P,V_1$.
It is therefore zero by the choice of $\Sigma$.

Repeat at $r=j-1$ with $\phi-4\widetilde\Psi|_Y$.
It has values killed by $2^{j-1}$ by the common
reduction $z$, and is a cocycle modulo $D_{j-1}$
since $4D_{j+1}=D_{j-1}$. At $\Sigma$ and $P,V_1$
one can use for $4\widetilde\Psi$ a constant lift to
level $j$ of $z$ up to $D_{j-1}$. Hence on $\Sigma$
the contraction cancels, and at $P,V_1$ one subtracts
just a multiple of the residual value of $z$ satisfying
the local condition. At $\TI_b$ one gets zero, since
the fixed signature there has even inertia and $\Psi$
is unramified. At $\TI_p$ in direction $i$, write $s_p$
for the slice sum of the relation. The first term gives
$(s_p/2^{j-2})h_i$ in $U$. The second gives exactly
the same, since $d_i(\TI_p)$ is the indicator of $p$
minus its base value, and the total sum is divisible by
$2^{j-1}$. All other inertia outside $P,V_1$ vanish.
Thus we again get zero, proving \eqref{lead} for $\phi$.
Treat the second witness of the pair in the same way.

Now let $Y=X\setminus\{y\}$, and multiply $a$ by
a sign to have $a(y)=1$. Extend each tuple to $D_j(X)$.
The inverse of restriction is equivariant, so the
extensions are cocycles. The leading congruences
\eqref{lead} still hold there by extending the errors
in $D_{j-1}$ value by value and using uniqueness. The new
components are the negative sums of the old ones against the
other coefficients. This preserves the prescribed reductions
and the values on $\Sigma$ and at $\TI_b$ since the total sum
is zero. It also preserves the local conditions at $P\cup V_1$
and $b$ because the twists agree there.

For $p\in X_i$ restrict the relation to the slice $x_i=p$.
This restricted relation sums to zero in the other $j-1$
directions, so kills $D_{j-1}$. On $G_p$ it also kills
$4\widetilde\Psi$ by (ii). Indeed only components involving $i$
occur modulo $D_{j-1}$, and their degree is at most $j-1$ after
multiplication by four, so each omits at least one other direction. Consequently
each slice contracts to zero on its own decomposition group.
If $y_i=p$, this expresses the new local cocycles using the old
ones in the slice, with identical local twist, and preserves the
inertia signature since the slice sum is zero. If $y_i\ne p$,
remove the slice from the total relation to see that the new
cocycles are unramified there. Elsewhere unramifiedness is
immediate. Thus $y$ realizes the same signature, proving closure.
\end{proof}
\section{A pairing on two successive layers}\label{two}
Return to the single chosen pair signature on an
admissible cube. Use $\Psi,\Xi,F$ for the three
cochains associated to this pair. We first define
an auxiliary sum whether or not the signature is realized.

Put
\[
 \mathcal B=D_{j+2}(X)/D_j(X),\qquad
 \mathcal M=D_{j+1}(X)/D_j(X)=U_\Lambda .
\]
These have the action for the twists at all the points of $X$.
There is a sequence
$0\to\mathcal M\to\mathcal B\xrightarrow{2}\mathcal M\to0$.
In coordinates divided by $2^{|I|}$ on component $I$ it is the
sequence of reduction from modulus four to modulus two.
For the alternating array $a\in\ZS(X)$ use the pairing
\begin{equation}\label{sumdet}
       \widetilde e_a(\mathsf P,\mathsf Q)=2^{-j}\sum_{x\in X} a(x)[\mathsf P_x,\mathsf Q_x]
                         \pmod4
\end{equation}
in $T/2^{j+2}T$ coordinates, with cyclotomic target
$(\OO/4)(1)$. The numerator is divisible by
$2^j$ since only products of components whose union is the full
index set survive. This also proves independence modulo four of
the choices of representatives in $\mathcal B$. Reduction modulo
two is
\[
                    e_a(C,C')=a\cdot[C,C']_{\rm top}
\]
with $\Lambda$ multiplication, because intersecting index sets
cost one more factor of two. Both pairings are equivariant with
the cyclotomic target, directly from \eqref{sumdet}.
No nondegeneracy on these auxiliary modules is needed.

We pair the two global cocycles $\Psi,\Xi$ by this sequence as
follows. Choose a cochain $\mathsf P$ lifting $\Psi$ to $\mathcal B$.
Then $d\mathsf P$ is in $\mathcal M$. Trivialize $d\mathsf P\cup_{e_a}\Xi$
by a global $2$-cochain with coefficients in $\overline{\Q}^*$
after the scalar trace and inclusion of $\mu_2$. Use the local
invariants of
\begin{equation}\label{ctaux}
                (\mathsf P-\mathsf P_l)\cup_{e_a}\Xi-\text{trivialization}
\end{equation}
where $\mathsf P_l$ is a local cocycle lift to $\mathcal B$ at the place
$l$. As usual read \eqref{ctaux} after the same trace. Global
trivializations exist by the vanishing used for the cochain
formula in \cite[\S\S3--4]{MS}. Their choice does not affect
the sum by reciprocity. Changing $\mathsf P$ shifts the trivialization
by the same cup, with no effect. At unramified places use
unramified lifts, which may be changed freely since the
unramified cup has invariant zero. We prescribe lifts at the
remaining places below. Twice a trivialization is a global $2$-cocycle, so
reciprocity puts the sum in the subgroup killed by two.
Denote the sum, reconstructed from all scalar traces,
by $\mathcal C_a(\Psi,\Xi)\in R$.

\subsection{Local lifts}

Here $Y$ may be any set of points with the same
signature and the witnesses $\phi,\nu$ fixed there.
We shall also use the formula when $Y$ is empty.
It is useful to choose actual cocycles in $D_{j+2}(X)$ reducing
to $\Psi$, and correspondingly for $\Xi$. At $P$ and $V_1$ use
constant lifts in the local Selmer condition, since the leading
cocycles there are just $z_1,z_2$. At a test prime use a local
coboundary lifting the leading coboundary. More explicitly,
choose a $0$-cochain with leading value $Y_\Psi$ such that
$\Psi(\sigma)=(\sigma-1)Y_\Psi$ locally, lift it in $D_{j+2}$
and take the boundary. This gives local Selmer cocycles at
every point. Elsewhere outside active primes take unramified
lifts by specifying the value at Frobenius.

At an active prime $q\in X_i$ choose the local lift $\mathsf P_q$ to
agree after reduction to level $j$ with $\phi_x$ for all
$x\in Y$ selecting $q$. In this slice all the local cocycles
are identical, by the inertia signature and split Frobenius.
Choose an integral boundary lifting them. If the slice misses
$Y$, choose a boundary with the prescribed signature
value at inertia modulo $2^j$, even and equal to $2h_i$
modulo four. At each active prime any such value is
possible, by taking the negative of a lift divided by two. Either way the constant term modulo two is zero
since $\rho(\Fr_q)=1\bmod 4$ and the inertia is even.
On all other slices use unramified cocycles.
Here is the check that the prescribed leading value can be met.
Use $q$ temporarily as the origin in direction $i$. Changing
the origin just replaces a function $w\in W_i$ in the leading
coordinates by $w-w(q)$, since dropping an index from a divided
component contributes an extra factor two. On inertia take
the chosen value times the indicator of the selected slice,
giving exactly $d_i(\TI_q)h_i$ in the leading module. At
Frobenius start with the constant value on the selected slice,
and add the prescribed components of $\Psi(\Fr_q)$ involving
$i$, lifted with factors $2^{|I|}$ and zero on that slice.
This fits all unramified Frobenius values on the other slices.
These choices really give a cocycle in $D_{j+2}$ since it is
a Galois submodule, the values at inertia and Frobenius are in
it and the wild and odd tame parts act trivially and have zero
cocycle. Indeed the image of their restriction would be
both of odd order and two-primary. This proves the lifting assertion. The same construction
works for the second class.
The lifts at all active primes can therefore be fixed
from the signature and ordered blocks independently of the
choice of $b$, since the local twists there do not change.
At $P,V_1$ use the same constant choices as $b$ varies.
If the residual data are impossible there the signature
never occurs and may be omitted. These choices allow
a comparison at two different completions even when the
witnesses exist for only one of them.
\section{The alternating sum of the ordinary pairings}\label{compress}

If the pair signature is realized everywhere,
put $Y=X$. For $x\in Y$ form the ordinary Cassels--Tate pairing
\[
                 f_Y(x)=\CT_{\chi(x)}(\phi_x,2^{j-2}\nu_x)
                        \in(E/\OO)[4].
\]
Thus the second class is at level two. Write $R$ as the
order-dividing-two subgroup of $(E/\OO)[4]$.
\begin{proposition}\label{sum}
For our alternating array $a$,
\[
                        a\cdot f_Y=\mathcal C_a(\Psi,\Xi).
\]
\end{proposition}
\begin{proof}
Use the ordinary cochain formula with the sequence
$0\to A^\chi[4]\to A^\chi[2^{j+2}]\xrightarrow{4}
 A^\chi[2^j]\to0$, which gives the indicated restriction of the
pairing by \eqref{4seq} and \cite[Definition 3.2]{MS}. Choose a global cochain
$\mathsf P$ on $D_{j+2}(X)$ lifting $\Psi$ and satisfying $4\mathsf P|_Y=\phi$.
This is possible by Lemma~\ref{closed}, since $4D_{j+1}=D_{j-1}$
also after restriction. Its differential lies in $D_{j+1}(X)$
and on $Y$ is killed by four as well.

Choose any cochain $\mathsf Q$ lifting $\Xi$ to $D_{j+2}(X)$ with
$4\mathsf Q|_Y=\nu$. Formula \eqref{sumdet}, applied to $d\mathsf P$ and $\mathsf Q$
with the group action in the cup, gives precisely the sum of
the ordinary global $3$-cochains, with coefficients $a(x)$, as
the $3$-cochain for \eqref{ctaux}. Indeed on $Y$ the first
argument is divisible by $2^j$ in integral coordinates and the
second reduces modulo four to the level-two cocycle. On the
full box $d\mathsf P$ represents the submodule $\mathcal M$ in
$\mathcal B$, so the resulting pairing uses $e_a$ included
into the order-four target by doubling. Global trivializations
may therefore be interchanged in the sum by reciprocity.
Choose integer representatives of $a(x)$ modulo $2^{j+2}$
when computing the local cups before division by $2^j$.
Use the same integers for the ordinary pairings and their
trivializations. It is the pairing after summing the local
invariants over all places that depends only on the residues
modulo four. The cochain trivializations themselves need
not take values in $\mu_4$.

We check the local expressions. For a common local twist at
$P,V_1$ or a test prime, $\mathsf Q$ can be chosen locally as a Selmer
cocycle at every point with the same two requirements, namely
leading value $\Xi$ and reduction $\nu$ on $Y$. To see this,
first use the local lifts of Section~\ref{two}. The error on
$Y$ lies in $D_{j-1}(Y)$ and consists of local Selmer cocycles.
It lifts to a tuple of local Selmer cocycles in $D_{j+1}(X)$.
Indeed the module of integral local Selmer cocycles, the inverse
image of the rational condition, is a finite free $\OO$-module,
saturated in the module of integral cochains. Finiteness follows
from local cohomology and the finite rank of the coboundaries.
The coefficients in a basis are integral linear combinations
of finitely many evaluations, by choosing independent evaluations
modulo $\vp$ and lifting the invertible matrix. Thus the difference
conditions hold in each basis coordinate, which can be lifted
and extended separately by the difference-module identities.
This proves the assertion, including at the real place.
The same argument or the Frobenius coordinate works at other
unramified places.

Use the $\mathsf P_l$ of Section~\ref{two} in \eqref{ctaux}, as lifts
to $D_{j+2}$. Applying \eqref{sumdet} to $\mathsf P-\mathsf P_l$ and the local
$\mathsf Q$ computes its cup term. For comparison, in the ordinary
formula one subtracts from $\mathsf P_x$ a local Selmer cocycle
$\mathsf P_{x,l}$ lifting $\phi_x$, and then pairs with the same $\mathsf Q_x$,
since the difference is killed by four. Replacing $\mathsf P_{x,l}$
by $(\mathsf P_l)_x$ costs only a pairing between two local Selmer
cocycles at exponent $j+2$, of invariant zero by self-duality.
Here the comparison is made in $\mu_{2^{j+2}}$ after trace,
including $\mu_4$ by multiplying its coordinates by $2^j$.
This handles all the places just considered.

It remains to check an active prime $q$ because the twist
depends on the slice. Start $\mathsf Q$ locally with the actual lift
of $\Xi$ constructed there. Its error from $\nu$ at level $j$
on $Y$ factors through the unramified quotient as a function,
being zero on the selected slice and unramified elsewhere.
Lift that error value by value to $D_{j+1}(X)$ as above, using
a section sending zero to zero. This gives $\mathsf Q$ with the two
required reductions and unramified as a cochain on every
unselected point. It need not be a cocycle. On the selected
slice take $\mathsf P_{x,q}=(\mathsf P_q)_x$, which already lifts $\phi_x$.
Thus the two computations agree on this slice, since only
$\mathsf Q_x\bmod4$ is used. On unselected slices choose unramified
$\mathsf P_{x,q}$. The difference in the two cup computations on those
slices factors through the unramified quotient. In fact it is
the sum of the cups of $(\mathsf P_q)_x-\mathsf P_{x,q}$ with $\mathsf Q_x$ and the
action on unselected slices is unramified. The total difference
is a $2$-cocycle since the two differentials agreed globally.
It therefore has invariant zero. This proves the proposition.
\end{proof}
\section{Changing the test prime}\label{change}

Keep the external primes and the ordered active blocks fixed,
including the cochains in (i)--(iii). Compare two permissible
completions $b,b'$ with their respective arrays as in (iv).
By Section~\ref{boxes} the quotient of the two twist families
is a single character $(-1)^\eta$, independent of $x$,
trivial at $P,V_1$ and on all the active decomposition groups.
On $\mathcal B$ the two actions differ by this sign and on
$\mathcal M$ they are identical. The cochain $F$ trivializes
the top cup by \eqref{prim}.

\begin{lemma}\label{changelemma}
Fix the external choices and all ordered pairs.
Separate the test candidates by their index among
the boundedly many lifts of each rational prime.
Within one such part, on admissible completions with
the prescribed local lifts the value
\[
                   \mathcal C_a(\Psi,\Xi)-R_b
\]
is independent of $b$.
\end{lemma}
\begin{proof}
Use the same lifting cochain in $\mathcal B$. Its differential
changes by $\eta\cup\Psi$ in $\mathcal M$. Hence the global
trivializations can differ by $\eta\cup(a\cdot F)$, after taking
the scalar trace and including into $\overline{\Q}^*$. At any
place with unchanged twist take identical local lifts. At each
changed prime take the coboundary of a common lift
of $Y_\Psi$, allowed also for the family unramified there. The
change of local lifts is the cochain
$\tau\mapsto\eta(\tau)\tau Y_\Psi$ in $\mathcal M$.
The resulting comparison is the cup of $\eta$ with the local
character whose value on Frobenius is $a\cdot R_b$ or $a\cdot R_{b'}$.
Indeed the cochain $F+[Y_\Psi,\Xi]_{\rm top}$ is locally
closed by the coboundary identity and is unramified.
At any other place where $\eta$ is nontrivial all the data are
unramified and the invariant is zero. The local unramified cup
formula gives the result, since $\eta$ ramifies at exactly the two changed test
primes away from $P$, and each unramified bit paired
with a ramified character there gives that bit in the
invariant convention $\mu_2=\F$. Since $a$ evaluates to one modulo two at the top slot
this gives $R_b+R_{b'}$.

This proves the assertion, since the test candidates
in one part are distinct as rational primes.
\end{proof}

Fix an additive character $\xi$ of $(E/\OO)[4]$ with
$\xi(\lambda)=-1$, using $R=(E/\OO)[2]$ as before.
Such characters exist by finite duality. Define
$\epsilon_b$ by $\xi(R_b)=(-1)^{\epsilon_b}$. When the
chosen pair signature occurs at every corner,
Proposition~\ref{sum} and Lemma~\ref{changelemma} give
\begin{equation}\label{altsign}
 \prod_{x\in X}\xi(\mathsf f(x))^{a(x)}
                     =\zeta\,(-1)^{\epsilon_b},
       \qquad
 \mathsf f(x)=\CT_{\chi(x)}(\phi_x,2^{j-2}\nu_x).
\end{equation}
Here $|\zeta|=1$ and $\zeta$ depends only on the
ordered pairs and fixed data including the part.
Indeed on the full cube $f_Y=\mathsf f$. When
there is no completion with all the witnesses one
may use any $\zeta$ throughout, since both sides
will be multiplied by the indicator of this event.

\subsection{The sign and its Fourier coefficients}
Write $\xi|_R=(-1)^\ell$ for the binary linear
functional $\ell:R\to\F$. Let
$t_\sigma(v)=\ell(\mathcal T_\sigma(v))$ for the
response of \eqref{lf:central}. On admissible cubes
$\epsilon_b=t_\sigma(v)$ by \eqref{binary} and
\eqref{Rtest}. The signed factor is therefore
\begin{equation}\label{lf:mask}
      k_\sigma(v)=\ind_{\{L_\sigma(v)=0\}}(-1)^{t_\sigma(v)}
       =\frac1{\#\im L_\sigma}
           \sum_{\omega\in(\im L_\sigma)^\vee}
             (-1)^{t_\sigma(v)+\omega L_\sigma(v)}.
\end{equation}
Every row $\varphi$ in this expansion has the form
\begin{equation}\label{lf:rows}
       \varphi(v)=\ell([Jv]_{\rm top})+\nu(Dv)+\tau(\pi v)
\end{equation}
for some binary linear functionals $\nu,\tau$. Indeed
extend $\omega$ linearly over the two targets and absorb
the fixed term involving $Y$ in $\nu$.

Each such row has $\varphi(\Omega)=1$ on the inertia
expression of \eqref{lf:offset}. That expression has zero
projection over $K$ and vector in $(\sigma-1)M$,
and its response is $\lambda$. Although the expression
itself can depend on the earlier pairs and on $\sigma$,
$\ell$ is fixed throughout the calculation for a given $\xi$.
In particular the first term of \eqref{lf:rows} always
has the same coefficient.
\section{Doubling the variables twice}\label{double}

We now prove cancellation while allowing the domain
of the pairing to vary with all the prime choices.
The two uses of Cauchy--Schwarz have different jobs.
The first produces cubes on which the pairing sum is
known. The second removes conditions on all but two
primes from the final character sum.

Fix the class $\YY$, the testing record, a choice
of the external primes with lifts, and a part for the
test prime as in Lemma~\ref{changelemma}. Use independent
uniform variables in the $j+1$ original prime sets
$A_1,\ldots,A_{j+1}$ of the refined product, with
$b$ last. In particular we have not conditioned this
product measure on membership in $\YY$. The indicator
of that condition and of the part will appear in the
integrand. By \eqref{interval} and \eqref{sep},
\begin{equation}\label{sizes}
 \# A_i\ge Y_i\exp(-2L^3),\qquad
 y_i=\log Y_i\ge\exp(L/4),\qquad
 y_{i+1}/y_i\ge\exp(c_7 L/n).
\end{equation}
All estimates below are uniform in the external data.
A choice with no completion in the class contributes zero.

Fix a pair signature $s$ as in Section~\ref{boxes}.
Let $J$ indicate occurrence of $s$ and of \emph{any
specified list} of additional signatures at the same
point. Each additional one is another pair signature
at level $j$ with the \emph{same reduction modulo four}.
All use the same detection set $\Sigma$.
They are numerical, so a test at a corner depends just
on its own primes. Define on the product
\[
         \mathcal U_0=\one_{\YY}\one_{\rm part}\,J\,\xi(\mathsf f_s)
\]
with $\mathsf f_s$ the pairing for $s$, taking the
integrand to be zero when undefined.
\begin{proposition}\label{bias}
For every such list and every additive character
$\xi$ with $\xi(\lambda)=-1$ one has
\[
                    |\E\mathcal U_0|\le\exp(-\exp(L/8)).
\]
\end{proposition}

\subsection{Matching two choices at a time}

Write
\[
              B_{\rm c}=\exp(L/12),\qquad
              \delta_*=\exp(-\exp(L/5)).
\]
At step $i$, the previous $i-1$ active variables
have each been replaced by two independent copies
$p_l^0,p_l^1$. There is a mask consisting of
membership of each current corner in the class and part,
matching conditions from the preceding steps, and
omissions. Unreplaced variables are singletons. We first
give the precise update. Only points of the current
mask are used.

\begin{enumerate}
\item Form $\LL$ from the earlier pairs. Exclude any
remaining variable over $P_{\LL}$. This costs at
most $\delta_*$ in absolute product measure, by
\eqref{deg}, \eqref{sizes} and the bound for
$\#P_{\LL}$. Indeed after fixing only earlier pairs
this is an omission in each of the full independent sets.
\item Hold all variables but $p_i$ fixed. Group
possibilities for $p_i$ by its color and by the full
string of symbols $s_{p_i}^{\LL}(q_l)$ against the
later singletons. For $i=j$ record instead
$L_\sigma(B_{p_i}^{\LL}(\Fr_b))$. The linear map is
fixed given the other variables by \eqref{lf:constraint}.
The logarithm of the
number of groups is bounded by $B_{\rm c}$ by
\eqref{deg} and \eqref{colors}, since each symbol
uses at most $d$ bits, $j\le j_0+n$ and
$\log d\le L/1000$. In particular the log
costs in \eqref{colors} are all at most $\exp(L/300)$
for sufficiently large $H$.
\item Take two independent copies $p_i^0,p_i^1$
with both old masks and require matching groups.
Omit coincidences of their underlying rational primes.
The latter omission again costs at most $\delta_*$
in the full product measure by bounded lift multiplicity.
\end{enumerate}

For precision, let $T_i$ be the expectation with the
new mask of the product of $J\,\xi(\mathsf f_s)$
over its $2^i$ corners, conjugating at odd corners.
Take $T_0=\E\mathcal U_0$. Write $V$ for the old masked product
after the omissions in step (1). Cauchy--Schwarz
over all other variables and the group index $h$ gives
\[
 \big|\E V\big|^2
  \le e^{B_{\rm c}}\E_{\ne i}\sum_h
             \left|\E_{p_i} V\one_{\{\text{group}=h\}}\right|^2.
\]
On expansion the sum on the right with its expectation
is exactly the next masked expectation before removing
coincidences. Thus
\begin{equation}\label{csone}
             |T_{i-1}|^2\le 2\delta_*^2
                              +2e^{B_{\rm c}}(|T_i|+\delta_*).
\end{equation}
All masks have values zero or one. In particular we
have introduced no reciprocal counts of completions.
Condition \eqref{clean} applied to the remaining
singletons makes the next active prime split in
the next field. The same matching holds for both copies
of any later singleton when doubled. At the end the
mask is exactly the admissibility condition of
Section~\ref{blocks}, including the test part.

\subsection{Leaving a corner out}

Denote the final mask by $M$. Let $\mathbf p$
stand for the list of the $j$ ordered pairs, and $J_x$
for $J$ at the corner $x$. On this cube
\eqref{altsign} and Lemma~\ref{closed} give
\begin{equation}\label{missing}
  T_j=\E\, M\,\zeta(\mathbf p)(-1)^{\epsilon_b}
                 \prod_{x\ne(1,\ldots,1)}J_x.
\end{equation}
Indeed occurrence on every other corner implies occurrence
on the last one, separately for each required signature.
If this fails for any signature both products vanish.
This is the step that permits cancellation despite the
dependence of the witnesses on the primes.

Write $p_0=p_j^0,\ p=p_j^1$. Keep the old base
primes $p_i^0$, $i<j$, and $p_0,p,b$ as single
variables. Now double just $p_i^1$ for $i=1,\ldots,j-1$,
once each. At each step, omit all remaining $J$ factors
that lack the variable to be doubled and apply
Cauchy--Schwarz in the other variables. Explicitly, with
$u$ the variable to be doubled, if $|A(v)|\le1$,
\[
 |\E_{u,v} A(v)B(u,v)|^2
       \le\E_{v,u',u''} B(u',v)\overline{B(u'',v)}.
\]
Keep the full masks, signs and $\zeta$ factors inside
$B$ at every step. Thus this procedure uses full
product measures even though the masks may depend
on all the variables.

There are now $2^{j-1}$ configurations indexed by
$\alpha\in\{0,1\}^{j-1}$, choosing one of the two
copies of each earlier non-base prime and keeping the
same base primes. The only surviving $J$ factors
come from the corner $(1,\ldots,1,0)$ in these
configurations. In particular none involves $p$.
For fixed earlier choices and $p_0$, their product
is a bounded function of $b$ alone. The product of
the possibly conjugated $\zeta$ factors is a bounded
function of $p$ alone. Hence
\begin{equation}\label{cstwo}
 |T_j|^{2^{j-1}}\le
  \E_{\rm earlier,\,p_0}
    \left|\E_{p,b} A(p)B(b)
                 \prod_{\alpha}\big(M_\alpha(-1)^{\epsilon_{\alpha,b}}\big)\right|
\end{equation}
for some complex weights of absolute value at most
one. In this notation $\epsilon_{\alpha,b}$ also
depends on $p$. One may assign arbitrary values to
these signs off the respective masks.

Exclude coincidences among the three old primes
in each direction at cost at most $\delta_*$ in
\eqref{cstwo}. This uses again the full product measure
and \eqref{sizes}. We will show that on every remaining
choice the inner absolute value is at most
$\delta_*$.
\section{The common character field}\label{finalpair}

Use the notation of \eqref{lf:map}--\eqref{lf:central}
for each of the configurations in \eqref{cstwo}. Here
$r=j-1$.
After omitting coincidences, each of the $r$ earlier
directions has three distinct primes, one base and
two non-base choices. A configuration
$\alpha\in\{0,1\}^r$ chooses one non-base prime in each.
Keep the earlier triples and $p_0$ fixed. Index $\LL$,
$\Gamma$, $\mathsf A$, $\CalC$, the maps and the regular sections
by $\alpha$. All earlier fields are fixed. Put
\[
       M_0=\prod_\alpha\LL_\alpha,\qquad
                  \Pi=\Gal(M_0/\Q)
\]
using a compositum. Partition $b$ by its Frobenius
$\gamma\in\Pi$, with projections $\sigma_\alpha$.

The two final variables are $p,b$. Conditions on
earlier symbols against either of these are separate.
The only original class edge still coupling them is
the one imposed by projection in \eqref{lf:constraint},
since $p_0$ has the correct edge and $p,p_0$ have the
same color. Thus there are bounded
weights in $p$ and $b$ separately. The only joint factor
left is the product of \eqref{lf:mask} over the configurations.
All signs are real so conjugating some factors leaves
them unchanged. All allowed $p,p_0$ split completely in $M_0$.

In particular with $B_p$ as in \eqref{lf:dif} below, the
quantity to bound for this partition has the form
\[
   \left|\E_{p,b} a(p)c(b)
      \prod_\alpha k_{\sigma_\alpha}
                       \big(B_p(\Fr_b)_\alpha\big)\right|,
              \qquad |a(p)|,|c(b)|\le1 .
\]
Use the full prime sets in these expectations. The
two weights include the individual restrictions.

For each $p$ meeting the individual conditions define the
cocycle on $G$
\begin{equation}\label{lf:dif}
  B_p=(B_p^{\LL_\alpha}-B_{p_0}^{\LL_\alpha})_\alpha
                     \quad\text{in}\quad \bigoplus_\alpha \mathsf A_\alpha .
\end{equation}
Here and below the index $p$ includes its chosen lift.
In choosing the individual conditions keep the required
splitting, color matches and omissions with respect to
each configuration. The joint factor with $b$ is still
to be evaluated. We may ignore empty sets.

Take one row from \eqref{lf:mask} for each $\alpha$,
and let $\varphi=\sum_\alpha\varphi_\alpha$ on the
direct sum of the regular modules. Let $\mathcal W_0$ be the
binary span of all values $B_p(g)$ in \eqref{lf:dif}, for
all candidates $p$ and all $g\in G$. It is stable
under $\Pi$ by the cocycle identity
$gB_p(t)=B_p(gt)-B_p(g)$.

\paragraph{Choice of subgroup.}
We need a subgroup $\mathcal H\subseteq\Pi$ containing
$\gamma$ and fixing the restriction of $\varphi$ to
$\mathcal W_0$. For the smaller depth in \eqref{parameters}
take $\mathcal H=\langle\gamma\rangle$. In fact $\gamma$
acts by $\sigma_\alpha$ in component $\alpha$. Each row is
defined on coinvariants, so it is fixed even on the
whole regular module. With this choice pass directly
to Section~\ref{lf:subfield}.

For the greater depth we enlarge the subgroup to control
the field degree. The next calculation uses compatibility
only on $\mathcal W_0$.
\subsection{Summing the copied components}\label{lf:collapse}

For an array $x=(x_\alpha)_\alpha$ in copies of
$V_0\otimes\Lambda_*$, with $V_0$ any binary vector space,
write $x_{\alpha,I}$ for its coefficient at
$\prod_{i\in I}\eta_i$. Call the array compatible if
$x_{\alpha,I}$ depends only on $\alpha|_I$ for each $I$.
In that case name the coefficient $x_{\theta,I}$ for
$\theta\in\{0,1\}^I$. Define a linear operation
\[
              (\mathcal S x)_I=\sum_{\theta\in\{0,1\}^I}
                                               x_{\theta,I}.
\]
The constant coefficient is read once.

\begin{lemma}\label{lf:sumalg}
For any bilinear map $B:V_0\times V_1\to V_2$ extended
by $\Lambda_*$ multiplication and any compatible arrays,
the array $B(x_\alpha,y_\alpha)$ is compatible and
\begin{equation}\label{lf:sumprod}
           \mathcal S B(x,y)=B(\mathcal S x,\mathcal S y).
\end{equation}
In particular, summing its top coefficients over all
$\alpha$ gives the top coefficient on the right.
\end{lemma}

\begin{proof}
The coefficient at $I$ sums over partitions
$I=J\sqcup J'$ since any repeated indicator vanishes.
Each term depends only on the choices in $I$. On
summing over these choices, the two restrictions to
$J,J'$ vary independently. Bilinearity gives exactly
the product of the two separate sums. This proves
\eqref{lf:sumprod}, including for $I$ empty.
\end{proof}

In particular this applies to $\beta(x_\alpha,y_\alpha)$
and, using the two columns, to $q(x_\alpha)$.
The sum over configurations alone would count a lower
component with even multiplicity. The rule uses the sum
over just the slots present in that component before
taking products.
\subsection{The common space of differences}\label{lf:common}

\begin{lemma}\label{lf:compatible}
For $g\in G$ the array $(\CalC_\alpha(g))_\alpha$ is
compatible. For $v=B_p(g)$ the augmentations
$\delta_\alpha v_\alpha$ all agree, and the array
$(D_\alpha v_\alpha)_\alpha$ is compatible.
\end{lemma}

\begin{proof}
First consider the old leading cocycles. Their constants
are the fixed $Z$. Compare two components on the same
subset $I$ of earlier directions, with the same choices
there. By induction on $|I|$ their difference is a
cocycle with values in $U\oplus U$. Indeed the correction
terms use only the character differences in $I$ and
proper subcomponents. For $I$ nonempty the difference
vanishes on $\Sigma$ and at $P,V_1$. It is unramified
at the earlier primes, since the only possible nonzero
inertia entries are the singleton ones, fixed by their
own pair and its divided inertia. This uses the actual
lifts shared for the slots in $I$. Elsewhere it is
unramified as well. Detection in Section~\ref{boxes} gives
equality.

The augmentation in \eqref{lf:dif} is the character
difference for the same last pair by Section~\ref{blocks}.
The argument just given applies also after adjoining
that pair. Its components involving the new direction
are $D+\delta\CalC$. Subtract the common scalar times
the compatible old array to obtain the assertion for $D$.
This uses no condition at $b$.
\end{proof}
\section{Fixing a Fourier row}\label{lf:fixing}

On the stable space $\mathcal W_0$ above, Lemma~\ref{lf:compatible}
still gives a common augmentation and compatible
vectors by linearity.

Let $N\subseteq\Pi$ be the kernel on $K$ and on all
$2r$ earlier character differences, two for each
direction. It acts trivially on $M$ in every component.
The restrictions of all $\CalC_\alpha$ to $N$ are
ordinary additive maps. Define
\[
 N_\circ=\left\{g\in N:
   \mathcal S\CalC(g)=0,\quad
             \sum_\alpha\nu_\alpha(\CalC_\alpha(g))=0\right\}.
\]
This is a subgroup. Its index satisfies
\begin{equation}\label{lf:index}
       [\Pi:N_\circ]\le \#\Delta\;2^{2r+2u\,2^r+1}
                               =\exp(O_f(2^j)).
\end{equation}

\begin{lemma}\label{lf:stabilize}
The subgroup $\mathcal H=\langle N_\circ,\gamma\rangle$
fixes the restriction of $\varphi$ to $\mathcal W_0$.
\end{lemma}

\begin{proof}
The element $\gamma$ fixes each component row since
it acts by $\sigma_\alpha$ and the row is defined on
coinvariants. For $g\in N_\circ$ and $v\in\mathcal W_0$ write
$x_\alpha=D_\alpha v_\alpha$ and
$s=\delta_\alpha v_\alpha$. The projection to
$\F[\Delta]$ is unchanged by $g$. In \eqref{lf:rows}
the vector terms therefore change in total by
$s\sum_\alpha\nu_\alpha(\CalC_\alpha(g))=0$.
For the central terms \eqref{lf:action} gives the total
change
\begin{align*}
  &\sum_\alpha \ell\left(
    [\beta(\CalC_\alpha(g),x_\alpha)+s q(\CalC_\alpha(g))]_{\rm top}\right)\\
  &\hspace{12pt}=\ell\left(
    [\beta(\mathcal S\CalC(g),\mathcal S x)
                +s q(\mathcal S\CalC(g))]_{\rm top}\right)=0.
\end{align*}
Here we used Lemma~\ref{lf:sumalg}. Stability of $\mathcal W_0$
gives invariance under the generated group.
\end{proof}

\subsection{A character on a subfield}\label{lf:subfield}

In either construction of $\mathcal H$, put
$F_0=M_0^{\mathcal H}$. This field is allowed
to be nonnormal. For each candidate $p$ we have a
quadratic character on $G_{F_0}$ given by
\begin{equation}\label{lf:char}
                \lambda_p(t)=(-1)^{\varphi(B_p(t))}.
\end{equation}
Indeed $B_p(t)$ belongs to the common space and for
$g,t\in G_{F_0}$ the invariance under $\mathcal H$ gives
\[
 \varphi(B_p(gt))=\varphi(B_p(g))+\varphi(gB_p(t))
                  =\varphi(B_p(g))+\varphi(B_p(t)).
\]
This proves the
character assertion at once for all $p$. All the data
in $F_0$ are determined by the earlier triples, test
Frobenius and the Fourier choices, independently of
which $p$ is used.

Since $\gamma\in\mathcal H$, the prime under the test
lift has degree one in $F_0$, with Frobenius represented
by $\Fr_b$ itself. Thus \eqref{lf:char} evaluated there
is the required product of the selected Fourier signs.
It is important here to use the differences in
\eqref{lf:dif}, retaining the $p_0$ term inside the
character. Individual regular sections need not give
compatible vectors. At the greater depth, Lemma~\ref{lf:stabilize}
uses invariance just on $\mathcal W_0$.
\subsection{Ramification}

\begin{lemma}\label{lf:ram}\label{separation}
The character $\lambda_p$ is ramified at some prime over $p$,
and unramified at all finite places away from $p,p_0$.
For $p,p'$ with different underlying primes the product
$\lambda_p\lambda_{p'}$ is unramified over $p_0$.
\end{lemma}

\begin{proof}
Write $e=(1_\alpha)_\alpha$ for the simultaneous
identity basis vectors. On the fixed tame generator
$\TI_p$ the value of $B_p$ is $e$. Since $p$ splits
completely in $M_0$, the conjugate by a lift of
$g\in\Pi$ has value $ge$ and belongs to $G_{F_0}$.

Fix a configuration $\alpha_0$. Lift its end-factor
expression for $\Omega$ to the group ring $\F[\Pi]$
as follows. Lift all conjugating
and translating elements and use the actual inertia
differences for the non-base primes of $\alpha_0$.
Every product contains such a factor in every earlier
direction. In another configuration at least one
of these primes is absent. Its field is unramified
there, since the auxiliary ramification was removed in
forming each difference. The expression therefore
acts by zero on $1_\alpha$ for $\alpha\ne\alpha_0$.
On $1_{\alpha_0}$ it gives the required class in
coinvariants. Applying $\varphi$ to the result on $e$
gives one by \eqref{lf:rows} and the response to the
offset. Thus $\varphi(ge)=1$ for some $g$.

Away from $p,p_0$ the cocycle in \eqref{lf:dif} vanishes
on one common inertia group at each prime by the
reference convention and unramifiedness elsewhere.
A conjugate inertia element in $G_{F_0}$ therefore
has value of the form $(1-h)B_p(g)$ with $h$ its
image in $\mathcal H$ and $g$ a conjugator. This
is killed by $\varphi$. Over $p_0$ the two copies of
its regular section cancel in $B_p+B_{p'}$. Both
remaining sections are unramified there, with trivial
inertia action. Ramification over $p,p'$ is tame
since both are odd.
\end{proof}
\subsection{The cost of the character field}\label{lf:estimate}

In either version \eqref{deg} gives $\log d\ll_f 2^j$.
Multiply the degrees of the $2^{j-1}$ earlier fields to obtain
\[
             \log\#\Pi\ll_f 4^j\ll_f L^2 .
\]
Put $d_0=[F_0:\Q]$. We have
\begin{equation}\label{smallindexcost}
         \log d_0\le L/1000
\end{equation}
after fixing $c$ sufficiently small in \eqref{parameters}.
At the smaller depth this follows from $d_0\le\#\Pi$
and $4^j\le 4^{j_0} cL$. At the greater depth
\eqref{lf:index} gives $\log d_0\ll_f 2^j$ and
$2^j\le 2^{j_0} cL$. There we use the larger
compositum bound only to count choices of $\gamma$.
If $Y_i$ is the upper endpoint at position $i$,
write $y_i=\log Y_i$ with $b$ at $j+1$. The primes
ramifying in $M_0$ are supported on $P$ and the
$3r$ earlier primes. The local different bound of
Section~\ref{blocks}, applied directly to $F_0$, gives
\begin{equation}\label{lf:disc}
   \log|\Delta_{F_0}|
           \ll_f d_0(1+j)(1+\log(2d_0)+y_{j-1}).
\end{equation}
Indeed over a rational prime $l$ the different
exponent of each local field is at most
$e_l-1+e_l v_l(e_l)$ for ramification index $e_l$,
by the derivative of a uniformizer polynomial over
the maximal unramified subfield. Multiply by the
local residue degrees and sum to obtain the bound
$d_0(1+\log d_0/\log l)$ for the discriminant
exponent. This argument applies without normality,
even if $M_0$ has much larger discriminant.

Thus the discriminant bound uses the degree in
\eqref{smallindexcost}, even after the two duplications.
At the greater depth the key saving in \eqref{lf:index}
comes from imposing only $2u\,2^r$ binary conditions
on the old vector array after summation, plus one bit
for the sum of the changes of the linear terms.
\paragraph{The final two primes.}

Use Lemma~\ref{bilin} on $F_0$, with the characters
\eqref{lf:char}, the single omitted rational prime $p_0$
and the bounded lift multiplicities of the original
product. Lemma~\ref{lf:ram} gives its character
hypotheses by global class field theory. The endpoints
are $Y=Y_j$ and $Z=Y_{j+1}$. We have
\[
 y_i\ge\exp(L/4),\quad
 y_{j+1}/(1+y_j)\ge\exp(L/9),\quad
                 \log\log Z\le L+1
\]
by the separate final range. With \eqref{smallindexcost}
this gives
\begin{align*}
 d_0\log\log Z&=o(y_j),\\
 d_0(\log(2d_0)+1+y_j)+\log|\Delta_{F_0}|
                                      &=o(y_{j+1}).
\end{align*}
The two terms in that lemma are therefore
$O_f(e^{-y_j/3}+e^{-y_{j+1}/5})$ in the $YZ$
normalization.

The Fourier norm in \eqref{lf:mask} is one, also for the
product of the expansions. There are at most
$\exp(O_f(L^2))$ choices of $\gamma$. Dividing by
the actual sizes of the prime sets costs at most
$\exp(4L^3)$ after the $YZ$ normalization of the
estimate. Thus for the inner absolute value in
\eqref{cstwo} we obtain at most
$\delta_*=\exp(-\exp(L/5))$ for large $H$.

\begin{proof}[Conclusion of Proposition~\ref{bias}]
We have $|T_j|^{2^{j-1}}\le2\delta_*$. Iterating
\eqref{csone}, for instance by bounding
$\max(|T_{i-1}|,\delta_*)^2$ by
$6e^{B_{\rm c}}\max(|T_i|,\delta_*)$, gives
\[
    |T_0|\le 6e^{B_{\rm c}}
                      (2\delta_*)^{1/2^{2j-1}}.
\]
Since $2^{2j}$ grows only polynomially in $L$ and
$B_{\rm c}=\exp(L/12)$, this implies the asserted
bound for large $H$.
\end{proof}
\section{Counting the surviving lifts}\label{loss}

\subsection{Labels and the cost at the starting level}\label{sec:charge}

Fix one testing record with a specified violation as
in Sections~\ref{plane} and~\ref{boxes}. At a point
with twist $\chi$ let $Z_T$ be the additive group of
actual continuous cocycles in $A_T^\chi$ whose classes
lie in the discrete Selmer group for the chosen line.
Then $Z_T[2^j]$ consists precisely of the actual level-$j$
Selmer cocycles, since the local conditions are inverse
images. These groups are finite. In particular, at a
maximizing vertex $T_*$ of the product,
\begin{equation}\label{cost}
             \#Z_{T_*}[2]\le 2^{u+d_{T_*}} .
\end{equation}
There are at most $2^u$ coboundaries per residual class.
Choose lattice scalars taking $T$ to $T_*$ and back,
giving maps
\[
        Z_T\xrightarrow{f_*}Z_{T_*}
           \xrightarrow{g_*}Z_T,\qquad g_*f_*=2^{r_0}.
\]
One $r_0$ works for every pair of vertices, by finiteness.
These maps preserve the local conditions, induced by
the same rational subspaces at both vertices. Take
$j_0\ge\max(4,R_*+2,r_0+2)$ fixed.

At this point let $W_j\subset Z_T[2^j]^2$ be the
pairs realizing $E_j$, with prescribed bottom $Z$ and
first divided inertias on the initial list. Doubling in
$Z_T$ reduces the level coordinates from $j+1$ to $j$,
so $2W_{j+1}\subset W_j$. For $i=j-2$ put
\[
   l_j(\phi,\nu)=2^i(\phi,\nu),\qquad
   q_j(\phi,\nu)=\CT_\chi(2^i\phi,\nu)\in (E/\OO)[4].
\]
The first is the label of Section~\ref{boxes}. The
second uses cohomology classes and equals $\mathsf f$
of \eqref{altsign} by biadditivity. It depends only
on the label among all realizations at this point.
Indeed a change in the first argument of the pairing
is zero, and for a change in $\nu$ move $2^i$ to that
argument.

Write $a_j$ for the number of distinct realized labels
with $2q_j=0$ and $h_j^0$ for the number with $q_j=0$.
Both counts are intrinsic to the record at this point.

\begin{lemma}\label{keep}
For $j\ge j_0$ we have
\begin{equation}\label{survive}
   \one_{E_{j+1}}\le a_j,\qquad
       a_{j+1}\le h_j^0\le a_j\le 2^{2u+2d_{T_*}} .
\end{equation}
\end{lemma}
\begin{proof}
On $W_{j+1}$ doubling preserves the label and gives
\[
           q_j(2\phi,2\nu)=2q_{j+1}(\phi,\nu).
\]
The right side is killed by two. This gives the first
inequality and carries every label counted by $a_{j+1}$
to the identical label counted by $h_j^0$.

If $W_j$ is nonempty, subtract one fixed witness pair.
The differences lie in $Z_T[2^{i+1}]^2$ by the common
bottom reduction. All labels thus lie in a translate
of $U_i^2$, with $U_i=2^iZ_T[2^{i+1}]$. Put
$C=f_*(Z_T[2^{i+1}])$. The map $2^{i-r_0}g_*$
induces a surjection $C/2C\to U_i$. Consequently
\[
        \#U_i\le\#(C/2C)=\#C[2]\le\#Z_{T_*}[2].
\]
Apply \eqref{cost} and square.
\end{proof}

\subsection{A contraction at every level}

\begin{proposition}\label{step}
For the uniform probability on the retained class
$\YY$ and $j_0\le j<j_0+n$ one has
\begin{equation}\label{balancezero}
  2\E_{\YY} a_{j+1}\le 2\E_{\YY}h_j^0
     \le \E_{\YY}a_j+\exp(-\exp(L/9)).
\end{equation}
\end{proposition}

\begin{proof}
Use \eqref{survive} for the first inequality. For the
second, fix the external choices and one part of the
test prime as in Section~\ref{double}. List all possible
full pair signatures and group them by their numerical
reduction modulo four. At each point the nonempty groups
of realized signatures correspond bijectively to the
labels by Section~\ref{signatures}. Fix an order within
each group and select the first present signature $s$,
if any. Write $I_t$ for presence of signature $t$.

For each $s$ use its nonzero displacement $\lambda_s$
from \eqref{lf:offset}, fixed on this slice, and write
$q_s$ for its value of $q_j$ when present. On
$B=(E/\OO)[4]$ finite Fourier inversion gives
\begin{align*}
  2\one_{\{q_s=0\}}-\one_{\{2q_s=0\}}
     &\le\one_{\{q_s=0\}}-\one_{\{q_s=\lambda_s\}}\\
     &=\E_{\xi\in B^\vee:\,\xi(\lambda_s)=-1}\xi(q_s).
\end{align*}
In fact $\lambda_s$ is a nonzero element of $B[2]$,
so exactly half the characters have the required value
and each contributes with coefficient $2/\#B$.
This formula includes $q_s$ of order four.

Multiply by $I_s\prod_{t<s}(1-I_t)$ with $t$ restricted
to the same group. Take the result zero when $s$ is
absent. Expansion uses only products covered by
Proposition~\ref{bias}, with the class and part
indicators in the integrand. In particular all the
additional pair signatures share the same leading
cocycles. No characters are chosen after seeing the
last two prime variables. For $M$ possible full
signatures the sum of absolute coefficients, including
the sum over $s$, is at most $M2^M$. Uniformly on the
slices, Section~\ref{boxes} gives
\[
         \log M\ll_f (1+L^{1/3}+j)j=o(L)
\]
when the list is nonempty.

Average over external choices in the independent
product, sum over the bounded number of original
test parts, and divide by the relative mass of
$\YY$, at least $\exp(-L^6)$. With $M$ a common
upper bound the resulting error is
\[
   O_f\big(\exp(L^6) M 2^M\exp(-\exp(L/8))\big)
                            \le\exp(-\exp(L/9)).
\]
The two intrinsic counts sum across the slices even
though their numerical coordinates may differ. This
proves \eqref{balancezero}.
\end{proof}

\needspace{12\baselineskip}
\subsection{Summing the records}

\begin{proof}[Proof of Proposition~\ref{boundJ} and Theorem~\ref{strict}]
Apply Lemma~\ref{gridmass}. On each remaining class
draw the initial positions as at the end of
Section~\ref{elimination}. With those positions fixed,
test all the numerical records with a specified
violation. There are boundedly many such records per
draw. Each uses the same prefix throughout. At each
step choose the later active positions and the test
position as in Section~\ref{boxes}. There are enough
ranges since $j_0+n+1\le 3n+2$ for large $H$.

Iterating Proposition~\ref{step} and applying
Lemma~\ref{keep} at both ends gives for each record
\[
 \Prob_{\YY}(E_{j_0+n+1})\le \E_{\YY}a_{j_0+n}
   \le 2^{-n}2^{2u+2d_{T_*}}+\exp(-\exp(L/9)).
\]
This uses one further level for existence and no
further prime range. Every point with a rational plane
supplies an integral realization of at least one
tested record with probability at least
$(\theta/2^{2u})^{R_*}$ in the draw. Its cocycles
\eqref{z} give witnesses at every level. Average the
display over the draws and sum over the records.
Up to a fixed constant the same upper bound therefore
holds for the proportion with a plane.

Extend the nonnegative initial cost to the entire
product. By Lemma~\ref{gridmass} its expectation is
$O_f(1)$. The products have total weight $O_f(H)$.
Each twist with a plane has weight one in its retained
and discarded copies together, including any initial
discard as one lost copy. Summing with these weights
therefore gives
\[
  \#\{\chi:h(\chi)\le H,\ \dim_E S_D(J)\ge2\}
                     \ll_f H(L^{-1}+2^{-n}).
\]
The greater depth in \eqref{parameters} gives $O_f(H/L)$.
The smaller gives $O_f(H/\sqrt L)$, already sufficient
for the limit. Set $H=X$ since $h(\chi_D)\le |D|$.
Taking the two choices in \eqref{otherline} bounds
all twists with a nonzero strict space.
\end{proof}

\clearpage\runningtitle{Relative parity and auxiliary fields}
\clearpage
\part{Relative parity and the auxiliary fields}\label{relative-part}

\section{Comparing two twists}\label{paritystart}
Return to the Bloch--Kato condition at two and write
$s(\chi)=\dim_E\Hf(\Q,V^\chi)$. We need a relative
parity law only. In particular the sign of $f$ need not
be identified with $(-1)^{s(1)}$ in this argument.

\begin{proposition}\label{relative}
Let $\chi,\chi'$ be quadratic characters, allowing the
trivial character. Suppose they agree at a finite set
of finite primes containing the primes of $2N$, and
have disjoint finite ramification outside it. Then
\[
           (-1)^{s(\chi)+s(\chi')}=\chi_\infty(-1)
                                             \chi'_\infty(-1).
\]
\end{proposition}

We use two different applications of Cassels--Tate duality.
First an invariant quadratic refinement modulo \emph{two}
controls the finite linking pairing on a lattice of rank
four. Then a calculation modulo the \emph{uniformizer}
accounts for the contributions of newly ramified primes.

\subsection{An alternating pairing for the sum of the twists}
Take two quadratic characters $\chi,\chi'$ and write
$\chi'/\chi=(-1)^\eta$ with $\eta:G_\Q\to\F$ additive.
Let $T$ be a stable lattice in $V$, and choose a determinant
pairing $e:T\times T\to\OO(1)$. Use the same notation for
its extensions and reductions. Form
\[
 \TT=T^\chi\otimes_\OO\OO^2,\qquad
 \VV=\TT\otimes_\OO E,\qquad
 \MM=\TT/\vp\TT,\qquad M=T/\vp T .
\]
Here the superscript denotes twist and the two coordinates
of $\OO^2$ are interchanged when $\eta=1$. Over $E$ the
diagonal and antidiagonal give $V^\chi\oplus V^{\chi'}$.
On $\TT$ use the alternating form
\begin{equation}\label{cross}
   \langle(x_1,x_2),(y_1,y_2)\rangle
                       =e(x_1,y_2)+e(x_2,y_1).
\end{equation}
It is perfect and equivariant, and the two rational summands
are orthogonal with forms $2e,-2e$. Their rational local
Bloch--Kato subspaces are self-annihilating by \cite[(3.8)]{BK},
using the de Rham property at two. Use their sum on $\VV$.
Rational cohomology at the real place is zero.

On $\mathbb A=\VV/\TT$ take the images of the rational conditions,
and on $\MM=\mathbb A[\vp]$ their inverse images under the map
to $H^1(\Q_v,\mathbb A)$. Denote the resulting Selmer groups
by $S_{\mathbb A}$ and $S_{\MM}$. The local
conditions on $\MM$ are equivalently the reductions of the
integral conditions by the argument of Section~\ref{models}.

\begin{lemma}\label{first}
Writing $s(\chi)=\dim_E\Hf(\Q,V^\chi)$, we have
\[
 s(\chi)+s(\chi')\equiv
       \dim_\kk S_{\MM}-\dim_\kk\MM^{G_\Q}\pmod2 .
\]
\end{lemma}
\begin{proof}
Choose a generator $\delta$ of the inverse different and
use $t(a)=\tr_{E/\Qt}(\delta a)$ to make \eqref{cross}
perfect over $\Zt$. We may equally use $t(ua)$ for any
unit $u\in\OO^\times$. Reduction of this latter perfect
form modulo two has invariant quadratic refinement
\[
      (x_1,x_2)\longmapsto t(u e(x_1,x_2))\bmod 2
           \quad\text{on }\TT/2\TT.
\]
Indeed interchanging the coordinates changes the sign,
and the cyclotomic character is trivial modulo two.
Identify $\Zt(1)/2$ with $\F$. The polar form is precisely
the reduction of the trace of the cross pairing.

The Cassels--Tate pairing on the finite quotient of
$S_{\mathbb A}$ by its divisible subgroup is perfect
and alternating for each of these unit choices by
\cite[Theorem 1.7 and Remark 1.8]{MS}. For clarity, use the
$\OO$-balanced pairing with values in $E/\OO$, defined
by requiring its trace against each $a\in\OO$ to be
the ordinary pairing for $t$ with the first argument
multiplied by $a$. The perfect trace duality and naturality
in \cite[Section 4]{MS} give existence and balance, as
multiplication by $a$ is self-adjoint. Testing against
units gives alternation over $\OO$, since every nonunit $a$
can be written as $1-(1-a)$ with both terms units. Thus the dimension of the
$\vp$-torsion of the finite quotient is even. Here are details that
also cover ramified coefficient fields.

Write $A_0$ for this finite quotient, $p$ for its pairing,
$W=E/\OO$ and $q_0=\#\kk$. The cyclic submodules of
$W$ form a chain, and every nonzero one contains
$W[\vp]$, of size $q_0$. Take a submodule $C\subset A_0$
on which the restriction of $p$ separates points.
If $C\ne0$, choose $x,y\in C$ so that
$\OO p(x,y)$ is largest among the cyclic submodules generated
by values on $C$. Write $h=p(x,y)\ne0$. Put
\[
   C'=C\cap\ker p(x,-)\cap\ker p(y,-).
\]
Given $v\in C$, subtract a multiple of $y$ and a multiple of $x$
to put it in $C'$. Indeed $p(x,v)$ is a multiple of $h$ and
$p(y,v)$ is a multiple of $-h$. Thus $C'$ is strictly smaller
and its form still separates points.

The map $a\mapsto(p(x,a),p(y,a))$ from $C[\vp]$ to $W[\vp]^2$
is onto. For $w\in W[\vp]$ choose $r$ with $rh=w$. Then $ry$
pairs with $x,y$ to give $(w,0)$ in the indicated order, and
$\vp ry=0$ since its pairing with every $v\in C$ is a multiple
of $\vp rh=0$. Interchange $x,y$ to obtain the second coordinate.
The kernel is $C'[\vp]$, so
\[
             |C[\vp]|=|C'[\vp]|\,q_0^2 .
\]
Induct down from $A_0$ to the zero module.

The invariants of $\mathbb A$ are finite, since $\VV$ has
no invariants by irreducibility of the two-dimensional
summands. Hence
\[
 0\longrightarrow\mathbb A^{G_\Q}/\vp\mathbb A^{G_\Q}
 \longrightarrow S_{\MM}\longrightarrow S_{\mathbb A}[\vp]
 \longrightarrow0
\]
has left dimension $\dim_\kk\MM^{G_\Q}$. The residual
group is finite by finite ramification and Hermite--Minkowski.
The corank of $S_{\mathbb A}$ is $s(\chi)+s(\chi')$ by
taking Tate modules and inverting $\vp$, using the finite
quotients by the divisible parts of the local and global
Kummer kernels, as in Section~\ref{models}. The image of
each rational condition is that subspace modulo a full
lattice. Finally the $\vp$-torsion
of $S_{\mathbb A}$ surjects onto $A_0[\vp]$.
For any lift of such a torsion element, its multiple by
$\vp$ lies in the divisible subgroup and can thus be
canceled by changing the lift there. The kernel has
dimension $s(\chi)+s(\chi')$. These facts give
the congruence.
\end{proof}

\section{An exact sequence over the residue field}\label{parityses}

Let $P$ be any finite set of finite primes containing the
primes of $2N$. Suppose $\chi$ and $\chi'$ agree at $P$
and have disjoint ramification outside $P$ at finite primes.
Let $J$ consist of all finite primes where $\eta$ is ramified
and the real place if $\eta$ is nontrivial there. In
coordinates $(a,b)$ corresponding to $(a,a+b)$ on $\MM$
the action of $g$ and the form are
\[
    (a,b)\longmapsto (ga+\eta(g)gb,gb),\qquad
    \langle(a,b),(c,d)\rangle=e(a,d)+e(b,c).
\]
The residual $G_\Q$-action on $M$ is the same for both
twists. Use the exact sequence
\begin{equation}\label{ses}
        0\longrightarrow M\xrightarrow{i}\MM
          \xrightarrow{p}M\longrightarrow0,\qquad
           i(a)=(a,0),\quad p(a,b)=b.
\end{equation}
Give the first term the local conditions $L^+$ pulled
back from the middle term on $H^1$, and the last term
the images $L^-$. Denote their Selmer groups by $S^+,S^-$.

\begin{lemma}\label{localparity}
Outside $J$ the two conditions coincide and are
self-annihilating under $e$. At $J$ they are respectively
the whole local $H^1$ and zero. In particular
\begin{equation}\label{differ}
 \dim_\kk S^+-\dim_\kk S^-=
        \sum_{p\in J,\ p<\infty}\dim_\kk M^{\Fr_p}
        +\one_{\infty\in J}\big(\dim_\kk M^c-1\big),
\end{equation}
where $c$ is complex conjugation.
\end{lemma}
\begin{proof}
Where $\eta_v=0$ the middle local condition is two copies
of the ordinary one for a single twist. Its self-duality
was checked in Section~\ref{models}, including at the
real place. Here the two rational conditions for the same
local character agree, so the middle condition really is
the product in the original integral coordinates.

At a finite prime off $P$ where $\eta$ is unramified and
nontrivial, both twists are unramified. The middle condition
is the unramified subgroup. For example the same dimension
and reduction argument on $\TT$ gives this by inclusion,
since integral inertia cohomology for an unramified lattice
is torsion free at an odd prime. The image on the last
term is unramified cohomology by right exactness of Frobenius
coinvariants. The pullback is unramified since $i$ is
injective on inertia cohomology there.

At a ramified $p\in J$, let $K_p/\Q_p$ be the local quadratic
extension cut out by $\eta$. The middle lattice is induced
from $T^\chi|_{G_{K_p}}$, unramified there since one of
the two original twists is unramified. Under Shapiro the
middle residual condition is unramified over $K_p$.
Indeed the rational unramified condition corresponds under
Shapiro by restriction to the inertia subgroups, and
integral propagation commutes with Shapiro. In \eqref{ses}
the two maps on local cohomology are restriction and
corestriction. The unramified subgroup over $K_p$ is already
the restriction of the rational-prime unramified subgroup
for $M$, since the extension is totally ramified. Its
corestriction vanishes by multiplication by two. Every
local class of $M$ restricts to an unramified one since its
inertia restriction is an additive homomorphism factoring
through the order-two quotient of tame inertia, killed
by restriction. This proves both assertions at $p$.
At a changed real place the middle cohomology is zero
by induction from $\C$, with the same result.

These middle conditions are self-annihilating for the
cross pairing. At the odd finite primes this also follows
from the integral isotropy and dimension calculation on
$\TT$. Thus the sequence is self-dual with the two outer
conditions exchanged. By Poitou--Tate duality the image of
$S^+$ in the sum of local cohomologies at $J$ is its own
annihilator, with kernel $S^-$. At each finite $p$ in $J$
the local dimension is $2\dim M^{\Fr_p}$. The real dimension
is $2(\dim M^c-1)$ by the cyclic resolution in Section~\ref{models}. This proves
\eqref{differ}.
\end{proof}

Use the pairing for \eqref{ses} from
\cite[Theorem 1.3]{MS}, after identifying the dual of
the first term with the last via the trace over $\F$ of $e$.
By scalar naturality and the duality identity it gives a
symmetric $\kk$-bilinear form
\[
                  \ct:S^-\times S^-\longrightarrow\kk
\]
with radical $p(S_{\MM})$. As before the field-valued form
is recovered by taking all scalar traces. The cohomology
sequence gives
\[
  0\to M^{G_\Q}\to\MM^{G_\Q}\to M^{G_\Q}\to
  S^+\to S_{\MM}\to\rad\ct\to0.
\]
Here the connecting image lies in $S^+$ by its definition.
Writing $d=\dim_\kk M^{G_\Q}$, the image of the connecting
map has dimension $2d-\dim_\kk\MM^{G_\Q}$. Consequently
Lemma~\ref{first} gives
\begin{equation}\label{reduce}
       s(\chi)+s(\chi')\equiv
       \dim_\kk S^+-\dim_\kk S^-+\rk_\kk\ct\pmod2 .
\end{equation}

\section{The characteristic vector of the finite pairing}

Write $e$ in residual coordinates as the determinant, and
$q(u)=u_1u_2$. The representation in these coordinates
lands in $\mathrm{SL}_2(\kk)$. For
$g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$ put
\[
              z(g)=(\sqrt{ab},\sqrt{cd})^t,\qquad
              F(g)=\sqrt{bc}.
\]
Use the same symbols for pullbacks. Direct multiplication in the finite field gives
\begin{align}
 z(gg')&=z(g)+gz(g'),&
 dF&=z\cup_e z,\nonumber\\
 q(g^{-1}u)+q(u)&=e(u,z(g))^2 .\label{identity}
\end{align}
In particular for any $1$-cocycle $x$ we have the cochain
formula
\begin{equation}\label{self}
      d(q\circ x)=x\cup_e x+(z\cup_e x)^{[2]},
\end{equation}
where the bracketed square is Frobenius on coefficients.
Indeed expand $q(x(g)+g x(g'))$ and apply \eqref{identity}
with $u=g x(g')$.

The class of $z$ lies in $S^-$. Outside $J$, pairing
\eqref{self} locally with the invariant map shows that $z$
is orthogonal to every element of the self-annihilating
condition because the invariant of the self-cup is zero there.
We identify the invariant on $H^2(\Q_v,\kk)$ with values
in $\kk$ using $\mu_2\simeq\F$ and extension of scalars.
This identification commutes with coefficient Frobenius.
At $J$ the residual action is cyclic, generated by a
Frobenius or by conjugation. There is a vector $y$ such
that $z(g)=(g-1)y$ on this group. This is immediate for
odd order. A nonidentity element of trace zero has $a=d$.
For $b\ne0$ take $y=(0,\sqrt{a/b})^t$ and otherwise
interchange the coordinates. This also proves triviality
when the local group acts through an involution.

\begin{lemma}\label{char}
We have
\[
    \ct(x,x)=\ct(z,x)^2 \quad (x\in S^-),\qquad
    \ct(z,z)=
       \sum_{p\in J,\ p<\infty}\dim_\kk M^{\Fr_p}
              +\one_{\infty\in J}\dim_\kk M^c\quad\text{in }\F .
\]
\end{lemma}

\begin{proof}
Use the cochain formula of \cite[Definition 3.2]{MS}
for the pairing in Section~\ref{parityses}. The global lift of $x$ to
$\MM$ is $(0,x)$, with differential in the first term
equal to $\eta\cup x$. For each $v$ use a local cocycle
lifting $x$ in the middle condition, and denote by $d_{x,v}$
the difference between the global and local lifts in the
first coordinate. For $\eta_v=0$ take the global lift
itself locally. At an unramified nonsplit place outside
$J$ use an unramified lift, with Frobenius value
$(0,x(\Fr_v))$. At $v\in J$ write $x(g)=(g-1)y_x$ and take
the boundary of $(0,y_x)$. Then
\[
                  d_{x,v}(g)=\eta(g)g y_x .
\]
Use the same choices with $z$ and $y_z=y$.

To compute $\ct(x,x)+\ct(z,x)^2$ the combined global
$3$-cocycle is
\[
        \eta\cup\big(x\cup_e x+(z\cup_e x)^{[2]}\big).
\]
Use $\eta\cup(q\circ x)$ as its trivialization by \eqref{self}.
This use of the cochain formula for a sum of outputs can be
read after every scalar trace $\tr_{\kk/\F}(a\,\cdot)$ and
inclusion of $\mu_2$ in $\overline{\Q}^{\,*}$. For the squared
term use $\sqrt a$ in place of $a$ before tracing. Any two
combined trivializations differ by a global $2$-cocycle and
give the same answer by reciprocity. Thus the combined
local terms are the invariants of
\begin{equation}\label{combined}
     d_{x,v}\cup_e x+(d_{z,v}\cup_e x)^{[2]}
                                    +\eta\cup(q\circ x).
\end{equation}
These vanish where $\eta_v=0$, and at all the other places
outside $J$ by unramifiedness. At $J$, evaluating at
$(g,g')$, the expression is $\eta(g)$ times
\[
        e(y_x,x(g'))+e(y_z,x(g'))^2+q(x(g')) .
\]
This vanishes since the first and third terms sum to
$q(g'y_x)+q(y_x)=e(g'y_x,z(g'))^2$, and
$e(y_z,x(g'))=e(g'y_x,z(g'))$. This proves the first assertion.

For $\ct(z,z)$ use $\eta\cup F$ as trivialization by
\eqref{identity}. Only $J$ contributes and the term is
the invariant of $\eta\cup R$, where locally
\[
                 R(g)=F(g)+e(y,z(g)).
\]
It is a character since $dy=z$. It is zero at elements
of odd order, and at a nonidentity involution its two
terms are $1+a$ and $a$. In particular its value on a
cyclic generator is the residual fixed dimension modulo two.
At a finite prime in $J$ it is unramified and $\eta$
is ramified, giving that value by the local cup product
formula at an odd prime. At a changed real place the cup
of the two nonzero bits has invariant one in the same
convention. This proves the second assertion.
\end{proof}

\subsection{The trace of the residual pairing}

\begin{lemma}
Let $B$ be a symmetric bilinear form on a finite-dimensional
space $S$ over any field of characteristic two. If
$B(x,x)=B(w,x)^2$ for all $x$, then
\[
                      (\rk B)\cdot1=B(w,w).
\]
\end{lemma}
\begin{proof}
Choose a complement $U$ to $\rad B$ and a basis
$u_1,\ldots,u_n$ of $U$, where $n=\rk B$.
The map $a\mapsto(B(a,u_i))_i$ has kernel $\rad B$ by
symmetry, and is therefore onto. Choose vectors $v_i\in S$
mapping to the standard basis. No choice of representatives
in $U$ is required. Subtracting $\sum_i B(a,u_i)v_i$ from $a$
leaves an element of the radical. Thus
\[
           B(a,b)=\sum_i B(a,u_i)B(v_i,b).
\]
The next double sum has symmetric summands by symmetry of $B$.
Every off-diagonal term cancels with its transpose. Consequently
\begin{align*}
 n\cdot1
 &= \sum_i B(u_i,v_i)\\
 &= \sum_{i,j} B(u_i,u_j)B(v_j,v_i)\\
 &= \sum_i B(u_i,u_i)B(v_i,v_i)\\
 &= \sum_i \big(B(w,u_i)B(v_i,w)\big)^2\\
 &= B(w,w)^2=B(w,w).
\end{align*}
This includes $n=0$. The calculation needs no perfection
assumption on the field once $w$ is given.
\end{proof}

Applying the lemma to $\ct$ gives $\rk_\kk\ct$ modulo
two as $\ct(z,z)$. Each finite contribution of
Lemma~\ref{char} thus occurs twice in \eqref{reduce}.
Precisely, \eqref{differ} and \eqref{reduce} give
\begin{equation}\label{parity}
          s(\chi)+s(\chi')\equiv\one_{\infty\in J}\pmod2 .
\end{equation}
This proves Proposition~\ref{relative}. \hfill$\square$
\section{Two localized Selmer lines}\label{start}

We now work towards Theorem~\ref{ptw}. Suppose
$S^\st(\Q,V_\lambda)=0$ for every dyadic place $\lambda$
of the Hecke field $A$ of $f$. Fixing one such place, write
$V=V_\lambda$, $E=E_\lambda$ and $s=\dim_E\Hf(\Q,V)$.
Then $s\le1$ with injective localization at two by
Section~\ref{models}. The dimension may depend on $\lambda$.

\begin{corollary}\label{fields}
There are infinitely many coprime negative odd fundamental
discriminant pairs $D,D'<-4$, both split at $2N$,
with $(D/|D'|)=1$, having the following properties
simultaneously at all $\lambda\mid2$.
For
\[
       K=\Q(\sqrt D),\qquad F=\Q(\sqrt{DD'}),\qquad L=FK ,
\]
both $\Hf(K,V)$ and $\Hf(K,V_{D'})$ are lines with nonzero
localization at each place above two. The restriction
$V|_{G_L}$ is absolutely irreducible. For either choice
of one of the two places of $K$ at two, the global classes
of $V$ over $L$ with zero localization over that place,
unrestricted at the other and finite elsewhere, form the
zero space.
\end{corollary}

\begin{proof}
Take $D$ negative fundamental and locally square at $2N$.
This is a positive-density class by Section~\ref{sec:local}.
By Theorem~\ref{strict} we can require strict vanishing
for $V_D$ at every dyadic place of $A$, by removing a
finite union of density-zero sets. Keeping this $D$ fixed, take $D'$ in the
same class and also in the unit squareclasses of $-1$
at the primes of $D$. These conditions still have
positive density. Quadratic reciprocity gives $(D/|D'|)=1$
since $|D'|$ is square modulo $|D|$. By applying
Theorem~\ref{strict} to the fixed forms $f$ and $f_D$
simultaneously, require strict vanishing also for
$V_{D'},V_{DD'}$ at all those same places. The remaining
argument applies separately at each place.

All four dimensions are at most one. Apply
Proposition~\ref{relative} from the trivial character
to each of the three auxiliary characters, at the
original level $N$. It gives
\[
  \big(s(1),s(\chi_D),s(\chi_{D'}),s(\chi_{DD'})\big)
                          =(s,1-s,1-s,s).
\]
In particular the primes of $D$ need not split in the
field of $D'$. By quadratic restriction the two Selmer
spaces over $K$ are lines. This uses the usual splitting
of the rational conditions by the two idempotents. At
two the primes split, and away from two unramifiedness
descends by restriction and corestriction. Each line
comes from just one character summand, so it localizes
nontrivially at both dyadic places.

There is a direct irreducibility check, including for CM.
Extend coefficients to $\coef$. By Frobenius reciprocity,
\[
 \op{End}_{G_L}(V)\simeq
 \bigoplus_{\chi\in\{1,\chi_D,\chi_{D'},\chi_{DD'}\}}
                \Hom_{G_\Q}(V,V^\chi).
\]
Each nontrivial character on the right ramifies at an odd
prime of $DD'$ where $V$ is unramified. Thus only the
trivial summand contributes and the dimension is one.
The restriction is semisimple, since the sum of its
simple submodules is nonzero and stable under $G_\Q$.
Hence it is irreducible.
The relative extension $L/F$ is CM and everywhere
unramified at finite primes, since the absolute
discriminant of $L$ is $D^2(D')^2=\op{disc}(F)^2$.
All primes above $2N$ split in $L/F$.

For either of the two representations over $K$, a class
strict at one dyadic place has singular projection zero
at the other by reciprocity against the localized Selmer
line. Here the singular projection is the image modulo
the finite line and pairs perfectly with that line.
Hence the class belongs to the Selmer line and is zero.
Decompose by the two characters of $L/K$ to finish.
All these restrictions and projections are rational and
the dyadic places split completely.
\end{proof}

Use a fixed embedding at two. Let $\Sigma$ denote the two
places of $L$ over a chosen place of $K$ above two and
$\overline\Sigma$ their conjugates. For any fixed finite
ramification set $S$ containing the archimedean, dyadic
and bad places, and after any finite scalar extension
$\kp/E$, we have proved
\begin{equation}\label{zero}
  \HGr(L,V)=
  \ker\left(H^1(G_{L,S},V)\longrightarrow
                     \bigoplus_{w\in\overline\Sigma} H^1(L_w,V)\right)
     =0 .
\end{equation}
At all odd places the local rational $H^1$ vanish. Indeed
the local extensions are multiquadratic, so by Shapiro
it suffices to use the vanishing in Section~\ref{models}
for the local quadratic twists. Thus extra fixed places
in $S$ are harmless. The same argument gives vanishing
if the roles of $\Sigma$ and $\overline\Sigma$ are exchanged.

\clearpage\runningtitle{The CM value and the analytic order}
\clearpage
\part{From one CM value to the analytic order}\label{cm-part}

\section{The value to detect}\label{value}

Keep $D,D'$ as in Corollary~\ref{fields}, with the
chosen embedding of $K$ in $\Qt$. Write $f=\sum_{m\ge1}a_mq^m$.
Choose an ideal of $\OO_K$ of norm $N$ with cyclic quotient.
At the distinguished dyadic embedding take the orientation
giving the connected subgroup for the dyadic part of the level.
Write $T_D$ for the resulting conductor-one CM orbit on
$X_0(N)$, indexed by $\Pic(\OO_K)$. The CM elliptic curves
have good ordinary models after a fine auxiliary odd level
is added. Use the canonical section of the ordinary locus,
attaching the connected dyadic level to the tame level.
On this section put
\begin{equation}\label{psum}
 f^{[2]}(q)=\sum_{2\nmid m}a_m q^m,\qquad
 F_f=\theta^{-k} f^{[2]},\qquad
 \PD(f,D)=\sum_{y\in T_D}F_f(y).
\end{equation}
Here $\theta=q\,d/dq$ in the logarithmic frame of the ordinary
Igusa tower. The inverse means the limit of $\theta^{u-k}f^{[2]}$
for positive $u\to+\infty$ tending to zero in $\Zt$.
The result has weight zero. We give the construction below.

\begin{proposition}[The CM value]\label{goal}
For the auxiliary fields with \eqref{zero} and the irreducibility
of Corollary~\ref{fields}, we have $\PD(f,D)\ne0$.
\end{proposition}

We prove this by contradiction in Parts~\ref{theta-part}--\ref{extensionpart},
using \eqref{zero} at a single place. In this part we prove the
implication from the CM value to the analytic order.

\begin{proposition}\label{heightgoal}
Keep the fields of Corollary~\ref{fields}. For $k\ge2$ assume
the flag and period comparison of Theorem~\ref{arch}.
Suppose $\PD(f,D)$ in \eqref{psum} is nonzero for every embedding
of the Hecke field into $\coef$, with the same orientation.
Then $\ord_{s=k}L(f/K,s)=1$.
\end{proposition}

\begin{proof}[Deduction of Theorem~\ref{ptw}]
Choose $D,D'$ once by Corollary~\ref{fields}. For each embedding
of the Hecke field $A$ into $\coef$, apply Proposition~\ref{goal}
at the induced place. The hypotheses there persist on extending
scalars. Since $A$ is totally real and $K$ is imaginary quadratic,
the fields are linearly disjoint over $\Q$. We can extend each
embedding to $\Qb$ with the chosen restriction to $K$. Thus the
level ideal, the orientation and the CM orbit stay fixed.
Proposition~\ref{heightgoal} now gives
\[
    1=\ord_{s=k}L(f/K,s)=\ord_{s=k}L(f,s)+\ord_{s=k}L(f_D,s).
\]
Since $D<0$ is locally square at the level, \eqref{eq:sign}
gives $w(f_D)=-w(f)$. The odd order is one and the even order
is zero.
\end{proof}

In weight two, a nonzero sum at one embedding already gives a
Heegner point of infinite order (\S\ref{logcompare}). In higher
weight we use all the projections to compare a cycle class with
an archimedean height at disjoint Hecke translates. We need no
separate injectivity hypothesis on Chow groups.
\section{The abelian quotient in weight two}\label{logcompare}

Take $k=1$ and use the modular quotient $A=A_f$ of $J_0(N)$
as in \cite{Ri}. It has dimension $[H:\Q]$ and rational
endomorphism algebra $H$, the Hecke field. Write
$\phi:X_0(N)\to A$ for the induced map with base point
infinity. Let $\log_f$ be the abelian logarithm evaluated
on the invariant eigen-differential for our fixed embedding.
Its pullback is a nonzero multiple $c_\phi$ of
$\omega_f=f(q)\,dq/q$. We give the details of the version
at two of the comparison in \cite[Proposition~4.9]{BT}
for this quotient.

Write $N=2^a N'$,
$N'$ odd. Use $V_0$ for the map quotienting by the connected
subgroup of order two on the ordinary locus of $X_0(N')$,
with the connected cyclic level of order $2^a$ attached.
At the distinguished embedding choose the level orientation
at $v$ giving precisely this connected subgroup. Use $U$
for half the trace over the inverse images of $V_0$.
In elliptic curve coordinates the two inverse images come
from quotient by the noncanonical subgroups, with multiplicities.
Their reductions coincide since $V_0$ lifts Frobenius.

These calculations can be made with an auxiliary neat odd
level and then on the invariant functions. When computing $U$
on the fine cover transport the prime-to-two marking by the
unique inverse to the marking change induced by $V_0$, using
that the isogeny is invertible on it. Thus the two preimages
lie in a single residue disc upstairs as well. Vary all components
of the fixed pairing if necessary. The ordinary locus with
cusps removed is smooth there and each geometric component
is connected, being a smooth tame component with finitely
many points removed. Alternatively on the ordinary interior of
$X_0(N')$ at two the only geometric automorphisms of the
underlying elliptic curves are $\pm1$ (the extra-automorphism
invariant $j=0$ is supersingular), and they act trivially
on the cyclic level and the deformation.

Let $E_2(X)=\sum e_j X^j$ be $1-a_2X+2X^2$, $1-a_2X$ or
$1$ for $a=0,1,\ge2$, respectively. Write
$f^{[2]}=E_2(V_0)f$, using the operator $q\mapsto q^2$ on
series, and $\theta=q\,d/dq$. In the canonical ordinary frame
the limit as positive $m\to0$ on the torsion branch is
\[
  F_f=\lim_m\theta^{m-1}f^{[2]},\qquad
  F_f(q)=\sum_{2\nmid n}\frac{a_n}n q^n,\qquad
  dF_f=\omega_{f^{[2]}},\quad UF_f=0 .
\]
Here and below $m$ also tends to infinity in the usual sense.
For clarity, the convergence on the ordinary Igusa tower
follows from the unit-index expansions and saturation, as
detailed in Section~\ref{c-prim}. The expansion
at infinity suffices using all its multiplicative markings
on the connected tame curve. For a fixed fine cover one
may choose the markings over infinity in every tame component.
A change by a dyadic unit raised to $2m$ tends uniformly to
one. Division by odd indices is bounded, and the kernels
$n^{m-1}$ converge to $n^{-1}$ uniformly there. The weight-zero
limit descends since the finite Igusa markings form \'etale
torsors. Equivalently take invariants by faithfully flat
descent at each reduction precision. The differential and
trace identities follow on expansions and thus on the
connected ordinary locus. The canonical-section Frobenius
has degree two by the Serre--Tate coordinate $q_{\rm ST}\mapsto
q_{\rm ST}^2$, or by the above isogeny description.

Put $B=\log_f\circ\phi$. Then $B$ is analytic on each open
residue disc, including when $A$ has bad reduction at two.
Indeed the map from the disc lifts to the Raynaud cover of
$A$ because the disc is contractible. Its tropicalization is
constant by \cite[Proposition~3.21]{KRZ}. Thus differences
of abelian logarithms on the disc are ordinary analytic
primitives of the differential, by \cite[Proposition~3.16
and \S3.1]{KRZ}. Power-series antidifferentiation converges
on an open disc. This argument allows an abelian variety of
any dimension and uses no ordinary reduction of $A$.

The function
\[
             G=\sum_j e_j 2^{-j} B\circ V_0^j
\]
satisfies $dG=c_\phi\,dF_f$ there, since the pullback of a
differential contributes the factor two. The good-prime
Hecke identity gives $B\circ V_0+2UB=a_2 B$ for $a=0$.
The bad-prime identity gives $2UB=a_2 B$ otherwise.
These hold on the eigen-differential, and cuspidal constants
have zero logarithm. Since $U(B\circ V_0)=B$, they give
$UG=0$ in all three cases. Now $G-c_\phi F_f$ is constant
on each residue disc. The operator $U$ is injective on such
functions, by the common reduction of the two preimages and
surjectivity of Frobenius on geometric points. Hence
\[
                    c_\phi F_f=G .
\]

At the CM points $V_0$ just translates the classes by
a fixed prime above two. Summation over the orbit gives
\[
 c_\phi\,\PD(f,D)= E_2(1/2)\,\log_f\left(\sum_{y\in T_D}\phi(y)\right).
\]
Thus the image of the Heegner trace in $A(K)$ has infinite
order if $\PD(f,D)\ne0$. The trace on $J_0(N)$ then
has nonzero $f$-projection for the specified complex
embedding. Indeed a nonzero vector of an $H$-space stays
nonzero after extending scalars by that embedding.
The projection is real since $H$ is totally real.
Positive definiteness of the real N\'eron--Tate pairing
and the projected formula \cite[Theorem~1.1]{CST} give
$L'(f/K,1)\ne0$. We use the trivial character of conductor
one, with every level prime split and $D<-4$. This
proves Proposition~\ref{heightgoal} when $k=1$.\hfill$\square$
\section{The oriented cycle}\label{cycle}

Take $k\ge2$ for the rest of this part.
Use $a=k-1$, $n=2a$, $h=n+1=2k-1$. On a smooth compact
Kuga--Sato variety $\widetilde X$ with fibre $A_y^n$ over a noncuspidal
point $y$, take the Scholl projector, trivial on level
translations, odd on each elliptic coordinate and
alternating in permutations. In relative cohomology of
the abelian scheme this gives $\Sym^n H^1$ in degree $n$,
by the signs in the K\"unneth rule. Work on a fine normal
full-level cover including an auxiliary full odd level
prime to $2N D$, using all determinant components. Average
over the markings beyond the required cyclic level.
On individual smooth fibres the level translations act
trivially on cohomology and rational Chow, as in
\cite[Appendix B.2]{Du}.
The compact Scholl summand occurs in degree $h$ and gives
parabolic cohomology at the indicated cyclic level. On its
$f$-summand the \'etale representation is
$B=V_E(f)$ in the cohomological convention of \cite{Ka},
with determinant $E(-h)$. Its de Rham filtration in degree
$h$ contains the class of the holomorphic top form $\omega_f$.
These are the usual Kuga--Sato realizations, cf.\
\cite[\S6.5]{Du} and \cite{Sch}.

For $y\in T_D$ take the mixed divisor of the graph of
$\sqrt D$ on $A_y^2$, using a common CM type, removing
the two axis terms. Take the signed projection of its
$a$-fold exterior product on $A_y^n$ and push to $\widetilde X$.
Denote the sum of these cycles by $C$. This notation
includes the normalization by the number of fine markings.
The same normalization will be used in the trace on fibres.
It is harmless to pass to a further fine cover, since
pushforward after pullback multiplies by its degree.
The cycles are homologically trivial in the total space
by the compact projector. All projections to the newform
below can be performed on cohomology and on extensions
of Galois representations.

\begin{proposition}\label{aj}
If the dyadic \'etale Abel--Jacobi class $\AJt(C)$ has zero
projection to the newform locally at the distinguished dyadic
embedding, then $\PD(f,D)=0$.
\end{proposition}

We follow the primitive approach of \cite{BDP}. We will use
a comparison for a relative cohomology group that allows
bad reduction of the total space at two. The good reduction
used for the Frobenius calculation is on an ordinary open.
\section{A relative class with a specified splitting}\label{extsec}

At the chosen embedding first use the compact fine cover
$\widetilde X$ with the full marking and let $\widetilde Z$
be the union of the marked fibres in the orbit. In the
construction of the extension write $(X,Z)$ temporarily
for this pair.
Thus $Z$ is the union of the
full fibres above the orbit including the auxiliary markings.
It is defined over $\Qt$. In fact the embedding puts $K$
in $\Qt$, the class orbit is stable there, and we use
all extra markings. The full dyadic markings are allowed
to be ramified. They will be removed before restricting
to ordinary reduction. The fibre cycles, summed
as above, define a Galois-equivariant functional
\[
    \pl:H^n_{\et}(Z_{\overline{\Qt}},E)\longrightarrow E(-a)
\]
by cup and trace. It kills the image from $X$ by homological
triviality of $C$. Use relative cohomology in the convention
$\mathrm{fib}(R\Gamma(X)\to R\Gamma(Z))$. Pull back in
degree $h$ along $B\to H^h_{\et}(X_{\overline{\Qt}},E)$
and push out the kernel by $\pl$. The pullback surjects
onto $B$ since on the signed fibres only degree $n$ occurs.
This gives an exact sequence
\begin{equation}\label{ext}
           0\longrightarrow E(-a)\longrightarrow B_C
                        \longrightarrow B\longrightarrow0.
\end{equation}

Its class is the projected local Abel--Jacobi class up to
a sign, in
\[
 \Ext^1(B,E(-a))=H^1(\Qt,B^\vee(-a))
                       \simeq H^1(\Qt,B(k)).
\]
Here $B$ pairs with itself into $E(-h)$ by the determinant
and $h-a=k$. To see the extension description, compose
restriction of cochains to the disjoint fibres with cup by
the fibre cycle and trace to $E(-a)[-n]$. By the projection
formula the composite pairs against the pushed cycle on
$X$. Its degree-$n$ map is zero. On the degree-$h$ piece
the connecting class of the fibre of this composite is
the degree-one Galois component of the cycle class, by the
truncation triangle, equivalently by the first edge map
of Hochschild--Serre. The induced map from relative
cohomology is precisely pushout by the degree-$n$ map
$\pl$ on $Z$. This proves the description, including the
normalization of the Tate twist.

Assume the vanishing in Proposition~\ref{aj}.
Then \eqref{ext} splits as representations of $G_{\Qt}$.
If necessary descend a splitting from a finite extension
by averaging. The filtered potentially semistable realization
therefore splits. In its de Rham realization the lift of
$\omega_f$ in $\Fil^h$ is unique because
$\Fil^h E(-a)_{\dR}=0$. It is represented by
\begin{equation}\label{c-relative}
                         (\omega_f,0)
\end{equation}
in the relative de Rham complex, followed by pushout.
Indeed this is a filtered cocycle since a top form restricts
to zero on the fibres. Use the comparisons for proper
pairs, compatible with the exact sequence and the fibre
cycle maps, as in \cite[Constructions 4.4--4.6, Corollary 4.7
and \S4.15]{DN}. In these comparisons a
smooth projective variety has its usual filtered de Rham
complex, and the relative complex uses the fibre of
restriction. The usual filtration by degree on this
two-term diagram gives the asserted filtered class.

\paragraph{Discarding the auxiliary dyadic marking.}
From now on $X$ denotes the smooth \emph{open} elliptic
power with just cyclic level $N$ and the extra prime-to-two
full marking, and $Z$ its corresponding fibre union.
Over the noncuspidal locus the full cover above is finite
\'etale over this open $X$. Restrict the compact relative
calculation to that full open and then take invariants
in the extra marking, equivalently normalized trace. On
the signed part the degree-$n$ cohomology of the open is
zero, by the absence of $\Sym^n$ invariants under a
finite-index modular group, using Betti comparison.
The parabolic $B$ injects into degree $h$. Thus the map
on extensions pulled back along $B$ and pushed out using
the averaged functional is the identity on the two ends,
hence is an isomorphism. The top form with zero boundary
restricts to exactly that form with zero boundary.
These maps are compatible with the comparisons by
functoriality and finite-group descent. In particular the
class in the open relative calculation after pushout still
comes from the split copy of $B$. Here the remaining
$Z$ has a good formal model since the ordinary CM elliptic
curves are canonical lifts, the odd markings are unramified,
and the specified cyclic dyadic marking is connected.
Two distinct marked points cannot have the same special
point, by uniqueness of the canonical lift and of the
prime-to-two markings lifting the chosen reductions.
\section{Ordinary restriction by a smooth deformation}\label{comparison}

Keep the open pair $(X,Z)$ of Section~\ref{extsec}
and assume that \eqref{ext} splits. Write $U_0$ for
the ordinary noncuspidal base of tame level with the
fine auxiliary marking. Over it attach the connected
cyclic subgroup for the dyadic part of the level.
Write $X^\circ$ for the resulting elliptic power and
$Z^\circ$ for its marked fibres. Let $\Phi$ be the
canonical quotient by the connected subgroup of
order two, applied on the base and in each elliptic
coordinate with the target marking as specified
in Section~\ref{yc:ordinary}. Put
\[
           P_2(T)=1-a_2(f)T+\ind_{2\nmid N}2^hT^2 .
\]

\begin{lemma}\label{poly}
In the ordinary relative de Rham group of $(X^\circ,Z^\circ)$
modulo the boundary image of the kernel of $\pl$,
\[
              P_2(2^{-h}\Phi^*)[(\omega_f,0)]=0 .
\]
\end{lemma}

Here zero means an actual boundary including the specified
fibre components. The distinction matters on a rigid affinoid,
where images of differentials need not be closed.

\paragraph{Plan of proof.}
Add one parameter $t$. The smooth deformation
to the normal bundle carries relative cohomology in a single
higher degree, with an extra Tate twist. On the ordinary side
restrict to a circle and a disc, and extract the coefficient of
$\de t/t$. This operation kills forms from the disc, keeps the
boundary of the original pair, and compensates for the Tate
twist. Crystalline Frobenius acts on the whole smooth lift.
Only three of its auxiliary pieces need explicit Frobenius lifts.
\subsection{A single smooth variety}\label{yc:geometry}

Use the smooth open $n$-fold universal elliptic power $X$ over
$\Qt$ with cyclic level $N$ and auxiliary full odd marking as
in Section~\ref{extsec}. Use all determinant components. The union $Z$
of the full fibres above the marked conductor-one CM orbit
is a smooth closed divisor, proper over $\Qt$. The
distinguished embedding puts the imaginary quadratic field
in $\Qt$ and the whole marked orbit is Galois stable there.
Individual points need not be rational. The normalization of
$\pl$ averages over the extra markings.

The deformation and the purity calculation below apply to
any smooth divisor in a smooth variety. Define
\[
  Y=\operatorname{Bl}_{Z\times\{0\}}(X\times\Ao)
                       \setminus\widetilde{X\times\{0\}} ,
\]
where the tilde denotes strict transform. If $Z$ is given by
$x=0$, the remaining chart has equation $x=tu$. In coordinates
adapted to the divisor, $u,t$ replace $x$, so $Y$ is smooth.
Over $t\ne0$ one has $U=X\times\Gm$, while the fibre at zero
is the normal line bundle $L=N_{Z/X}$. The projection
$p:Y\to X$ has section $s$ at $t=1$.

There is also a smooth closed subvariety $V=Z\times\Ao$
given by $u=0$. It intersects $L$ transversally in its zero
section. With $W=Z\times\Gm$ consider the diagram
\begin{equation}\label{yc:eq:square}
\begin{matrix}
 W&\longrightarrow&V\\
 \big\downarrow&&\big\downarrow\\
 U&\longrightarrow&Y .
\end{matrix}
\end{equation}
The horizontal arrows are the open immersions where $t$ is invertible. The inverse image of
the parameter $t$ on $V$ has order one at the zero section.
This multiplicity is what fixes the map on cohomology with
support.

The assertion below uses purity and homotopy invariance in
algebraic cohomology. On the rigid ordinary lift we will only
use a restriction \emph{into} a diagram of complexes. In
particular no homotopy invariance for closed rigid discs will
be needed.
\subsection{Recovering a pair by algebraic purity}\label{yc:purity}

Use either geometric \'etale cohomology with dyadic coefficients,
retaining the Galois action, or algebraic de Rham cohomology.
Write $C(A)$ for the cochain complex of $A$ and
$C(X,Z)=\fib(C(X)\to C(Z))$. Use derived diagrams of restriction
maps, with the commutation in \eqref{yc:eq:square} coming from the
maps of varieties themselves.

\begin{lemma}\label{yc:le:pair}
The comparison by restriction is a quasi-isomorphism
\[
   C(Y)\longrightarrow
       \fib\big(C(U)\oplus C(V)\xrightarrow{\,r_U-r_V\,}C(W)\big).
\]
Its right hand side is naturally the sum of $C(X)$ and
$C(X,Z)(-1)[-1]$. The first summand is split by $p^*,s^*$.
\end{lemma}
\begin{proof}
Take fibres horizontally on cochains. The map between them is
\[
    C_L(Y)\longrightarrow C_{Z\times\{0\}}(V).
\]
Purity identifies it with the pullback
$C(L)(-1)[-2]\to C(Z)(-1)[-2]$ along the zero section.
Indeed the local orientation in either theory is the boundary
of the Kummer class or logarithmic differential of $t$, and
restriction uses the same parameter. Equivalently use smooth
divisor purity with transversal base change
\cite[\S16]{Mi}, \cite[\S3.6(b)]{Be}. The zero-section
pullback is an equivalence by vector-bundle homotopy
invariance. The fibre criterion proves the first assertion.

By K\"unneth, $C(U)$ is $C(X)\oplus C(X)(-1)[-1]$,
and likewise for $W$ with $Z$ in place of $X$. The second
summand uses the generator of $\Gm$ trivialized at one.
For \'etale cohomology use the Kummer torsors of $t$ with
the compatible roots $1$ over one. For de Rham use $\de t/t$.
The complex of $V$ contributes $C(Z)$ in the first summand
only. Thus the first map is $(b,c)\mapsto b|_Z-c$, with
fibre $C(X)$, and the second is restriction shifted and
twisted as asserted.
\end{proof}
\subsection{The extension and its boundary}\label{yc:recover}

Put $K_Y=\ker(s^*:H^{h+1}(Y)\to H^{h+1}(X))$.
Lemma~\ref{yc:le:pair} gives the exact sequence
\begin{equation}\label{yc:eq:gy}
 \begin{split}
 H^n(X)(-1)\to H^n(Z)(-1)
      &\xrightarrow{\,j\,} K_Y\\
      &\longrightarrow H^h(X)(-1)\to H^h(Z)(-1).
 \end{split}
\end{equation}
The first and last arrows are restriction. The map out of $K_Y$
is restriction to $U$ followed by projection to the
$\Gm$ generator. Up to a single choice of connecting sign,
$j$ is pullback to $L$ and Gysin along $L\subset Y$. This follows
by mapping the localization triangle for $Y$ to that for $V$,
as in the first half of the proof of Lemma~\ref{yc:le:pair}.
Equivalently the shifted summand from $C(W)$ maps into the fibre
by its connecting map. There is no factor varying among fibres.

Write $B$ for the two-dimensional parabolic $f$-summand in
$H^h_{\et}(X)$, with determinant $E(-h)$.
Pull \eqref{yc:eq:gy} back along $B(-1)$ and push out by
$\pl(-1):H^n(Z)(-1)\to E(-a-1)$. These operations are defined
since $B$ restricts to zero and $\pl$ kills restrictions from
$H^n(X)$. Here we use the signed projector and the open
restriction of Section~\ref{extsec}. The resulting extension is exactly
the Tate twist by $-1$ of \eqref{ext}, up to the common sign.
This is an identification of extensions. It follows from the
quasi-isomorphism on the \'etale complexes in
Lemma~\ref{yc:le:pair}, including its Galois action.

Write $R=j(\ker\pl(-1))$ for the boundary subspace discarded
in the pushout. By hypothesis the quotient extension splits
as a Galois representation. In the preimage of $B(-1)$ in
$K_Y$ let $M$ denote the preimage of a split copy. Thus
\begin{equation}\label{yc:eq:sub}
                     M/R\simeq B(-1).
\end{equation}
The subspace $M$ is a subrepresentation of the cohomology
of the single smooth algebraic variety $Y$.
\subsection{The filtered lift}\label{yc:top}

Use the Beilinson periods in \cite[\S\S2, 4.15]{DN}. They
preserve pullbacks, products, the Kummer generator of
$\Gm$ and divisor Gysin maps \cite[\S3.6(a)--(b)]{Be}.
Thus the de Rham realizations of the maps in Section~\ref{yc:recover} are the
maps described there. In particular $R$ realizes to the image
by $j$ of the de Rham kernel of the fibre functional.
This functional uses products, graph divisors and trace on the
smooth proper fibres. The trace convention is fixed by a point
class after splitting the points over a finite extension.

Consider on $U$ the top differential
\[
                 \Omega=\frac{\de t}{t}\wedge p^*\omega_f .
\]
It is regular on $Y$. Locally $\omega_f=\de x\wedge\alpha$
near $Z$, and $\de t/t\wedge\de x=\de t\wedge\de u$.
Moreover its algebraic class lies in $\Fil^{h+1}$.
Here the filtration on the open variety requires a check.

Take a smooth proper compactification of $X$ with normal
crossings boundary. The top form extends regularly. Indeed
its pullback to the fine cover comes from the compact
Kuga--Sato form. Resolve the map from that compactification
to the chosen one. Along a divisor above the generic point
of a boundary divisor, with ramification index $e$,
a pole of order $m\ge1$
would give order $-em+e-1<0$ upstairs, in characteristic
zero. This is impossible. Now blow up the product with
$\pc^1$ at $Z\times\{0\}$. The centre avoids the old
boundary. In the other chart $t=xv$ the singular term
$\de x/x$ wedges to zero and $\de v/v$ is logarithmic
on the strict transform. At infinity the pole is logarithmic
as well. This proves the filtration assertion.

The class restricts to zero at $t=1$ and projects to
$\omega_f$ with the extra Tate factor in \eqref{yc:eq:gy}.
Since $\Fil^{h+1}E(-a-1)_{\dR}=0$, strictness of de Rham
realization gives
\begin{equation}\label{yc:eq:omega}
                         [\Omega]\in D_{\dR}(M).
\end{equation}
Its restriction to $V$ is the zero differential, by dimension.
\subsection{Good lifts over the ordinary locus}\label{yc:ordinary}

Write $N=2^s N_0$ with $N_0$ odd. Let $\pX$ be the smooth
formal elliptic power over the noncuspidal tame ordinary locus
with the odd marking. Attach the connected subgroup of
order $2^s$ on the rigid generic fibre. The resulting map
$X^\circ\to X^{\rm an}$ is defined over $\Qt$. Here a circle
superscript denotes a generic fibre, with geometric base
extension understood in comparison statements.

Write $\pZ\subset\pX$ for the marked fibre union on this
lift. The CM points are canonical lifts and the auxiliary
markings have order prime to two. Thus the marked base is
finite \'etale over $\Zt$ and the full fibre union is a
relative smooth divisor, as in Section~\ref{extsec}. In particular the
components remain disjoint after passage to a splitting
unramified extension. Form $\pY$ by the same chart $x=tu$,
with formal completion at two. It is smooth over $\Zt$ and
$Y^\circ\to Y^{\rm an}$ exists since the ideal of the
algebraic divisor pulls back into that of $Z^\circ$.
Indeed each algebraic equation divided by $t$ pulls back
locally to $u$ times an analytic function.

Write $\mathbb B$ for the closed unit disc and $\mathbb T_1$
for $|t|=1$. On $\pY$ use the formal pieces with generic fibres
\[
 U^\circ=X^\circ\times\mathbb T_1,\qquad
 V^\circ=Z^\circ\times\mathbb B,\qquad
 W^\circ=Z^\circ\times\mathbb T_1 .
\]
The maps are exactly the restrictions of \eqref{yc:eq:square}.
All four models are quasi-compact, separated and smooth.
For the last three use the product of $\Phi$ and $t\mapsto t^2$.
These lifts commute with both arrows from $W^\circ$.
Indeed quotient by the connected subgroup of order two
reduces to relative Frobenius. Transporting the odd markings
permutes the determinant components, and on the CM orbit
the quotient translates the ideal classes. The connected
dyadic level is attached anew.

A lift on all of $\pY$ with those formulas could fail even
on a formal coordinate chart. If $x\mapsto (1+x)^2-1$,
then $u$ would have to map to $u^2+2u/t$. We will use only
absolute Frobenius on the special fibre of $\pY$.
\section{The smooth comparison used here}\label{yc:comparison}

Put $F=\Qt^{\rm nr}$, $\breve F=\widehat F$. Fix the
Hyodo--Kato convention at the uniformizer two throughout.
For $\sigma$ a lift of arithmetic Frobenius and $\ph$ the
semilinear Frobenius, write $A=\ph\sigma^{-1}$. Keeping the source operators, form the composite
\[
 \begin{split}
 D_{\pst}H^{h+1}_{\et}(Y)
       &\ \simeq\ H^{h+1}_{\HK}(Y_{\cmp}^{\rm an})\\
       &\longrightarrow H^{h+1}_{\HK}(Y^\circ)
        \longrightarrow H^{h+1}_{\HK}(\mathcal D).
 \end{split}
\]
The first comparison is over $F$. Write $\mathcal D$ for
$U^\circ\leftarrow W^\circ\to V^\circ$, with cohomology
defined using the fibre of the difference of restrictions.
The initial restrictions use $F$ as well. For the four formal
models in Section~\ref{yc:ordinary} we then map to the completed
unramified theory to apply the geometric
de Rham comparison. The composite to de Rham cohomology
gives ordinary restriction of de Rham classes.

We specify the inputs to this assertion.
\begin{enumerate}[itemsep=3pt]
\item For algebraic $Y$ use the potentially semistable
comparison \cite[\S\S2.3, 4.15]{DN}. Then use the geometric
analytic comparison \cite[Theorem 5.3]{Sh}. This is a
comparison on a single smooth variety, compatible with the
Galois action, $\ph,\N$ and the de Rham GAGA map.
\item Restrict analytically. In the smooth rigid theory the
change from $F$ to $\breve F$ has a natural map, given on
formal models by crystalline base change
\cite[(2.21), (4.1), Lemma 4.2]{CN}. Use the map on complexes
before passing to cohomology. Specifically, on the basic
models map each finite descent to crystalline cohomology
over the completed unramified ring by (2.21) and take the
induced map from the filtered colimit. This is the local
construction of (4.1). The geometric map to de Rham
cohomology is the one of
\cite[Corollary 2.31, Theorem 4.6]{CN}, as in
\cite[\S3.2.1]{Sh}. The map from the local model and the
de Rham comparison are also given in the solid formulation
of \cite[Definition 3.13, Theorem 3.14, footnote 27]{Bo}.
\item On the four formal models use local-global compatibility
\cite[Proposition 3.10]{Sh}, \cite[Theorem 3.14(i)]{Bo}.
The resulting crystalline diagram is described in Section~\ref{yc:diagram}.
\end{enumerate}

We never identify the cohomology of a completed complex with
the completion of its cohomology. Only the finite algebraic
source needs extension of scalars at the level of vector spaces.
\subsection{Frobenius on the restriction diagram}\label{yc:diagram}

On each smooth model $\mathfrak A$ in Section~\ref{yc:ordinary} the special
log structure is the pullback of the base log point.
Relative log crystalline cohomology is ordinary crystalline
cohomology here. In local smooth lift coordinates the
relative differential complex uses only the ordinary
differentials. Allowing the base log differential adds a
direct summand obtained by wedging with that differential.
The splitting uses the global base parameter, hence glues,
and the connecting monodromy is zero. In particular
$\N=0$ on $H^{h+1}_{\HK}(Y^\circ)$.

The special fibre is defined over $\mathbb F_2$. Its geometric
crystalline complex over $\breve F$ comes from that model with
unramified scalars extended. Galois acts on those scalars,
so inertia acts trivially. Absolute Frobenius on the
geometric special fibre is the composite of the base change
of $\mathbb F_2$-Frobenius with scalar Frobenius. Thus
$A=\ph\sigma^{-1}$ acts by the former pullback alone. This
description applies to restrictions as well, since the maps
are defined over the same base.

Here the diagram assertion requires some care. Use the
presheaf of crystalline complexes of the special fibres and
its map to the geometric Hyodo--Kato hypersheaf, as in
\cite[(3.11)]{Bo}. Absolute Frobenius on the special fibres is
a natural transformation of the diagram, including its maps
to $\pY$. On $\mathcal D$ the three chosen lifts form a
morphism of formal diagrams inducing this very transformation
on reduction over $\mathbb F_2$. Consequently, on the fibre
of the difference of restrictions, $A$ is their joint pullback.
This follows before taking cohomology by applying the
contravariant crystalline functor to the diagram with its
endomorphism. Local-global comparison is induced by the
presheaf map, an equivalence at each object. In particular
we can form the whole diagram with its endomorphism in
the derived $\infty$-category of \cite[\S3.3]{Bo}, and take
the finite limit there.

The geometric de Rham comparison on these diagrams likewise
uses the natural maps on models \cite[(3.12)--(3.13)]{Bo}
and their sheafification. It therefore intertwines $A$ on
$\mathcal D$ with the indicated lifts on the de Rham diagram.
No choice of an endomorphism of a cone from separate
cohomology endomorphisms is involved. The preceding
restriction from $Y^\circ$ uses crystalline functoriality only.
\section{Laurent residue on the circle}\label{yc:residue}

Let $C$ now denote rigid de Rham complexes over $\cmp$. Work
with usual differentials on the smooth pieces
\cite[Proposition 2.17]{Bo}. For $A=X^\circ$ or $Z^\circ$
there is a degree $-1$ operator
\[
 C(A\times\mathbb T_1)\ \xrightarrow{\quad\Res_t\quad}
                           C(A)[-1].
\]
On an affinoid chart write a form uniquely as
\[
           \sum_{m\in\Z} t^m\alpha_m+
            \frac{\de t}{t}\wedge\sum_{m\in\Z}t^m\beta_m ,
            \qquad \Res_t=\beta_0 .
\]
Coefficients tend to zero at both ends. One coefficient is a
bounded operation. There is no division by Laurent indices.
The base forms are finite projective modules on these smooth
charts, so coefficient extraction is independent of local
frames. The $t$-derivative of the first sum contributes
$m\alpha_m$ in the second slot and vanishes at $m=0$. Hence
$\Res_t\de=-\de\Res_t$. For forms from the disc the
coefficient is identically zero since $\de t=t\,\de t/t$.

Put $C(\mathcal D)=\fib(C(U^\circ)\oplus C(V^\circ)
\to C(W^\circ))$, using the difference of restrictions.
With fibre differential
$(b,c,d)\mapsto(\de b,\de c,b|_W-c|_W-\de d)$
we have a chain map
\begin{equation}\label{yc:eq:resmap}
 \rr:C(\mathcal D)\longrightarrow C(X^\circ,Z^\circ)[-1],
 \qquad (b,c,d)\longmapsto(\Res_t b,-\Res_t d).
\end{equation}
The minus sign comes from the shift. These formulas apply
on compatible affinoid covers and their refinements. For
example take the de Rham differential first and multiply
the \v Cech differential by the sign of the form degree.
The identities hold on the resulting total complexes.
For the joint pullback $\Psi$ of the three lifts of Section~\ref{yc:ordinary},
\begin{equation}\label{yc:eq:power}
                \rr\Psi^*=2\Phi^*\rr .
\end{equation}
Indeed the indices double, only zero reaches zero, and
$\de(t^2)/t^2=2\,\de t/t$.
\subsection{Recovering the boundary as well as the form}\label{yc:boundary}

Write $T$ for analytic restriction of $H^{h+1}_{\dR}(Y)$
to the ordinary diagram followed by $\rr$. The maps can be
taken after extending the finite source to $\cmp$. There
are two normalizations to check.
\begin{align}
              T[\Omega]&=[(\omega_f,0)],\label{yc:eq:top}\\
        T(D_{\dR}(R))&\subseteq \partial(\ker\pl)
                       \quad\text{after extension.}\label{yc:eq:bd}
\end{align}
Here $\partial$ denotes the boundary of the ordinary pair.
For the first identity, $\Omega$ gives the triple
$(\de t/t\wedge\omega_f,0,0)$. Its restrictions on the
intersection agree as actual forms. Formula \eqref{yc:eq:resmap}
gives \eqref{yc:eq:top}.

For \eqref{yc:eq:bd} first compute on the algebraic diagram
of Section~\ref{yc:purity}. For $v\in H^n_{\dR}(Z)$, $j(v)$ is represented,
up to the connecting sign, by
\[
                    (0,0,\de t/t\wedge v).
\]
For instance represent $v$ by a \v Cech cocycle of differential
forms. Taking its $\Gm$ product on $W$ and then the connecting
map gives precisely the displayed triple. This is the
description of $j$ by localization in Section~\ref{yc:recover}. Restriction to
the ordinary diagram takes it to the same triple on the
circle. Applying \eqref{yc:eq:resmap} gives the boundary of the
restricted $v$ up to a single sign. Since all the original
fibres are present in the ordinary diagram, the restriction
here uses the same functional $\pl$. This proves
\eqref{yc:eq:bd}.

These checks can also be made directly on algebraic affine
covers restricted to rigid charts. A representative on $Y$
maps by actual pullback to triples with equal restrictions.
A different representative in the quasi-isomorphic algebraic
diagram changes that triple by a boundary after restriction.
The comparison on a singular algebraic gluing is unnecessary.

The subspace $\partial(\ker\pl)$ is $\Phi^*$-stable.
On the orbit each graph uses the same CM type and the quotient
isogeny commutes with the CM action. It contributes its degree
two to each mixed pair of eigenvectors. Permuting the orbit
therefore gives $\pl\Phi^*=2^a\pl$.
\subsection{The polynomial on the quotient}\label{yc:euler}

In this paragraph use $M,R$ also for their potentially
semistable modules. Let $I$ be inertia. Set
\[
           Q=M\big/\big(R+\N M+\sum_{\tau\in I}
                                               (\tau-1)M\big).
\]
On $Q$ the operator $A=\ph\sigma^{-1}$ is independent of
the lift of arithmetic Frobenius. We claim that
\begin{equation}\label{yc:eq:ann}
                     P_2(2^{-h-1}A)Q=0 .
\end{equation}

First perform the calculation on $D=D_{\pst}(B)$
before adding the Tate twist. The determinant pairing into
the line of twist $-h$ is perfect. Monodromy is skew for
this pairing because it is zero on the determinant, and
inertia preserves it. Hence
\[
        \left(\N D+\sum_{\tau\in I}(\tau-1)D\right)^\perp
                                    =(\ker\N)^I .
\]
In particular the quotient on the left pairs perfectly
with the right hand space. Work after unramified descent of
the latter space, keeping $E$ as coefficient field.
It is $D_{\cris}(B)$ after descent, and $A$ acts by crystalline
Frobenius there. This uses the linearization by the inverse
Galois action of $\sigma$. On the determinant $A$ is $2^h$.

Write $F_0$ for Frobenius on $D_{\cris}(B)$. By
\cite[(14.10.4)]{Ka}, $\det(1-T F_0)=P_2(T)$.
Thus the action on the quotient before twisting is
$2^h(F_0^{-1})^t$. By \eqref{yc:eq:sub} the extra twist on
$Q$ multiplies this by two. Cayley--Hamilton gives
\eqref{yc:eq:ann}, including the zero-dimensional case.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Level at two & $\dim_E D_{\cris}(B)$ & Action on $Q$\\
\midrule
$2\nmid N$ & $2$ & $2^{h+1}(F_0^{-1})^t$\\
$2\parallel N$ & $1$ & $2^{h+1}/a_2(f)$\\
$4\mid N$ & $0$ & zero space\\
\bottomrule
\end{tabular}
\end{center}
\subsection{Descent to the ordinary class}\label{yc:apply}

Write $r$ for the composite to diagram cohomology in Section~\ref{yc:comparison},
and $\iota$ for the Hyodo--Kato map to geometric de Rham
cohomology. On $M$ the image under $r$ of both $\N M$ and
the inertia differences is zero. This already holds after
restriction to the single smooth ordinary model $\pY$.
It follows from \eqref{yc:eq:ann} that
\begin{equation}\label{yc:eq:r}
                P_2(2^{-h-1}A)r(M)\subseteq r(R).
\end{equation}
The endomorphism $A$ on the right hand diagram comes from
the three chosen lifts, so by Section~\ref{yc:diagram} and \eqref{yc:eq:power}
\[
          \rr\iota A r(m)=2\Phi^*\rr\iota r(m),\qquad m\in M.
\]
This identity is used first on the unramified module.
The operators $A,\Phi^*$ are linear, so the induced identities
extend by linearity to finite combinations with coefficients
in $\cmp$. No action of scalar Frobenius on arbitrary de Rham
coefficients is needed.

By \eqref{yc:eq:omega}, after comparison $[\Omega]$ is such a
combination from $M$. Apply $\rr\iota$ to \eqref{yc:eq:r} for
the terms of that combination. The algebraic and analytic
de Rham restrictions agree by Section~\ref{yc:comparison}. Using
\eqref{yc:eq:top} and \eqref{yc:eq:bd} yields
\[
      P_2(2^{-h}\Phi^*)[(\omega_f,0)]
                         \ \in\ \partial(\ker\pl).
\]
This proves Lemma~\ref{poly}. \hfill$\square$

The argument uses neither a cohomological decomposition
of the analytic disc nor exactness of a completed tensor
product on arbitrary ordinary cohomology groups. It uses
a map of complexes on the smooth diagram and a bounded
coefficient map on two of its terms. In the solid formulation
evaluate the resulting complexes on a point. This is exact,
as a point is extremally disconnected. Coherent cohomology
on affinoids is computed by sections, so a zero class gives
an actual coboundary.
\section{Computing the restriction}

In this section and the next, $U$ denotes the ordinary
base $U_0$ of Section~\ref{comparison}. Let $\HHH$ be the relative de Rham $H^1$ of the elliptic
curve on $U$. The signed part on the ordinary locus is
computed, with the shift by $n$, by
\begin{equation}\label{GM}
  \Gamma(U,\Sym^n\HHH)\xrightarrow{\nabla}
               \Gamma(U,\Sym^n\HHH\otimes\Omega^1_U).
\end{equation}
Indeed only relative degree $n$ survives. The two columns
in the filtration by base degree give Gauss--Manin as
the differential. Coherent higher cohomology on the
affinoid vanishes. Restriction to a union of fibres gives
the evaluation map from column zero. Equivalently, filter
the relative complex for the pair by the same base degree.
The kernel on the base-degree-zero column uses the fibre of
evaluation to the marked points. Its differential into
base degree one is induced by the connection. This gives
in total degree $h$ the presentation
\begin{equation}\label{presentation}
 \frac{\Gamma(U,\Sym^n\HHH\otimes\Omega^1_U)
       \oplus\bigoplus_{y}\Sym^n\HHH_y}
      {\{(\nabla G,(G(y))_y):G\in\Gamma(U,\Sym^n\HHH)\}},
\end{equation}
where $y$ runs over the marked CM points after base change.
More explicitly, the filtration on the absolute complex
has just the two associated graded complexes, with
cohomology in degrees $n$ and $n+1$ respectively. The
restriction to fibres factors through the first graded
complex. Taking the cone replaces the map out of degree
$n$ by the pair of the connecting map and evaluation.
The signs in \eqref{presentation} fix the cone convention.
This calculation also shows that a top differential with
zero boundary is represented by its base-degree-one form
with zero in the second component.

In the logarithmic differential frame $\omega$ on the
ordinary tower and Kodaira--Spencer form $\nu$ corresponding
to $\omega^2$, the form in \eqref{c-relative} has first
component $f\,\omega^n\nu$, up to one common scalar.
Write $V_0$ for the canonical quotient on the base, with
the compatible marking on the quotient. At the Tate chart
this sends $q$ to $q^2$, the elliptic pullback on the
logarithmic form contributes two, and the base pullback of
$dq/q$ contributes two. Thus
\[
      2^{-h}\Phi^*(\omega_f,0)=(\omega_{V_0 f},0),
       \qquad P_2(V_0) f=f^{[2]} .
\]
These are identities on the ordinary locus. They follow
on the compatible Tate charts and hence by the expansion
principle below. For the last identity use the Euler
recurrence, with the degree-one polynomial at $2\parallel N$
and the constant one at $4\mid N$.
Lemma~\ref{poly} and \eqref{presentation} now imply that
there exists a section $G$ with
\begin{equation}\label{G}
        \nabla G=f^{[2]}\omega^n\nu,\qquad
                        \pl((G(y))_y)=0 .
\end{equation}
In this inference one can project any boundary equality
to the signed part, since $\pl$ factors through that part.
We use the de Rham trace to read the target Tate line.
\section{The middle component of the primitive}\label{c-prim}

Use the completed tower of multiplicative markings of the
ordinary connected group. Besides $\omega$ take the unit-root
frame $\eta$ dual to it, with sign fixed by
\[
           \nabla\omega=\eta\nu,\qquad \nabla\eta=0 .
\]
These formulas follow from the logarithmic frame at the
Tate curve and the Gauss--Manin connection, cf.\
\cite[\S2.6]{KaCM}. With the sign of the symplectic basis
chosen accordingly, $\nu=dq/q$ there. The line of $\eta$
is the de Rham line of the \'etale quotient, dual under
the polarization to the connected direction. The formulas
hold also at two. They can be checked on each component
by the following expansion argument.

On the formal ordinary open with the cusps removed, use the
$2$-adic completion of functions at finite marking levels
before inverting two. At each finite marking level the
cover is \'etale, with smooth reduction. Every geometric
component over a fixed tame component dominates that
component, which is the smooth tame curve with finitely
many points removed. Its function field is detected at a
punctured Tate chart over infinity, using all lifts of
that chart to the finite multiplicative markings. One
can use all determinant components upstairs and choose
the auxiliary markings above the infinity cusp of the
cyclic tame curve. This supplies a chart on every tame
component. At the Tate object the connected torsion is
multiplicative, so the lifts are precisely the choices
of unit in the marking. The expansions take values modulo
each precision in a Laurent series ring with the tame
cusp width allowed. Reduction of any completed function
comes from a finite level. Thus vanishing of all expansions
modulo the uniformizer implies vanishing of that reduction.
Induction gives the same test to arbitrary precision,
including integral bounds by clearing denominators first.
In the separate theta argument we will use the arithmetic
level of Section~\ref{arith} for products of two kernels.
The present expansion test works over finite extensions
and passes to the completion. For instance the sections from
\eqref{presentation} may also be taken over a finite field
extension by descent using a continuous linear retraction
of $\cmp$ onto the field of definition of the equations,
on the scalar factor in affinoid sections. Such a retraction
exists by the nonarchimedean Hahn--Banach theorem over a
complete discretely valued field.

Write $\theta$ on the tower for differentiation in the
frame $\nu$. This is compatible with the completed rings
by the integral Kodaira--Spencer isomorphism and \'etale
pullback. For $0\le j\le n$ the power
$\theta^{-1-j}f^{[2]}$ exists as the limit of
$\theta^{u-1-j}f^{[2]}$ with $u$ as in Section~\ref{value}.
Indeed on unit indices $m^{u-1-j}$ tends uniformly to
$m^{-1-j}$, and $2$-adic unit changes of frame to power
$2u$ tend uniformly to one. Use the preceding expansion
test to pass from the Tate charts to the tower. The limit
has weight $n-2j$. In particular the weight-zero case
$j=a$ descends to the ordinary base by faithfully flat
descent at each precision. The same argument gives descent
of the tensor
\begin{equation}\label{explicit}
 G_*=\sum_{j=0}^n(-1)^j\frac{n!}{(n-j)!}
           (\theta^{-1-j}f^{[2]})\,\omega^{n-j}\eta^j .
\end{equation}
The weights cancel independently in each term. Direct
differentiation telescopes to
$\nabla G_*=f^{[2]}\omega^n\nu$.

We need only the middle component of a primitive. Write
$G-G_*=\sum b_j\omega^{n-j}\eta^j$. Horizontality gives
\[
          \theta b_0=0,\qquad
          \theta b_j=-(n-j+1)b_{j-1}\quad (1\le j\le n).
\]
At every compatible Tate chart the first equation makes
$b_0$ constant, including for expansions in the completed
Laurent ring. The second equation at $j=1$ then forces
that constant to be zero by its constant term. Repeating
gives $b_0=\cdots=b_{n-1}=0$ on all these charts and
hence on the tower. The remaining term $b_n$ need not be
determined. In particular the middle term is unique
since $0<a<n$.

At each marked CM object, $\omega,\eta$ are the two CM
eigenvectors. The signed mixed graph in degree two is a
fixed nonzero multiple of
$\omega\otimes\eta+\eta\otimes\omega$ since the two eigenvalues
of the trace-zero endomorphism are $\sqrt D,-\sqrt D$,
and the identification uses the fixed symplectic pairing.
The common CM type fixes the sign throughout the orbit.
In degree $n$ the projected tensor is therefore a common
nonzero multiple of $\omega^a\eta^a$, by symmetrization.
It pairs to zero with all other monomials and pairs
nontrivially with itself, as one sees by pairing each word
with its complementary word, cf.\ \cite[(2.2)]{Du}.
Consequently
\[
          \pl((G(y))_y)=\pl((G_*(y))_y)
                    =c_{D,k}\sum_{y\in T_D}
                                 (\theta^{-k}f^{[2]})(y)
\]
for a fixed $c_{D,k}\ne0$. The extra markings cancel with
their averaging factor. Equation~\eqref{G} proves
Proposition~\ref{aj}.
\hfill$\square$
\section{A criterion via the complex derivative}\label{archsec}

Keep $k\ge2$, $D<-4$, $K$ and the orientation of
Section~\ref{value}. Use the positive imaginary square
root of $D$ at the chosen complex embedding. Fix
$\Qb\hookrightarrow\coef$ when comparing Hecke operators.
We will also use the conjugate Hecke systems for the
other embeddings of $A$, the Hecke field of $f$.
Write $L(f/K,s)=L(f,s)L(f_D,s)$, and for the Petersson
norm of \cite[Ch.~IV]{GZ} put
\begin{equation}\label{beta}
 B_f=\frac{(2k-2)!\sqrt{|D|}}{2^{4k-1}\pi^{2k}}\,
                        \frac{L'(f/K,k)}{(f,f)} .
\end{equation}
Use the conductor-one orbit $C$ of Heegner cycles
of Section~\ref{cycles}, with all lifts at one fixed
fine level for all the embeddings. Write $\AJ(C)$
for its dyadic Abel--Jacobi class over $K$.

\begin{theorem}\label{arch}
Assume the flag calculus and comparison at a point of
\cite[\S\S5.1--5.3, Theorems 5.2 and 5.5]{O}
for the systems described below.
If $\AJ(C)$ has nonzero projection at every embedding
of $A$ into $\coef$ on the corresponding central
representation of $f$, then $B_f\ne0$ and
\[
                     \ord_{s=k} L(f/K,s)=1 .
\]
\end{theorem}

We first identify $B_f$ up to a nonzero algebraic scale
and an algebraic linear combination of real logarithms of
primes with a sum of real biextension heights. All Green
pairings will have disjoint supports. We then use the
Hecke trace and one rational Betti row to show that
the resulting combination cannot vanish. We construct
this row using a common Frobenius splitting.

\section{The levels and the cycles}\label{cycles}

Use the $a,n,h$ and variety $X=\widetilde X$ of
Section~\ref{cycle}. To specify the correspondences,
take the full level $M\ge3$, divisible by $N$, prime to $D$, sufficiently
divisible for a smooth projective Kuga--Sato variety $X$.
Take the usual desingularization of the $n$-fold elliptic
power, using all Weil-pairing components, over $\Q$.
On the open modular curve the fibre is $E_z^n$.
Use the signed projector of Scholl \cite{Sch}, trivial on the
level translations, odd in each coordinate, alternating
on the permutations. Include the average over additional
markings preserving the cyclic level. Denote the resulting
self-adjoint projector by $e$. We use it on representatives
by taking the indicated finite averages.

Write $H=eH^h(X)(k)$ in the Betti, de Rham and \'etale
realizations. The signed part of the compact cohomology
occurs only in degree $h$ and gives the parabolic cohomology
of $\Sym^n$ at cyclic level. On unions of smooth fibres
stable under the averages only degree $n$ survives.
The first assertion is the Kuga--Sato realization of
\cite[\S1.2]{Sch}, followed by level invariants. The second
follows from K\"unneth. Permuting the odd factors accounts
for the symmetric power. The cup product on the middle gives
a perfect alternating pairing
\[
                    H\otimes H\longrightarrow\Q(1)
\]
since $2k-h=1$. On $H_2=H_{\et}\otimes\coef$ we have the
semisimple sum of cusp form representations with the
multiplicities of their level spaces. At exact level the
good Hecke system of $f$ occurs once, on $V$. The good
classical $T_p$ are self-adjoint since the character is trivial.
Thus the good Hecke projection $\PPf$ is orthogonal and
the pairing is perfect on $V$. We give the precise
polynomial used below.

Use the chosen ideal $\mathfrak n\subset\OO_K$ of norm $N$ with
cyclic quotient. Write $z_A$ for the point of $X_0(N)$
given by $\C/\mathfrak a$ and
$\mathfrak n^{-1}\mathfrak a/\mathfrak a$,
where $A=[\mathfrak a]\in\Cl(K)$. At any lift to the
fine level take the graph of $\sqrt D$ in two elliptic
coordinates, subtracting $E_z\times0+|D|(0\times E_z)$.
Take the exterior product of $a$ copies, push to $X$
and apply $e$. Let $C$ be the sum for all $A$ and all
lifts. Here and until the end of this part $C$ denotes
the unnormalized sum, the cycle of Section~\ref{cycle}
multiplied by the constant number of lifts. This integer
is nonzero. We write $\AJ$ for the same dyadic
Abel--Jacobi map after scalar extension. The common CM type and
the entire orbit make this cycle defined over $K$.
It is homologically trivial on $X$, by the vanishing of
signed cohomology in degree $h+1$. Its dyadic Abel--Jacobi
class thus belongs to $H^1(K,H_2)$. All of these cycles
are supported on smooth fibres.

For squarefree $m$ with $(m,MD)=1$ use the classical correspondence
$T_m$ of degree-$m$ isogenies, transporting the full marking
and acting on cycles by the isogeny in every elliptic
coordinate. Reapply the projector. These are algebraic
correspondences over $\Q$. One may close the graphs over
the modular curves, since over a cusp both ends are cusps
and no term at the boundary meets our cycles. On the
parabolic summand the classical normalization can also
be checked on a holomorphic differential
$f(z)\,\dd z\wedge\dd u_1\wedge\cdots\wedge\dd u_n$.
At $p\nmid M$ the pullback and sum over the targets gives
\[
           p^{n+1}f(pz)+p^{-1}\sum_{j\bmod p} f((z+j)/p).
\]
Indeed the respective maps on the elliptic coordinates
are multiplication by $p$ and the identity. The adjoint
acts with the same eigenvalues. Products at distinct
primes give $T_m$. This also verifies the normalization
against the action on fibre classes in
Section~\ref{green}. Functoriality gives
$\AJ(T_m C)=T_m\AJ(C)$.

Let $c$ denote complex conjugation. If $m$ contains a
prime $\ell$ inert in $K$, then the fibres supporting
$T_m C$ or $T_m cC$ are disjoint from those supporting
$C$ or $cC$. The order at $\ell$ acquires conductor
$\ell$ since there is no line stable under
$\OO_K/\ell\OO_K$ in the $\ell$-torsion. Isogenies of
degree prime to $\ell$ preserve the local order.
Also, writing $r_A(m)$ for the number of integral ideals
of norm $m$ in $A$, we have
\begin{equation}\label{none}
                     r_A(m)=0\qquad\text{for all }A,
\end{equation}
since the valuation of a norm at $\ell$ is even.
\section{The Green function at disjoint fibres}\label{green}

Use $\ddc=\ii\pr\br/(2\pi)$, so that
$\ddc\log|z|^2=\delta_0$. For disjoint homologically
trivial cycles supported on distinct fibres put
\[
     \HA(Z,W)=\int_W g_Z,\qquad \ddc g_Z=\delta_Z ,
\]
where $g_Z$ is a real Green current smooth off the support.
It exists by K\"ahler theory. For example apply the
$\pr\br$ lemma with the Green operator on the compact
manifold, which is smooth off the diagonal. Two such
choices differ by a $\pr\br$-closed current. On a compact
K\"ahler manifold the resulting class modulo images of
$\pr$ and $\br$ is represented by a harmonic form, so
pairing with a null-homologous $W$ gives zero. Equivalently
use the Green pairing of \cite[pp.~6--7]{BGP} with a fixed
sign change. In particular the pairing is symmetric and
is unchanged on simultaneously conjugating the two cycles.
For the latter assertion, pullback by conjugation on
currents of integration of codimension $k$ contributes
$(-1)^k$, the interchange of $\pr,\br$ contributes $-1$,
and the orientation of the complex dimension-$a$ cycle
of integration contributes $(-1)^a$.

For $z,w\in\HH$ let
\[
 g_k(z,w)=-2 Q_{k-1}\left(1+\frac{|z-w|^2}
                          {2\Im z\Im w}\right),\qquad
 \Gk(z,w)=\sum_{\gamma\in\Gamma_0(N)/\{\pm1\}}g_k(z,\gamma w).
\]
Here $Q_{k-1}$ is the real Legendre function of the second
kind on $(1,\infty)$ as in \cite[Ch.~II]{GZ}.
Write $\Gk^m(z,w)$ for the sum over $T_m$ in the
second variable, \cite[II, (2.24)]{GZ}. The following
is the disjoint case of the archimedean calculation of
\cite[Propositions 3.4.1 and 4.1.2, \S4.3]{Z}.
We give the calculation to identify the power of $m$
and the meaning of the constant on a full lift.

\begin{lemma}\label{archgreen}
For squarefree $m$ prime to $MD$ and divisible by an
inert prime, there is a single $b\in\Q^\times$ with
\begin{equation}\label{greenid}
       \HA(C,T_m C)=b\,m^{k-1}\sum_{A,B\in\Cl(K)}
                                          \Gk^m(z_A,z_B).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Fibre classes.}
On the upper half-plane put $z=x+\ii y$, $q_0=z-\bar z$.
Use real fibre coordinates $s_i,t_i$ modulo $\Z$, so that
$u_i=s_i+zt_i$. Set
\[
 \alpha_i=\dd s_i+z\dd t_i=\dd u_i-t_i\dd z,\qquad
 S_j=\sum_{\#I=j}\beta_1^I\wedge\cdots\wedge\beta_n^I ,
 \qquad
 \beta_i^I=\begin{cases}
              \alpha_i&i\in I,\\
              \bar\alpha_i&i\notin I .
            \end{cases}
\]
These $\alpha_i$ have type $(1,0)$. The middle tensor
$q_0^{-a}S_a$ is invariant under the modular change of
frame. Its constant multiple $\Omega_z$ will be fixed
by the fibre class of $C$ at each marked point.

Indeed, the mixed class of the graph at a CM fibre is
a fixed nonzero multiple of
\[
          \frac{\sqrt D}{q_0}
          (\alpha_1\wedge\bar\alpha_2+
                      \bar\alpha_1\wedge\alpha_2).
\]
This follows by pairing with the two cross terms,
using $\int_E\alpha\wedge\bar\alpha=-q_0$ and the
eigenvalues $\sqrt D,-\sqrt D$ of pullback on those
two lines. The axis classes are removed.
After the $a$-fold product and signed averaging the
result is a fixed nonzero multiple of $q_0^{-a}S_a$.
The wedge signs in permuting the slots cancel the signs
in the projector. Thus we take $\Omega_z$ equal to this
real, translation-invariant representative, extended to
every fibre by the displayed formula. Its self-pairing is
a constant $I\in\Q^\times$. Only complementary words
pair and all such pairings have the same nonzero sign
and value. Rationality follows also from the class on
one CM fibre.

For any isogeny $\varphi:E_z\to E_w$ of degree $m$,
the pullback of $\Omega_w$ by the product is
$m^a\Omega_z$, since pullback on each normalized
holomorphic and antiholomorphic pair contributes
$m$ by the polarization. Pushforward contributes the
same power since the total degree is $m^{2a}$.
This applies to the transported classes whether or not
the target has maximal CM order.

\emph{The scalar equation.}
Average $g_C$ on each fibre of the open family over
the real translation torus. On a simply connected base
chart, translations by constant $(s_i,t_i)$ are
holomorphic, so this operation commutes with $\pr,\br$,
including on currents. Use also the signed finite
projection, choosing $g_C$ in its image. Oddness in
every elliptic coordinate and degree $n$ require
one differential per coordinate, with no base factors
in the real frame. Type $(a,a)$ and the permutation
sign then leave precisely
\[
                            F(z)\Omega_z
\]
for a scalar distribution $F$. These computations may
be made with distribution coefficients by integrating
against smooth test forms in the product trivialization.
The source averages to the sum of the point currents
in the base times $\Omega_z$. The multiplicity at each
lift is one. In particular all markings are included.

With differentiations in the full family we have
\[
 \pr\Omega_z=(a+1)c_0 q_0^{-a-1}\dd\bar z\wedge S_{a+1},
 \qquad
 \br\Omega_z=-(a+1)c_0 q_0^{-a-1}\dd z\wedge S_{a-1}
\]
where $\Omega_z=c_0 q_0^{-a}S_a$. In fact
$\dd\alpha_i=q_0^{-1}\dd z\wedge(\alpha_i-\bar\alpha_i)$
and likewise for the conjugate. The diagonal terms
cancel the derivative of $q_0^{-a}$. Consequently
\[
 \pr\br(F\Omega_z)=
    \left(F_{z\bar z}+\frac{a(a+1)}{q_0^2}F\right)
            \dd z\wedge\dd\bar z\wedge\Omega_z .
\]
For example, the $\dd\bar z$ term in $\pr S_{a-1}$
is $a\,q_0^{-1}\dd\bar z\wedge S_a$, and the first
derivatives of $F$ multiplying the two off-diagonal
terms give repeated base differentials. Thus the
operator off the points is
$4y^2\pr_z\pr_{\bar z}-k(k-1)$ with point sources
normalized by $\ddc\log|z|^2=\delta_0$.

\emph{Growth and uniqueness.}
The Legendre equation and the logarithmic singularity
of $-2Q_{k-1}$, cf.\ \cite[II, \S2 and IV, (5.7)]{GZ},
show that $\sum_A\Gk(z,z_A)$ solves that same equation
on pulling back to the fine curve, including the point
sources. The points have no elliptic stabilizer since
$D<-4$. To see convergence and decay at a cusp,
move the cusp to infinity and bound by the full modular
sum in absolute value. For a fixed $w$, the heights $v$
of its images modulo translations satisfy
$\sum v^k<\infty$, by summing
$(\Im w)^k/|cw+d|^{2k}$ over primitive bottom rows.
For $y$ large, a row with real coordinate $u$ contributes
at most a constant times
\[
            \sum_{r\in\Z}\frac{(yv)^k}
                        {((x-u-r)^2+y^2)^k}
                              \ll_k y^{1-k}v^k .
\]
Here we used $Q_{k-1}(t)=O_k(t^{-k})$ away from $1$.
This argument also gives local uniform convergence off
the singularities, treating the finitely many nearby
terms separately. The equation passes to distributions.

The scalar $F$ is bounded at the cusps. To see this,
on any smooth fibre away from the chosen points one has
\[
                  I F(z)=\int_{E_z^n}g_C\wedge\Omega_z .
\]
Indeed the second factor is translation invariant. Choose
a smooth K\"ahler form $\kappa$ on the compact $X$.
Near the cusps $g_C$ is smooth, bounded in the metric of
$\kappa$. On a smooth fibre put
$\rho_z=\ii\sum_i\dd u_i\wedge\dd\bar u_i/(2y)$.
The tensor $\Omega_z$ is bounded in the metric of
$\rho_z$ by its formula. Hence
\[
     \left|\int_{E_z^n}g_C\wedge\Omega_z\right|
                   \le C_1\int_{E_z^n}\kappa^a\wedge\rho_z^a .
\]
For the pointwise inequality diagonalize $\kappa$
relative to $\rho_z$. In a unitary frame a minor with
index sets $I_1,I_2$ of size $a$ costs at most the
geometric mean of the two products of eigenvalues,
bounded by their arithmetic mean. The sum is controlled
by the indicated mixed volume. This volume is constant
on a connected open base component because both classes
are flat on the fibres, the latter being the product
polarization. Thus no estimate on a model over the
integers is needed.

The difference of the two solutions is smooth on the
open curve by elliptic regularity, including across the
sources. It is bounded near each cusp and in $L^2$ by
finite hyperbolic volume. A positive eigenvalue $k(k-1)$
for the nonpositive hyperbolic Laplacian is impossible.
Indeed, testing against the solution times a squared
compact cutoff bounds $k(k-1)$ times its cutoff squared
norm by the integral of its square times the squared
gradient of the cutoff. Take cutoffs increasing to one
with gradients uniformly tending to zero on the complete
surface. Thus $F(z)=\sum_A\Gk(z,z_A)$.

\emph{Evaluation.}
On a disjoint fibre $g_C$ is $\pr\br$-closed.
In integrating against the target cycle we may replace
its current by the invariant representative of the fibre
class, by the $\pr\br$ lemma on that abelian variety.
Each target of a degree-$m$ isogeny hence contributes
$m^a I F(z)$ at its base point $z$. The isogenies
transport full markings bijectively since $(m,M)=1$.
Summing over the markings contributes a fixed degree,
since the units of the CM orders are $\{\pm1\}$.
The resulting sum over targets is exactly the Hecke
sum of the Green function, giving \eqref{greenid}.
\end{proof}
\section{The analytic kernel at the same indices}\label{analytic}

We now use the analytic part of Gross--Zagier.
Let $\Phi_A$ be the cusp form of \cite[IV, Theorem (5.8) and V, Theorem (4.1)]{GZ}
for the ideal class $A$, and $\Phi=\sum_A\Phi_A$.
Write $a_m(g)$ for the classical Fourier coefficient of $g$.
With the Petersson product linear in its first variable,
\begin{equation}\label{scalar}
               (f,\Phi)=B_f(f,f),\qquad L(f/K,k)=0 .
\end{equation}
In fact the classical Rankin series in \cite[IV, (0.1)]{GZ}
uses the Dirichlet factor away from $N$ at $2s-2k+1$.
Summing over $A$ gives precisely $L(f/K,s)$ by
\cite[IV, (0.3)--(0.4)]{GZ} with trivial class character.
At a split level prime $p$ the ideal counts are $r(p^j)=j+1$,
with $r=\sum_A r_A$, and the newform coefficients there are
$a_{p^j}(f)=a_p(f)^j$ for $j>0$. This gives the product of
the two identical local factors, also for $p^2\mid N$.
The hypotheses in the analytic formula are $k>1$ and
$\chi_D(N)=1$, with $(D,N)=1$. Both equalities in
\eqref{scalar} follow from that formula. All coefficients
of $\Phi$ and of $f$ are real, so the same scalar occurs
when projecting $\Phi$ onto $f$.

Put $\Lambda_{\log}=\sum_p\Qb\log p$, with finite sums.
For the indices of Lemma~\ref{archgreen} we claim
\begin{equation}\label{logcoeff}
            \HA(C,T_m C)-b m_0\,a_m(\Phi)\in\Lambda_{\log},
                       \qquad m_0=(|\OO_K^\times|/2)^2=1.
\end{equation}
The restriction on $m$ lets us use the unregularized
Green function in the coefficient identity.

Write $d_K=|D|$, $P_{k-1}$ for the Legendre polynomial,
and set
\[
  \gamma^m(A)=
    \sum_{A_1 A_2^{-1}=A}\Gk^m(z_{A_1},z_{A_2}).
\]
The definitions of the Green sums and of this class sum
are \cite[II, (2.24) and (3.3)]{GZ}. For the present
indices the CM points are disjoint from their Hecke
images, so no value at a singularity occurs. We have
$k>1$ and every prime of $N$ splits, which is condition
(3.1) of Chapter V. Apply the combined coefficient
identity \cite[V, Theorem (4.1), equation (4.2)]{GZ}
with $u^2=m_0$. Its term proportional to
$r_A(m)\log(N/m)$ vanishes by \eqref{none}. Thus
\begin{equation}\label{finitearch}
 \begin{split}
 a_m(\Phi_A)-m^{k-1}\gamma^m(A)/m_0
       =-m^{k-1}\!\!\sum_{0<j\le md_K/N}
      \sigma'_A(j)r_A(md_K-Nj)
                 P_{k-1}\left(1-\frac{2Nj}{md_K}\right).
 \end{split}
\end{equation}
At an endpoint use the convention $r_A(0)=1/|\OO_K^\times|$.
The factors $\sigma'_A(j)$ are sums over divisors of $j$
with coefficients $0,\pm1$ multiplying $\log(j/d^2)$
for $d\mid j$, by \cite[IV, Proposition (4.5)]{GZ}.
Hence \eqref{finitearch} lies in $\Lambda_{\log}$.
Summing over $A$ now gives \eqref{logcoeff} by
\eqref{greenid}. All these identities are complex
identities with no omitted finite-intersection hypothesis.
\section{Projection using squarefree indices}\label{projection}\label{h-support}

The restriction $V|_{G_K}$ is absolutely irreducible.
In fact $V$ is absolutely irreducible over $G_\Q$.
A self-twist by $\chi_D$ is impossible, since at an
odd prime of $D$ the original representation is unramified
and its twist is ramified. If the restriction had a
stable line, its conjugate would give the complementary
line and changing sign on one of the two lines would
intertwine $V$ with its quadratic twist. This also
explains why a CM newform is allowed here.

Choose an inert $\ell\nmid MD$ with $a_\ell(f)\ne0$.
Otherwise the two twists would agree at almost all primes,
giving the excluded isomorphism by Frobenius density.
For every good Hecke system $\lambda$ on
$S_{2k}(\Gamma_0(N))$ different from that of $f$,
choose a \emph{different} prime $p_\lambda\nmid MD\ell$
at which the systems differ. This is possible by strong
multiplicity one. On this space and on $H$ use
\[
  \PPf=\prod_{\lambda}
        \frac{T_{p_\lambda}-\lambda(T_{p_\lambda})}
        {a_{p_\lambda}(f)-\lambda(T_{p_\lambda})},
 \qquad
       T_\ell\PPf=\sum_m b_m T_m .
\]
There are finitely many systems, including all old systems
and the distinct coefficient embeddings. The eigenvalues
are real algebraic. Every nonzero term in the expansion
has a squarefree index of the required kind because we
chose distinct primes. The polynomials act on the
Galois realization at the fixed embedding of their
coefficients. In that realization the second operator
acts as $a_\ell(f)\PPf$.

Since $a_1(T_m\Phi)=a_m(\Phi)$ and $\PPf\Phi=B_f f$,
equations \eqref{scalar} and \eqref{logcoeff} yield
\begin{equation}\label{archprojection}
   \sum_m b_m \HA(C,T_m C)
              =b m_0 a_\ell(f) B_f + \lambda_0,\qquad
                       \lambda_0\in\Lambda_{\log}.
\end{equation}
This projection requires no decomposition of a Chow
group or of a height quotient.

For $\sigma\in\{+1,-1\}$ take
\[
                 Z_\sigma=C+\sigma cC,\qquad
                 W_{\sigma m}=T_m Z_\sigma .
\]
Their supports are still disjoint across the two
sides, including when the two orientations coincide.
Both cycles transform by $\sigma$ under $c$. Define
\[
                  R=\sum_{\sigma,m}b_m
                                \HA(Z_\sigma,W_{\sigma m}).
\]
The cross terms cancel by bilinearity. The two
remaining pairings agree by simultaneous conjugation.
The two consequences we will use are therefore
\begin{align}
     R &=4 b m_0 a_\ell(f) B_f+4\lambda_0,\label{archsum}\\
   \sum_m b_m\AJ(W_{\sigma m})
        &=a_\ell(f)\PPf\AJ(Z_\sigma)
                    \quad\text{in }H^1(K,H_2).
                                                \label{rowsum}
\end{align}
The first equation is in $\C$, the second in dyadic
cohomology. We will vary the sum of heights, retaining
both signs. Knowing only that one of the two projected
classes is nonzero does not by itself exclude cancellation
in $R$.
\section{Simultaneous relative cohomology}\label{pairs}

We spell out the period argument with the two signs.
Take $A_0$ to be the union of the full fibres over the
two initial orbits, and $A_1$ the union for all the
Hecke images used above. Include all markings. These
are disjoint smooth divisors on $X$, defined over $\Q$
as unions. Put $U=X\setminus A_0$. In every realization the following
sequences are exact.
\begin{align*}
 0\to H\to eH^h(U)(k)&\to eH^n(A_0)(a)\to0,\\
 0\to eH^n(A_1)(k)\to eH^h(U,A_1)(k)
                          &\to eH^h(U)(k)\to0 .
\end{align*}
For the first use localization and the concentration
statements in Section~\ref{cycles}. For the second use
the relative sequence and $eH^n(U)=0$, again by
localization.

Write $E_\sigma$ for the rational Artin line having
trivial action on $G_K$ and value $\sigma$ on $c$.
For the pair $Z_\sigma,W_{\sigma m}$ pull the first
sequence back on the right by the fibre class of
$Z_\sigma$, mapping $E_\sigma$ into $eH^n(A_0)(a)$.
Use this pullback also in the second sequence and
push out its left end by
\[
              v\longmapsto\tr_{A_1}(v\cup[W_{\sigma m}])
                         \quad\text{to } E_\sigma(1).
\]
The trace sums over all components. These maps are
defined with the stated characters by the transformation
of the cycles, and $k+a-n=1$. Over $K$ one may simply
use the trivial line in place of $E_\sigma$. Use the
actual pullback and pushout even if a map is zero.
Write $M_{\sigma m}$ for the result, with graded pieces
in descending order
\[
                      E_\sigma,\quad H,\quad E_\sigma(1).
\]
The extension of the top by the middle is independent
of $m$ for each sign.

Here are the two interpretations of this system.
\begin{enumerate}[leftmargin=*]
\item Over $K$ the upper extension in \'etale cohomology
has class $\AJ(Z_\sigma)$. The lower one has class
$\AJ(W_{\sigma m})$ after identifying $H$ with $H^\vee(1)$.
Each assertion allows a common cone sign. For the first,
lift the fibre class through the residue map and take
Galois differences. This is the first Hochschild--Serre
edge of the Gysin pushforward of that class. In cochains
one takes a null cochain of the geometric Gysin image
and forms its Galois difference modulo boundaries.
This computes the cycle edge since only degree $n$
on the signed fibres survives. For the second restrict
the relative sequence to $H$, giving the construction
on $(X,A_1)$ dual by Poincar\'e duality to the residue
construction for $A_1$. These identifications are
functorial for the finite averages and for Hecke
correspondences.
\item In mixed Hodge structures the real biextension
height is $\HA(Z_\sigma,W_{\sigma m})$ up to a common
rational factor of sign and degree convention.
For Hain's description see \cite[Propositions 3.3.2
and 3.3.12]{H} or \cite[pp.~6--7]{BGP}. We recall
why the relative group above can be used.
Hain uses the complement of the support of the first
cycle relative to the support of the second, with
the residue vector and integration on the second
cycle. Their signed representatives have stable
supports under the projector group. Projecting
preserves the oriented top and bottom, so it
preserves the real splitting obstruction by
functoriality. With $Z=Z_\sigma$ and $W=W_{\sigma m}$,
restrict both relative groups to $(U,|W|)$.
The residue maps to the full fibre class by the
Gysin composition. The integral on $|W|$ after
restriction from $A_1$ is the displayed trace.
Semi-purity gives $H^j_{|Z|}(X)=0$ for $j<2k$ and
$\dim |W|\le a$ gives $H^h(|W|)=0$. Consequently
after pullback and pushout the arrows are isomorphisms
on the signed middle as well as on the oriented
ends. Rational coefficients are handled by clearing
denominators and bilinearity. This also works on a
disconnected variety by adding the evaluations in the
bottom line.
\end{enumerate}

Take the direct sum of all these systems together with
$H$, both Artin lines, $\Q(1)$, $\Q(-1)$ and the
Kummer pairs $H^1(\mathbb G_m,\{1,p\})$ for any
finite list of primes we will need. Over $K$ this is
a compatibly presented system for \cite[\S\S5.3 and 8.1]{O}.
Indeed every pair used to present it is smooth with
smooth divisor, with disjoint components allowed.
Purity, rational projectors, trace, algebraic cycle
classes, pullbacks and pushouts give compatible maps
and subquotients. The extra Artin lines become trivial
over $K$. Keep the action of $G_\Q$ on the dyadic
direct sum, using the signed descents above.
\section{A test for one rational row}\label{rowsec}

Take a system $U$ over a number field as in \cite[\S5.3]{O}.
Thus its rational Betti and algebraic de Rham realizations are
presented compatibly with its dyadic realization by the indicated
geometric operations. Denote de Rham to Betti comparison by
$\CCP$, the inverse of $c_U$ in that paper. In Betti coordinates
write $\Gamma$ for the dyadic Galois image.

\begin{lemma}\label{row}
Let $e,h$ be rational Betti rows and $v$ an algebraic de Rham
vector. Assume that over every further finite extension, with
image $\Gamma'$, one has
\[
                 h\in\Span_{\Qt}\{eg:g\in\Gamma'\}.
\]
Under the flag hypotheses of Theorem~\ref{arch},
\[
                e\CCP v=0\quad\Longrightarrow\quad h\CCP v=0.
\]
\end{lemma}

We adapt the packet argument of \cite[Proposition 7.1 and
proof of Theorem 7.3]{O}. The change is in the lower bound.
We use only the one rational hyperplane $\ker h$, completing
it by integral columns. The full arithmetic quotient in this
argument can therefore be defined over $\Qt$ alone.

\paragraph{Inputs for the proof.}
We recall the rules of \cite[\S\S5.1--5.3]{O} that enter the
argument. They specify all the measurements used below. For a
large parameter $l$ (denoted by $k$ there) and a fixed band
$[-R,R]$, a rank $u$ lattice gives two copies of its reduction
modulo $2^b$, where $b$ counts the binary digits in the band.
A subband gives the same construction with its own number of
digits. The digit spacing is $\log 2/\log l$. All linear maps
act on both copies. A \emph{state} below means one of the objects
of the limiting order there. The rules are as follows.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item A state $X$ has a size $\sz X$. A subgroup and quotient
give residues whose sizes add. Projection gives the pushforward
$\pi_! X$, inclusion gives the restriction, and the order is
preserved by both. Pushforwards compose. A map is an arrow
$X\to Y$ exactly when its pushforward of $X$ is at most $Y$.
An arrow factoring through a subgroup gives an arrow into the
restricted state. An injection preserves size under pushforward.
All operations here are on the finite reductions and interpreted
in the limit.
\item If $X_J$ are the grades on a fixed subdivision into bands,
their sizes add to $\sz X$. For a row $u$ write $u_J$ for its
reduction on $J$. The rules (5.1)--(5.2) of \cite{O} give
\begin{align*}
  \sz X&\le\sum_i\sz (u_i)_!X
              &&\text{if the joint kernel has bounded order},\\
  \sum_J\sz (u_J)_!X_J&\le\sz u_!X .
\end{align*}
The first rule also applies on each subband. The second allows
a kernel at full precision even when ranks drop on reduction.
\item For a weighted space and two filtrations, active $F$ and
dormant $G$, write $L(U,F;G)$ for the state of
\cite[Theorem 5.2]{O}. Here the weights are integral with rational
weight filtration. On a sufficiently large band its size is
\[
       2R\dim U-\wt(U)+2\eta H(F)+2(1-\eta)H(G),
\qquad H(F)=\sum_i i\dim\gr_F^i ,
\]
where $\wt$ is the sum of weights with multiplicities. The common
$\eta$ for a given grid is in $[\eta_0,1]$ with $\eta_0>0$
depending only on the comparison exponents. Fixed integral maps
respecting weights and both flags give arrows. Along a fixed rational
subspace with fixed adapted frames the quotient residue is computed
by the induced flags, provided the dormant frame in moving
coordinates also satisfies the bound of \cite[Theorem 5.2(4)]{O}.
We use this formula only for a single weight, constant dormant flag
and fixed rational hyperplane.
\item For a system at a point the active flag may be any algebraic
de Rham flag, transported by $\CCP$. The dormant flag is Hodge.
Theorem 5.5 of \cite{O} compares a fixed finite list of sizes of
expressions in these states formed by the permitted finite group
operations. With the hypotheses on packets of embeddings and
transport there, it gives simultaneous equalities of limiting sizes
at selected embeddings. The grids and $\eta$ may differ between
packets. Arbitrary subgroups and homomorphisms at finite precision
may enter the operations when transported as prescribed.
\end{enumerate}
\section{The dyadic quotient}

\begin{proof}[Proof of Lemma~\ref{row}]
Suppose $e\CCP v=0$ and $h\CCP v\ne0$. The span
hypothesis implies $e\ne0$. On a fixed lattice $\Lambda$
make $e$ integral and $h$ primitive integral by scaling. Write
$u=\dim U$. Fix exponents $0<\alpha<1$ and
$\max(7/10,(1+\alpha)/2)<\beta_-<\beta_+<1$ for the comparison
and take its lower bound $\eta_0(\beta_+)$. Bound the absolute values
of the weights and Hodge indices by $a$. Choose an integer $n$ with
\[
                              2\eta_0 n>6au.
\]
Use the algebraic de Rham flag having the whole space at step zero,
the line of $v$ in steps $1,\ldots,n$, and zero at step $n+1$.
Transversality is automatic at a point. Make the fixed finite
extension for the flag, the lattice and the comparison of
\cite[Theorem 5.5]{O}. At all embeddings considered below the
complex data in the chosen Betti marking are the same. The
arithmetic instructions will change.

Write $\Gamma'$ for the resulting arithmetic image and put
\[
       K_2=\bigcap_{g\in\Gamma'}\ker(eg)\subset\Lambda\otimes\Qt,
 \qquad
       \pi:\Lambda\otimes\Zt\twoheadrightarrow
                   Q=(\Lambda\otimes\Zt)/(K_2\cap(\Lambda\otimes\Zt)).
\]
The quotient is free of rank $1\le q\le u$ and the kernel is
stable. We have $h=\bar h\pi$ with $\bar h$ surjective over
$\Zt$. Choose $q$ translates $e_i=eg_i$ independent on $Q$,
and use a bar for rows on the quotient. Their joint kernel on
each reduction of $Q$ has bounded order by the nonzero fixed
determinant. This assertion applies on both copies together.

\paragraph{Upper bound.}
Use a band $[-R,R]$ large enough for the flag states here, including
the auxiliary ones below. Let $X$ be the full state with the
transported line flag and the dormant Hodge flag. Form $Y=\pi_!X$
on the full band, then take its grades $Y_J$. This is a finite
quotient operation using the reduction of the saturated lattice
at the required precision. We do not apply a formula for an
induced complex flag on $Q$.

Take $\epsilon>0$ with $\epsilon u^2<\alpha$ and mark the arithmetic
basis to $m=\lfloor\epsilon\log_2 l\rfloor$ digits. The original
marking and its translates by the $g_i$ specify packets of embeddings
by restriction to the field of this marking, as in the proof of
\cite[Proposition 7.1]{O}. Each has mass at least
$2^{-mu^2}/[E_0:\Q]$ for the fixed field $E_0$ after spreading.
The height is bounded and $l^{\alpha-\epsilon u^2}$ grows
faster than $\log l$, so (5.4) of \cite{O} holds. Adjoin further
finite data as necessary, taking all lifts of each packet. This
leaves the masses unchanged. Subdivide the band into a fixed number
greater than $2R/\epsilon$ of nearly equal subbands $J$.
Each then has at most $m$ digits for large $l$.

Prescribe the measurements
$\sz(\bar e_{i,J})_!Y_J$ in packet zero, transported arithmetically.
The stable kernel specifies the full quotient at every depth,
including depths greater than $m$. It is enough to transport the
kernel, since the quotient may use its induced identification.
On each $J$ transport to packet $i$ is given by $g_i$ at the
precision needed for the row, so that $\bar e_i$ becomes $\bar e$.
This also shows independence of the choice of a lift inside a
packet. Repeated packets can be identified. Apply
\cite[Theorem 5.5]{O} to this finite list at once. Using subscripts
in parentheses for the resulting choices, we obtain
\[
\begin{split}
   \sz Y_{(0)}
   &\le \sum_{i,J}\sz(\bar e_{i,J})_!Y_{(0),J}
     =\sum_{i,J}\sz(\bar e_J)_!Y_{(i),J} \\
   &\le \sum_i\sz\bar e_!Y_{(i)}
      = \sum_i\sz e_!X_{(i)} \le (2R+3a)q.
\end{split}
\]
The first and third steps use (ii). For the last step map by $e$
to a single coordinate of weight $-a$ with active index $0$ and
dormant index $a$. The map respects both flags because $e\CCP v=0$.
The upper bound follows from (iii).

\paragraph{Lower bound without descent.}
In packet zero grade $Y$ along $\ker\bar h$. The quotient grade is
$h_! X$. Put weight $a$ everywhere on the original lattice, keep
the line flag and put the dormant flag entirely at $-a$. This
auxiliary state maps into $X$ by the identity. Its quotient by
$\ker h$ is computed by (iii). Indeed $h$ is rational, the active
line is transverse to this hyperplane, and all frames can be fixed.
For the single weight the change to moving coordinates is
scalar. Rescaling by this common scalar gives an adapted
dormant frame fixed in moving coordinates, with bounded
matrix and inverse as required by (iii). The surviving line has index $n$, so
\[
                   \sz h_!X\ge 2R-3a+2\eta_0 n .
\]

For the other grade choose $q-1$ fixed integral columns of
$\ker h$ projecting to a $\Zt$-basis of $\ker\bar h$.
Such columns exist because the integral kernel of a primitive
row spans its dyadic kernel, which surjects onto $\ker\bar h$.
Select columns independent modulo two from an integral basis.
Give their source lattice weight $a$, active index zero and
dormant index $-a$. This gives an arrow to $X$, then to $Y$.
It factors through the subgroup grade and there is injective
on every reduction. By (i) and (iii) this grade has size at
least $(q-1)(2R-3a)$. For $q=1$ the assertion is empty.
Adding gives
\[
        (2R-3a)q+2\eta_0 n\le\sz Y_{(0)}\le (2R+3a)q,
\]
contrary to the choice of $n$. This proves the lemma.
\end{proof}

Rationality is used for one row in this lower bound. No
rationality of $K_2$, or of the span of all the $e_i$, entered
either estimate.
\section{A common denominator for two signs}\label{denominator}

We apply this test to the periods of
Section~\ref{pairs}. Write $\dim H=2d$. For each
sign take the fibre product $M_\sigma$ of the
$M_{\sigma m}$ over their common upper extension.
The objects come from the same pair by changing the evaluation on
the second cycle. The common quotient keeps its top and middle.
The fibre product has graded pieces, listed from top to bottom,
\[
               E_\sigma,\qquad H,\qquad
                          \bigoplus_m E_\sigma(1).
\]
Here $E_\sigma$ is the Artin line with conjugation $\sigma$,
trivial over $K$. All constructions can be presented over $K$
while the dyadic spaces keep the indicated rational Galois action.
The fibre product is a kernel of differences on finite sums, so
it is also compatibly presented. Each factor is recovered by
killing the other bottom lines.

Choose a rational splitting of the Betti weight filtration
equivariant for the involution $J$ of real conjugation, by averaging.
Write the resulting coordinates as top, middle and bottoms. Orient
the top by the same generator throughout and use the compatible
Tate generators in the bottoms. On the bottoms $J$ has sign
$-\sigma$. Put $F_\sigma=\CCP F^0_{\dR} M_\sigma$. Projection
onto the top coordinate and $H^{J=-\sigma}$ gives an isomorphism
\begin{equation}\label{isom}
 F_\sigma\xrightarrow{\ \sim\ }\C\oplus H^{J=-\sigma}_{\C}.
\end{equation}
Indeed $F_\sigma$ avoids the bottoms and maps onto the top.
On $H$ the Hodge zero space and its conjugate under $J$ are
complementary. Thus it intersects both eigenspaces trivially,
each has dimension $d$ and projection is bijective.

Let $w_\sigma$ be the lift of $(1,0)$ in \eqref{isom}, with
bottom coefficients $t_{\sigma m}$. Then $\sigma Jw_\sigma$
belongs to $JF_\sigma=\overline{F_\sigma}$, agrees with $w_\sigma$
modulo the bottoms and has opposite bottom coordinates. It equals
$\overline{w_\sigma}$ by uniqueness. Projecting to each factor
gives the two matching lifts for that height. To read the height, in a single factor the common image
modulo the bottom is real and gives the real splitting
of the upper extension. Relative to a real lift, the
coefficient of the Tate generator has imaginary part
equal to that of $t_{\sigma m}$. The splitting obstruction
in \cite[\S2, Theorem 2.9]{BJS} is
$\Re(2\pi\ii\,t_{\sigma m})$. Since
$\bar t_{\sigma m}=-t_{\sigma m}$ this gives, with
the common rational normalization in Section~\ref{pairs}
and some $\kappa\in\Q^\times$,
\begin{equation}\label{height}
                 R=\kappa(2\pi\ii)\sum_m b_m
                                      (t_{+m}+t_{-m}).
\end{equation}

Choose a nonzero algebraic generator $\omega_\sigma$ of
$\bigwedge^{d+1} F^0_{\dR} M_\sigma$. On
$\bigwedge^{d+1} M_\sigma$ use the rational determinant row
$D_\sigma$ formed by the top coordinate followed by fixed
coordinates on $H^{J=-\sigma}$. Define $N_{\sigma m}$ by
replacing just the first row by bottom coordinate $m$.
Use
\[
\begin{gathered}
      W=\bigwedge^{d+1} M_+\otimes\bigwedge^{d+1}M_-,
      \qquad \omega=\omega_+\otimes\omega_-,\\
      D_0=D_+\otimes D_-,\qquad
      N_m=N_{+m}\otimes D_- + D_+\otimes N_{-m}.
\end{gathered}
\]
Cramer's rule in \eqref{isom} gives
\begin{equation}\label{cramer}
    D_0\CCP\omega=\delta\ne0,\qquad
           N_m\CCP\omega=(t_{+m}+t_{-m})\delta .
\end{equation}
In particular the same row $D_0$ works for both signs and all
indices, including a factor for which the height vanishes.
\section{The rational trace}\label{tracesec}

Write $G_{\Q}=\Gal(\Qb/\Q)$. Recall the two adjacent
extensions of Section~\ref{pairs}. The row $D_\sigma$ ignores every bottom coordinate. Put
\[
 \overline M_\sigma=M_\sigma/\textstyle\bigoplus_m E_\sigma(1),
 \qquad
 \overline W=\bigwedge^{d+1}\overline M_+
                    \otimes\bigwedge^{d+1}\overline M_-,
\]
and let $\pi:W\twoheadrightarrow\overline W$ be the quotient.
Thus $D_0=\overline D_0\pi$ for a rational row on $\overline W$.
This change of space will make the two products commute on
the whole logarithm summand. Likewise write $M_{\sigma m}$
for the quotient retaining just bottom $m$, $W_m$ for the
corresponding tensor of exterior powers and $\pi_m:W\to W_m$
for the quotient. Both $N_m$ and $D_0$ factor through $\pi_m$,
by rows which we denote by the same letters. The original
splittings induce all these splittings.

For a finite set of primes $\mathcal P$ let $\mathcal K_p$
denote the relative $H^1$ of $(\mathbb G_m,\{1,p\})$.
Our final representation is
\begin{equation}\label{sg:final}
       U=\bigoplus_m W_m(-1)
          \ \oplus\ \bigoplus_{p\in\mathcal P} \overline W\otimes\mathcal K_p .
\end{equation}
Attach the rational Tate row of period $2\pi\ii$ to $N_m$
on its summand. On each logarithm summand use $\overline D_0$
times the row integrating along the path from $1$ to $p$.
These components define a single rational Betti row $e$.
All factors such as $-4$ and algebraic coefficients will
go in the de Rham vector. Write $d_m$ for $D_0$ with the
same Tate row on summand $m$, extended by zero elsewhere.

\begin{theorem}[Finite trace calculation]\label{shift}
Assume $\AJ(C)$ has nonzero projection to $V_\tau$ in
$H_2$ for every embedding $\tau:A\hookrightarrow\coef$
as in Theorem~\ref{arch}. Set
\[
        u_m=\Tr_{A/\Q} a_m(f), \qquad h_*=\sum_m u_m d_m .
\]
In the Betti marking of $U$, for every further finite
extension $L/K$ the dyadic representation $\rho$ satisfies
\[
               h_*\in\Span_{\Qt}\{e\,\rho(g):g\in G_L\}.
\]
The conclusion holds for any finite $\mathcal P$.
\end{theorem}

Only the indicated data on the graded pieces, the two adjacent
classes and the determinant rows will enter the proof. In
particular, no formula for a top-to-bottom extension entry is
used.

\subsection{Removing the graded action}\label{sg:strip}

Given $L$, choose an open normal subgroup $\Gamma$ of
$G_\Q$ contained in $G_L$, for instance by taking a normal
closure. We work over $\coef$ until the last step. Choose
a good rational prime $p\ne2$ outside all the finite ramification
sets and let $s$ be a positive power of a geometric Frobenius
at $p$ lying in $\Gamma$. Say the power is $b$.
On each pure grade of weight $w$ all the eigenvalues of $s$
are algebraic with complex absolute value $p^{bw/2}$.
Here the weights on $M_\sigma$ are $0,-1,-2$, and on
$\mathcal K_q$ the weights are $0,2$. Choose $p$ also outside
$\mathcal P$.
The dual Tate factor in \eqref{sg:final} has weight $2$.

\begin{lemma}\label{sg:weights}
On each of these filtered spaces the primary spaces of $s$,
grouped by weight, split the filtration. The resulting splitting
is compatible with sums, tensor products, exterior powers and
filtered subquotients with their induced weights.
\end{lemma}
\begin{proof}
A primary space with eigenvalue $\lambda$ contributes to just
one graded piece, since the absolute values distinguish the
weights. Primary decomposition is exact on invariant subspaces
and quotients, by the coprime polynomial projections.
Thus the sum assigned to a weight projects isomorphically
to that grade. On tensor products the primary spaces for
$\lambda,\mu$ contribute to the primary space for $\lambda\mu$,
as follows by triangularization. All contributions to a given
product have the same sum of weights. Taking exterior quotients
or filtered subquotients gives the asserted compatibility.
This reasoning allows nilpotent parts within one weight.
\end{proof}

Write $P_w$ for the projections on the final space $U$ and put
\[
  \mathcal B_\Gamma=\Span_{\coef}\{\rho(g):g\in\Gamma\},\qquad
  \rho_0(g)=\sum_w P_w\rho(g)P_w,\qquad
  U_g=\rho(g)\rho_0(g^{-1}).
\]
The symbol $U_g$ denotes an endomorphism of $U$. The same
construction on a factor will be indicated by naming the factor.

\begin{lemma}\label{sg:inside}
For $g,t\in\Gamma$,
\[
  U_g\in\mathcal B_\Gamma,\qquad
  e(U_gU_t-U_tU_g)\in\Span_{\coef}\{e\rho(a):a\in\Gamma\}.
\]
The action of $U_g$ on \eqref{sg:final} is obtained by applying
the indicated tensor operations to the corresponding normalized
actions on the factors.
\end{lemma}
\begin{proof}
The span of the group is a unital algebra. Each $P_w$ is a
polynomial in $\rho(s)$ on $U$. In detail, choose coprime
polynomials $P,Q$ annihilating respectively the chosen block
and its complement. If $AP+BQ=1$, then $B(\rho(s))Q(\rho(s))$
is the projector. This proves both inclusions.

In the chosen splitting the diagonal blocks of a
filtration-preserving operator are the actions on the
associated graded. In particular $\rho_0(g^{-1})$ is
$\rho_0(g)^{-1}$. Taking these diagonal blocks commutes
with the tensor construction by Lemma~\ref{sg:weights}.
Indeed, every block below a diagonal strictly lowers
weight, so no product involving one can have equal total
source and target weights. This proves the last assertion.
\end{proof}

Taking the projections on the final space is essential to
this proof. Acting independently on the two signs by different
group elements would have no such justification.

\paragraph{Adjacent entries.}
For each $g$ the normalized action on $M_\sigma$ in split
coordinates is
\begin{equation}\label{sg:tri}
 (a,x,(y_m))\longmapsto
 \left(a,\,x+a v_\sigma(g),\,
       (y_m+r_{\sigma m}(g)x+z_{\sigma m}(g)a)_m\right).
\end{equation}
These adjacent entries remain unchanged when we return to
the Betti splitting over $\coef$. Indeed conjugating a
triangular matrix with identity diagonal by a change of
splitting with identity diagonal leaves both adjacent blocks
unchanged. We allow the $z_{\sigma m}$ to change.

On the underlying signed extensions we can read the column
for every $g\in G_\Q$, using the same splitting by $s$ and
dividing the original column by the action of $g$ on its
source. Hence
\begin{equation}\label{sg:coc}
 v=(v_+,v_-):G_\Q\longrightarrow
   X=H_2\oplus (H_2\otimes\chi_D),\qquad
 v(gt)=v(g)+r(g)v(t),\qquad v(s)=0 ,
\end{equation}
where $r$ is the action on $X$. In the second coordinate
the inverse source character is $\chi_D$. The formula
follows by multiplying the adjacent blocks before stripping.
The normalized operators themselves need not form a group.

For $g\in\Gamma$ the row is given by
\begin{equation}\label{sg:entry}
       r_{\sigma m}(g)x
            =\varepsilon\langle T_m v_\sigma(g),x\rangle
                  \qquad(\varepsilon=\pm1).
\end{equation}
Indeed $r_{\sigma m}$ is likewise normalized on its source
and represents the lower extension class. By Section~\ref{pairs} and Hecke functoriality
the difference of the two cocycles is a coboundary
$w-gw$ in $\operatorname{Hom}(H,E_\sigma(1))$ over $\Gamma$.
Both cocycles vanish at $s$. That Hom space has weight $-1$,
so $s$ fixes no nonzero vector in it. Thus $w=0$.
We have used $\Gamma\subset G_K$ here, where the Artin
lines are trivial.

\subsection{Separating one summand}\label{sg:separate}

\begin{lemma}\label{sg:normal}
In the coordinates \eqref{sg:coc},
\[
        V_\Gamma:=\Span_{\coef}v(\Gamma)
                     =\Span_{\coef}v(G_\Q).
\]
In particular this space is invariant under $r(G_\Q)$.
\end{lemma}
\begin{proof}
The cocycle law gives stability under $r(\Gamma)$ by
$r(g)v(t)=v(gt)-v(g)$ for $g,t\in\Gamma$. For $a\in G_\Q$
let $b=a s a^{-1}\in\Gamma$. Comparing $ba$ and $as$ gives
\[
                  (1-r(b))v(a)=v(b)\in V_\Gamma .
\]
All eigenvalues of $s$ on $X$ have weight $-1$ and $b$
is conjugate to $s$. Thus $1-r(b)$ is invertible on $X$.
Its restriction to the stable finite-dimensional space
$V_\Gamma$ is injective, hence onto. This puts $v(a)$ in
$V_\Gamma$. Apply the cocycle law once more to obtain
full invariance.
\end{proof}

We next use the determinant of the two-dimensional summands.
For a good prime $q$ write $t_q$ for a geometric Frobenius at
$q$ in the \emph{full} group. On any one of the summands,
including those with the quadratic twist, the characteristic
identity gives
\begin{equation}\label{sg:frobenius}
    T(q)=r(t_q)+q^{-1} r(t_q^{-1})
       =\Tr(r(t_q)|_{\text{summand}})\cdot 1
          \qquad\text{on that summand}.
\end{equation}
In fact its determinant is the value $q^{-1}$ of the
cyclotomic character. These operators preserve $V_\Gamma$
by Lemma~\ref{sg:normal}. We do not use $t_q$ to act separately
on one factor of $U$.

\begin{lemma}\label{sg:isolate}
For each $\tau$ there is a sign $\sigma$ such that the entire
copy of $V_\tau\otimes E_\sigma$ in $X$, with all its other
coordinates zero, is contained in $V_\Gamma$.
\end{lemma}
\begin{proof}
Over $K$ the two classes from $Z_\sigma$ sum to $2\AJ(C)$.
For at least one sign the projected upper extension does not
split over $K$. Therefore some $v(a)$ has nonzero projection
to the named summand. It is enough here that an identically
zero cocycle would split the extension.

Call this summand $S$. It has multiplicity one. Within the
same sign this follows by exact level and distinct good
systems. The other sign is excluded by ramification at an
odd prime dividing $D$, since every summand of $H_2$ is
unramified there. For each of the other summands $S_i$
choose a good prime $q_i$ where the two traces on $S,S_i$
are different. They exist by Frobenius density and semisimplicity.
Write $\theta_i(B)$ for the trace of $t_{q_i}$ on $B$.
Then
\[
             \prod_i
                \frac{T(q_i)-\theta_i(S_i)}
                     {\theta_i(S)-\theta_i(S_i)}
\]
acts as the identity on $S$ and as zero on every other
summand by \eqref{sg:frobenius}. Repeated oldform copies cause
no difficulty. Apply it to $v(a)$ and use stability under
the full group and simplicity of $S$.
\end{proof}

This order of the two lemmas avoids any simplicity or
multiplicity-one requirement after restriction to a finite
extension. In particular it makes no large image assumption
on a CM system.

\subsection{The calculation on the tensor of signs}\label{sg:calc}

Consider \eqref{sg:tri} first on one sign, and apply two such
operators in opposite orders. The top coordinates are
unchanged. The two middle outputs are the same. In the
bottom $m$ the difference, with $U_gU_t$ first, is
\[
   \Delta_{\sigma m} a,\qquad
   \Delta_{\sigma m}
       =r_{\sigma m}(g)v_\sigma(t)-r_{\sigma m}(t)v_\sigma(g).
\]
The entries $z_{\sigma m}$ cancel without a choice of their
normalization.

For a wedge of $d+1$ columns, $D_\sigma$ is unchanged by
either product. Each middle row in its determinant acquires
a scalar multiple of the top row. For $N_{\sigma m}$ the
middle rows of the two outputs are equal, so one can subtract
just the two bottom rows. The resulting first row is
$\Delta_{\sigma m}$ times the top row, and removing the
added multiples in the other rows gives
$\Delta_{\sigma m}D_\sigma$. In doing this, one does
\emph{not} remove the top multiples from $N_{\sigma m}$
before taking the difference. The top row need not be
present there.

For $N_m$ each term has a denominator on the other sign.
The differences therefore add. On the logarithm summands
the two products are equal as operators. Indeed on each
$\overline M_\sigma$ and each $\mathcal K_p$ they act by
two-step shears. For two such shears $1+P,1+Q$ on one
factor, both $PQ$ and $QP$ vanish. Pairwise commutation
passes to exterior powers and tensor products. On a Tate factor each
normalized action is the identity. Using decomposable
wedges and tensors, which span, we obtain
\begin{align}
 e(U_gU_t-U_tU_g)
    &=\sum_m \big(B_m(v(g),v(t))-B_m(v(t),v(g))\big)d_m,
                                                   \label{sg:answer}\\
 B_m(x,y)&=\varepsilon\sum_{\sigma=\pm1}
                \langle T_m x_\sigma,y_\sigma\rangle .\nonumber
\end{align}
Here we used \eqref{sg:entry}. Using all of $W$ in the logarithm
summands instead would give agreement after the row is applied,
which is weaker than the operator identity on $\overline W$.

\begin{proof}[Proof of Theorem~\ref{shift}]
The left side of \eqref{sg:answer} lies in the required span
over $\coef$, by Lemma~\ref{sg:inside}. By bilinearity the
right side belongs to this span with $v(g),v(t)$ replaced
by \emph{any} $x,y\in V_\Gamma$.
Choose one $\tau$ and its sign from Lemma~\ref{sg:isolate}.
On that summand choose two vectors with nonzero pairing.
By alternation the coefficient of $d_m$ is
\[
              2\varepsilon\,\langle x_\sigma,y_\sigma\rangle
                          \,\tau(a_m(f)).
\]
Divide by the common nonzero factor and sum over $\tau$.
The coefficient at $m$ is now $u_m$. Both $h_*$ and
the translates of $e$ are defined over $\Qt$ in the
Betti marking. Membership in a linear span descends by the
rank criterion on a finite list of vectors. This proves
the inclusion over $\Qt$ for $\Gamma$, hence for $G_L$.
\end{proof}

The complex Hecke projector detects the vector of rational traces since
\begin{equation}\label{nonzero}
  \sum_m b_m u_m=\sum_{\tau:A\hookrightarrow\C}
                 \sum_m b_m \tau(a_m(f))=a_\ell(f)\ne0 .
\end{equation}
The inner sum vanishes on every coefficient conjugate
except the chosen one. This is why dyadic directions for
different embeddings can be combined without assuming that
each individual direction is rational.
\section{The derivative is nonzero}\label{derivative}

\begin{proof}[Proof of Theorem~\ref{arch}]
By \eqref{archsum} write
\[
    R=4 b m_0 a_\ell(f) B_f+4\lambda_0,\qquad
    \lambda_0=\sum_{p\in\mathcal P} c_p\log p,\qquad c_p\in\Qb
\]
for a finite set of primes $\mathcal P$. Use the system
\eqref{sg:final} with an algebraic de Rham vector $\xi$
whose component at $m$ is $\kappa b_m\pi_m(\omega)$
times the de Rham Tate generator of period $2\pi\ii$.
At $p$ take $-4c_p\pi(\omega)$ tensored with the class
of $\dd t/t$. The path from $1$ to $p$ gives the real
logarithm. Comparison commutes with the quotients, so
\eqref{height}, \eqref{cramer} and \eqref{nonzero} give
\begin{align*}
   e\CCP\xi
        &=\delta R-4\delta\lambda_0
           =4 b m_0 a_\ell(f)\delta B_f,\\
   h_*\CCP\xi
        &=\kappa(2\pi\ii)\delta\sum_m b_m u_m
          =\kappa(2\pi\ii)\delta a_\ell(f)\ne0.
\end{align*}
All coefficients on the de Rham side are algebraic.
The presentations in Section~\ref{pairs} are closed
under the sums, quotients, tensor and exterior powers
used here. We have adjoined only the rational Tate and
Kummer systems. Theorem~\ref{shift} puts $h_*$ in the
required span over every further finite extension.
Lemma~\ref{row}, using only \cite[\S5]{O} for the
comparison, gives $e\CCP\xi\ne0$, so $B_f\ne0$.
By \eqref{beta} and \eqref{scalar} the order is one.
\end{proof}

\begin{proof}[Conclusion of Proposition~\ref{heightgoal}]
Section~\ref{logcompare} treated $k=1$. When $k\ge2$ the
nonzero CM sum at a place $\lambda$ gives a nonzero
local projection by Proposition~\ref{aj}. Its global
projection over $K$ is nonzero as well. This holds at each
embedding above $\lambda$, since extension of the
coefficient field preserves a nonzero cohomology class.
Indeed a coboundary over the algebraic closure would
already be a coboundary over a finite extension containing
the coordinates of a single vector. A linear retraction
of that finite coefficient extension would give a
coboundary over the original local field. The lift to a common sufficiently
fine marking, and the choice of normalization of the sum
in Section~\ref{cycles}, multiply the projected class
only by nonzero rational factors under the level
identifications.

The hypothesis supplies these projections at all $\lambda$
for one and the same oriented $C$. Theorem~\ref{arch}
therefore gives the desired order.
\end{proof}

\clearpage\runningtitle{Theta series at two}
\clearpage
\part{Theta series at two}\label{theta-part}

\section{Contradiction with the one-sided condition}\label{strategy}

We return to arbitrary $k\ge1$. It remains to prove
Proposition~\ref{goal}. Work at one fixed embedding at
two, writing $E$ for the corresponding completion.
The proof is to be applied at each of the finitely many
places over two of the same coefficient field.
In the theta calculation $A$ will denote a Hermitian
space. Fix $f,K,F,L$ as there and assume
\begin{equation}\label{vanishing}
                           \PD(f,D)=0.
\end{equation}
We retain $\Sigma$ and $\overline\Sigma$ of Section~\ref{start}.
All odd conductors in the rest of the proof will be fixed.
We will produce a nonzero element of \eqref{zero}.

We adapt the proof in \cite[\S\S4--9]{OA}. We use its
standard local and global theorems and its arguments at
the steps specified below. Its stated result for elliptic
curves does not apply to a general coefficient field or
higher weight, and its theta construction is at an odd
prime. Here are the changes on which the deduction depends.
\begin{enumerate}
\item The compact source now has a fixed, possibly nontrivial,
algebraic representation at infinity. It occurs in both a
binary and a four-dimensional theta lift. We use a single
normalization for the two lifts and for the elliptic periods.
At two the individual unary Fourier indices may have denominator
two. Pairing the kernels gives integral weights at arithmetic
level. The Lie creation operators give a single measure
with the required support.
\item We need all constant coefficients to tend to zero, while
some coefficient of positive index retains bounded valuation.
The first conclusion comes from \eqref{vanishing} by a
square identity, the second from one joint torus lift
whose two degrees can be separated by Fourier inversion. We
keep the complete compact type in both computations.
\item On the canonical branch of the ordinary locus we get
congruences to genuine characteristic-zero cusp forms by
reinserting the divided constant locally before reduction
and raising the weight. This step requires integral Hecke
operators on the changed coefficient bundle. The new
automorphic weights in turn affect transfer to Galois
representations and the exclusions using their local
characters.
\item The group \eqref{zero} is already zero with field
coefficients. The final algebra argument works with a
compact algebra of matrices at fixed ramification. The
only infinitude used in the congruences comes from the
weight and precision. We need no tame character deformation.
\end{enumerate}

\paragraph{Conventions.}
Use the fixed embeddings at infinity and two.
For a group $H$ over a number field write $[H]$ for its
adelic quotient by rational points. Normalize the measures
of compact source and torus quotients algebraically, and
give maximal compacts volume one almost everywhere. A
fixed nonzero scalar between these measures and norm
formulas will be handled in the comparison. Use geometric
reciprocity for unramified parameters. In a de Rham
representation $\eps^{-1}$ has weight one, where $\eps$
denotes the cyclotomic character. Write $c$ for complex
conjugation on a CM field. A character on a norm-one
torus is evaluated on the multiplicative group via
$z\mapsto z/z^c$. Denote the corresponding algebraic
dyadic character by the same letter when appropriate.
An estimate $O(1)$ for algebraic quantities in the
remaining parts is in the dyadic absolute value, with
$|2|_2=1/2$, unless indicated otherwise. A bound can
depend on the fixed data, including auxiliary levels.
\section{The two theta lifts}\label{type}

Use the unitary pair of \cite[(4.1)]{OA},
\[
        A=(L^2,1_2),\qquad B=(L^2,b_0\sqrt D\,1_2),
            \qquad W=B\oplus\mathbb H .
\]
The last summand is a hyperbolic plane with basis $e,e'$.
One chooses $b_0\in F^{\times,+}$ a unit at the dyadic
places with the parity of \cite[(4.2)]{OA}. Indeed the
only possibly odd contributions in the norm product are
at primes of $D'$ nonsplit in $K$, and the Jacobi symbol
in Corollary~\ref{fields} makes their number even. The
extension is unramified at every finite place and all
nonsplit places have odd residue characteristic. The
self-dual lattices and changes of scale in \cite[\S4.1]{OA}
therefore apply. At two use the integral basis
$1,\tau=(1+\sqrt D)/2$, with $\Im\sqrt D>0$.
Indeed, the quadratic norm obstruction is the product
of the prescribed local signs. The totally positive
condition prescribes the trivial norm class at infinity,
and the Jacobi condition makes the product trivial.
Multiplication by a global norm allows the unit
conditions at the split dyadic places. At inert places
the extension is unramified and
$v(b_0\sqrt D\,\mathfrak d_F)$ is even, where
$\mathfrak d_F$ is the different. A homothety by
half the opposite valuation gives the self-dual
lattice for the trace character.

Write $\pi$ for the representation on $U(A)$ obtained by real
quadratic base change from $f$, Jacquet--Langlands on the
definite quaternion algebra over $F$ split at all finite places,
and pullback from its projective group. The adjoint group
of $U(A)$ is that projective group. The central character
of $\pi$ is trivial. At both real places its type is
\[
        \rho_a=\Sym^{n}\C^2\otimes\det^{-a},\qquad
                      a=k-1,\quad n=2a .
\]
The successive base changes are cuspidal. A quadratic
self-twist in either base change would contradict absolute
irreducibility on $G_L$, by the intertwiner argument
of Section~\ref{h-support}. We use the binary lift from $U(A)$ to $U(B)$ and
the lift from $U(A)$ to $U(W)$ of signature $(3,1)$ at
both real places. Use trivial even splitting characters.
Let $C$ be the character of the norm-one torus over $\Q$
of \cite[\S2.3]{OA}, pulled back by $L/K$ norm for the
unitary groups over $F$. Its parallel infinity weight is
one, and conductor is supported at fixed split primes off
$2NDD'$. Such a character exists by imposing
a deep enough split conductor to eliminate the obstruction
from the finite norm-one units in $K$, then extending across
the finite ray class quotient. Put
\[
        \eta=C^m,\qquad d=m-k,\qquad m>k .
\]
Take the torsion branch tending to the identity, with
$m\to+\infty$ and $m\to0$ dyadically. This means imposing
divisibility by the fixed torsion orders and arbitrarily
large powers of two. The source integration in
\cite[(4.4)]{OA} uses a vector in $\pi^\vee$ times
$\eta^{-1}(\det)$. More explicitly, with bare source
vector $z$ and Schwartz data $\Phi$, the function at
the target argument $g$ is
\begin{equation}\label{theta}
    \Theta_m(g;\Phi,z)
       =\int_{[U(A)]}\theta_\Phi(g,h)\,z(h)\,
                              \eta^{-1}(\det h)\dd h .
\end{equation}
The sum in the theta kernel is taken in a rational
polarization, with the Fock data below at infinity.
The quotient is compact. Every finite vector we use
will be spherical at nonsplit places.

The norm-image argument in \cite[\S5.1]{OA} applies also
to this compact infinity type. More explicitly the
projective quaternion quotient is cut by the sign of
the reduced norm for $L/F$, and extension by zero from
the positive part preserves the split finite actions and
the prescribed compact real type, since norms at infinity
are positive. In the cuspidal Hilbert transfers of weight
$2k$ the split Hecke data determine the restriction of
the Galois representation to $G_L$, by Chebotarev. This
uses the classical Hilbert newform Galois theorem as in
\cite[\S5.1]{OA}, in the regular cohomological range.
The restriction is absolutely irreducible, so extensions
differ by at most the character of $L/F$. Multiplicity
one and identical restrictions of these two twists give
the assertion on the positive part. A reduced-norm character
is excluded by its noncuspidal split Hecke system. In particular extension
of the compact type has not introduced a second scalar.
The restriction of the prescribed representation is
injective since a nonzero function supported on the other part would
belong also to the distinct quadratic twist. At nonsplit
finite places only spherical vectors occur in this
calculation. At fixed level the compact model with algebraic
type $\rho_a$ has algebraic vectors by the finite
double-coset description and algebraic Hecke action.

\subsection*{The coefficient lattice}

At each real place use Fock variables $Z_{ij}$ for two
rows and three positive columns. Write $z_j=Z_{1j}$ and
$p_{ij}$ for the $2$ by $2$ minor in columns $i,j$.
Use polynomials of degree $n$ in the $z$'s and $d$ in
the $p$'s. Their span consists of highest row vectors.
The source type including vacuum is
$\Sym^n\det^{d+1}=\rho_a\det^m$. Pair with the dual
highest-weight functional in the compact model, using the
lowest vector in the dual. The antiholomorphic lowering
operators annihilate these polynomials as negative variables
do not occur. The target lowest compact weight, including
the vacuum, is
\begin{equation}\label{lambda}
                 (m+a,m-a,1;-1).
\end{equation}
Indeed the non-vacuum highest column weight is $(n+d,d,0)$.
The binary calculation uses two positive columns and
highest test $Z_{11}^n\det(Z)^d$.

Here is the integral convention in the three-column
case. For the positive Hodge bundle $H$ take the test
module of bidegree $(n,d)$ in
\[
    \Sym\big(H^\vee\oplus(\wedge^2 H)^\vee\big)
          \big/ (z_1p_{23}-z_2p_{13}+z_3p_{12}).
\]
Use its literal linear dual for coefficients and tensor by
$\det H$ and the opposite differential line for the vacuum.
This is the frame convention of \cite[(4.6)]{OA}.
The displayed relation is the incidence of the row and
its plane and generates the kernel in characteristic zero.
Indeed any nonzero row and compatible bivector can be
obtained by adding a second row. The equation is primitive
and irreducible, and this open set is dense. Straightening
by its monic initial term gives a free integral quotient
and hence the same kernel integrally. The test dimension is
$(n+1)(d+1)(n+d+2)/2$, that of the highest weight
$(n+d,d,0)$, verifying that one takes precisely this
irreducible type. The dual sits as a saturated submodule
of the dual of the full bidegree. Its transition action
in differential frames is polynomial and integral,
also on integral noninvertible differential maps, by
functoriality of the relation. Evaluation on any integral
monomial is integral. There is no inversion of a
weight-dependent binomial coefficient.
\section{Split variables and the target level}\label{places}

Use the isometry components in the split PEL description of
\cite[\S4.2]{OA}. Fix the finite multiplier class and the
pairing on the level structure. The unitary Hecke operators
preserve this description, since the multiplier is one.
The complex automorphic bundle is given in algebraic Hodge
frames by the dual of the test lattice of Section~\ref{type},
including the vacuum. In particular the active compact type
and the passive changes between differential frames are
dual. An auxiliary neat level at an odd split place permits
the use of schemes, with the original level recovered by
fixed finite invariants in characteristic zero.

At a split place $v$ identify the two groups on the
distinguished components with linear groups of dimensions
two and $r=2,4$. Denote the local module by $|\cdot|_v$.
In covector coordinates on the Schr\"odinger model
the two even splittings give the action
\[
 (\omega_v(h,g)\Phi)(Y)=|\det h|_v^{r/2}|\det g|_v
                      \Phi({}^thYg),\qquad Y\in M_{2,r}(F_v).
\]
The factors are the square root of the modulus of this
linear substitution. At each of the two places above two
use the columns $e,B_1,B_2,e'$ in that order. In rank four
take
\begin{equation}\label{headtest}
 \Phi_v(Y)=\varphi_v(Y_{[1,2]})\one_{\Zt^2}(Y_3)
                       \one_{\Zt^2}(Y_4),
 \qquad \op{supp}\varphi_v\subset\GL_2(\Zt).
\end{equation}
The function $\varphi_v$ is locally constant of fixed depth
at most $s$. The group $J_v$ preserves the flag of ranks
two and three modulo $2^s$ and acts trivially on the first
two vectors there. Its upper block unipotent and its final
two unit factors are full. Increasing $s$ by a fixed amount
is harmless. In particular \eqref{headtest} is fixed by $J_v$.
The ordinary marking of this level will select the
multiplicative subgroup for the rank-three member.

Use the unnormalized right-coset sum $U_j$ for
$J_v\,\op{diag}(1_j,2^{-1}1_{4-j})J_v$, $j=2,3$.
On \eqref{headtest} its eigenvalue is $4$. Indeed an upper
shift adds combinations of the first $j$ columns to the last
$4-j$ before division by two. Each shifted column must be
even. On the given support there are $2^{j-2}$ choices per
column by invertibility of the first two. Off the support
either the first block test vanishes or a nonintegral column
remains nonintegral. Multiplication by the modulus gives
$2^{(j-2)(4-j)}2^{4-j}=4$, as in \cite[Lemma 4.1]{OA}.

Away from two we use spherical data except at fixed split
places. The changes of finite polarization at odd primes
are sums with roots of unity and powers of odd primes
(including square roots) as coefficients. In particular
they preserve bounds for the dyadic denominators. A
spherical split place with source parameter $\pi_v$
has target parameter in rank four
\begin{equation}\label{hecke}
       (\pi_v\otimes\eta_v)\oplus|\cdot|_v^{-1/2}
                                         \oplus|\cdot|_v^{1/2}
\end{equation}
in unitary normalization by the unramified theta
correspondence, cf.\ \cite[Lemma 4.2]{OA}. On the first
block $\eta_v$ acts through determinant. In rank two
only this first block occurs.
\section{Dyadic moments at a split CM point}\label{mom}

In a unary theta series a position $x$ can have Fourier index
$bx^2/2$, with $b,x$ both dyadic units. Each application of
$q\,d/dq$ then loses a factor of two. Burungale and Tian
\cite[Remark 1.3]{BT} point to this difficulty in extending the
theta argument of \cite[\S4.4]{OA} to two.

We give a direct proof for the induced CM type of
Section~\ref{type}. In this calculation only, $A,B,V,W$
denote matrices and rational spaces for scalar theta
series.
We square a combination of values before comparing it with a
Fourier expansion. This gives ordinary integral weights.
Harmonic decomposition introduces denominators, but it also
lets us reconstruct the whole polynomial before estimating a
single coefficient.

Take $V=\Q^r$, $r\ge1$, with rational positive definite
symmetric matrix $B$. Write $V_2=V\otimes\Qt$. Fix a split
ordinary elliptic CM point as in \S\ref{frames} and a scalar
Schwartz test $\phi^\circ$ away from two and infinity. Tests
initially have algebraic values. For each locally constant
compactly supported $\phi$ on $V_2$, denote by $\CJ_\phi(P)$
the CM theta value with creation polynomial $P$ in the fixed
multiplicative frame of \S\ref{frames}. All norms are dyadic,
with $|2|_2=1/2$.

\begin{theorem}\label{measure-thm}
There is a bounded $\C_2$-valued measure $\mu$ on $V_2$ of
norm at most $\|\phi^\circ\|_\infty$ such that
\[
 \boxed{\displaystyle
     \CJ_\phi(P)=\int_{V_2} \phi(x)P(Bx)\dd\mu(x).}
\]
The same measure works at every depth of the test and for all
polynomial degrees. For any finite list, with coefficients in
$\C_2$ by extension of scalars,
\begin{equation}\label{bound}
 \left|\sum_i\CJ_{\phi_i}(P_i)\right|_2\le
       \|\phi^\circ\|_\infty\sup_{x\in V_2}
               \left|\sum_i\phi_i(x)P_i(Bx)\right|_2 .
\end{equation}
\end{theorem}

In particular a cut of the test to any compact open set is
restriction of the measure. The constant is unchanged even for positions with
denominators. The frame is fixed throughout. Here a measure
means a bounded linear functional on $C_0(V_2,\C_2)$.

\subsection{The marking and the operators}\label{frames}

Let $D<0$ be a fundamental discriminant, $D\equiv1\bmod8$,
$\tau=(1+\sqrt D)/2$ in the upper half plane. Use fixed
embeddings of $\bQ$ into $\C$ and $\C_2$ and write $\iota$ for
transport of algebraic numbers. Mark the lattice of
$E_z=\C/(\Z+\Z z)$ by $e=1,h=z$. At $\tau$ set
\[
 g=\begin{pmatrix}
 -\bar\tau/(\tau-\bar\tau)&-\tau\\
 1/(\tau-\bar\tau)&1
 \end{pmatrix}\in\SL_2(\Zt).
\]
Use the chosen splitting at two. The columns are in the
two CM eigenspaces. The first projects to $1$ under $du$
and the second to zero. At each finite dyadic level, over
a sufficiently large finite extension with good ordinary
reduction, these give bases of the multiplicative and \'etale
groups respectively.
Indeed the split CM idempotents act integrally, and the first
acts as one on the Lie algebra. Use compatible roots of unity
$\e^{2\pi\ii/2^s}$ to identify the first basis with
$\mu_{2^s}$. Write $\omega_*$ for the differential pulling
back to the logarithmic differential in this marking. For a
fixed algebraic generating differential $\omega=\Omega\,du$
write $\omega_*=\lambda\omega$ at two, with $|\lambda|_2=1$.

Put $Q(x)=x^t Bx/2$, $G_z(x)=\exp(2\pi\ii zQ(x))$ and
\[
 \Cr_z=\frac{(2\pi\ii)^{-1}\nabla_x-\bar z Bx}{z-\bar z}.
\]
The entries commute. In the homology convention $e$ acts by
$2\pi\ii Bx$, $h$ by $\nabla_x$. Thus $\Cr_\tau$ is the
logarithmically normalized action of the first column of $g$.
The second column annihilates $G_\tau$.

Take $\Phi_\phi=\phi^\circ\otimes\omega_{V,2}(g)\phi$,
with a fixed metaplectic lift, using the action of
\S\ref{slash}. For $P\in\bQ[Y_1,\ldots,Y_r]$ homogeneous
of degree $d$ set
\begin{equation}\label{jet}
 \CJ_\phi(P)=\lambda^{-w}\iota\left(
  (2\pi\ii/\Omega)^w\sum_{x\in V}
        \Phi_\phi(x)\,[P(\Cr_\tau)G_\tau](x)\right),
 \qquad w=r/2+d .
\end{equation}
Choose square roots once for the vacuum, and extend by
linearity in the homogeneous parts. Algebraicity inside
$\iota$ follows from the product calculation below. The
scalar $\lambda$ is used only after transport. It need not
be algebraic.

\subsection{Contractions and the connection}\label{raising}

Use a positive symmetric matrix $A$ in $N$ variables.
Put $Q_A(X)=X^tAX/2$, $\Delta_A=\nabla^t A^{-1}\nabla$,
$G_{A,z}=\exp(2\pi\ii zQ_A)$, $c=(2\pi\ii(z-\bar z))^{-1}$
and $U_c=\exp(c\Delta_A/2)$ on polynomials. Write
$\Cr_{A,z}$ for \eqref{jet}'s operator with $A$ in place of $B$.
Then
\begin{equation}\label{heat}
  P(\Cr_{A,z})G_{A,z}=G_{A,z}U_c\big(P(AX)\big).
\end{equation}
Indeed conjugation by the Gaussian gives $AX+c\nabla$.
Conjugating multiplication by $AX$ by $U_c$ gives the same
operator, and $U_c1=1$.

For $R$ homogeneous of degree $l$ one has
\begin{equation}\label{connection}
  G_{A,z} U_c(Q_A R)=\delta_{N/2+l}(G_{A,z}U_c R),
 \qquad
  \delta_w=(2\pi\ii)^{-1}(\partial_z+w/(z-\bar z)).
\end{equation}
With $E=X^t\nabla$, the commutators
$[\Delta_A,Q_A]=2E+N$ and $[\Delta_A,E]=2\Delta_A$ give
\[
  U_c Q_A U_c^{-1}=Q_A+c(E+N/2)+c^2\Delta_A/2.
\]
Since $EU_c R=l U_c R-c\Delta_A U_c R$, the result on $U_cR$
is multiplication by $Q_A+c(l+N/2)$ followed by subtraction
of $c^2\Delta_A U_c R/2$. This is exactly the derivative
in \eqref{connection}, using $(2\pi\ii)^{-1}\partial_z c=-c^2$.

Take $A=B\oplus B$ on $W=V\oplus V$ and write $X=(x,y)$.
A product of two terms of \eqref{jet} before scalar
normalization gives the polynomial
\[
 R(X)=P_i(Bx)P_j(By)=\sum_{\nu\ge0} Q_A(X)^\nu H_\nu(X),
               \qquad \Delta_A H_\nu=0 .
\]
Use homogeneous $P_i,P_j$ for this calculation. The decomposition
is over the algebraic numbers. In orthonormal coordinates the
adjoint of multiplication by $2Q_A$ for the monomial inner
product of squared norms $\alpha!$ is $\Delta_A$. This gives
the direct sum in each degree and linear equations give the
algebraic decomposition. By \eqref{connection} the term
$Q_A^\nu H_\nu$ contributes $\delta_{r+\deg H_\nu}^{\,\nu}$
applied to $H_\nu G_{A,z}$, raising the weight by two at
each step. All final weights are $r+\deg R$.
\section{The common action on the finite tests}\label{slash}

Let $H$ be homogeneous harmonic of degree $l$ for $A=B\oplus B$.
For $\Psi$ on the finite adeles of $W$, put
\[
 \Theta_{H,\Psi}(z)=\sum_{X\in W}\Psi(X)H(X)\e^{2\pi\ii zQ_A(X)} .
\]
Use the standard global additive character $\psi$ with
$\psi_\infty(t)=\e^{2\pi\ii t}$. On the finite positions use
the Weil action for $\psi^{-1}$. Thus the upper shift $u(v)$
acts by $\psi_f(-vQ_A)$ and
$S=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$
acts by Fourier transformation with kernel $\psi_f(X^tAY)$
and the Weil scalar. Use self-dual measures. See \cite[\S\S7--8]{YW}
for the generator formulas. For $W$ the action is linear.
At two it is the tensor of the two actions in \eqref{jet}.
Indeed this tensor descends to $\SL_2$, since the two
covering signs cancel. It agrees on upper shifts and on lower
shifts, the latter by conjugating with Fourier transformation,
which factors up to a scalar. These shifts generate $\SL_2(\Qt)$.

For $\gamma=\left(\begin{smallmatrix}a&b\\c'&d\end{smallmatrix}\right)
\in\SL_2(\Z)$, let
$\gamma^\sharp=\left(\begin{smallmatrix}d&b\\c'&a\end{smallmatrix}\right)$.
In the usual weight slash convention,
\begin{equation}\label{slash-eq}
 \Theta_{H,\Psi}|_{r+l}\gamma
          =\Theta_{H,\omega_{W,f}(\gamma^\sharp)\Psi}.
\end{equation}
For translation by one use the product formula. For $S$
apply Poisson summation. The positive real Fourier transform
of $H G_{A,-1/z}$ is $(z/\ii)^r z^l H G_{A,z}$.
Completing the square gives the argument $zY$, with every
lower term a contraction of $H$, hence zero. Thus the scalar on the finite
Fourier transform must be $\ii^{-r}$, independently of $l$.
To see the agreement with the Weil scalar without an index
convention, let $\kappa$ be the ratio between these two
scalars. Apply $(Su(1))^3=S^2$ to the family with $H=1$.
The Weil action is a representation and $\sharp$ reverses
order, so $\kappa^3=\kappa^2$ on a nonzero series (use an
integral lattice). Thus $\kappa=1$. The generators suffice.

Choose a common level $M\ge3$ deep enough that the principal
subgroup fixes all the untransformed tests. The series are
holomorphic at every cusp by \eqref{slash-eq} and positivity.
They give algebraic forms of weight $r+l$ on Katz's arithmetic
level $M$ by \cite[\S\S2.2, 2.4]{KaEis}, since the coefficients
are finite sums of values of the algebraic data. The rule
\eqref{slash-eq} persists after any raises at the new weight,
by covariance of $\delta_w$.

\subsection{Arithmetic level at two}\label{arith}

Here are the precise inputs from Katz \cite{KaEis}. Use the
symplectic marking
$\beta:\mu_M\times\Z/M\Z\xrightarrow{\sim}E[M]$ of
\S2.0 there. On $E_z$ take $(1,z)/M$ for the ordered images
of $(\e^{2\pi\ii/M},0),(1,1)$. At the CM point act on the
columns at two by $g$, keeping the odd markings. This is
an integral arithmetic marking. After finite base extension
the two factors of the split CM divisible group are the
multiplicative and constant groups at the required level.
Their generic bases have the prescribed pairing, which
continues to hold by flatness. The connected marking is
compatible with the full trivialization used for $\omega_*$.

Choose $\gamma\in\SL_2(\Z)$ with $\gamma^\sharp$ reducing
to these changes, using surjectivity modulo $M$. The map
$E_{\gamma z}\to E_z$ given by multiplication by $c'z+d$
carries its standard columns to the columns changed by
$\gamma^\sharp$. Consequently a CM evaluation in the
changed marking uses exactly the transformed tests of
\eqref{jet} on both copies by \eqref{slash-eq}. At the
standard Tate point the tests have no such transformation.

In the ring of trivialized curves with compatible arithmetic
level $M$, sums of different weights can be evaluated together.
Use the following results, allowing $2\mid M$. The level here
uses $\mu_M$ for the first factor even in residue characteristic
two. A constant full level group would not give this test.
\begin{itemize}
\item The expansion at $\operatorname{Tate}(t^M)$ with
$\beta(\zeta,n)=\zeta t^n$ detects integrality
\cite[(5.2.1)]{KaEis}. In particular if a function in this
ring after inverting two has integral expansion, it is
integral, by flatness of the cokernel over the coefficient
ring. Work over a finite extension for each finite list.
\item In this expansion the weight-two derivation $\theta$
over the fraction field is $M^{-1}t\,d/dt$
\cite[Lemma 5.8.1]{KaEis}. It multiplies $t^{M Q_A(X)}$ by
$Q_A(X)$. We allow denominators here.
\item Comparison at the CM object \cite[5.9.3, 8.0.9]{KaEis}
takes the complex raises $\delta_w$ to $\theta$.
Indeed on periods $(w_1,w_2)$, $z=w_2/w_1$, the operator
$W$ of \cite[\S1.5]{KaEis} has
$W(z)=2\pi\ii/w_1^2$, $W(\bar z)=0$ and
$W(w_1)/w_1=-(2\pi\ii/w_1^2)/(z-\bar z)$.
On $(2\pi\ii/w_1)^w f(z)$ this gives $\delta_w f$ with
the new factor of weight $w+2$. The comparison first uses
$\omega$ and then scaling to $\omega_*$.
\end{itemize}

\subsection{Reassembling the polynomial}\label{estimate}

\begin{proof}[Proof of Theorem~\ref{measure-thm}]
First take algebraic data. Keep the standard tests
$\Psi_{ij}=(\phi^\circ\otimes\phi_i)\boxtimes
(\phi^\circ\otimes\phi_j)$ in the modular forms. For each
pair of homogeneous terms use the decomposition in
\S\ref{raising} and take the sum, over all terms and pairs,
of the functions
\[
                      \theta^\nu\Theta_{H_\nu,\Psi_{ij}}
\]
in the ring of \S\ref{arith} after inverting two. Here we
evaluate the original modular forms in the differential from
the trivialization, as in \cite[\S5.4]{KaEis}.
At the changed CM marking its value is
$(\sum_i \CJ_{\phi_i}(P_i))^2$ by \eqref{heat}--\eqref{slash-eq}
and comparison. For a single homogeneous term, the square
in the algebraic differential frame is algebraic by the
same comparison. Hence the number inside $\iota$ in
\eqref{jet} is algebraic. With the fixed roots, the
normalization of every product is the product of the two
normalizations, so there is no sign choice for a cross term.

Put $F(x)=\sum_i\phi_i(x)P_i(Bx)$ on $V_2$, with coefficients
transported to $\C_2$. The expansion of the entire function is
\begin{equation}\label{recombined}
 \sum_{x,y\in V}\phi^\circ(x)\phi^\circ(y)F(x)F(y)
               \,t^{M(Q(x)+Q(y))}.
\end{equation}
Indeed the multiplier $Q_A(X)^\nu$ restores the polynomial
on each pair. The arguments of $F$ use the same rational
points viewed at two. We may increase $M$ so that the displayed
exponents on the supports are integers. Each coefficient is
a finite sum by positive definiteness and compact finite
support. It is bounded by
$\|\phi^\circ\|_\infty^2\|F\|_\infty^2$, regardless of the
number of terms or denominators of the harmonic components.
Scaling and using \S\ref{arith} gives that bound at the
integral CM object. For $F=0$ use injectivity directly.
The scaling can be done in the finite local coefficient field
since the two suprema are attained there. Taking the absolute
value of the square gives \eqref{bound}.

The estimate gives a well-defined bounded linear functional
on the span of the $F$'s. This span already contains all
locally constant compactly supported functions with algebraic
values, by $P=1$. These are dense in $C_0(V_2,\C_2)$.
The unique extension is the required measure. The bound
extends to finite lists over $\C_2$ by continuity.
\end{proof}
\section{Cutoffs and interpolation}\label{units}

For example let $B=(b)$ with $b$ odd at two, and restrict
the positions to $\Zt$. The relation in \eqref{connection}
says that two more creations introduce $2b\,\delta_{1/2+l}$
on the term of degree $l$. In the recombined expansion
the added multiplier is
\[
                   (2b)(b x^2/2)=b^2x^2 .
\]
There is also a way to avoid fractional indices on the doubled
support. Split the position test by $x\bmod2$ and square each
piece separately. Then $b(x^2+y^2)/2$ is integral at two, so
every integral upper shift fixes the paired test. In general
on a lattice with integral $B$ the same argument uses the bit
$B(x,x)\bmod 2$. The full arithmetic level proof above
allows unequal bits as well and retains all cross terms.

In particular, for $\|\phi^\circ\|_\infty,\|\phi\|_\infty\le1$
and $a\ge2$ we get the explicit estimate
\[
 \left|\CJ_\phi(X^{2^a})-\CJ_{\phi\one_{\Zt^\times}}(1)\right|_2
                   \le 2^{-a-2}.
\]
Here $\Supp\phi\subseteq\Zt$. For odd $bx$ this follows by
squaring from $(bx)^2\equiv1\bmod 8$, and for even $bx$
use $2^a\ge a+2$.

\subsection{The two embeddings of the real quadratic field}
Keep $K,F,L$ and $\tau$ as above, so $D\equiv1\bmod 8$.
Use the type induced from the given embedding of $K$, with
the associated multiplicative direction at two.
Use a fixed identification of algebraic numbers in $\C$ and
$\overline{\Qt}$. On each paired positive line take the pairing
\[
        \tr_{L/F}(b_0\sqrt D\,x\bar y),\qquad
 b_0\in F^{\times,+},\qquad b=-D b_0\in(\OO_F\otimes\Zt)^\times .
\]
Thus $1,\tau$ have pairing $b$. The trace from $F$ is understood
in the rational symplectic model.

Use $V=F$ over $\Q$ with the positive rational pairing
$\Tr_{F/\Q}(bxy)$. The same $\tau$ is used at both embeddings.
Indeed the elliptic lattice tensored by $\OO_F$ has the two
split directions of \S\ref{frames} in each component.
In a rational basis of the lattice the trace pairing gives
the matrix $B$. Changing to the two embedding coordinates is
integral with integral inverse at two, since the discriminant
is odd. The creation in a direction $v$ inserts the coordinate
$v^t Bx$ in \eqref{recombined}. This follows from
\eqref{heat}, so the same matrix changes the Lie directions
and arguments of the polynomial. Thus Theorem~\ref{measure-thm}
applies to all mixed monomials, with no requirement that their
degrees at the two embeddings agree. In other fixed integral
CM frames one restores the corresponding unit powers afterwards.

In particular start with the elliptic curve with lattice
$\Z+\Z\tau$ and tensor by the rational space $F$.
Choose a rational basis of $\OO_F$ localized at two.
The comparison with other fixed lattices identical at
two uses only prime-to-two isogenies after clearing odd
denominators. We can thus use a common elliptic period
per direction before changing to the embedding basis.
Vacuum determinant factors are fixed. At each split
place a position may equivalently be specified by the
covector on the multiplicative line, so its entry in an
integral frame includes the local unit $b$ of the
pairing. It is this covector which is tested after
the change of real quadratic coordinates.

For products of several such lines the symplectic sum
gives the tensor of these oscillators. Finite tests
decompose into sums of simple tensors. Use disjoint
boxes at two, without averaging. Tame changes of
polarization have dyadic unit normalization. This
gives the same estimate on these products, using
the coordinate maps just specified. Full arithmetic
level has been used only for the elliptic comparison.
It imposes no extra level on $U(W)$.

\paragraph{Limit on units.}
For $x_i$ in $\Zt$, powers of any nonunit tend uniformly to
zero as the positive exponents tend to infinity. On units write
$x_i=\pm\langle x_i\rangle$ with
$\langle x_i\rangle\in1+4\Zt$. Fix the parity of the exponent
and use $\exp(s_i\log\langle x_i\rangle)$, uniformly analytic
on $|s_i|_2\le1$. Integrating gives the analytic unit moments.
For a fixed further $\C_2$-unit choose a positive power bringing
it into $|u-1|_2<1/2$ and fix the residue of its exponent
modulo that power. This gives the required interpolation on
a smaller branch, including the second column in Section~\ref{positive}.
\section{The determinant and the toric period}\label{j-det}

It remains to check a different issue. A bound for the
theta with a freely rescaled creation in each degree would
not suffice in the square identity of \cite[Lemma~5.2]{OA}.
We need the \emph{same} normalization there.

Over $F$ put
\[
 M=\left\{\begin{pmatrix}u&v\\-\bar v&\bar u\end{pmatrix}
                         :u,v\in L\right\},\qquad
 Q(X)=\det X,\quad B_M(X,Y)=Q(X+Y)-Q(X)-Q(Y).
\]
On this quaternion space $B_M(X,Y)=\tr(X\bar Y^{\,t})$
with matrix trace. The binary symplectic space of \cite[(4.1)]{OA}
is $M_2(L)=M+\tau M$, orthogonal to itself on each of these
two summands, with cross-pairing $b B_M$. All identifications
are integral isomorphisms at two. Indeed, over a split place
the first projection of $M$ gives an arbitrary matrix $X$ and
the second its cofactor matrix $\op{cof}(X)$. The kernel of the
map from $M\oplus M$ to the two projections of $M+\tau M$
is zero modulo two since $\tau-\bar\tau$ is a unit. The
determinant form has perfect polar matrix, and
$B_M(X,X)=2\det X$.

At infinity take the scalar upper half plane on the last
displayed polarization. In position $X\in M$ the vacuum is
\[
                      \exp(2\pi\ii\, b\det(X) z).
\]
At $z=\tau$ the projected creation of $Y\in M$ has leading
polynomial $b B_M(Y,X)$, by the calculation of
Section~\ref{frames} in several variables. Under the first
projection over the splitting field the matrix of these
polynomials for the four elementary entries is therefore
$b\,\op{cof}(X)$. To see that these are the original
creations, the Lie projection $M_2(L)\to M_2(\C)$ takes
$Y+\tau Z$ to $Y^++\tau Z^+$, where the superscript denotes
the selected embedding. The same four basis vectors lift
the four elementary entries in that quotient. In particular
the determinant creation has leading polynomial
$b^2\det X$. Normalized scalar raising of the vacuum has leading
polynomial $b\det X$. The ratio is $b$, a dyadic unit.
There is no division by two in identifying this determinant
with the quadratic form.

The comparison holds at every degree. In fact the
matrix $A$ of the pairing $bB_M$ in \eqref{heat} gives
$Q_A(X)=b\det X$, $\det(AX)=bQ_A(X)$. Equations
\eqref{heat} and \eqref{connection} therefore identify
the $j$th determinant creation on the Gaussian with
$b^j$ times the $j$th normalized derivative starting at
weight two. They include all lower Hermite terms.

The comparison is with the raised vector of the weight-two
discrete series in the toric formula. To specify its scale,
in the oscillator let $g_z$ translate $\ii$ to $z$ by the
upper triangular Iwasawa section. Use here the standard upper half-plane action
$\omega_{\rm std}(g)=\omega_{\rm hom}(JgJ)$ with
$J=\op{diag}(-1,1)$. Indeed on the homology columns
the shift $h\mapsto h+r e$ acts by the phase of $-r$,
and on the upper half-plane the translation is by $+r$.
The vector family is $y^{-1}\omega_{\rm std}(g_z)G_{\ii}$,
$y=\Im z$, by real dilation in four variables. For a holomorphic weight-two vector in the
automorphic model the family in the same frame is
$y^{-1}\pi(g_z)v_2$, by the definition of the classical form.
Both start the same holomorphic discrete series. The
intertwiner taking one lowest vector to the other therefore
commutes with the indicated $z$-differentiations of these
families. Its scaling on invariant pairings is fixed at degree
zero. Hence the comparison of raised pairings has exactly the
unit power just calculated on each vector, up to the fixed
pairing constant. This also explains why the two
$j!(j+1)!$ in the unit Fock frame of \cite[(5.14)]{OA}
cancel. There is no independent height power to estimate.

For the dual pairing take the conjugate frames. Entrywise
conjugation preserves $M$ and $Q$ and takes $\tau$ to
$\bar\tau$. It acts on $M$ by a matrix of determinant a unit
at two. The torus normalizer in the basis $1,\tau$ acts by
$1\mapsto1$, $\tau\mapsto1-\tau$, so its differential
comparison at the two conjugate points also has unit scale.
Indeed on the two coordinates of $M+\tau M$ conjugation
acts by $(U,V)\mapsto(\bar U+\bar V,-\bar V)$ with
$\bar U=\op{cof}(U)$ on $M$. The scalar reflection
$z\mapsto 1-\bar z$ fixes $\tau$, and
$\left(\begin{smallmatrix}-1&1\\0&1\end{smallmatrix}\right)g_\tau
=g_\tau\op{diag}(-1,1)$.
One can equivalently compute the conjugate Hermitian norms
first and identify the bilinear dual by these involutions.
The period powers match as well. Four half-weight bases and
$2j$ creations have weight $2+2j$, exactly that of the raised
elliptic vector. CM lattices here differ only by changes with
unit determinant at two.

\paragraph{The hyperbolic position.}
In the mixed hyperbolic column the
projected logarithmic creation inserts the holomorphic
coordinate of the index vector, by the integral hyperbolic
pairing. Concretely for the source $A=L^2$ the cross-pairing in the
hyperbolic plane is $B_A(u,v)=\tr_{L/F}(u\bar v^{\,t})$.
The Gaussian is $\exp(\pi\ii z B_A(x,x))$. For the distinguished
idempotent vectors $Y_r$ in its two rows,
$B_A(Y_r,Y_s)=0$ and $B_A(Y_r,x)$ is the opposite component
of $x_r$, equivalently the $r$-th entry of the position
covector on the distinguished column. The contractions
therefore vanish and the position coefficient is one.
Thus its iterates have no lower terms and no growing
dyadic denominator. This uses logarithmic
coordinates for the torus, with the same $2\pi\ii$
normalization as above.
\section{A highest vector and its norm}\label{raised}

We need to use the \emph{same} scale in the CM
comparison and in the mixed expansion. We give the details
since keeping a scalar of complex absolute value one, or
dropping the lower terms in a raised polynomial, can
invalidate a dyadic estimate.

Consider one real place and use the binary polarization of
Section~\ref{j-det}. Thus $M$ is the quaternion space of matrices
$\left(\begin{smallmatrix}u&v\\-\bar v&\bar u\end{smallmatrix}\right)$
with form $Q=\det$, $M+\tau M$ has pairing given by
a positive scalar $b$ times the polar form, and
$b$ is a unit at two. In the complexification of $M$ the
four independent entries are denoted by $X_{ij}$. For the
Gaussian $G_z=\exp(2\pi\ii bQ(X)z)$ use the creation
matrix $\mathcal A$ at $\tau$ of that section. Its leading
part is $b\op{cof}(X)$. In particular
\[
         \mathcal A_{11}^nG_\tau=(bX_{22})^nG_\tau .
\]
The linear form $X_{22}$ is isotropic for the inverse
quadratic form, so all its self-contractions vanish.
Under the scalar symplectic $\SL_2$ this vector has
lowest weight $2+n=2k$. Indeed in positive orthonormal
coordinates the lowering operator is proportional to the
Laplacian in the Fock variables. The Iwasawa family of
this weight is
\[
 y^{-k}\omega_{\rm std}(g_z)((bX_{22})^nG_{\ii})
          =(bX_{22})^nG_z,\qquad y=\Im z,
\]
by dilation, using the action convention of Section~\ref{j-det}.
Since $(bX_{22})^n$ is harmonic for the inverse
polar form, \eqref{heat} and \eqref{connection} give
\begin{equation}\label{polynomial}
 (\det\mathcal A)^d\mathcal A_{11}^nG_\tau
      = b^d\left.\delta_{2k}^d\big((bX_{22})^nG_z\big)
                                                \right|_{z=\tau}.
\end{equation}
Here $\delta^d$ increases the starting weight by two at
each step. The two leading multipliers per step are
$b^2\det X$ and $b\det X$. This proves equality with every contraction term included.

For a direct norm check take unit Fock coordinates.
Orthogonality of monomials gives
\begin{align*}
 \|Z_{11}^n\det(Z)^d\|^2
  &=\sum_{j=0}^d\binom dj^2 (n+j)!\,j!\,(d-j)!^2\\
  &=(d!)^2 n!\binom{n+d+1}{n+1}
    =n!\,d!\,(2k)(2k+1)\cdots(2k+d-1).
\end{align*}
The ratio to degree $n$ is the raised discrete-series
pairing, since the lowering multiple at step $j$ is
$j(2k+j-1)$. Equivalently intertwine the two lowest
vectors of weight $2k$ and differentiate their Iwasawa
families as in Section~\ref{j-det}. This includes the weight
connection factors in \eqref{polynomial}. In evaluating
the compact pairing one contracts the same highest row
type against the chosen dual source. Its dimension is
$n+1$ independently of $d$. Schur orthogonality contributes
a fixed factor, since the determinant characters cancel
in the two slots. In the target use the highest column
vector and its dual, with the same fixed-dimensional
normalization. On the toric side the compact circle
projects onto the raised weight $2m$, with fixed volume.
Each of the two real places is matched with one raised
elliptic vector.

Conjugation on the compact group interchanges the required
dual types. On the oscillator it gives the conjugate
frames of Section~\ref{j-det}, and the rational torus normalizer
on the elliptic side acts on the lattice by
$1\mapsto1,\ \tau\mapsto1-\tau$. Thus the dual comparison
has the same unit property. Factors from the fixed
harmonic polynomial have fixed degree. The total period
weight at each place is $2+n+2d=2m$. In particular the
normalization $(2\pi\ii/\Omega_\sigma)^{2m}$ in
\cite[\S5.1]{OA} uses the identical CM period on each
side up to unit changes of differential. This proves
that the weight-dependent ratio in the archimedean
comparison costs at most a fixed denominator at two.

\clearpage\runningtitle{Cusp congruences}
\clearpage
\part{A cusp congruence of increasing precision}\label{cong-part}

\section{The mixed expansion}\label{mixed}

For a fixed split level at the exceptional primes, including
the tests \eqref{headtest}, use the expansion at a rational
isotropic $L$-line in $W$. The binary part of the boundary
is definite and the Jacobi variables vary on an abelian
scheme. At a canonical cusp the multiplicative level
selects the span of $e,B_1,B_2$ modulo the fixed dyadic
depth. The canonical branch and integrality test for
these expansions will be detailed in
Sections~\ref{cs-level}--\ref{before}.

\begin{lemma}\label{bounded}
In algebraic differential frames on that branch the
Fourier--Jacobi coefficients of \eqref{theta} have a
common bounded denominator as $m$ varies. The assertion
uses the dual of the integral incidence module. The
constant coefficients are values of binary theta series.
\end{lemma}

\begin{proof}
Use the mixed polarization of \cite[\S4.5]{OA}. The
hyperbolic variable is an element $x\in A$. The central
character of the unipotent radical on its summand has
index $(x,x)$ in $F$. Thus a nonzero index is totally
positive, and at index zero $x=0$. At zero Jacobi
argument the creation in row $i$ of the positive
hyperbolic column inserts the $i$th coordinate of $x$.
Indeed the variables used in this column are mutually
isotropic for the contractions, as computed in
Section~\ref{j-det}. After removing the central
exponential no other hyperbolic factor remains. The
creations in the other columns are the paired ones of
Theorem~\ref{measure-thm} in the coordinates of
Section~\ref{units}. Expand any integral test monomial
in Section~\ref{type} in individual creations. All
coefficients in this expansion are integers. In
particular the extra degree $n$ uses the very same
creations. At $x=0$ one retains only monomials in
the $B$ columns, giving the binary assertion.

Here are the bounds in this calculation.
\begin{itemize}
\item At the two dyadic places use integral source
representatives. Weak approximation follows from the
rational Cayley parametrization. We can use a fixed
level on the compact source, since the conductors of
the smooth characters on units are bounded. The
archimedean projection onto the prescribed row
contributes only fixed denominators, by the compact
pairing in Section~\ref{raised}. In fact polarizing
a row of degree $n$ involves only degrees through
$n$, and the minors transform by determinant. The
bare algebraic compact vector at these representatives
is bounded. The character powers on the representatives
are powers of dyadic units.
\item Take integral boundary representatives at two
compatible with the indicated multiplicative member.
This uses local Iwasawa decomposition and approximation
in the rational cusp parabolic, including the Cayley
chart of its binary factor as in \cite[\S7.1]{OA}.
The change of variables on finite tests preserves
integral support and the column to be Fourier transformed
remains invariant under integral translations. In fact
the entries feeding it back into the first three are
zero modulo $2^s$. Consequently both the variables
on the binary columns and the dual variable in $x$
are integral at two. All tests have fixed dyadic
depth. One can decompose them into boxes on this
finite quotient without division. Away from two use
the finite changes of Section~\ref{places}.
\item At prime-to-two Jacobi torsion, use rational
Heisenberg translation to carry the point to zero and
translate the Fourier trivialization with it. The
parameters may be required to be divisible by any
fixed level at two, since these torsions have odd
order. This supplies a splitting of the semiabelian
differentials by an odd isogeny. The position factors
are integral and use the logarithmic toric frames,
and the factors on $B$ are the normalized CM jets.
At a given index the sum is finite, by definiteness
at infinity and the finite lattice restrictions.
The moment estimate applies to scalar tests after
tensor decomposition. Hence these evaluations are
algebraic and have a common valuation bound. The
number of terms is immaterial for this bound.
\end{itemize}

To pass from evaluations to sections, first work at one
weight and one index. The holomorphic coefficient on
the proper abelian chart belongs to the complexification
of a finite-dimensional algebraic space by proper
comparison. Finitely many torsion evaluations separate
that space, proving algebraicity. The same reasoning,
or the characteristic-zero expansion principle at a
cusp on each component, gives algebraicity of the form.
For this assertion alone one may use arbitrary dyadic
markings. The characteristic-zero products of jets in
Section~\ref{arith} still apply to any fixed
Schwartz data by allowing fractional position lattices
and a larger fixed level. Only the bounds use the
canonical branch.

On each integral abelian chart of the branch the bound
on all the torsion evaluations gives the same bound on
the section. Otherwise clear a least extra denominator.
The reduction would be nonzero but vanish on a dense
set. For density one may take powers of an odd prime
away from the specified exceptional set. The closure
of that torsion is the whole abelian variety, by counting
torsion in a proper closed subgroup. On each connected
finite \'etale chart cover, choose an origin above zero
and take these torsions on the resulting isogeny cover
with the prime also away from its degree. Differential
frames used at the torsions are integral by the splitting
above. This proves the bound at every index. Finally
the incidence dual is saturated, so bounds on the
monomial evaluations are bounds in the asserted lattice.
\end{proof}

The Fock lowering and the absence of negative indices
give holomorphy also at the cusps. We will use the
ordinary expansion principle to transfer the lemma to
sections on the canonical branch. First we refine the
bound in opposite directions for zero and positive index.
\section{The two elliptic periods}\label{toric}

For the binary scalar $S(m)$ we specify the normalization
of \cite[\S5.1]{OA} with the highest test of Section~\ref{type}
and the periods of Section~\ref{raised}. At the exceptional
split finite places use the integral
\begin{equation}\label{binaryop}
   \int_{\GL_2(F_v)}\Phi({}^th)|\det h|_v\,\pi_v^\vee(h)
                          \eta_v^{-1}(\det h)z\dd^\times h .
\end{equation}
The maximal compact has volume one. Here the output
is identified by inverse transpose in the split basis.
The map is equivariant by a change of variables, and
is nonzero by taking a test on an open compact
subgroup fixing $z$, dividing by its fixed volume.
At the center we use the rational zeta integral,
as in \cite[Theorem 13.1]{JL}. The nonsplit map
is spherical-to-spherical. This gives a single scalar
by the multiplicity calculation, local uniqueness and
Schur's lemma. At infinity, varying the binary column
monomial $z_1^j z_2^{n-j}p_{12}^d$ uses only the fixed
representation $\rho_a$ times the determinant character.
The monomials are obtained by polarization in degree
$n$, at fixed cost. The determinant transforms as a
character under each change of columns.

For precision, $S(m)$ multiplies the tensor of the maps
\eqref{binaryop} at the exceptional split places, the
spherical maps elsewhere and the chosen highest-type
projection at infinity. As in \cite[\S5.1]{OA}, include
the conversion to algebraic CM frames
$\prod_{\sigma:F\hookrightarrow\R}(2\pi\ii/\Omega_\sigma)^{2m}$,
with the fixed differential unit powers. The compact
representation at the output before the determinant
twist is the original one identified by field conjugation.
This follows from the local correspondence at split places
and the multiplicity argument of Section~\ref{type}.
Open tests and the spherical maps allow a nonzero fixed
bare vector in this calculation. At a representative
where it has nonzero value, integral at two, the
determinant-character evaluations are dyadic units.
Theorem~\ref{measure-thm} then gives algebraicity of $S(m)$,
by evaluating the binary lift and dividing by that
algebraic value with the determinant character restored.

For $j=0,1$ take $P_j(m)$ to be the elliptic
torus integral on
$K^\times\backslash\mathbb A_K^\times/\mathbb A_\Q^\times$
as in \cite[\S5.2]{OA}, with $\eta_K(t)=C^m(t/t^c)$. Use the forms
$f_0=f$, $f_1=f_{D'}$, raised by $\delta_{2k}^{m-k}$
and paired against $\eta_K^{-1}$, with integral CM frames.
Choose the differentials giving the complex $\Omega_\sigma$
over algebraic numbers, integral and generating at two.
Only in the estimate do we compare them to multiplicative
frames. The comparison ratios are units in
$\widehat{\overline{\Qt}}$, which need not be algebraic.
Their powers tend to one along the branch since the residue
of any fixed unit has finite order. There is
no moving prime in either test. Use the split Kirillov
function $\one_{\Zt^\times}$ at two. This is the
two-depleted newvector for both, also for ramified
representations. Indeed in unitary normalization at
$2^r$, $r\ge0$, the newvector has value $2^{-kr}a_{2^r}$
for the relevant eigenform and vanishes for negative
$r$. In the series variable $V_0:f(z)\mapsto f(2z)$ one shift is the right
translation by $\op{diag}(2^{-1},1)$ at two multiplied by
$2^{-k}$. Indeed moving the rational diagonal to the
real place introduces the factor $2^k$ in weight $2k$.
This shifts the valuation sequence up by one with the
indicated multiplier. Multiplication by $1-a_2 V_0+
\one_{2\nmid N}2^{2k-1}V_0^2$ leaves just valuation
zero. The corresponding higher cyclic level is taken
in the connected direction. The change of coordinates
between the torus lattice $1,\tau$ and the two split
directions has determinant a unit at two.

To identify the distinguished finite character, let $M(t)$
be multiplication by $t$ in $1,\tau$. In standard
$\GL_2$ coordinates use $\iota(t)=J M(t)J$ with
$J=\op{diag}(-1,1)$ as in Section~\ref{j-det}.
For $t=A+B\tau$ this is
$\left(\begin{smallmatrix}A&B|\tau|^2\\-B&A+B\end{smallmatrix}\right)$,
fixing $\tau$ with automorphy factor $\bar t$. The
raised vector therefore has circle character $(t/\bar t)^m$.
For the split marking $P=g$ of Section~\ref{frames},
$JPJ$ diagonalizes $\iota(t)$ in the order $t^+,t^-$.
Indeed the action on torsion columns is
$(\iota(t)^\sharp)^{-1}=M(t)/\mathrm{Nm}(t)$, with the
central scaling immaterial to this orientation. Thus the
connected line is the first one, and the character in the
Mellin integral is $\eta_v^{-1}$ on that component.
More explicitly the change of the finite argument by $JPJ$
takes the standard connected level to the required CM marking
because $((JPJ)^\sharp)^{-1}=P$. At a split odd level prime
one uses the ordered local eigenbasis for the ideal in
Section~\ref{value} in the same way. Since the two eigenvalues
can be separated integrally at a split prime, this change
preserves the maximal lattice and gives the diagonal torus
in coordinates adapted to the newvector.

Away from two use the oriented conductor-one test for $f_0$. Its local factors at
split level primes are nonzero central Euler integrals.
For $f_1$ take fixed tests with nonzero toric integrals
at the comparison character. The additional ramified
twist at a prime of $D'$ nonsplit in $K$ is a tempered
principal series. Here the field torus acts transitively
on the projective line, so its invariant functional in
the induced representation is nonzero. At the other
unramified places use the ordinary spherical formulas
of that section, including for ramification of $K$.

In the chosen dyadic embedding one has
\begin{equation}\label{limit}
                   P_0(m)\longrightarrow0,\qquad P_1(m)=O(1).
\end{equation}
Indeed ordinary CM comparison changes the raised values
to $\theta^{m-k}$ on the depleted vectors. This uses
the equality of the CM and unit-root splittings of
\cite[Theorem 8.0.9]{KaEis} in the arithmetic marking
of Section~\ref{arith}, valid here since
the CM elliptic curves have canonical ordinary lifts and
we mark the connected part at two. In multiplicative
frames each odd Fourier mode $u$ acquires the factor
$u^{m-k}$, tending uniformly to $u^{-k}$. One can apply
the integral expansion argument of Section~\ref{c-prim}.
For fixed translates away from two commute those
translates through the raising and use fixed
prime-to-two isogenies, whose differential factors are
units. Take class representatives integral and prime
to two. The frame powers of weight $2m$ and the
character powers tend to one on the indicated branch.
For $f_0$ the resulting sum is $\PD(f,D)$ times a
fixed volume, since the conductor-one local unit
subgroups fix the oriented tests. The periods are algebraic since the ordinary
calculation agrees with algebraic CM evaluation using
the CM complement in the weight connection. These
observations prove \eqref{limit} by \eqref{vanishing}.
\section{A square identity for the constant terms}\label{constant}

We compare the \emph{bilinear} pairings at the unitary
center following \cite[\S5]{OA}. This keeps the same
embedding on both factors of every square. We will also
track the normalization of the raised vectors. A factor
depending on the weight can consume all the precision at
two even when its complex absolute value is one.

\begin{lemma}\label{square}
For the choices of Section~\ref{toric} there exist a fixed
$c_*\in\Qb$ and $b_m\in\Qb$, with $|b_m|_2=O(1)$, such that
\begin{equation}\label{scaled}
             S(m)^2=c_* b_m P_0(m)^2P_1(m)^2
\end{equation}
for all sufficiently large $m$ sufficiently close to zero
on the branch. This holds also at zeros of the common central
value. In particular $S(m)\to0$ under \eqref{vanishing}.
\end{lemma}

In the proof let $H=U(A)$ and $G=U(B)$, with $B_0=B$
when we need to distinguish the binary space from the
bilinear pairing. Write $c$ for field conjugation.
Use the representations $\pi_0,\pi_1$ of the forms $f$
and $f_{D'}$ in unitary normalization. Write
$\rho=\pi^\vee$ for the bare compact source and put
\[
 \eta_K(t)=C^m(t/t^c),\quad
 \eta_L(t)=\eta_K(N_{L/K}t),\quad
 \sigma=\rho\otimes(\eta^{-1}\circ\det).
\]
Take $a=k-1$, $n=2a$, $d=m-k$ as in
Section~\ref{type}. We impose a fixed divisibility on $m$
to make $\eta$ and $\eta_K$ trivial on the local units at
the exceptional finite places. Use the same embedding at
two for all normalized values. We will compute the following factors
in the raw complex pairings, taking Haar probability on
the compact real groups modulo the real split center.
\[
\begin{array}{lcc}
\toprule
 &\text{binary}&\text{elliptic}\\
\midrule
\text{one real place} & \|\phi_{n,d}\|^2/(n+1)
                                   & B(u_d,r u_d)\\
\text{one matched dyadic place} & \gamma(\tfrac12,\pi\otimes\chi,\psi)
                     &\gamma(\tfrac12,\pi\otimes\chi,\psi)\\
\bottomrule
\end{array}
\]
Here the symbol $\pi$ in the finite entries denotes
the same bare local representation on the two sides.
Those entries omit fixed nonzero pairing and measure
constants. At the real place the two entries have ratio a
fixed nonzero constant times a dyadic unit to power $d$.
The proof treats the variable exponents before estimating
either side.
\subsection{Normalizing the binary scalar}\label{pq:maps}

Let $\omega$ be the Weil action for $H\times G$ with
the two trivial splitting characters. In this calculation
we order the arguments as source, target, reversing their
display in \eqref{theta}. Use
\[
 T_m(\Phi,z)(g)=\int_{[H]}\theta_\Phi(h,g)z(h)\dd h,
                     \qquad z\in\sigma .
\]
Write $z$ as a bare function times the indicated character.
The output belongs to $\sigma^c$, identified on $G$ by
precomposition with $c$. We use the multiplicity statement
of Sections~\ref{type} and~\ref{toric} with the spherical lines at nonsplit
finite places. The following normalizations specify a
complex scalar $S^\circ(m)$, which may be zero.

\paragraph{Split finite places.}
For the distinguished projection the groups are $\GL_2$,
$c(h)={}^{t}h^{-1}$ and
\[
 \omega(h,g)\Phi(Y)=|\det h|\,|\det g|\Phi({}^{t}hYg).
\]
At an exceptional split place put $\chi(\det h)=\eta^{-1}(\det h)$
in this projection and set
\begin{equation}\label{pq:J}
 J_\chi(\Phi,z)=\int_{\GL_2}
    \Phi({}^{t}l)|\det l|\,\chi(\det l)\rho(l)z\dd^\times l.
\end{equation}
The output space is the same vector space, acted on
by $\sigma\circ c$. The transformation rule follows by
putting $l'=({}^{t}g)lh$ in the integral, giving
$J_\chi(\omega(h,g)\Phi,z)=
\sigma(c(g))J_\chi(\Phi,\sigma(h^{-1})z)$.
For computing the scalar take
$\Phi({}^{t}l)=\one_U(l)/\op{vol}(U)$ with $U$ an open
compact subgroup of the integral maximal compact fixing $z$
on which $\chi\circ\det=1$. This gives $J_\chi(\Phi,z)=z$.
We may fix $U$ for the whole branch. At all other finite
places use spherical-to-spherical maps. We may enlarge
the exceptional set once, keeping both dyadic places
exceptional throughout. If an unramified odd split
place is added, \eqref{pq:J} on the spherical pair
contributes the unramified central Euler factor,
by the spherical matrix zeta calculation. This
changes the scalar by an algebraic factor with
bounded value and inverse near the comparison
character, as in \S\ref{pq:product}.

\paragraph{Real places.}
The highest test in the Fock description is
\[
                     Z_{11}^{\,n}\det(Z)^d .
\]
Use the actual creation operators and Gaussian of
Sections~\ref{j-det}--\ref{raised}. Denote this vector in the oscillator
by $\phi_{n,d}$. In the source row its span under $H$
has type $\Sym^n\C^2\otimes\det^{d+1}$, with the same
type on the columns for $G$. The initial one in the
determinant exponent is from the vacuum. Thus the
source vector we use in $\sigma$ is the functional
$z_+$ taking value one on $e_1^n$ and zero on the other
monomials, with the dual determinant twist. Indeed
$a-m=-(d+1)$. Normalize contraction of the row against
$z_+$ to send this test to the highest column vector
$t_+$ with coordinate one in $\sigma^c$.
Equivalently, take a fixed identification at $d=0$
and tensor the actions by the further determinant
powers. This fixes the normalization also when $n=0$.

For the chosen levels and types, $T_m$ is
$S^\circ(m)$ times the tensor of these maps. To see
what this convention entails at infinity, the abstract
tensor $e_1^n\otimes e_1^n$ with the two determinant
characters maps to the indicated \emph{polynomial},
with no rescaling by its norm. The other vectors of
this compact type are obtained by polarizing only the
two symmetric powers of degree $n$. Indeed the minor
is a determinant under both actions. A different choice
of fixed invariant pairings on the bare representations
changes the scalar by a fixed factor.

\paragraph{A bilinear pairing.}
Use the form
\[
        B_c(z_1,z_2)=\int_{[H]}z_1(h)z_2(h^c)\dd h
\]
and the same form on the target. Opposite determinant
characters cancel. The bare pairing is nondegenerate
by self-duality, multiplicity and the nondegeneracy of
the automorphic pairing with the dual. For example
$h^c=(\det h)^{-1} w h w^{-1}$ with
$w=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
Thus $c$ acts by an inner automorphism on the bare
projective group. Choose the local factors of $B_c$ on
the bare representations, normalized on the spherical
vectors outside a finite set. By uniqueness their
product differs from the global pairing by a fixed
nonzero scalar. The same local forms work for all $m$.

At the real places take $B_c(z_+,z_+)=B_c(t_+,t_+)=1$
on the respective spaces. Such pairings exist because
precomposition with $c$ interchanges the two extremal
weights. At the split exceptional finite places choose
two bare vectors $z_1,z_2$ with $B_c(z_1,z_2)=1$ locally.
Use open tests as above. Pairing the first lift at $g$
with the second at $g^c$ now gives
\begin{equation}\label{pq:left}
       \int_{[G]} T_m(\Phi_1,z_1)(g)\,T_m(\Phi_2,z_2)(g^c)
                      \dd g = c_G S^\circ(m)^2
\end{equation}
with $c_G$ fixed and nonzero. The second scalar appears
with exactly the same complex embedding as the first.
\subsection{The transported oscillator}\label{pq:dual}

The change of variables in \eqref{pq:left} must realize
the dual used by doubling. We describe it with the
linear pairing of functions in opposite models. Denote
the oscillator for the inverse additive character by
$\omega^-$ and the trace additive character by $\psi$.

\begin{lemma}\label{pq:transport}
There is a linear transport $\CalC$ such that
\begin{align}
 \omega^-(h,g)\CalC\Phi&=\CalC\omega(h^c,g^c)\Phi, \label{pq:transport1}\\
 \theta^-_{\CalC\Phi}(h,g)&=\theta_\Phi(h^c,g^c).\label{pq:transport2}
\end{align}
Its local factors may be taken, up to fixed scalars,
as follows.
\begin{enumerate}
\item At split finite places use Fourier transformation
for the pairing $\op{tr}({}^{t}X Y)$ multiplied by a
fixed scalar, a unit at the dyadic places.
\item At the real places in quaternionic position
coordinates $X$, put $Q(X)=\det X$ and use the positive
scalar $b$ of Section~\ref{j-det} in the cross-pairing. The
map is
\begin{equation}\label{pq:creal}
         (\CalC\phi)(X)=
        e^{-2\pi\ii bQ(X)}\phi(-\overline X).
\end{equation}
Here $\overline X$ is entrywise conjugation.
\end{enumerate}
\end{lemma}

\begin{proof}
Field conjugation on both factors gives a rational
anti-symplectic involution of the tensor space, since
the skew-Hermitian coefficient $b_0\sqrt D$ changes sign.
It carries the Heisenberg action to the opposite action.
In rational polarizations this change of model is made
of linear substitutions, quadratic phases and Fourier
transforms with self-dual measures. The corresponding
change of the rational summation functional is the
identity by rational reindexing, triviality of the
additive character on $F$ and Poisson summation. One
can use any rational polarization globally and then
transport both local models to the coordinates used
in the calculation. Scalar choices in these fixed
transports are independent of $m$.

For clarity, the splitting compatibility can also be
seen from the possible discrepancy. Conjugating a split
Weil action this way gives another splitting by the
uniqueness of Heisenberg intertwiners. Their ratio on
$H\times G$ is an adelic character trivial on rational
points. This last assertion follows by evaluating the
two actions on the rational summation functional at a
rational element, using the preceding identity and the
rational splitting of the theta action. At split finite
places the two Lagrangians are exchanged. In the first
matrix projection the pairing with the other is a
scalar times $\sum X_{ij}Y_{ij}$, by the diagonal
forms of $A,B_0$. The scalar is up to sign the split
component of $b_0\sqrt D$ in trace coordinates.
Fourier substitution in the formula of
\S\ref{pq:maps} gives exactly the inverse transpose
actions with the inverse moduli. Thus there is no
character there.

At almost every nonsplit finite place both spherical
lattice vectors are fixed by the hyperspecials and
the rational involution preserves the self-dual
lattice. Its transport carries one such line to the
other. This follows also from the characterization by
lattice translations and modulations at odd residue
characteristic. Hence the character is trivial on
the hyperspecial. The special unitary group is split
of type $A_1$ there and has no characters, as follows
from the elementary unipotents in $\SL_2$. The
determinants of the hyperspecial fill the norm-one
torus, all of whose elements are units there. Therefore
the local character is trivial on the whole group.
Only finitely many places remain. The rational groups
satisfy weak approximation by the Cayley chart on the
skew-adjoint matrices, which has dense open image in
each local group. This proves triviality at the
remaining places as well.

Finally, in the quaternionic polarization $M+\tau M$
of Section~\ref{j-det} the involution is
$(U,V)\mapsto(\overline U+\overline V,-\overline V)$.
Use $V$ as position. The anti-symplectic change
$(U,V)\mapsto(\overline U,-\overline V)$ acts by
the indicated substitution. Follow it by the shear
$(U',V')\mapsto(U'-V',V')$. With the inverse additive
character and the homology action of Section~\ref{j-det},
this gives the phase in \eqref{pq:creal}. Equivalently
$e^{2\pi\ii bQ(X)\tau}$ is sent to the Gaussian at
$\tau-1=-\bar\tau$ in the exponent. This proves the
claimed formulas.
\end{proof}

Changing $h$ to $h^c$ in the second integral of
\eqref{pq:left} therefore pairs $\Phi_1$ with
$\CalC\Phi_2$ and $z_1$ with $z_2\circ c$. All maps
in this assertion are complex linear. Only at a real
place on a specific vector will the first transport
agree with taking complex conjugates.
\subsection{Doubling at zero}\label{pq:boundary}

Let $S$ be a finite set of rational places including
$\infty,2$ and large enough for all the data to be
unramified with the prescribed spherical normalizations
elsewhere. A superscript $S$ omits places over $S$.
Write $\Pi_L$ for the unitary base change to $L$ of
$\pi_0$. The binary formula takes the form
\begin{equation}\label{pq:rallis}
 S^\circ(m)^2=c_H L^S(1/2,\Pi_L\otimes\eta_L^{-1})
                            \prod_{v\mid S} Z_v,
\end{equation}
where $v$ runs over places of $F$ and
\begin{equation}\label{pq:raw}
 Z_v=\int_{H(F_v)}
   \langle\omega(h,1)\Phi_1,\CalC\Phi_2\rangle
          B_c\big(\sigma(h)z_1,z_2\big)\dd h.
\end{equation}
The oscillator pairing is the integral of the product in
dual position models. Fixed normalizations are absorbed
in $c_H\ne0$. We justify both the identity and the use
of the actual integral.

\paragraph{The global identity.}
Use \cite[Theorem~7.1]{GQT} for the split doubled group
of rank two with anisotropic integration group $G$.
The two input dimensions are equal to two. Thus $s_0=0$,
the Eisenstein series is holomorphic there, and
$E(0)=2I$ with the measure of that theorem. On restriction
to the two copies of $H$, pair with the two indicated
source functions. By the doubling identification of
\cite[\S11.3]{GQT}, the value of the doubled Schwartz
function at zero is the local oscillator pairing. The
additional determinant character in that identification
is trivial. The real test is finite under the pair of
compact groups by \S\ref{pq:maps}. The theta side is
\eqref{pq:left}, up to the fixed measure and the displayed
two. The Eisenstein side factors for $\Re s$ large as in
\cite[\S\S11.5--11.6]{GQT}. Its local section at $s=0$
evaluated on $(h,1)$ gives the first factor in
\eqref{pq:raw}. The second factor has the stated order
because translating the first source function on the
right by $h$ gives $\sigma(h)z_1$.

The spherical calculation of \cite[\S2C, (2-4)]{Liu}
has denominator
\[
        \zeta_F^S(2s+2)L_F^S(2s+1,\omega_{L/F})
\]
and standard numerator $L^S(s+1/2,\Pi_L\otimes\eta_L^{-1})$.
Indeed the split parameters are the untwisted base change
times the stated determinant character, and the unramified
nonsplit parameter is the restriction of the projective
transfer, with trivial torus twist. The bare dual makes
no difference by trivial central character. The displayed
denominator is finite and nonzero at zero because $L/F$
is quadratic. The numerator is holomorphic there by
cuspidality. Thus continuation gives \eqref{pq:rallis}
once the exceptional local specialization is justified.
This uses the anisotropic identity itself, avoiding the
positive-$s_0$ hypothesis of \cite[Theorem~11.4]{GQT}.

\paragraph{Local convergence at the center.}
At the real places the groups are compact. At a finite
place write $q$ for the residue cardinality. Use a flat
extension of the doubled section from $s=0$. Its value
at $(h,1)$ differs from the value at zero parameter by
a power $|\det a(h)|^s$ on the Siegel Levi. For Cartan
exponents of absolute values at most $R$ this power is
bounded in absolute value by
$q^{C(1+R)|\Re s|}$. For example the wedge of a basis
of the isotropic two-plane has its lattice norm changed
by at most $q^{C(1+R)}$ in both directions under
$(h,1)$. Iwasawa decomposition relates that change to
the determinant of the Levi or its inverse. The same
bound holds with any two fixed choices of the lattices.

At a split place take the open first test of
\S\ref{pq:maps}. The oscillator coefficient has
absolute value at most a constant times $|\det h|^{-1}$
since the substitution $Y\mapsto{}^{t}hY$ on two columns
costs $|\det h|^{-2}$. On its support $h^{-1}$ has
bounded entries, since $Y$ belongs to a fixed compact
and the matrix $({}^{t}h)Y$ belongs to a compact of
invertible matrices. Write the Cartan exponents of
$h^{-1}$ as $t+j,t$, where $j\ge0$ and $t\ge-C_0$.
Then
\[
 |\det h|^{-1}=q^{-j-2t},\qquad
       \op{vol}(K_v h K_v)\asymp q^j .
\]
Here $K_v$ denotes the integral maximal compact.
The corresponding double coset modulo the center
also has volume comparable with $q^j$, by counting
lines modulo $\varpi^j$ for a uniformizer $\varpi$.
A smooth matrix coefficient of the tempered representation
is $O(q^{-j/3})$. Indeed it lies in $L^3$ modulo center
and is bi-invariant under a fixed open subgroup of
$K_v$ of finite index. Thus the absolute integral is
bounded near zero by a constant times
\[
         \sum_{j\ge0,\ t\ge-C_0}
              q^{-j/3-2t+C(1+j+|t|)|\Re s|},
\]
which converges locally uniformly.

At a nonsplit finite place use a hyperbolic basis
of $A$. It exists since $L/F$ is unramified there
and $-1$ is a norm. The Cartan representative has
diagonal $\varpi^j,\varpi^{-j}$ with $j\ge0$.
Indeed, the determinant can be removed in the
maximal compact, leaving the split special unitary
group. In its projective image the double coset
has volume comparable with $q^{2j}$ by the same
line count. The central torus is compact. The
tempered coefficient is $O(q^{-2j/3})$ by the same
$L^3$ argument. In the position model given by one
isotropic line tensored with $B_0$ the position has
dimension four over $F_v$. Dilation by $\varpi^j$
therefore gives an oscillator coefficient
$O(q^{-2j})$, using the square root of the modulus
and compact Schwartz data. The opposite dilation gives
the same bound by changing variables. Only finitely
many compact translates occur. This again yields
an integrable bound on a neighborhood of $s=0$.
These estimates justify \eqref{pq:raw} by specialization,
including for a ramified representation at two.
\subsection{The matrix integral at a split place}\label{pq:split}

Let $R=F_v$ at a split finite place with exceptional
data. Put $F_i(l)=\Phi_i({}^{t}l)$, use a hat for the
trace Fourier transform
\[
        \widehat F(V)=\int_{M_2(R)} F(X)
                       \psi(\op{tr}(XV))\dd X .
\]
For the moment take the scalar in the pairing of
Lemma~\ref{pq:transport} equal to one, so
$\CalC\Phi_2(V)=\widehat F_2(V)$ up to a fixed factor.
Remove the singular matrices of measure zero from the
position integral in \eqref{pq:raw}. Put
\[
           Y={}^{t}u,\qquad l=u h,\qquad V={}^{t}u .
\]
With matrix additive measure, $\dd Y$ is a fixed
multiple of $|\det u|^2\dd^\times u$. The product
with $|\det h|$ becomes $|\det l|\,|\det V|$.
The character becomes
$\chi(\det l)\chi^{-1}(\det V)$. The bare coefficient is
\[
 B_c(\rho(u^{-1}l)z_1,z_2)
       = B_c\big(\rho(l)z_1,\rho(V^{-1})z_2\big),
\]
because the transported action is $c(u)={}^{t}u^{-1}$.
Thus the $l$ integral gives \eqref{pq:J}, equal to $z_1$
on the chosen test. By \S\ref{pq:boundary} the
integrals are absolutely convergent, also with absolute
values inside the position integral. We obtain, up to
the fixed measure constant,
\begin{equation}\label{pq:dualGJ}
       \int_{\GL_2(R)}
       \widehat F_2(V)\,c_2(V^{-1})\chi^{-1}(\det V)
                                   |\det V|\dd^\times V ,
       \qquad c_2(V)=B_c(z_1,\rho(V)z_2).
\end{equation}

For the original matrix coefficient $c_2$ the integral
with $F_2,\chi$ and $|\det V|^{s+1/2}$ is one, by the
open test. Apply the functional equation of
\cite[Theorem~13.1(iii),(v)]{JL} to $\rho\otimes\chi$.
At $s=1/2$ this gives precisely
\begin{equation}\label{pq:gamma}
 \Gamma(\rho,\chi)=
 \eps(1/2,\rho\otimes\chi,\psi)
       \frac{L(1/2,\rho^\vee\otimes\chi^{-1})}
            {L(1/2,\rho\otimes\chi)}
\end{equation}
for \eqref{pq:dualGJ}. The function $\Gamma$ is nonzero
and finite here by temperedness and unitarity. It is
important that there was only one Fourier transform.

If the pairing scalar is $\xi$, substitute $V'=\xi V$
in \eqref{pq:dualGJ}. The bare central character is trivial.
The change therefore multiplies this answer by
$\chi(\xi)^2$ and a fixed measure and modulus constant.
At two $\xi$ is a unit and $\chi$ is unramified, so this
additional character value is one. At fixed odd places
all such character values are dyadic units. In particular
there is no unknown power of $\chi(2)$ left in the choice
of the matrix coordinates.
\subsection{The elliptic pairing}\label{pq:circle}

Write $P_j^\circ(m)$ for the complex period before
the algebraic frame conversion. The rational torus
embedding and its normalizer are
\[
 \iota(A_1+B_1\tau)=
 \begin{pmatrix}A_1&B_1|\tau|^2\\-B_1&A_1+B_1\end{pmatrix},
 \qquad r=\begin{pmatrix}-1&1\\0&1\end{pmatrix}.
\]
They satisfy $r\iota(t)r^{-1}=\iota(t^c)$. Thus if
$v$ denotes the chosen automorphic test and
$\xi=\eta_K^{-1}$, its period against $\xi$ equals
that of $\pi_j(r)v$ against $\xi^{-1}$. This follows
by translating out the rational $r$ on the left and
changing $t$ to $t^c$. The representation is self-dual.
With local invariant bilinear pairings $B$, put
\[
 I_{j,p}=\int_{K_p^\times/\Q_p^\times}
        B\big(\pi_j(\iota(t))v_p,\pi_j(r)v_p\big)\xi_p(t)
                  \dd t ,
\]
including the analogous expression at infinity.
Waldspurger's formula \cite[\S\S II.7, III.3]{Wald} gives
\begin{equation}\label{pq:wald}
 (P_j^\circ(m))^2
   =c_j L^S(1/2,\pi_{j,K}\otimes\xi)\prod_{p\in S}I_{j,p}.
\end{equation}
The constants $c_j\ne0$ are independent of $m$.

Here are details of this use of the formula. The local
torus distinction for these representations is that of
Section~\ref{toric}. The circles at infinity have the required
weight, the split groups admit the Mellin functional,
and the nonsplit finite tests are discussed below.
The characters are trivial on the central ideles.
In \cite[(2-1)]{CST} factor the global Petersson
pairing on pure tensors as a fixed multiple of the local
pairings. For a pair of pure tensors with nonzero pairing,
multiplication clears all pairing denominators. The
$L$-factors at $S$ in the numerator cancel with the
local normalizations there. Adjoint and measure factors
are fixed. The unramified normalizations elsewhere are
one. The cleared identity is multilinear in the two
lists of local tests. In finite spans, enlarged to
contain a pair pairing nontrivially at every variable
place, such pairs are dense. It follows that the cleared
formula applies to our two lists even if a local pairing
between $v_p$ and $\pi_j(r)v_p$ is zero.

\paragraph{The split integral}

Use coordinates in which $\iota(t)$ is diagonal in
the order $t^+,t^-$. Put $a(x)=\diag(x,1)$ and take
the same additive character as in \S\ref{pq:split}.
Let $W$ be the Whittaker function of the test in these
coordinates. Write
\[
 M(W,\mu)=\int W(a(x))\mu(x)\dd^\times x,\qquad
 W^w(g)=W(gw).
\]
For each unitary character $\mu$ of the local field,
\cite[Theorem~2.18(ii)--(iv)]{JL} gives
\begin{equation}\label{pq:JL}
       M(W^w,\mu^{-1})=\Gamma(\pi_j,\mu)M(W,\mu).
\end{equation}
Indeed apply that equation to $\mu(\det g)W(g)$,
whose central character is $\mu^2$.
The second integral uses $\mu\mu^{-2}=\mu^{-1}$,
and $\det w=1$. These Mellin integrals are absolutely
convergent at the center. For example each unit-character
coefficient of the Kirillov function has its Laurent
series given by the local zeta integral. It vanishes
far enough toward negative valuations by smoothness
under upper translations. The rational zeta formula
and tempered local factors give a convergent series
on a disc of radius greater than one in the valuation
variable. Only finitely many unit characters occur.

The invariant pairing in these coordinates is,
up to a fixed factor,
\[
      B(W_1,W_2)=\int W_1(a(x))W_2(a(-x))\dd^\times x .
\]
One may check it directly. Diagonals and upper unipotents
preserve this expression, and \eqref{pq:JL} gives invariance
under $w$ by multiplicative Fourier inversion. In fact
$\Gamma(\pi_j,\mu)\Gamma(\pi_j,\mu^{-1})=1$ by applying
\eqref{pq:JL} twice, since $w^2=-1$ acts trivially and the
Kirillov model contains compact open tests detecting
each $\mu$. The argument $-x$ contributes the same
$\mu(-1)$ in both directions. This also proves
nondegeneracy by the compact open tests.

In the split coordinates $r$ is $a(u)w$ up to the
center. With $\chi$ the character of $t^+/t^-$
in $\xi$, integrate first in that ratio and then in
$x$. In the first integral change variables from the
ratio $t$ to $tx$, and in the second put $y=-ux$.
The result, up to the fixed factor, is
\begin{equation}\label{pq:torus}
      \chi(-u) M(W,\chi)M(W^w,\chi^{-1})
           =\chi(-u)\Gamma(\pi_j,\chi)M(W,\chi)^2 .
\end{equation}
The change of variables is allowed also with absolute
values by the convergence just noted.

At two the matrix diagonalizing $\iota$ in the ordered
marking is integral with integral inverse. Indeed
$\tau-\bar\tau$ is a unit and the first line is the
connected one in Section~\ref{toric}. Hence $u$ is a unit.
The depleted local test is $W(a(x))=\one_{\Zt^\times}(x)$.
With the unit group given volume one, $M(W,\chi)=1$.
The distinguished component in \eqref{pq:J} uses precisely
$\chi$, by the pullback from $K$ and the choice of the
first split projection in both copies. Also $D'$ is a
square at two. Thus the product of the two factors in
\eqref{pq:torus} at two agrees up to a fixed nonzero
constant with that of \S\ref{pq:split} at the two
places of $F$ over two. This equality includes the
special and supercuspidal cases.

\paragraph{The finite tests away from two}

At an odd split prime the chosen Mellin integral has
a nonzero value at the trivial character. For the
oriented newvectors of $f$ it is the central Euler
factor, with a possible fixed translation. This follows
from the newvector expansion on the diagonal. For
$f_{D'}$ one may choose compact open Kirillov tests at
the exceptional split primes. Thus \eqref{pq:torus} is
nonzero there at the comparison character.

At a nonsplit prime of $K$ the characters of the
compact local torus quotient are trivial along the
chosen branch. The unramified representation with the
maximal-order embedding admits its spherical test. In
the unramified field case, the torus modulo the center
lies in the integral compact modulo the center. In the
ramified case there is also the coset of a uniformizer.
Its normalized spherical coefficient has modulus at
most $2\sqrt p/(p+1)<1$, by the degree-$p$ Hecke
operator and temperedness. The torus average therefore
does not vanish. The lattice $\Z_p+\Z_p\tau$ and the
reflection $r$ preserve the stated integral model.
For $p\mid D'$ inert in $K$, the additional twist has
a principal series model with trivial central character.
Restriction to the field torus is the regular action
on its compact quotient, by transitivity on the
projective line with central stabilizer. Choose its
invariant vector. Both it and its reflection span
the same line. The pairing on that line is nonzero by
averaging and nondegeneracy. These choices realize
the required local tests and keep all levels fixed.
\subsection{The compact integral and the circle}\label{pq:real}

Work at one real place. Set $y=\Im\tau$.
In the quaternionic model use the positive determinant
form $Q$ and $G_z(X)=\exp(2\pi\ii b Q(X)z)$, with
$b$ a dyadic unit. For the operator
$\delta_\ell=(2\pi\ii)^{-1}(\partial_z+\ell/(z-\bar z))$
raise the subscript by two at each iteration.
The vector in Section~\ref{raised} is
\begin{equation}\label{pq:gaussian}
 \phi_{n,d}=
 b^d\,\delta_{2k}^d\big((bX_{22})^n G_z\big)\big|_{z=\tau}.
\end{equation}
The scale $b^d$ here is part of the assertion used
from that calculation. The determinant creation has
leading multiplier $b^2 Q(X)$, and the heat identity
accounts for the lower terms.

\begin{lemma}\label{pq:compact}
For probability Haar measure on $H(F_v)$ at this real
place, the integral \eqref{pq:raw} equals
\[
                         \frac{\|\phi_{n,d}\|^2}{n+1}
\]
up to the fixed scalar in the oscillator transport.
\end{lemma}

\begin{proof}
After the Gaussian is removed, the polynomial in
\eqref{pq:gaussian} is $(bX_{22})^n$ times a real polynomial
in $bQ(X)$ and $1/(4\pi y)$. This follows by induction
with the displayed $\delta_\ell$. Formula \eqref{pq:creal}
sends $G_\tau$ to $\overline{G_\tau}$ and carries the
polynomial to its conjugate, since $n$ is even. Thus
the oscillator factor in \eqref{pq:raw} is
\[
   \|\phi_{n,d}\|^2\, h_{11}^n (\det h)^{d+1} .
\]
Indeed the row polynomial is the highest vector in the
type of \S\ref{pq:maps}. Orthogonality of the torus
weights leaves its highest matrix entry. The coefficient
of $\sigma(h)$ between the chosen functionals for $B_c$
is $\overline{h_{11}}^n (\det h)^{-d-1}$. Integration
leaves the mean of $|h_{11}|^{2n}$. The first column
is uniform on the unit sphere in $\C^2$, so $|h_{11}|^2$
is uniform on $[0,1]$. This gives the stated factor.
\end{proof}

\paragraph{An explicit raising calculation}

For comparison with the toric integral, take the
Iwasawa matrices and the three real Lie elements
\[
 g_z=\begin{pmatrix}\sqrt{y_z}&\Re z/\sqrt{y_z}\\0&1/\sqrt{y_z}\end{pmatrix},
 \quad y_z=\Im z,\quad
 H_0=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad
 X_0=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 w=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
In a unitary representation with compact weight convention
$\exp(\theta w)v=e^{\ii\ell\theta}v$, write
\[
        R_+=-\frac{H_0+\ii X_0}{8\pi},\qquad
        R_-=-\frac{H_0-\ii X_0}{8\pi}
\]
for the corresponding differentiated operators. Then
\begin{equation}\label{pq:iw}
  \delta_\ell\big(y_z^{-\ell/2}\pi(g_z)v\big)
      =y_z^{-\ell/2-1}\pi(g_z)R_+ v .
\end{equation}
Indeed $g_z^{-1}\partial_z g_z=(X_0+w-\ii H_0)/(4y_z)$.
The $w$ term cancels the scalar term from the derivative
of $y_z^{-\ell/2}$ and the weight connection. This
calculation fixes the scale at every degree.

For a lowest vector $v$ of weight $2k$,
$R_-v=0$ and $[R_-,R_+]=\ii w/(16\pi^2)$ give
\[
 R_-R_+^{j+1}v=-\frac{(j+1)(2k+j)}{16\pi^2}R_+^j v .
\]
Since $R_+^*=-R_-$, put
\[
             A_d=\frac{d!\,(2k)(2k+1)\cdots(2k+d-1)}
                              {(16\pi^2)^d},\qquad A_0=1.
\]
Then $\|R_+^d v\|^2=A_d\|v\|^2$.

Use the scalar action in the oscillator with the
upper-half-plane convention of Section~\ref{j-det}.
The harmonic vector $\phi_*=(bX_{22})^nG_{\ii}$ is
a lowest vector of weight $2+n=2k$. Its Iwasawa
family in \eqref{pq:iw} is $(bX_{22})^nG_z$, by dilation
in four real dimensions and the quadratic phase.
Consequently
\begin{equation}\label{pq:leftreal}
                 \|\phi_{n,d}\|^2=
             b^{2d}y^{-2m} A_d\|\phi_*\|^2 .
\end{equation}

\paragraph{Reflection in the elliptic pairing}

Take the holomorphic lowest vector $v_*$ of $\pi_j$
of weight $2k$ and use the raised torus vector
$u_d=y^{-m}\pi_j(g_\tau)R_+^d v_*$. This is the
archimedean test in $P_j^\circ(m)$ by \eqref{pq:iw}.
The torus acts on it by $(t/\bar t)^m$, since $\iota(t)$
fixes $\tau$ with automorphy factor $\bar t$.
Thus the real integral in \eqref{pq:wald} with probability
measure gives $B(u_d,\pi_j(r)u_d)$. Write
$J=\diag(-1,1)$. The equality $\Re\tau=1/2$ gives
$r g_\tau=g_\tau J$. Conjugation by $J$ interchanges
$R_+$ and $R_-$. Invariance of the bilinear pairing
and the same lowering calculation now yield
\begin{equation}\label{pq:rightreal}
 B(u_d,\pi_j(r)u_d)
     =y^{-2m} A_d B(v_*,\pi_j(J)v_*).
\end{equation}
Explicitly, move one $R_+$ from the first slot with
a minus sign, commute it through $J$ and apply $R_-$
to the second raised vector. The two minus signs
cancel. The last pairing of extremal vectors is
nonzero by nondegeneracy and the multiplicity-one
opposite weights in the discrete series.

Comparing \eqref{pq:leftreal} and \eqref{pq:rightreal} shows
that $y^{-2m}$, the full factorial and the powers of
$16\pi^2$ cancel at each matched place. The remaining
variable factor is $b^{2d}$. In particular a factor
of two in the imaginary part of $\tau$ has no effect
on the dyadic estimate.
\subsection{Reassembling the normalized periods}\label{pq:product}

\begin{proof}[Proof of Lemma~\ref{square}]
First work with the three complex scalars. The partial
$L$-values in \eqref{pq:rallis} and \eqref{pq:wald} satisfy
\[
 L^S(1/2,\Pi_L\otimes\eta_L^{-1})
       =\prod_{j=0,1}L^S(1/2,\pi_{j,K}\otimes\eta_K^{-1}).
\]
Indeed $L/K$ is the quadratic extension cut out by the
restriction of the character of $D'$, and $\eta_L$ is
the norm pullback of $\eta_K$. The identity follows from
the unramified factors by continuation.

Put this product in \eqref{pq:rallis}. Each factor in
\eqref{pq:wald} outside its partial $L$-value is nonzero
on a sufficiently small dyadic neighborhood on the
branch. For the real places this is \eqref{pq:rightreal}.
At two the statement follows from \eqref{pq:torus}.
At the fixed odd places we explain the neighborhood
in a moment. Hence we may replace the two partial
values by \eqref{pq:wald} divided by \emph{local} factors
and fixed constants. This works even if one or both
partial values vanish.

The contribution of the two real places is a fixed
nonzero scalar times $\prod_{v\mid\infty} b_v^{2d}$
by \S\ref{pq:real}. At two \eqref{pq:gamma} and
\eqref{pq:torus} cancel before any estimate. At a nonsplit
finite place of $L/F$ the local data in \eqref{pq:raw}
are fixed, since $\eta$ is trivial on that compact
torus along the branch. Thus even a vanishing fixed
factor here would only make the binary scalar zero.

At a fixed odd place, unramified parameters of the
characters are $m$-th powers of algebraic dyadic units.
Indeed an idele supported away from two can be raised
to a fixed power and expressed modulo the level units
using a principal generator which is a unit at two.
Evaluation by the integral infinity type gives the
assertion. These powers tend to one on the torsion
branch. At a split place the variable local factors
in \eqref{pq:gamma} and \eqref{pq:torus} are rational functions
of the unramified parameters, up to fixed scalars.
Their coefficients can be taken algebraic. For the
Euler factors this follows from the algebraic
newform parameters. An unramified twist multiplies
the local epsilon factor at the center by a fixed
integral power of the twist parameter, as follows
also by shifting the zeta variable in the functional
equation. The Mellin integrals here are either the
newvector series or compact open tests with fixed
translations. At the trivial character the Euler
denominators are nonzero by temperedness, and the
Mellin values in the denominator are nonzero by
\S\ref{pq:circle}. Nonsplit elliptic factors are
fixed and nonzero there. This proves the asserted
local nonvanishing and gives the dyadic bound on the
ratio, after absorbing all fixed scalars.

Finally pass from the three complex scalars to their
algebraic frames. Use the lattice with basis $1,\tau$
and a CM differential generating at two.
At one real place the binary scale is
$(2\pi\ii/\Omega)^{2m}$ up to powers of algebraic
dyadic units. The four basic half-weights and the
$n+2d$ creations have total weight $2+n+2d=2m$.
In the elliptic calculation the raised weight is
$2k+2d=2m$ for that same lattice. This is the
common differential convention of Sections~\ref{j-det}--\ref{toric}.
One can use the same $\Omega$ at both places since
the CM type is induced from $K$. In particular the
integral quaternionic polarization at two has unit
transition determinant by $\tau-\bar\tau\in\Zt^\times$
in the selected embedding. The changes of fixed CM
lattices prime to two and of generating differentials
give only units in the two copies. There are two
matched pairs. Squaring the normalized quantities
therefore introduces no remaining power of a
transcendental period.

We obtain \eqref{scaled} with $b_m$ algebraic and
bounded and with a fixed complex constant. If any
$S(m)$ on this branch segment is nonzero, division
at that single weight shows the constant algebraic,
since all three normalized quantities are algebraic.
If all $S(m)$ vanish, take $c_*=0$. The asserted
implication of the limits now follows in the chosen
dyadic embedding.
\end{proof}

\paragraph{Uniformity after projection.}
In the mixed expansion at index zero all occurrences
of the hyperbolic column vanish. This leaves precisely
the binary monomials above. At the fixed odd places the
projected maps have bounded denominators by the fixed
level argument of \cite[\S5.5]{OA}. At each dyadic place the
following sharper support property suffices. In the
boundary bases of Section~\ref{mixed}, a change $g$
of finite frame preserves the span of the first three
columns modulo $2^s$. Thus the last row of $g$ is
zero modulo $2^s$ on those columns. Projecting to
$x=0$ amounts, up to a fixed normalization, to taking
\[
        \Phi_B(B)=\int_{\Qt^2}
                      \Phi_v\big((0,B,u)g\big)\dd u
\]
where $B$ has two columns. A nonzero integrand forces
$B,u$ integral by $g^{-1}\in\GL_4(\Zt)$. The first
block then reduces modulo two to
$B\,g_{\{2,3\},\{1,2\}}$. By \eqref{headtest} this
block has rank two, so $B\in\GL_2(\Zt)$. Thus the
projected integral in \eqref{pq:J} has only
unit determinants. The integration levels are fixed.
All bare translates are bounded on this compact,
including in the algebraic type $\rho_a$ since both
the matrices and their inverses are integral.
The compact determinant twists on the representatives
themselves are units. It follows that every constant
coefficient on the canonical ordinary branch tends to
zero with a common precision.
\section{Detecting a positive index}\label{positive}

We want a choice of the data for which the entire upper
theta form cannot tend to zero with the constant terms.
The test at two has to retain the shape \eqref{headtest}.

\begin{proposition}\label{unitcoef}
There are choices at fixed levels and weights $m_i$ tending
to infinity in $\R$ and to zero on the specified dyadic
branch for which a positive Fourier--Jacobi coefficient
on the canonical branch has valuation bounded from above.
One may test its value at a prime-to-two torsion and on
a prescribed test monomial varying with the weight.
\end{proposition}
The proof occupies this and the following sections
through Section~\ref{return}. We first isolate the source
period and the exact finite restrictions. Then we prove
nonvanishing with both binary tests cut to units. Finally
we vary the two degrees independently and restore the
second test.

\subsection{The norm-one orbit}
We use index one. At nonsplit places take the mixed
$x$-lattice $A(\OO_L)$, adjusting the complementary
hyperbolic lattice dually. Primitive norm-one vectors
form one orbit of the maximal compact over these
unramified odd places. Indeed the primitive vector
splits off an orthogonal line with unimodular complement,
and the remaining lines are isometric by their norm classes.
This hyperbolic choice and the homotheties of
Section~\ref{type} give the matched spherical tests.
Use $x=e_1$ on the source and its stabilizer
$T=\op{diag}(1,U(1))$. Let $\phi\in\pi^\vee$ at
infinity pair with the highest vector of Section~\ref{type}.
We can take a finite tensor, spherical at the nonsplit
places, so that its restriction to $[T]$ is nonzero.
Indeed one can translate to a nonzero value at split
places, removing the nonsplit components as in
\cite[\S6.1]{OA} using strong approximation for $\SU(A)$
away from a split place and the full determinant on the
nonsplit maximal compacts. To see why retaining the
particular archimedean vector is allowed, its automorphic
function cannot be zero at \emph{all} finite arguments
with infinity argument one. Rational left translation
and density at infinity would then make it zero everywhere.
Density follows already by the rational Cayley chart
and weak approximation. In the strong approximation step
we may also require the rational transformation to be
arbitrarily close to the identity at infinity. In fact,
starting with a nonzero value at $(1,g_f)$, the value at
$(1,\gamma_f g_f)$ is that at $(\gamma_\infty^{-1},g_f)$,
which stays nonzero for this choice. Thus the prescribed
weight vector is retained. At the fixed levels and fixed real
type, the choices may be taken algebraic since the space
of tensors is spanned over $\C$ by the algebraic ones.

The $T_\infty$ weight of the bare $\phi$ is $+a$
at each real place, since the highest source weight is
$(a,-a)$. By Fourier expansion there is a character
$d_0$ of parallel weight $-a$ with
\[
             I_T=\int_{[T]}\phi(s)d_0(s)\dd s\ne0 .
\]
It is unramified at nonsplit finite places and $C^a d_0$
has finite order. Normalize $[T]$ to mass one and put $H=U(B)$,
also anisotropic. This is a fixed algebraic average
up to the fixed Haar volume. A diagonal translation in
$T$ at two makes the integral lower unipotent fix the
source vector, at the cost of a nonzero constant.

For $d_1+d_2=d$ use at each real place the test
\begin{equation}\label{nonconstant}
                  Z_{1,e}^{n}\,p_{e,B_1}^{d_1}p_{e,B_2}^{d_2}.
\end{equation}
Unfold the mixed coefficient at norm one as in
\cite[Lemma 6.1]{OA}. We detail the extra projection.
We may average first by right translation of the
source by its compact real group in \eqref{theta},
before unfolding the rational orbit. This gives Schur
orthogonality between the compact row representation
and the bare dual, after cancellation of determinant
characters. The resulting invariant contraction is a
sum over the row weights, with the pairing on a highest
vector divided by $n+1$ at each place. At $x=e_1$
the hyperbolic column takes values $(1,0)$ on these
variables by Section~\ref{j-det}. Every lower row weight
replaces at least one $Z_{1,e}$ by $Z_{2,e}$, the
minors transforming only by determinant. Hence only the
specified highest row survives and the bare component
is exactly $\phi$. The two minors select just the second
row on the binary columns. The fixed power $n$ contributes
no extra contractions since the column creations insert
the isotropic position coordinates. The row-one Heisenberg
function is consequently the same fixed one as in
\cite[Lemma 6.1]{OA}.

All rational norm-one vectors are conjugate by Witt
extension. The rational sum therefore unfolds to integration
over $T(F)\backslash U(A)(\mathbb A_F)$, with finite places
cut to compact subsets modulo $T$ by the $x$-test.
At split odd places we can initially take arbitrarily
small transverse supports. At two the first column can
be restricted to a small neighborhood of $e_1$. The
integral dual position pairing to one with it then lies
in the orbit given by the deep congruence subgroup
and the integral lower unipotent. This leaves an arbitrary
fixed unit test on the second coordinate of $B_1$ and
the integer test on the corresponding coordinate of
$B_2$. This is precisely the finite cut in that lemma,
including at residue cardinality two. Explicitly for
the first position equal to $e_1$, a dual integral
column pairing to one has entries $1,t$, $t\in\Zt$.
These are obtained from $e_1$ by the lower unipotent.
Its transpose fixes the second entry of the first
binary test and preserves the full integral conditions.
A sufficiently deep congruence subgroup handles any
allowed perturbation of the first position. The
remaining compact integrations have fixed nonzero volumes.
The row-one evaluations
may be chosen at odd Jacobi torsion after each fixed
split odd translation of the two binary tests, by the nonzero Fourier expansion argument
of that lemma. More explicitly, at each of the finitely
many required binary representatives the first-row finite
test is nonzero. Choose a rational position in its support
by approximation. Its Gaussian is nonzero, and the
corresponding frequency in the real Heisenberg variable
detects it. Odd Jacobi torsion is dense, including with
the prescribed finite congruence conditions on rational
translates. Thus a fixed finite list of nonzero first-row
evaluations suffices. After moving each such argument to
zero the splitting of the differential sequence is integral
at two. All changes involve fixed factors or powers of
the units described in Section~\ref{mixed}.

\subsection{The joint scalar}\label{joint}

Let $\rho$ be the action of $T(\Af)$ on the second-row
oscillator for $Le_2\otimes_L B$. In the mixed model it is the
action left after the change on the hyperbolic variable, with
trivial action on the first row. Indeed these are orthogonal
symplectic factors. Remove the natural pullback on the
hyperbolic position in $A$, of modulus one. The resulting
operator commutes with the first-row Heisenberg action and
acts on the second row by the indicated symplectic change.
The rational sum is invariant under $T(F)$ by Poisson
summation, or by testing the full kernel on fixed other
factors of nonzero rational sum.

Write $\Lambda$ for summation over the rational positions
of the second row. Put $\Theta_\Psi(t)=\Lambda(\rho(t)\Psi)$.
Use the following conventions.
\begin{itemize}
\item At each real place take the monomial of degrees $d_1,d_2$
on the two columns in the CM frame. Its $T$-weight including
vacuum is $1+d_1+d_2$.
\item At nonsplit finite places take the matched lattice
vectors, fixed by $T(F_v)$. The lattice is an orthogonal
sum for the two columns. These places have odd residue
characteristic.
\item At split finite places write $T(F_v)=F_v^\times$
using the distinguished component. In covector positions,
$\rho_v(t)\Psi(Y)=|t|_v\Psi(tY)$ for $Y\in F_v^2$.
Indeed the rank-four formula has $|t|_v^2$, and the
partial Fourier transform on the last column removes one
power of $|t|_v$.
\end{itemize}

Up to the fixed projection and first-row factors, the unfolded
quantity to detect is
\begin{equation}\label{goal-int}
       \int_{[T]}\phi(t) C^{-m}(t)\Theta_\Psi(t)\dd t .
\end{equation}
This uses the mixed norm-one calculation of
\cite[Lemma 6.1]{OA} with the preceding highest row.
At split odd places one can prescribe arbitrary fixed
second-row tests using small transverse support.
At two the first column allows an arbitrary test on units,
and the second column requires the integer test. To see explicitly the effect of a perturbed
head, let $a_0\equiv e_1\bmod 2^s$ and
$b=(b_1,b_2)^t$ be integral with $a_0^t b=1$.
The matrix with rows $a_0^t,(-b_2,b_1)$ has determinant
one, is lower unipotent modulo $2^s$, and sends $b$ to
$e_1$. This gives the same test conditions. We first
replace the second column test by its unit cut in a
scalar calculation, before using \eqref{goal-int}
for the actual form.
\section{One classical specialization}\label{norm}

Fix two sufficiently large positive degrees $D_1,D_2$, put
$m_0=k+D_1+D_2$, and write $\xi=C^{m_0}d_0$. We may impose
any fixed divisibility on $m_0$. Its choice is made precise
in \S\ref{branch}. The weight of $\xi$ is $D_1+D_2+1$.
We first show that for suitable pure data at these degrees,
with both dyadic positions restricted to units,
\begin{equation}\label{witness}
                  \int_{[T]}\Theta_\Psi(t)\xi(t)^{-1}\dd t
                             \ne0 .
\end{equation}

Use the doubling calculation of \cite[\S\S11.2--11.3]{GQT}
for the lift from $T$ to $H$, with $\chi_B=1$. For the other
splitting choose a Hecke character restricting to
$\omega_{L/F}$ on $\mathbb A_F^\times$. One can prescribe
$z/|z|$ at infinity and use a sufficiently deep split odd
conductor. In a principal compatibility relation the ratio
of the principal element to its conjugate is a unit everywhere
and has modulus one at infinity, hence is a root of unity.
Take the conductor deep on both conjugate primes above a split place, so that congruence to one forces that root to be one. Compatibility
then reduces to the product formula for $\omega_{L/F}$,
unramified at all finite places. Extend across the finite
ray quotient by taking roots in the circle.

Denote the joint action of $T\times H$ for these splittings by
$\omega$. We allow
\[
                \omega(t,1)=\alpha(t)\rho(t),\qquad
                \mu=\alpha\xi .
\]
The ratio is a fixed unitary character by uniqueness for
the Heisenberg representation. It is trivial on $T(F)$
by invariance of the rational sum for both actions. In
particular $\mu$ has nonzero infinity weight for large
$D_1+D_2$. Put
\[
     \mathcal L_\Psi(h)=
          \int_{[T]}\Lambda(\omega(t,h)\Psi)\mu(t)^{-1}\dd t .
\]
Thus $\mathcal L_\Psi(1)$ is the left side of
\eqref{witness}. This allowance for different splittings
also makes all local tests below calculable in $\rho$.

\subsection{The rank-one Euler product}\label{euler}

Double the Hermitian line to its sum with its negative, write
$G=U(1,1)$ and let $P$ stabilize the diagonal line. Use the
Siegel--Weil section $\Phi_s$ attached to the pair
$\Psi,\overline\Psi$ by \cite[\S\S6.2, 11.3]{GQT}, with the
standard extension in $s$. Here $n_{\rm dbl}=1$, the dimension
of $B$ is two and its Witt index is zero. By the anisotropic
formula \cite[Theorem 7.1]{GQT} the series is holomorphic at
$s_0=1/2$. Its integral over $[T]^2$ against
$\mu(t_1/t_2)^{-1}$ there is, up to a positive constant,
$\|\mathcal L_\Psi\|^2_{[H]}$. Indeed the doubling isomorphism
takes evaluation at zero to the inner product and the doubled
theta sum to the product with the conjugate. The determinant
twist in \cite[\S11.3]{GQT} is trivial. In particular
\[
    \Phi_{v,s_0}(t,1)=\langle\omega_v(t,1)\Psi_v,\Psi_v\rangle
\]
with the pairing linear in the first argument. We take
unit spherical vectors at good places. At infinity the
torus pair is maximal compact in the doubled group and
the two weight vectors give a finite compact type.

Every rational isotropic line is the graph of a unique
element of $T(F)$. The action of $T(F)^2$ has just one orbit
with diagonal stabilizer. On that diagonal the inducing factor
is one for all $s$. Unfolding first for large $\Re s$ thus gives,
up to a fixed positive volume, the product of
\[
       Z_v(s)=\int_{T(F_v)}\Phi_{v,s}(t,1)\mu_v(t)^{-1}\dd t .
\]
Use volume one on unit groups and compact tori almost
everywhere. The identity continues meromorphically, as in
\cite[\S11.5]{GQT}.

Put $u=s+1/2$. At a good split place of residue size $q$
the spherical section on $t=\varpi^j$ equals $q^{-|j|u}$.
Indeed the parabolic in $\GLt$ fixes $(1,1)$ and its
factor is $|a/d|^u$ on the line and quotient. For
$g=\td(t,1)$ one has
\[
          |a/d|=1/(|\det g|\,\|g^{-1}(1,1)^t\|_\infty^2),
\]
using the local maximum norm and an integral primitive basis.
The sum over $j\in\Z$ is
\[
 Z_v(s)=\frac{1-q^{-2u}}{
        (1-\mu_v(\varpi)q^{-u})(1-\mu_v(\varpi)^{-1}q^{-u})}.
\]

\subsection{Nonvanishing of the norm}\label{locals}

At a good inert place $Z_v=1$ by compactness and sphericity.
Set $\nu(z)=\mu(z/z^c)$ on $\mathbb A_L^\times$. At an inert
unramified place the uniformizer comes from $F$ and has
$\nu$-value one. Hence, outside a finite set $S$ including
infinity and two, the product is
\begin{equation}\label{quotient}
        \prod_{v\notin S}Z_v(s)=
                       \frac{L_L^S(u,\nu)}{\zeta_F^S(2u)} .
\end{equation}
It has a finite nonzero value at $u=1$. Here is the argument.
The characters $\nu,\nu^2$ are nontrivial on the archimedean
unit circles. Their Hecke functions are holomorphic at one
\cite[Corollary 2.3.13]{Zh}, also after removing the indicated
factors. For real $\sigma>1$,
\[
   \zeta_L^S(\sigma)^3\,|L_L^S(\sigma,\nu)|^4
                       |L_L^S(\sigma,\nu^2)|\ \ge\ 1,
\]
by $3+4\cos x+\cos(2x)=2(1+\cos x)^2$ in the logarithms.
A zero of the first Hecke function contradicts the simple
pole of the zeta function.

At a place in $S$ compute $Z_v(s_0)$ by integrating
$\langle\rho_v(t)\Psi_v,\Psi_v\rangle\xi_v(t)^{-1}$.
\begin{itemize}
\item At infinity and at nonsplit finite places this is
the integral of a positive constant, by the weights and
the matched lattice vectors respectively.
\item At every split finite place in $S$, including those
over two, take
\[
    \Psi_v(Y)=\xi_v(Y_1)\ind_{\OO_v^\times}(Y_1)
                                     \ind_{\OO_v^\times}(Y_2).
\]
The matrix coefficient is zero off the units and equals
$\xi_v(t)\|\Psi_v\|^2$ on the units. This gives a positive
integral.
\end{itemize}
These local evaluations require no limiting cancellation.
At split places the standard section at $s$ differs from
its value at $s_0$ by the nonzero Iwasawa modulus to
$s-s_0$, so the support stays compact on $(t,1)$.
The other tori are compact. Together with \eqref{quotient}
this proves $\mathcal L_\Psi\ne0$.
\section{Moving the value with the allowed tests}\label{move}

We show that \eqref{witness} can be obtained by changing only
the data at split odd places. Choose $h$ with
$\mathcal L_\Psi(h)\ne0$. We may multiply on the right by
a sufficiently small archimedean element while keeping that
value nonzero. At nonsplit finite places the hyperspecial
group of $H$ preserves the line of the matched vector.
Indeed it preserves the self-dual lattice in the symplectic
space of the row. The lattice vector is the unique line of
invariants under the associated lattice translations and
modulations in the Heisenberg model, with the usual
half-pairing integral at these odd places. A change of
splitting acts only by a scalar. At two retain a sufficiently
small open stabilizer of the actual tests.

First use weak approximation on $T$ to choose
$\delta\in T(F)$ so that the determinant of
$h'=\td(\delta,1)h$ is sufficiently close to one at
infinity and above two. Weak approximation follows from
the rational circle parametrization. At each nonsplit
finite place the determinant is already a unit. A diagonal
unit there belongs to the matched compact, since the two
columns have the same lattice scale.
Write $h'=\td(\det h',1)h''$, $h''\in\SU(B)(\Af)$.
By strong approximation on $\SU(B)$ outside a split odd
place, find a rational special unitary element $q$ so that
$q h'$ is as close to one as required at infinity and two
and belongs to the matched compacts at all nonsplit
finite places. Explicitly approximate
$\td(\det h',1)(h'')^{-1}\td(\det h',1)^{-1}$ there.
This is an open adelic condition. The group is simply
connected, absolutely almost simple and split of type $A_1$
at the omitted place, as required in
\cite[Theorem 2.3]{Ra}.

Now multiply $q h'$ on the right at infinity by the inverse
of its infinite component. Automorphy and the initial choice
of neighborhood preserve nonvanishing. At the controlled
finite places we may strip off the compact factors, at most
multiplying by a nonzero scalar. Move the remaining split
odd components into $\Psi$. This proves nonvanishing at
identity. Each new split odd test is a finite linear
combination of products of algebraic-valued tests on the
columns, by decomposition into compact open boxes. Keep one
product with nonzero integral. This proves \eqref{witness}.

\subsection{A finite quotient with independent translations}\label{classes}

Keep these data fixed, including the unit cuts. Let
$K_f\subset T(\mathbb A_{F,f})$ be compact open, fixing the
second-row tests and the source function and in the kernels
of $C$ and $d_0$. At nonsplit finite places take the whole
torus. The quotient
\[
                  J=[T]/(T_\infty K_f)
\]
is finite, since it is discrete and compact. Choose representatives
$r_j$ supported at split odd places. Indeed the factors at
two can be removed modulo $K_f$ by weak approximation on
$T$. Let $\Gamma$ be the subgroup generated by these
representatives and let $\Gamma_0$ be the kernel of $\Gamma\to J$.

For $x\in\Gamma$ translate just one of the two position
tests by
\[
                 \Psi_i(Y)\longmapsto |x|^{1/2}\Psi_i(xY)
\]
in split coordinates, with the product of the local moduli.
Write $V_{i,d}(x)$ for the resulting unary rational sum at
degree $d$ at both real places. Here the polarization for
the rational sum is a direct sum on the two columns, with
the separate finite tests transported into it. Thus
$\Theta_\Psi(t)=V_{1,d_1}(t)V_{2,d_2}(t)$ for $t\in\Gamma$.
Independent translates $x,y$ change this to
$V_{1,d_1}(tx)V_{2,d_2}(ty)$. The same $K_f$ fixes the
translated product since the two split translations commute
with the joint action of $T$. No separate global splitting
of the two unary actions is needed.

Put
\[
        W_{i,d}(x)=C(x)^{D_i-d} V_{i,d}(x) .
\]
For any $\gamma\in\Gamma_0$ one has
\begin{equation}\label{paired-law}
 W_{1,d_1}(\gamma x)W_{2,d_2}(\gamma y)=
       \xi(\gamma)W_{1,d_1}(x)W_{2,d_2}(y).
\end{equation}
Indeed the product before this normalization transforms by
$C^m d_0$ on $T(F)T_\infty K_f$, by automorphy, the weight
$1+d_1+d_2=m-a$ and invariance. The correction changes
$C^m$ to $C^{m_0}$. This works for arbitrary nonnegative
degrees.

\subsection{Separating two nonzero functions}\label{separate}

By \eqref{witness} the product at the initial degrees is
nonzero at some representative $r_{j_0}$. In
\eqref{paired-law} hold one degree and its argument at
these values, first in one column and then in the other.
This gives characters $\lambda_i$ of $\Gamma_0$ with
\[
   W_{i,d}(\gamma x)=\lambda_i(\gamma)W_{i,d}(x),\qquad
                     \lambda_1\lambda_2=\xi|_{\Gamma_0}.
\]
Indeed both translated reference values stay nonzero,
and composing two translations proves multiplicativity.
The multipliers are algebraic. Each is a ratio at the same
degree, so the common period cancels by Theorem~\ref{measure-thm}.
Extend $\lambda_1$ to an algebraic-valued character
$\beta_1$ on $\Gamma$ by successively adjoining roots
for generators of the finite quotient. Put $\beta_2=\xi/\beta_1$.

Define functions on $J$ by
\[
     A_{i,d}([x])=W_{i,d}(x)/\beta_i(x),\qquad
     R([x])=\phi(x)d_0(x).
\]
Write $\mathbb E$ for a uniform mean over $J$.
At the initial degrees \eqref{witness} gives
$\mathbb E_j A_{1,D_1}(j)A_{2,D_2}(j)\ne0$.
Thus there is a character $\chi$ of $J$ with
\begin{equation}\label{separate-frequency}
 \mathbb E_j A_{1,D_1}(j)\chi^{-1}(j)\ne0,\qquad
 \mathbb E_j A_{2,D_2}(j)\chi(j)\ne0 .
\end{equation}

For translates $x=r_p$, $y=r_q$, divide \eqref{goal-int} by
$C(x)^{d_1-D_1} C(y)^{d_2-D_2}\beta_1(x)\beta_2(y)$.
Since $\beta_1\beta_2=C^{m_0}d_0$, the result is
\[
     P(p,q)=\mathbb E_j R(j) A_{1,d_1}(jp)A_{2,d_2}(jq).
\]
Consequently
\begin{equation}\label{project}
 \mathbb E_{p,q} P(p,q)\chi^{-1}(p)\chi(q)=
 I_T\big(\mathbb E_j A_{1,d_1}(j)\chi^{-1}(j)\big)
     \big(\mathbb E_j A_{2,d_2}(j)\chi(j)\big).
\end{equation}
Indeed replacing $p,q$ by $jp,jq$ in the two independent
means introduces $\chi(j)$ and its inverse, so the remaining
mean is $\mathbb E_j R(j)=I_T$. All denominators are fixed.
\section{Choosing the degree discs before the tests}\label{branch}

The size of $J$ and the representatives may depend on the
classical pair. We explain why no circular choice of that
pair occurs.

Fix a compact open $K_C$ in the finite kernel of $C$, using
the full units at two. If $h$ is the exponent of the finite
group $[T]/(T_\infty K_C)$, then for every $x$ supported
at split odd places write
\[
                  x^h=\gamma t_\infty u,\quad
     \gamma\in T(F),\quad u\in K_C.
\]
The element $\gamma$ is a unit above two. Thus
$C(x)^h=C(t_\infty)$ is a product of conjugates of
$\gamma^{-1}$ and is algebraic. After the fixed dyadic
embedding it lies in $\Zt^\times$ since the prime $2$ splits
completely. In particular $C(x)^{2h}\in1+8\Zt$ there.
All values of $C$ used in \S\S\ref{classes}--\ref{separate}
are therefore algebraic dyadic units, and the same is true
of $d_0$ by finite order of $C^a d_0$.

Use the same logarithmic CM frames in every evaluation of
the two unaries, as in Sections~\ref{frames} and~\ref{units}. Normalize each
column of degree $d$ at both real places by the common
period of weight $1+2d$ before transport and by the
logarithmic differential ratio afterwards. This is the
trace form on $F$ of Section~\ref{units}, with pairing factor $-Db_0$.
All split odd translations change only the tame tests.
Multiplying an entire column by its normalization preserves
\eqref{project} with the corresponding product on the left,
and preserves the nonvanishing in \eqref{separate-frequency}.
Use algebraic transport before including any nonalgebraic
dyadic frame units.

Choose $M$ divisible by $2h$, the prescribed torsion orders,
and enough to interpolate powers of any additional fixed
CM frame units. For the latter it suffices to take each
$M$-th power within distance $<1/2$ of one. These frames
are fixed before any finite translates are chosen. Take
the initial pair large with $M\mid m_0$. For
$d_i=D_i+M t_i$ the two normalized Fourier coefficients
in \eqref{project} now interpolate by analytic functions
$G_i(t_i)$ on $\Zt$. Indeed Theorem~\ref{measure-thm} applies on the unit cuts
and the correction factors are analytic by the uniform
bound on $C(x)^{2h}$. By \eqref{separate-frequency}, both $G_i(0)$ are nonzero.

\subsection{Returning to the required test}\label{return}

\begin{proof}[Completion of the proof of Proposition~\ref{unitcoef}]
The functions $G_i$ are restricted power series on the closed
unit disc. This follows from the uniformly converging powers
on units in Section~\ref{units} and the finite sums in \eqref{project}.
A nonzero such series has finitely many zeros there. Choose
$t\in\Zt$ such that
\[
           G_1(t)G_2(-m_0/M-t)\ne0 .
\]
Approximate the two arguments by nonnegative integers
$t_1,t_2$ tending to infinity in the usual order. Then
$d_i=D_i+M t_i$ tend to infinity and
$m=m_0+M(t_1+t_2)$ tends to zero dyadically. Extra fixed
odd congruences requiring divisibility of $m$ can be met
by the Chinese remainder theorem. Indeed one need only
make $t_1+t_2$ congruent to $-m_0/M$ to the required
odd moduli.

Writing $P^*$ for the normalized left-hand data,
\eqref{project} gives
\[
 \max_{p,q\in J}|P^*(p,q)|_2
        \ \ge\ \big|\, |J|^2 I_T G_1(t_1)G_2(t_2)\big|_2 .
\]
The right side tends to a positive limit. On the left
the fixed $\beta_i$-values are nonzero and the variable
powers of $C$ are units. Hence, on a subsequence, for
some fixed pair of translates the normalized integral
\eqref{goal-int} stays bounded away from zero.

Now restore the integer test in column two. In the two
position coordinates of this column at least one nonunit
is present on the difference of supports. Both exponents
equal $d_2$. By exact restriction and the supremum bound
of Theorem~\ref{measure-thm}, the resulting change is $O(2^{-d_2})$ in dyadic
absolute value. The first-column evaluations remain
bounded. The estimate passes through the integral since
the representatives and averaging denominators are fixed.
The units in $K_f$ at two already fix the uncut second
coordinate.

Finally use the corresponding split odd Schwartz tests
in the norm-one unfolding. Retain a nonzero first-row
evaluation at an odd torsion point and the split integral
differential frames there, as in Section~\ref{positive}.
The first row and the projection factors are fixed.
The frame powers varying with degree are units. This proves
the asserted upper bound on the valuation at a positive
index, with all levels fixed.
\end{proof}
\section{The fixed odd primes}\label{controls}

We need some local conditions on the cusp systems to be
obtained from the congruences. We impose them now at the
cost of a bounded denominator, using \cite[\S\S6.4--6.5]{OA}.

Enlarge the exceptional prime set once to include all
the fixed data. Keep the spherical condition at the
nonsplit places. At each exceptional split odd place
$v$ write $Q_v$ for the residue cardinality and $\varpi_v$
for a uniformizer. There are two kinds of level.
\begin{itemize}
\item Unless $\pi_v$ is an unramified twist of Steinberg,
use the subgroup given by an upper $(2,2)$ block
decomposition, a sufficiently deep principal congruence
subgroup on the head, full last Levi and upper radical,
and deep opposite radical. Use an open test with
invertible integral head as in \eqref{headtest}. We
retain two positive Hecke operators on the last block.
In the ramified special case the twist is quadratic, so
choose the Frobenius lift with negative quadratic value.
\item For an unramified twist of Steinberg use the
$(3,1)$ parahoric with no Hecke refinement. This includes
the case where a Frobenius root from the first block
could equal one from the last block after multiplication
by a power of $Q_v$.
\end{itemize}

\begin{lemma}\label{control}
For a subsequence the conclusion of Proposition~\ref{unitcoef}
holds, allowing fixed prime-to-two translates in testing
the content, for forms with these controls. In the first
case the expanding center and the degree-one spherical
operator on the last block have the normalized Jacquet
values of the trivial binary representation.
\end{lemma}

\begin{proof}
The smooth determinant twist at a fixed odd split place is
unramified on our branch, with parameter approaching one.
Work over the Laurent ring of this parameter localized at
one. Use the rank filtration of the split Schwartz space,
with the action in Section~\ref{places}, and tensor with
the determinant-twisted dual of the source before taking
source coinvariants. On rank zero a character quotient
of the generic irreducible source would be needed.

For rank one, choose the projective row direction and use
a nonzero two-component covector as orbit variable. The
stabilizer at the first coordinate is the lower unipotent
extended by $\op{diag}(1,d)$. Its condition on the raw
Jacquet module at comparison is $|d|_v^{-1}$. Indeed the
linear substitution on the variable has modulus $|d|_v$,
whereas the Weil action contributes $|d|_v^2$. On the
normalized lower Jacquet module the condition is therefore
$|d|_v^{-3/2}$. This is excluded by temperedness, including
the special representation, and for a supercuspidal the
module is zero. This calculation can be made by compact
induction on each compact open chart of the projective
directions. After localization the required uniformizer
eigenvalue minus the actual Jacquet action is invertible,
since every factor of its determinant is nonzero at
comparison. The lower two rank quotients thus vanish.
Right exactness of coinvariants gives a surjection from
the open rank-two part.

That part gives the normalized parabolic induction of the
twisted source and the trivial binary representation, by
orbit induction as in \cite[Lemma 6.4]{OA}. One can use
the row plane of $(1_2,0)$ and integrate over its bases
with the source action. The change in measure and the
Weil modulus give the normalized induction factors. At
comparison this induction is irreducible by the unitary
parabolic product theorem used there. The open-head test
can have nonzero value at this plane by taking the head
pairing against a nonzero source matrix coefficient. In
the special case its translates have a nonzero projection
onto the $(3,1)$ invariants. Indeed in the induced model
the two positions of the Steinberg block may be separated
by the one-step flag, leaving an Iwahori on that block
and an allowed stabilizer on the trivial block. Here the
twist is unramified.

Take invariants at a sufficiently deep fixed level to
include the finitely many desired tests. In the compact
realization the spaces of invariant vectors are finite
free in the parameter. The allowed translates, projected
to this level by a fixed compact average if necessary,
span at comparison by irreducibility. An invertible
minor there gives the expressions for the original
vectors with denominators nonzero at one. This is
sufficient since the open part surjects onto coinvariants.
All the finite choices can be made over algebraic
numbers, by the algebraic structure of the bare
representation after the fixed local normalizations.
Thus these expressions use finitely many translates
and have bounded dyadic denominators.

In the first case lift to the last block the expanding
operators with elementary divisors
$(\varpi_v^{-1},\varpi_v^{-1})$ and $(\varpi_v^{-1},1)$.
For each last-block coset exactly one upper shift
survives, by invertibility of the head. The determinant
modulus in Section~\ref{places} cancels the Jacquet
half-modulus. Thus in normalized Jacquet coordinates
the final Satake multiset is
$\{Q_v^{1/2},Q_v^{-1/2}\}$. In particular the central
operator is a dyadic unit. These positive operators
commute by the block Iwahori decomposition.

The theta map factors through the indicated coinvariants
by the compact integral \eqref{theta}. Prime-to-two
translates preserve ordinary integrality by the isogeny
interpretation in differential frames. All averages
here have fixed denominators. Thus if every controlled
choice tended to zero in content, so would the choice
of Proposition~\ref{unitcoef}. Passing to a subsequence
retains one controlled choice with bounded valuation at
a positive-index test. An auxiliary neat cover can always
be taken at a further fixed good split place, descending
by the fixed average. Its index is independent of $m$.
\end{proof}
\section{The canonical ordinary level}\label{cs-level}

We now convert the two bounds to a congruence to cusp
forms. The main point is that the theta section already
exists integrally on a formal branch. To treat its
constant term we will construct a local correction
before reducing, so that arbitrary reduced positive
coefficients will never need to be lifted.

\subsection{Model and weights}
Use the common-similitude PEL model of Section~\ref{places}.
Until the end of Section~\ref{before}, $D,D'$ in the
notation for divisors denote the toroidal boundary
and its pullback.
Here $F$ is real quadratic, $L/F$ is CM, two splits
completely in $L$, and $W=B\oplus\mathbb H$ is a definite
binary space plus a hyperbolic plane over $L$, of signature
$(3,1)$ at both real places. Use the components with the
specified finite multiplier class. The stabilizing rational
positive multiplier is a unit at every finite prime, hence
one. We may separate components and markings and work at a
fixed neat prime-to-two refinement. Use the maximal order
and a self-dual lattice at two. The good-prime conditions of
\cite[Definitions 1.2.1.18, 1.4.1.1]{Lan} allow two here
because the datum is split and has no type D factor.

Take the hyperspecial model at two. Use a smooth projective
fan satisfying \cite[Condition 6.2.5.25]{Lan}. Write
$\Xtor\to X$ for the toroidal to minimal map, $D$ for the
reduced toroidal boundary and $\cL$ for the ample total
Hodge determinant on $X$. These are given by
\cite[Theorems 6.4.1.1, 7.2.4.1 and \S7.3]{Lan}. The
boundary is a relative normal crossings divisor upstairs.
Downstairs the boundary consists of disjoint definite
Shimura sets, finite \'etale locally split over the base.
Indeed the only proper nonzero isotropic spaces are lines
and the remaining definite datum is zero dimensional.
It has good reduction and ordinary CM type at two.

Base change to the integers $\OO$ of a finite dyadic field
containing the marking constants and $\mu_{2^s}$ for
the fixed flag depth $s\ge1$. Let $\pi:Y\to\Xtor$ be
the finite normalization in the generic interior level
of \S\ref{cs-flag}, $\beta:Y\to X$ the composite and
$D'=\pi^*D$. Denote by $\cE$ the differential bundle on $Y$.
At each distinguished factor with positive Hodge bundle $P$
of rank three, its test module is the bidegree
$(2k-2,m-k)$ part of
\[
 \operatorname{Sym}(P^\vee\oplus(\wedge^2P)^\vee)/
                    (z_1p_{23}-z_2p_{13}+z_3p_{12}).
\]
Take the linear dual times $\det P$ and the opposite Hodge
line, then tensor over both places. The monic relation gives
a locally free quotient commuting with base change.

\subsection{The ordinary flag}\label{cs-flag}

Complete along two. Let $\cU$ be the ordinary formal open
of $X$, defined by the determinant Hasse invariant as in
\S\ref{cs-lift}. On its toroidal preimage let $G$ be the
tautological semiabelian scheme. Its dimension is eight.
For a distinguished dyadic factor the level specifies a
rank-three direct summand of the generic $2^s$-torsion,
a rank-two summand in it and an ordered basis of the latter,
all over $\Z/2^s$. The opposite factor is determined by
duality. This is the subgroup $J_v$ of Section~\ref{places}, with
full upper unipotent radical. In particular there is no
choice of a lift of an \'etale generator.

Here are details of the integral interpretation. In
characteristic two the kernel of relative Frobenius to
power $s$ on $G$ is finite flat of multiplicative type.
This follows fibrewise from ordinarity of the abelian part
and the torus exact sequence. It is the open and closed
part of $G[2^s]$ supported at the identity, since the
remaining factor of multiplication is an \'etale
Verschiebung. This open and closed part lifts uniquely in
$G[2^s]$ over each nilpotent thickening. It remains a
subgroup by the same support condition. It is finite
because its reduction is finite, and flat by the local
flatness criterion for a relative complete intersection.
Indeed in the smooth group it is cut out by pulling back
the identity along $[2^s]$, giving eight equations with
zero-dimensional fibres. Its Cartier dual stays \'etale.
This argument can start modulo two even over ramified
$\OO$.

At the distinguished idempotent the height is three by
the Hodge rank. Choose this multiplicative subgroup for
the rank-three member. The remaining data give a finite
\'etale cover by Cartier duality, using the fixed root of
unity to identify generic frames. Locally on a complete
affine base this construction gives an actual finite flat
subgroup and a finite \'etale flag cover. Finite locally
free modules and their maps pass to the limit, and the
subgroup map to $G$ is obtained in an affine neighbourhood
of the identity, locally on the base. Its closed immersion
there follows by Nakayama. The Cartier dual is finite \'etale also
over the complete base. Its geometric points are free
over $\Z/2^s$ at each idempotent by the ordinary special
fibres. In the generic interior this selects an open
and closed subset of the level cover.

The chosen cover is a summand of the completed normalization.
Indeed the base is excellent and regular. Its finite
normalization stays normal upon adic completion. The
idempotent of the generic interior therefore extends, being
integral in the total quotient ring. The finite \'etale
cover above, already normal, is the corresponding summand
by uniqueness of normalization. The constructions agree
on overlaps by their generic description. Denote this
open and closed branch by $Y_c$. In particular on $Y_c$
the divisor $D'$ is still relative normal crossings and
flat over $\OO$.
\section{The fibre over a minimal cusp}\label{cs-chart}

Fix one closed minimal cusp after splitting the finite
base by unramified extension as necessary. The toroidal
fibre lies over that point of the definite datum. For
the base model we spell out the gluing implicit in the
scalar calculation of \cite[Proposition 7.2.3.16]{Lan}.
Write $C$ for the abelian torsor of extension data, allowing
the finite markings. Use one cusp representative and all
its cones, with the cusp group $\Gamma$. The cone of
positive forms on a line is
\[
               (F\otimes_{\mathbb Q}\mathbb R)_{>0}
                      =\mathbb R_{>0}^2 .
\]
Every nonzero rational ray in the closure lies in this
open quadrant. No smaller positive-rank cusp occurs.
The fan is a chain of smooth two-cones, locally finite
in the quadrant, finite modulo $\Gamma$. Each ray
separates two adjacent cones.

Over $C$ take the torus embeddings for the two-cones.
Each is locally an affine plane with toric coordinates
$x,y$. Use the completion along the \emph{union} $xy=0$
of the boundary axes. Its vertex is the closed orbit,
a copy of $C$. Coordinate changes multiply monomials
by units from the base, with the lattice changes
specified by the fan. The family over these completions
is the Mumford family on the completion along all positive
strata in \cite[(6.2.5.22), Definition 6.2.5.28 and
Remark 6.2.5.30]{Lan}. It is functorial for the faces
and the $\Gamma$-action. We use the base construction
before passing to the flag cover.

\subsection{Why the charts cover the thickenings}\label{cs-atlas}

First work before the dyadic coefficient extension.
On an affine piece let $R$ be the ring completed along
$(xy)$. The Mumford family over $\Spec R$ gives a map
from its dense abelian open to $\Xtor$. We explain why
it extends over $\Spec R$. Work componentwise.
Every closed point lies over $xy=0$ by completeness.
Its local completion can also be obtained from the
completion along the orbit containing it. At the vertex
use $(x,y)$ and at a point on the open part of an axis
use that axis after inverting the other coordinate.

By \cite[Theorem 6.4.1.1(5), Lemma 6.2.5.27]{Lan}
the completion along the orbit identifies with that
along the corresponding toroidal stratum. Stabilizers
are trivial at the neat level. This identification uses
the very same family by the cited pullback property.
Consequently the map extends on the complete local ring
of every closed point, inducing an isomorphism of complete
local rings with the target at its image. The comparisons here are over the local rings
of the charts with the indicated cusp representative.
To descend
regularity, take an affine target neighbourhood of the
special image. Its functions belong to the local ring
since their rational pullbacks belong to the completion,
and a principal ideal contracts from a faithfully flat
completion. The rings in this argument are regular,
as one also sees from the smooth toric models. Finite
presentation gives a neighbourhood and separatedness
glues the extensions.
The dense-open identification of the semiabelian schemes
and its inverse extend uniquely over each normal chart
by \cite[Proposition 3.3.1.5]{Lan}.

The reduced boundary pulls back to the axes with
multiplicity one by the same local identifications.
On every boundary thickening the resulting maps are
\'etale. Indeed the sources at finite order are locally of
finite type and the maps induce the stated isomorphisms
on local completions with identical residue fields.
One can check at all points of the orbits, by completing
there as above, or at closed points on each thickening
over the closed residue field. The maps cover by the
stratification. These assertions persist under base
change and further completion along two.

For descent, two charts over a common point have the
same orbit label up to a cusp identification. After
applying it, both local maps are the canonical map
of the common orbit completion. Thus equality of
sections transported by faces and $\Gamma$ implies
equality on the overlaps, by testing on completed local
rings. This uses charts containing both axes throughout.

\subsection{The actual coefficient and flag on this cover}\label{cs-hodge}

The family on the completed torus embedding is formally
identified with its Raynaud extension. This extension is
an extension of the definite abelian scheme by the cusp
torus. The extension class is part of the data on $C$.
The torus coordinates specify the period data, after
the extension has been formed. In particular the whole
bundle of invariant differentials on the formal chart
is pulled back from $C$. This is the Lie dual
identification in the proof of \cite[Lemma 7.1.2.1]{Lan},
prior to taking top exterior powers. It is functorial
for the PEL action and change of cusp labels. It also
holds directly on the completion along the two axes
by the same formal Raynaud identification in Mumford's
construction.

Consequently this pullback description holds for all
the Hodge summands and for $\cE$ by its functorial
definition. There is no need to split the extension
of differentials into its abelian and toric graded
pieces. A change of the semiabelian frame on $C$ acts
on the actual incidence module, and is independent
of the period coordinates.

Now complete also along two, meaning that the ideal
of definition on the chart can be taken to be $(2,xy)$.
The ordinary subgroup of \S\ref{cs-flag} pulls back
from the Raynaud extension over the completion of $C$
along two. Indeed at every finite order the group
identification respects the kernel supported at the
identity, characterized modulo two by Frobenius and
then by the unique open and closed lift. At a distinguished
place its toric contribution has height one and the
definite contribution height two. Thus the flag data give
a finite \'etale cover $\clo$ of the completed $C$,
pulled back on each chart. No root of a toric coordinate
is introduced. This identification respects all
the face and label maps.

Write $E_0$ for the resulting vector bundle on $\clo$.
On the cover of the completed fibre described in
\S\ref{cs-atlas}, the restriction of $\cE$ is pulled
back from $E_0$, with the given equivariance. This
description applies equally to the reduced toric
boundary and to its successive neighbourhoods.

After taking a strict complete base at the cusp, each
connected finite \'etale cover of the abelian torsor
can be viewed as an abelian scheme by choosing an
origin over zero. On the geometric fibre the group
law lifts to the pointed cover by the abelian
fundamental group. The lift persists uniquely through
henselian thickenings by finite \'etaleness. This is
the isogeny cover used in Section~\ref{mixed}.

\subsection{Detection on the branch}
At the smooth neat base, every geometric component in
characteristic zero meets the boundary since $W$ has
a rational isotropic line and every finite adelic
component admits its cusps. Smooth proper component
comparison gives the assertion on the special fibre.
The binary CM datum is ordinary. Thus on each smooth
component the ordinary open is dense and irreducible.
Every component of the finite \'etale canonical cover
surjects onto a corresponding open and meets the
completed boundary charts. Zero expansions detect
the zero section on the special fibre, by injectivity
of local completion and density. Clearing a least
additional denominator and reducing proves that the
uniform estimate in Lemma~\ref{bounded} holds on the
whole canonical branch. This argument starts with an
algebraic section for each weight, for which initial
vertical denominators can be cleared on the integral
model. It does not require a single denominator in
advance. At every cusp of this branch
Section~\ref{constant} applies with the same precision.
\section{Removing the constant term before reduction}\label{before}\label{cusps}

Clear the common denominator once and call the
resulting section on $Y_c$ at weight $m_i$ simply
$\theta$. Choose $b=M_i\to\infty$ such that by
Lemma~\ref{square} and the projection bound all its
constant terms are divisible by $2^b$. The evaluation
at a positive coefficient of a fixed prime-to-two
translate still has bounded valuation by
Lemma~\ref{control}. For a given weight we suppress
the index $i$.

\subsection{A retraction at the boundary}\label{cs-fibre}

We first compute sections \emph{on} the boundary. Fix
a precision $2^r$ and take the reduced toric equation
$xy=0$ over $\OO/2^r$. Before the cusp identifications
the part attached to an interior ray is a projective
line bundle over $C'$ at that precision. Indeed the
adjacent smooth cones on the two sides give its two
affine lines and the transition on the common open
torus has exponent $-1$ times a base unit, by passage
to the quotient lattice modulo the primitive ray.
Here $C'$ denotes the corresponding reduction of $\clo$.

A section of the pullback of $E_0$ on this line bundle
is pulled back from its base. In local coordinates this
says that a polynomial in a coordinate which is also a
polynomial in its inverse is constant. The assertion
holds over nonreduced rings. At a vertex the two values
must agree and this is sufficient for gluing on the axes,
by the identity over any ring $A$
\[
 A[x,y]/(xy)=A[x]\underset{A}{\times}A[y]
\]
where both maps to $A$ are evaluation at zero.
Connectivity of the chain therefore gives a single
section on the marked base, with the $\Gamma$-equivariance
imposed by descent. This uses the full marked base if
there are several sheets. The group may permute them.

Pass to the inverse limit in $r$. For a boundary section
$v$ on the completed fibre, take its value in $E_0$
at a vertex and pull this value back on every chart
to \emph{all} orders in $xy$. This gives a section
$\iota(v)$ on the completion of $Y_c$ along the fibre,
by \S\S\ref{cs-atlas}--\ref{cs-hodge}. It has restriction
$v$. This is a retraction in the sense of a right inverse
to restriction, linear over $\OO$. Linearity over the
completed minimal local ring is neither claimed nor needed.

At a vertex, both primitive generators pair strictly
positively with each nonzero totally nonnegative
Fourier index in $F$. Hence in the holomorphic expansion
of Section~\ref{mixed}, evaluation at the vertex gives precisely
the constant coefficient. Its divisibility by $2^b$
is understood in $E_0$ with the actual integral
differential frames. Dividing at all vertices preserves
equivariance by $\OO$-flatness, without any averaging.
Thus such a $\theta$ has an integral correction
$u=\iota(\theta|_{D'}/2^b)$.

\subsection{Two uses of formal functions}\label{cs-image}

On $X$ form the coherent sheaves
\[
   \cM=\beta_*\cE(-D'),\qquad \cN=\beta_*\cE,\qquad
   \cK=\beta_*(\cE|_{D'}).
\]
The sequence $\cM\to\cN\to\cK$ is exact at $\cN$, with
the first arrow injective. The divisor is Cartier since
the normalization is dominant component by component.
Both $\cM$ and $\cN$ have no vertical torsion.

First complete along two and restrict to $\cU$.
By properness and formal functions \cite{FF} these are
direct images on the corresponding formal spaces.
Restrict to the open and closed summand $Y_c$, writing a
subscript $c$ on the completed direct images. Then
$\cK_c$ has no vertical torsion since $D'$ on $Y_c$ is
flat over $\OO$. Consequently
\[
              \cM_c/2^b\ \lhook\joinrel\longrightarrow\
              \cN_c/2^b
\]
is injective. This uses flatness only on this summand.
The integral formal section $\theta$ gives a section of
$\cN_c$ prior to reduction.

Now complete at any closed minimal cusp of the special
fibre. Faithfully flat completion detects membership in
the displayed image. By formal functions at the closed
point the relevant completed modules are sections over
the formal fibre, in the chosen summand. The topology
there can be computed using $(2,D')$ locally, since
its support over the chosen cusp is the same as that of
the inverse image of the closed point. Ideals with the
same radical have cofinal powers in these noetherian
rings. Thus \S\ref{cs-fibre} applies. The section
$\theta-2^b u$ restricts to zero on the divisor and
gives the required preimage.

Away from the boundary the two sheaves coincide.
Coherence on the special thickening therefore gives
membership everywhere, and injectivity glues the
preimages uniquely. Extend by zero on the complementary
summand. This produces a section of $\cM/2^b$ on the
ordinary open of $X$ modulo $2^b$. We have not identified
this quotient with the direct image of an arbitrary
reduced cusp bundle.

\subsection{Returning to characteristic zero}\label{cs-lift}

On the hyperspecial model in characteristic two,
determinant of Verschiebung on differentials gives
\[
                     h\in H^0(X\bmod 2,\cL).
\]
It descends from the toroidal model by
\cite[Proposition 7.2.4.3 and Corollary 7.2.4.8]{Lan},
as in \cite[Proposition 6.3.1.6]{LanOrd}. Its nonvanishing
means ordinarity, also for the semiabelian boundary.
Take its base change before any lifting. On
multiplicative frames, defined \'etale locally at
each finite precision by a sufficiently deep
trivialization, it reads as one modulo two.

Local lifts of $h$ agree modulo two, so their $2^b$-th
powers agree modulo $2^b$ by successive squaring. This
works for ramified coefficient fields as well. Denote
the resulting section of $\cL^{2^b}$ modulo $2^b$ by
$h_b$. It reads as one at this precision. The ordinary
open is $D(h_b)$ on the thickening.

Let $t$ be the section constructed in \S\ref{cs-image}.
For every sufficiently large $n$, the section $h_b^n t$
extends to a section on all of $X$ modulo $2^b$ of
\[
                  (\cM/2^b)\otimes\cL^{2^b n}.
\]
Indeed on a finite affine cover clear the powers of
the equation of the complement. On overlaps the
differences vanish after localization, so a further
common power kills them. We may make $n$ divisible by
$2^c$. Write $H=2^b n$.

For $H$ large, Serre vanishing gives
$H^1(X,\cM\otimes\cL^H)=0$. Multiplication by $2^b$
is injective on this sheaf, so the section lifts
integrally to $X$. By the projection formula we obtain
a section of $\cE(-D')\otimes\beta^*\cL^H$ on $Y$.
On the generic fibre it is cuspidal since it vanishes
on the entire boundary. Its restriction to the
canonical ordinary branch has the required congruence.
This proves the required cusp lifting assertion. The argument works
weight by weight and imposes no uniform bound on the
necessary weight increase.

The weight in the compact notation of \eqref{lambda}
is now
\begin{equation}\label{weightup}
        (m_i+a+H_i,m_i-a+H_i,1+H_i;-1-H_i).
\end{equation}
Take $H_i\ge3$ as large as necessary, divisible by
$2^{M_i+c}$ for any fixed $c\ge0$. After averaging on a fixed neat
refinement to recover the required invariance, the loss
of precision is at most the valuation of the fixed
index. We will test at the original weight after undoing
the Hasse shift on the ordinary thickening.
\section{Integral operators and the comparison map}\label{operators}

Congruences will be needed for every polynomial
in the operators. To keep the precision independent
of degree, we give one trace formula for the entire
positive diagonal monoid. The elementary cases follow
the method of \cite[Lemma~7.4]{OA}.

Use the split ordinary level of Sections~\ref{places}
and~\ref{cs-level}, writing $h$ for its fixed depth
to free the index $s$. At
one of the two places above two put
\[
 t_{r,s}=\diag(1,1,2^{-r},2^{-r-s}),\qquad
 U(r,s)=[Jt_{r,s}J],\qquad r,s\ge0 .
\]
Use unnormalized sums over right cosets and the convention
that the lattice expands. The level $J$ preserves the flag
of ranks two and three modulo $2^h$ with the rank-two
basis fixed, for fixed $h\ge1$. At a distinguished factor
the whole rank-three member is multiplicative. The
opposite factor is determined by duality.

For $a=k-1$, $m>k$ and $H\ge0$ use the weights
\[
 \lambda_H=(m+a+H,m-a+H,1+H;-1-H).
\]
The coefficient bundle $\cE_H$ is specified below. In particular
$\cE_H=\cE_0\otimes\cL^H$ with $\cL$ the total Hodge
determinant, using both places. Write
\[
             V_H(r,s)=2^{-2r-(2-H)s} U(r,s).
\]

Thus at weight $\lambda_H$ the two generators are
$\widetilde U_2=V_H(1,0)$ and $\widetilde U_3=V_H(0,1)$.
Equivalently $\widetilde U_j=2^{-N_j}U_j$ with
\[
     N_2=2+\lambda_{H,3}+\lambda_{H,4}=2,\qquad
     N_3=3+\lambda_{H,4}=2-H .
\]

\begin{lemma}\label{integralops}
On the canonical ordinary branch the following hold.
\begin{enumerate}
\item $U(r,s)=U(1,0)^r U(0,1)^s$, in either order.
For the action on ordinary differential sections on
the interior there are $2^{2r}$ multiplicative
graphs. Each has a finite
free trace of rank $2^{2r+3s}$.
\item $V_H(r,s)$ is integral. On classical sections the
assertion refers to the lattice of sections integral on
that branch. For $2^b\mid H$, multiplication by the
Hasse shift of Section~\ref{before} intertwines the normalized
actions modulo $2^b$. The two places can be used
independently.
\end{enumerate}
\end{lemma}

\paragraph{Geometric conventions.}
Work over the integers $\OO$ of a finite extension of
$\Qt$ containing the required marking constants and
$\mu_{2^h}$. We may extend further for individual
classical sections. Use a fixed neat prime-to-two
refinement and the polarized abelian schemes with
endomorphisms and level structure of Section~\ref{cs-level}.
The CM algebra is completely split at two, the order
maximal there and the polarization prime to two.
Use the common similitude model and its specified
isometry components. The two distinguished local
factors have height four and dimension three. The
paired factors are Cartier duals. Use the canonical
branch of Section~\ref{cs-flag} as an open and closed summand
of the completed normalization over the ordinary open.
It is finite \'etale over the ordinary toroidal base.
Its reduced special fibre is smooth and the ordinary
interior meets every component densely.

The double coset acts on the generic interior by the
usual isometry change of lattice and pullback on
differentials under the corresponding quasi-isogeny.
This convention also follows by keeping the rational
space and changing its integral homology lattice.
For global sections we use that the characteristic-zero
operators preserve holomorphic forms and cusp forms.
We will only need integral charts of the correspondence
on the ordinary \emph{interior}. The boundary enters
again for the comparison of sections.
\subsection{The relevant right cosets}\label{op:cosets}

Write
\[
    l=2^r,\qquad e=2^s,\qquad N=le,\qquad
    n(A,B,C)=\begin{pmatrix}1_2&A&B\\0&1&C\\0&0&1\end{pmatrix}.
\]
Here $A,B$ are columns of length two. The integer $N$
is local notation for the largest expansion index.
A complete set of representatives is
\begin{equation}\label{op:reps}
    n(A,B,C)t_{r,s},\qquad
      0\le A<l,\quad 0\le B<N,\quad 0\le C<e ,
\end{equation}
with componentwise inequalities. In fact $J$ admits block
elimination with the upper unipotent factor on the left,
followed by the block diagonal and lower unipotent factors.
The lower blocks in $J$ vanish modulo $2^h$. Thus the
successive bottom pivots are units, and elimination
preserves the congruence conditions on the diagonal.
The block diagonal and lower factors belong to
$J\cap t_{r,s}Jt_{r,s}^{-1}$. Two upper representatives
give the same right coset precisely when
\begin{equation}\label{op:test}
 \Delta A\in l\Zt^2,\qquad
 \Delta C\in e\Zt,\qquad
 \Delta B-A\Delta C\in N\Zt^2 .
\end{equation}
This follows by computing $n^{-1}n'$ and conjugating by
$t_{r,s}^{-1}$. Reduce $A,C$ first and then use the last
condition. There are $l^2N^2e=2^{4r+3s}$ representatives.

For multiplication by a second such list with primed
indices the new upper coordinates are
\[
       A+lA',\qquad B+NB'+AeC',\qquad C+eC'.
\]
The first and last already have the product ranges and
determine the corresponding digits. With these fixed,
reducing the middle entry modulo $NN'$ gives each column
once. This proves the asserted product law including
commutation, without a normalization factor. The same
is then true after the additive change of exponents in
$V_H$.

Choose a generic Tate basis $v_1,v_2,v_3,v_4$ adapted
to the ordinary flag. The first three span the
multiplicative lattice, and the first two lift the
marked pair. The last projects to a generator of the
\'etale lattice. In the lattice expanded by \eqref{op:reps}
the retained vectors are $v_1,v_2$ and the added
generators are
\begin{equation}\label{op:columns}
       \frac{v_3+vA}{l},\qquad
       \frac{v_4+vB+v_3 C}{N},\qquad v=(v_1,v_2).
\end{equation}
In particular the expansion quotient is killed by $N$.
Its intersection with the multiplicative group has
order $l$ in direction $v_3+vA$. Its \'etale image
has order $N$. This description will determine the
correct torsor of choices of the second generator.
\subsection{The three root equations}\label{op:torsion}

Complete strictly locally at a geometric ordinary interior
point, extending the dyadic integers by completed unramified
base change. Let $R$ be the resulting complete local ring.
The distinguished factor of the ordinary two-divisible
group has the form
\begin{equation}\label{op:ord}
   0\longrightarrow \mu_{2^\infty}^3
       \longrightarrow G\longrightarrow
                    \Qt/\Zt\longrightarrow0 .
\end{equation}
We have chosen bases in the two outside terms, including
a lift of the finite multiplicative marking. Write
$q_1,q_2,q_3$ for multiplicative deformation coordinates.
Then $R$ is a power series ring in the $q_i-1$ and
the spectator coordinates over the extended integers.

Here we use \cite[Theorem~2.1 and pp.~150--152]{KST}.
In more detail, over Artin quotients the ordinary formal
group is the unique multiplicative lift, the \'etale part
is constant, and a choice of the extension column gives
the three indicated parameters. By complete splitting
of the endomorphism order the idempotents deform
separately. Duality determines the opposite extension
by transposition in the pairing. There is no symmetry
condition within a single distinguished column, since
its idempotent and the dual idempotent are different.
These choices give all polarized deformations by the
Serre--Tate equivalence with its lifting of morphisms.
Indeed the order acts by scalars on each idempotent,
and a chosen plus group together with its dual has
the prescribed perfect alternating pairing. The order
and the polarization thus lift, with the same ranks
and prime-to-two level. These ranks give the determinant
condition. The finite ordinary markings add no deformation
coordinates. Passing to the complete limit gives the
description of $R$.

\paragraph{Convention for the extension column.}

For the kernel calculations take $N>1$. If $r=s=0$
there is just the zero kernel with trace over $R$,
as also given by \eqref{op:ring} below.

Choose the convention for the $q_i$ so that the fibre
of $G[N]$ over $1/N$ is given by $x_i^N=q_i$.
For a direct verification, at level $M=2^u$ take
$0\le j<M$ with $x_i^M=q_i^j$. Add the residues and
multiply the $x_i$, dividing each product by $q_i$
when the sum of residues reaches $M$. The transition
to level $2M$ keeps $x_i$ and doubles $j$. These are
extensions by $\mu_M^3$ with the required compatible
multiplications. For example lifting from level $M$
under multiplication by two is possible fppf locally
by extracting square roots. Over any Artin quotient
take $M$ large enough that all $q_i^M=1$. The generator
of the \'etale $M$-torsion has a lift at level $M^2$
with residue $M$ and coordinates one. Multiplication
by $M$ gives $(q_i^{-1})_i$ in the formal group. This
is the parameter read off by the large-power
construction in \cite[pp.~151--152]{KST}, with the
corresponding multiplicative identification. Thus one
can use these coordinates, inverting the usual column
if necessary. The model works simultaneously at every
finite level.

\begin{proposition}\label{op:cover}
For a chosen graph $A$ put $Q_i=q_iq_3^{-A_i}$ for
$i=1,2$. The required trace for this graph is over
\begin{equation}\label{op:ring}
 R_A=R[u_1,u_2,u_3]/
      (u_1^N-Q_1,\ u_2^N-Q_2,\ u_3^e-q_3).
\end{equation}
The algebra is finite free of rank $N^2e$. Each generic
choice determines the kernel of one expansion in
\eqref{op:columns}, and all kernels so obtained are distinct
for the fixed source flag.
\end{proposition}

\begin{proof}
In the multiplicative lattice replace $v_3$ by
$v_3+vA$. The characters now read $x_i x_3^{-A_i}$
for the first two coordinates and $x_3$ for the
third. Thus the corresponding parameters are
$Q_1,Q_2,q_3$. Take $K_A=\mu_l$ in the third
direction of this basis. In the fibre of $G[N]$
over $1/N$, quotient by $K_A$. The first two
coordinates are unchanged and the third becomes
$u_3=x_3^l$. This last quotient has equation
$u_3^e=q_3$ as fppf sheaves, since a lift exists
after taking an $l$-th root, and the ambiguity is
precisely $\mu_l$. This proves \eqref{op:ring}.

A point of that fibre modulo $K_A$ is exactly a
splitting of the projection
$G[N]/K_A\to\Z/N$, since the source is killed by
$N$. The inverse image of the section subgroup gives
a finite flat subgroup $K\subset G[N]$ with the
prescribed multiplicative intersection and \'etale
image. Conversely any such subgroup gives the section.
Over the generic fibre, choosing the final basis
generator identifies its lifts with the numerator
of the second column of \eqref{op:columns}. Modding out
by $K_A$ changes its two upper entries by $A$ times
the change of the third entry, the last congruence
of \eqref{op:test}. This proves the required bijection.

The equations are monic in independent variables.
The special closed fibre has a single point with
all $u_i=1$. The ring is complete and regular since
we can eliminate all three $q_i$ using the equations
in the complete local presentation. In particular it
is a power series ring in $u_i-1$ and the spectator
variables over the extended integers.
\end{proof}

\paragraph{Why the third exponent matters.}
First quotienting $G$ by $K_A$ changes the third
parameter to $q_3^l$. Using all $N$-torsion lifts in
that quotient would give the weaker condition
$u_3^N=q_3^l$. It allows a factor of $\mu_l$ in
$u_3^e/q_3$. Only the lifts coming from $G[N]$
are allowed in \eqref{op:columns}. For $r=1,s=0$ the
required third coordinate is $q_3$ itself, and for
$r=0,s=1$ all three coordinates take square roots.
These are the two elementary cases.
\subsection{The integral target of each graph}\label{op:quotient}

We construct the target over $R_A$ including the dual
factor, the flag and the pullback on differentials. This
checks that the fibres counted in Section~\ref{op:torsion}
really compute the correspondence on the indicated branch.

Write $f_+:G\to G'=G/K$ for the isogeny of two-divisible
groups and $f'_+:G'\to G$ for its reverse with both
composites $[N]$. These maps exist since $K\subset G[N]$.
One can form the quotient fppf locally on finite torsion,
using the preimages of $K$ under the successive powers of
two. On the multiplicative group $f_+$ is given in
the graph basis by $\diag(1,1,l)$, and on the \'etale
quotient by multiplication by $N$. In fact taking the
quotient by the split subgroup after $K_A$ amounts
to replacing the \'etale lattice by $N^{-1}$ times
that lattice. The multiplicative part is unaffected
by this last quotient. This also follows by taking
the quotient of the two exact sequences for $K$
and for $G$.

Prescribe the following quasi-isogeny on the
two-divisible group of the full abelian scheme.
On this distinguished pair take
\[
                  f_+\quad\text{and}\quad
                  (f_+^\vee)^{-1}=N^{-1}(f'_+)^\vee .
\]
Use the identity on the other pair. This is an
isometry in the rational pairing. To realize it
over the ring, multiply by $N$. The two maps become
$[N]f_+$ and $(f'_+)^\vee$, and the other pair has
$[N]$ on both sides. Their joint kernel $D$ is a
finite flat order-stable subgroup of the full
$N^2$-torsion. Here order-stable means stable under
the endomorphism order. In the two distinguished
positions the kernel sizes are $N^4(lN)$ and
$N^4/(lN)$, respectively. These give $N^8$ and
the other pair supplies another $N^8$, as required
in dimension eight.

The full quotient of the abelian scheme by $D$ exists
by \cite[Lemma~3.4.3.1 and Corollary~3.3.1.6]{Lan}.
Indeed the source is polarized and projective and the
kernel finite flat. Its fibres give abelian varieties
after quotient. Denote the resulting isogeny by $p$
and the source polarization by $\lambda$. On the
generic fibre there is a polarization $\lambda'$ with
\begin{equation}\label{op:pol}
                 p^\vee\lambda' p=N^2\lambda .
\end{equation}
To see integrality of the rational polarization there,
the images of the two-divisible groups in the quotient
are the target groups just constructed. On the two-adic
Tate lattices the rational transport of $\lambda$ by
$p/N$ is perfect, since the target factors were made
dual. Away from two $p/N$ is an isomorphism on the
integral Tate lattices. Equivalently one can clear a
power of two from the rational homomorphism. The
resulting integral map kills the corresponding torsion
by this lattice calculation and factors through that
power of two. Positivity follows by pullback under $p$.

The same argument works over the open where two is
invertible, since the torsions there are finite
\'etale. Normality of $R_A$ and
\cite[Proposition~3.3.1.5]{Lan} extend the homomorphism.
Equation \eqref{op:pol} and symmetry persist by density.
On each fibre the pullback is ample, so the extended
homomorphism is a polarization, by the criterion in
\cite[Proposition~1.3.2.15]{Lan}. Its degree is prime
to two by the kernel sizes above. The endomorphisms
descend, the determinant ranks persist, and $p/N$
transports the prime-to-two marking with the prescribed
multiplier. This gives a point of the same isometry
problem. At an auxiliary neat level one simply carries
the additional prime-to-two marking along this same
map.

The target is ordinary on the closed fibre. Its rank-three
member is the multiplicative part of $G'$ at depth $h$.
Its ordered pair comes from the first two multiplicative
directions under $f_+$. They still form a primitive pair
in the target lattice by the graph basis description.
The conjugate flag is determined by duality. This
constructs the target on the marked branch over $R_A$.
On the generic fibre the new integral lattice, pulled
back through the rational isometry, is exactly the
expansion \eqref{op:columns}. This identifies the right
coset action, including the level. Changes of the
auxiliary lift of the source frame permute the right
cosets. Thus on functions defined with the original
level the action is independent of that lift.

Finally, invariant differentials of the ordinary
abelian scheme in this completion are those of the
formal multiplicative part. In the indicated frames
the pullback by $p/N$ acts as
\begin{equation}\label{op:diff}
             \diag(1,1,l)\quad\text{on the plus part},
           \qquad N^{-1}\quad\text{on the opposite line}.
\end{equation}
For the second formula use that the opposite
multiplicative line is dual to the \'etale quotient
of \eqref{op:ord} on which $f_+$ acts by $N$. Neither
map depends on a choice of a root in \eqref{op:ring}.
In particular it is legitimate to take the indicated
maps outside the trace.
\subsection{One normalized trace for the full word}\label{op:trace}

Let $P$ be the rank-three positive Hodge summand and
$P_-$ the opposite line. In the notation of
Section~\ref{type} take $T$ to be the bidegree
$(n,d)=(2k-2,m-k)$ part of
\[
    \Sym(P^\vee\oplus(\wedge^2 P)^\vee)/
          (z_1p_{23}-z_2p_{13}+z_3p_{12}).
\]
The local coefficient factor is
\[
       T^\vee\otimes(\det P)^{1+H}\otimes P_-^{1+H}.
\]
Use the tensor of these factors over the two places.
The dual is the literal integral dual. Straightening
by the primitive monic relation gives a free quotient
and a saturated dual submodule. The relation is the
alternating product of a row and a bivector, so it
transforms by the determinant even for a noninvertible
integral matrix. The action of the positive pullback
on $T^\vee$ is therefore integral. More concretely,
for \eqref{op:diff} each occurrence of the third direction
contributes $l$, also when it occurs inside a minor.
There are no binomial denominators.

In the graph frames the two determinant factors in
\eqref{op:diff} contribute
\[
            (l/N)^{1+H}=2^{-s(1+H)} .
\]
Every change between multiplicative frames is over
$\Zt$ with unit determinant. This includes the
spectator factors. Over the basis of \eqref{op:ring}
the finite free trace has the formula
\begin{equation}\label{op:extract}
 \frac{1}{N^2e}\operatorname{Tr}_{R_A/R}
      \left(\sum_{0\le i,j<N,\ 0\le t<e}
             c_{ijt}u_1^i u_2^j u_3^t\right)=c_{000}.
\end{equation}
Indeed multiplication by a basis monomial moves the
indices by translation modulo $(N,N,e)$. Only the
identity monomial has a diagonal. This proves the
formula over $R$ without dividing any reduced section
by a nonunit.

For a test section, pull it back at the target point
of Section~\ref{op:quotient}. Sum over the generic members
of the fixed graph. In the fixed multiplicative frames
this is precisely the trace followed by the differential
maps. It agrees with the sum over generic cosets by
Proposition~\ref{op:cover}. Consequently the total lower
divisibility exponent before normalization is
\begin{equation}\label{op:balance}
         (2r+3s)-s(1+H)=2r+(2-H)s .
\end{equation}
This equality gives the normalization even if its right
side is negative. The normalized formula for the graph
amounts to extracting the coefficient \eqref{op:extract}
and applying integral maps. The sum over $A$ introduces
no denominator. This proves the integrality assertion
on the completed ordinary interior charts. The convention
at $r=s=0$ gives the identity map.

\paragraph{The weight increase.}
In multiplicative frames the determinant Hasse invariant
is one modulo two. The section $h_b$ of $\cL^{2^b}$
modulo $2^b$ in Section~\ref{before} is therefore one in
those frames. Indeed two integral lifts agreeing modulo
two have $2^b$-th powers agreeing modulo $2^b$, by
successive squaring. In a ramified coefficient ring
the starting agreement is modulo \emph{two} itself.
For $H$ divisible by $2^b$ let $h_{b,H}=h_b^{H/2^b}$.
This reads as one to the given precision. In the
normalized graph expression the change $-sH$ in
\eqref{op:balance} has already canceled the change of
normalization. The remaining determinant units to
power $H$ are one modulo $2^b$. Formula
\eqref{op:extract} is integral linear and commutes with
reduction of the input. Thus
\begin{equation}\label{op:intertwine}
        V_H(r,s)(h_{b,H} z)
                  =h_{b,H}V_0(r,s)z\pmod{2^b}.
\end{equation}
Here the left side can equivalently be computed on
any integral lift of the indicated product locally.
There is no error of size depending on $r+s$.

The same argument for a prime-to-two isogeny uses
invertible $\Zt$-matrices on all multiplicative factors.
It gives the corresponding statement for integral sums
with fixed algebraic integral normalizing scalars. This
proves Lemma~\ref{integralops} on the interior.
We justify the integral lattice at the boundary below.

\subsection{The odd actions and the coefficient field}

At odd primes the correspondences are prime-to-two
isogeny correspondences. They preserve the branch
and integral differential sections, and the extra
determinant factors are unit powers with the same
congruence property. Use all the good split spherical
coefficients with the standard parameter multiplied
by $Q_v^{3/2}$ and the positive binary controls of
Lemma~\ref{control} in the same Frobenius normalization.
The normalizations of these spherical operators
use integral powers of $Q_v$. For instance the $r$th
elementary symmetric operator in rank four acquires
$Q_v^{(3r-r(4-r))/2}=Q_v^{r(r-1)/2}$ relative to
the unnormalized minuscule operator. The same rule
on the final block combines with the integral
half-modulus of the $(2,2)$ parabolic.

Enlarge a fixed dyadic field $\kp$ once to contain
the algebraic comparison systems with these
normalizations, and put $\OO=\OO_\kp$. At good
split places the comparison coefficients are those
of $f$ after an integral Tate twist and powers of the
single character $C$, together with $Q_v,Q_v^2$.
This uses only a fixed field by algebraicity of the
Hecke character, or its construction using the
finite ray class quotient. The two dyadic eigenvalues
are one and the other retained comparison values
come from finitely many fixed controls.
\subsection{From boundary correction to an integral lattice}\label{op:sections}

We now have three facts from Sections~\ref{mixed}--\ref{operators}.
\begin{enumerate}
\item After a fixed denominator has been cleared, the theta
section $\theta$ of weight $\lambda_0$ is integral on the
ordinary branch. Its normalized eigenvalues for
$V_0(1,0)$ and $V_0(0,1)$ are one at both places. It is
an eigenvector for the specified commuting odd operators
with integral comparison values. Its constant terms
are divisible by $2^b$ in the actual boundary frames.
\item The correction and lift of Section~\ref{before} give
a classical cusp section $x$ of weight $\lambda_H$ for a
sufficiently large $H$ divisible by $2^b$. We recall
below the precise congruence needed from that input.
\item On the canonical branch there is an integral
linear test of a positive coefficient at the original
weight, allowing fixed prime-to-two translates.
On $\theta$ its valuation is bounded by a constant
independent of $b,m,H$. No test on the changed weight
is required.
\end{enumerate}
A bounded denominator in the test can be cleared once.
All valuations are normalized by $v_2(2)=1$. The
operators and the finite level are those of the
classical space under consideration. A fixed neat
refinement can be used to construct the lift as
explained below.

\paragraph{The precise congruence.}
Use $\beta:Y\to X$ and $D'$ as in Section~\ref{cs-level}
and identify $\cE_0$ with $\cE$ of Section~\ref{before}.
Recall that $\cM_c/2^b$ injects into $\cN_c/2^b$ and
that the constructed cusp class maps to the reduction
of $\theta$ there. Put $h_{b,H}=h_b^{H/2^b}$ as above.
In particular on the canonical branch one obtains
\begin{equation}\label{op:compare}
                x\equiv h_{b,H}\theta\pmod{2^b}
                    \quad\text{in the full differential bundle}.
\end{equation}
Indeed, apply the map from the reduction of the
direct image to the direct image of the reduced
bundle, using the projection formula for the shift.
Only the image of the indicated class is needed.
Surjectivity for arbitrary sections of a reduced
boundary problem is unnecessary. If the lift was
made on a finer tame cover, the fixed average there
takes \eqref{op:compare} to the corresponding congruence
at the required level, reducing $b$ by at most the
valuation of the fixed index. We absorb this bounded
loss, keeping the original divisibility for $H$.

\needspace{37\baselineskip}
\paragraph{Detection and divisibility.}

Work first over a finite model field $E'$ large
enough for this weight and level, with integers
$\OO'$. Take the space of classical cusp forms
modulo the kernel of restriction to the canonical
ordinary branch. It is equivalently the image $S$
of restriction, with denominators allowed. The kernel
is stable. In fact on the ordinary interior the
correspondences above and the prime-to-two
correspondences evaluate only on that same branch,
and the generic operators preserve cusp forms.
Restriction to the ordinary interior detects equality
on the branch.

Write $Q$ for integral formal sections of the full
coefficient bundle on the whole canonical ordinary
branch, including its toroidal boundary. Sections of
$S$ lie in
$Q[1/2]$, since a classical section can be multiplied
by a power of two to extend integrally on the model.
For this, use the extension of the coefficient bundle
on the proper model and localization of coherent
sections on inverting two. Put $\Lambda=S\cap Q$.
The same observation on a basis shows that $\Lambda$
is full. We give a bound in the other direction to
make finiteness explicit.

Coefficient functionals on the completed ordinary
interior charts separate $S$. Indeed a section integral
after scaling, with all its completed germs zero there,
is zero by faithful flatness and density on each
special component, successively modulo all powers of
a uniformizer. One can take charts at closed points
over finite residue extensions. After a finite
unramified extension splitting a closed point their
smooth completions have power series coordinates and
the coefficient bundle is free locally. Thus taking
a coefficient in a local frame gives a linear functional
into a finite extension, integral on $Q$. Taking its
coordinates over $E'$ gives scalar functionals with
bounded denominators. Finitely many suffice since $S$
is finite dimensional. This bounds $\Lambda$ inside
a finite fractional lattice, proving that $\Lambda$
itself is a lattice. This bound may depend on the
weight. The precision argument below does not use it.

For integrality and congruence of classical sections
we may test on the same ordinary interior. To see
this, clear a least power of a uniformizer in $Q$.
If the power is positive, the reduction of the
scaled section is nonzero. A section reducing to
zero on the dense interior would vanish on each
smooth special component and hence be divisible by
the uniformizer on the entire branch. This contradicts
minimality. Applying the argument to a difference
divided by $2^b$ proves the assertion for congruences.
In particular we need no finite free chart of a
Hecke correspondence at a boundary crossing.

Section~\ref{op:trace} now shows the stability of
$\Lambda$ and of its reductions. This completes the proof
of Lemma~\ref{integralops}. Moreover
\begin{equation}\label{op:saturated}
                         S\cap 2^b Q=2^b\Lambda,
\end{equation}
since division by $2^b$ preserves $S$. By
\eqref{op:intertwine} and \eqref{op:compare}, each
classical operator applied to $x$ is congruent
to its comparison value times $x$ in $Q$.
By \eqref{op:saturated} this congruence holds with
the same precision in the classical lattice.
\needspace{38\baselineskip}
\subsection{The comparison homomorphism}

\begin{proposition}\label{order}
Let $T_i^0$ be the $\OO$-order generated on the
detected cusp space of weight \eqref{weightup} by
these odd operators and the $\widetilde U_j$ at the
two dyadic places. We may retain the direct factor
at the residual comparison system. It is finite
torsion-free and there are ring homomorphisms
\[
                  T_i^0\longrightarrow\OO/(2^{M_i})
\]
with the specified comparison values, after reducing
$M_i$ by a bounded amount. In particular the dyadic
operators and the expanding binary centers are units
on this factor.
\end{proposition}

\begin{proof}
For this proof write $T^0$ for the algebra on the
detected space before taking the direct factor.
The generators commute by Section~\ref{op:cosets} at two and the
chosen commuting algebras away from two. Even if the
list is infinite, the algebra is finite torsion-free
over $\OO$ since it lies in $\operatorname{End}_{\OO'}(\Lambda)$
and $\OO'$ is a finite extension of $\OO$.

Let $P$ be a polynomial with coefficients in $\OO$
in any finite list of the operators. Write $\alpha$
for the comparison values. In $\Lambda/2^b\Lambda$
the image of $x$ satisfies every generator relation
with the prescribed scalar. The operators act on that
quotient. Thus
\[
                       P(U)x=P(\alpha)x\pmod{2^b\Lambda},
\]
where $U$ now denotes the list of normalized operators.
This argument allows arbitrary powers and arbitrary
sums. There is no division until after the polynomial
has been applied.

Suppose $P(U)=0$. The full reduction of $P(\alpha)x$
on the branch is zero, so \eqref{op:compare} gives
\[
                   P(\alpha)h_{b,H}\theta=0\pmod{2^b}.
\]
The Hasse shift is an isomorphism of the two bundles
on this ordinary thickening. Apply its inverse there.
Thus $P(\alpha)\theta$ vanishes modulo $2^b$ on the
branch in the \emph{original} weight. The kernel of
reduction on sections is exactly $2^b$ times the
integral sections, by left exactness applied to
multiplication by $2^b$. Apply the third fact in Section~\ref{op:sections} to obtain
\[
                         v_2(P(\alpha))\ge b-C
\]
for a fixed integer $C$, including any fixed
denominator or descent loss. The valuation inequality
is unchanged on contraction from a finite extension.
We have proved the well-defined comparison map
\[
                         T^0\longrightarrow \OO/(2^{b-C})
\]
for $b>C$. If the undetected classical kernel was
nonzero, compose with the surjection from the full
classical action to this quotient action. The finite
algebra of the detected action splits into local
factors by completeness, and the map to this local
ring factors through the one with the indicated
residual values. In particular the dyadic generators
are units on this factor, as are the expanding centers by
Lemma~\ref{control}.
\end{proof}

\clearpage\runningtitle{Galois representations}
\clearpage
\part{Galois representations of the cusp forms}\label{galoispart}

\section{The transfer at the raised weight}\label{system}

Let $\sigma$ be any irreducible cuspidal representation in
the characteristic-zero space of Proposition~\ref{order},
including all the level conditions. More precisely, take
any contributing automorphic summand before passing to the
detected quotient, retaining those simultaneous systems
that occur in this quotient. We work in characteristic zero
with a fixed identification of $\coef$ and $\C$. At a split place we
use the identification with a general linear group coming
from one of the two places of $L$. We will need simultaneous
compatibility at \emph{all} the split places, including
those where the level has changed. We use the argument of
\cite[\S8.1]{OA}, giving details for our weights.

\subsection{Discrete series and the sign hypothesis}
Write $m=m_i,H=H_i$. At both real places of $F$, the
weight in \eqref{weightup} is in the holomorphic
discrete-series range. Indeed the Harish--Chandra
coordinates $\lambda'+\rho_c-\rho_n$ are
\[
 \boldsymbol\kappa=
  (m+a+H+\tfrac12,\ m-a+H-\tfrac12,\ H-\tfrac12,\ \tfrac12-H).
\]
Here $\rho_c=(1,0,-1,0)$ and
$\rho_n=(\tfrac12,\tfrac12,\tfrac12,-\tfrac32)$.
The gaps are $2k-1,m-k+1,2H-1$. The lowest compact type
on a holomorphic cusp form generates that discrete series
and the negative-sign position is the fourth one.

For clarity about \cite[Corollary 5.3]{Lab}, take at each
real place the individual pseudocoefficient of this
discrete series from \cite[Proposition 4 and corollary]{CD}.
Its trace on basic standard modules is zero except for
the indicated discrete series where it is one. Expansion
in those modules permits us to restrict the unitary sign
test to the indicated regular integral infinitesimal
character. Use \cite[Theorem 1.2]{SR} on $\SU(3,1)$
with the compact central character restored on $U(3,1)$.
Each competitor is cohomologically induced from a
character of a $\theta$-stable Levi. Within each Levi
block the coordinates are consecutive, in ordered
blocks by dominance. For $k\ge2$ all blocks are
singletons. For $k=1$ only the first two coordinates
can lie together. In the latter case apply exactly
the argument of \cite[Lemma 8.1]{OA}. In the
standard-module expansion the discrete-series systems
of positive roots extend the roots of the nilradical,
by \cite[Theorem 8.2 and Lemma 8.8]{AJ}. Hence the
negative position of such a term lies in the block
of the single negative direction. If the Levi is
noncompact, that block has length at least two, so
the selected discrete series cannot occur. A compact
Levi gives a discrete series. Thus in all cases
the trace is zero or one, with value one only on the
selected representation. The product at the two
places has the requisite sign.

Our group is quasi-split at every finite place,
$[F:\Q]=2$, and $\sigma$ is spherical at all
nonsplit finite places. We apply
\cite[Corollary 5.3]{Lab} and the discrete-spectrum
classification in \cite[Lemma 8.1]{OA}. We get one
parameter
\[
               \boxplus_{\beta}\tau_\beta[b_\beta],
       \qquad \sum_\beta d_\beta b_\beta=4 ,
\]
with $\tau_\beta$ unitary cuspidal of rank $d_\beta$
over $L$. Its full infinitesimal coordinates are
$\boldsymbol\kappa$ and their negatives at the
distinguished embeddings and their conjugates,
respectively. It matches the standard local parameters
at every split place and every unramified place.
In particular at finite places the local parameter of
a length-$b$ block is the direct sum of the parameters
of its cuspidal factor with the shifts
\[
              s\in S_b=\{(b-1)/2-j:0\le j<b\}
\]
by powers of the norm. This is the local Langlands
description of the discrete block and its normalized
products as in \cite[(8.1)]{OA}. The monodromy
acts separately on the shifted copies. Sphericity
at the nonsplit places therefore implies unramifiedness
of every cuspidal factor there.

\subsection{The algebraic twists}
The factors are conjugate self-dual. Indeed for an
archimedean character $z^u\bar z^v$ before shifting,
$u,v$ are real and $u+v$ is integral by the two
infinitesimal characters. Unitary genericity gives
$|u+v|<1$, so $u=-v$. In the conjugate-dual transfer
distinct paired factors would now duplicate a first
infinitesimal coordinate, contrary to regularity.
Also no block repeats, and for $k\ge2$ all lengths
are one.

Use a unitary character $\chi$ on the ideles of $L$
modulo $L^\times$ with $\chi^c=\chi^{-1}$ and
infinity type $z/|z|$ at each distinguished complex
embedding. Here is a construction. On $K$ take
$z/|z|$ at infinity and on the finite units extend
the quadratic character of $K/\Q$ on
$\widehat{\Z}^{\times}$, using a finite quotient.
The two prescriptions agree on $-1$ and their product
is one on $\OO_K^\times=\{\pm1\}$. Extend trivially
on $K^\times$ and then across the finite ideal class
group using roots in the circle. The restriction to
the ideles of $\Q$ is the desired quadratic character
since $\Q$ has class number one. Pull back by the norm
of $L/K$. The restriction to the ideles of $F$ is
the character of $L/F$, proving the identity under $c$.
No conductor condition on $\chi$ will be needed.

For each $(\tau,d,b)$ choose $\delta=0,1$ according as
$b+d-1$ is even or odd. Then
$\Pi=\tau\chi^\delta$ is regular algebraic and conjugate
self-dual in the cuspidal normalization. Indeed
$u\in\Z+(4-b)/2$ and $u+\delta/2\in\Z+(d-1)/2$.
The tempered archimedean parameter of $\Pi$ has, at
each distinguished place, characters with exponents
$(u+\delta/2,-u-\delta/2)$. In particular it is
cohomological. Indeed take as coefficient the dual of
the algebraic representation with this infinitesimal
character. The principal-series computation of
\cite[Lemma~4.7]{Lab} gives cohomology for the tempered
series with these exponents (opposite order for the
second infinitesimal character). The compatible two
ordered lists determine the tempered series since the
second exponent of each inducing character is the negative
of the first. This verifies the cohomological hypothesis
below, also when the highest weight has a repeated entry.

For each $s\in S_b$ put
\[
           t_s=s+(d-4)/2,\qquad
           \nu_s=\chi^{-\delta}|\cdot|_L^{t_s}.
\]
The pair of exponents $t_s\mp\delta/2$ is integral, so the
whole character $\nu_s$ is algebraic. Define
\begin{equation}\label{rho}
   \rho_\sigma=\bigoplus_{\beta}\bigoplus_{s\in S_{b_\beta}}
                  r_2(\Pi_\beta)\otimes r_2(\nu_{\beta,s}).
\end{equation}

Use the regular algebraic conjugate-self-dual Galois
theorem in \cite[Theorem 8.4]{OA}, with
\cite[Theorem~3.2.3]{CH} away from two and
\cite[Theorem~1.1]{BL} at two. At odd places we may
use the stronger equality after Frobenius
semisimplification in \cite[Theorem~1.1]{Ca} for
$d\ge2$. This is for the same semisimple global
representation, as is seen by the good Frobenius
polynomials. For a character use class field theory. We obtain a continuous semisimple
representation of $G=G_{L,S}$ for the fixed ramification
set in Sections~\ref{controls} and \ref{operators},
enlarged by the places at infinity and over two.
In fact the local normalization is
\[
 (\tau\chi^\delta)|\det|^{(1-d)/2}\nu_s
                        =\tau|\det|^{s-3/2}.
\]
At nonsplit finite places the monodromy bound and
trivial Weil inertia give unramifiedness. At a split
place the semisimplified Weil representation agrees
with that of $\sigma_v|\det|^{-3/2}$ and the actual
monodromy partition on each inertial class is dominated
by the predicted one. At two we use only the
semisimplified Weil statement and the de Rham property.
Away from two \cite{Ca} also preserves the monodromy
operator up to isomorphism.
Moreover
\[
              \rho_\sigma^c\simeq\rho_\sigma^\vee\eps^{-3}
\]
by $\nu_s^c\nu_{-s}=|\cdot|_L^{d-4}$ and the exponent
$1-d$ in the polarization of $r_2(\Pi)$.
The systems are de Rham at two with weights
$3/2-\kappa_j$ at $w\in\Sigma$. In the convention
of \cite[\S1]{BL} the coefficient of highest weight
$\mu$ is dualized for the infinitesimal character.
Thus an ordered coordinate $b_j=-\mu_{d+1-j}+
(d+1-2j)/2$ gives weight $(d-1)/2-b_j$.
In \eqref{rho} a shifted
coordinate $u+s$ gives
$(d-1)/2-(u+\delta/2)-(t_s-\delta/2)$.
Explicitly these are
\begin{equation}\label{fourweights}
 (h_1,h_2,h_3,h_4)
      =(2-k-m-H,\ 1+k-m-H,\ 2-H,\ 1+H).
\end{equation}
At $\bar w$ the weights are their complements to three.
\section{Two local flags and the good operators}\label{flags-sec}

\subsection{Jacquet restriction}
A positive central element of a block Levi contracts
the upper radical and has an expanding inverse there.
We use normalized Jacquet restriction on the nonzero
generalized eigenspaces of such operators, as in
\cite[Lemma 8.6]{OA}. Recall the elementary reason for
injectivity. Our compact subgroups have upper, Levi,
and opposite decompositions. For a strictly contracting
element $t$ the operator on invariants is its action
followed by averaging over the upper compact and
multiplication by the number of upper cosets. The
$n$th power uses $t^n$ and the corresponding number
of cosets, by the same decomposition. If a vector
has zero Jacquet image, averaging over a sufficiently
large conjugate of the upper compact kills it, by
the definition of coinvariants. Thus a power of
the operator kills it. The image consists of vectors
fixed by the compact Levi. On the normalized Jacquet
module the formula for a central $t$ multiplies the
Levi action by $\delta_P(t)^{-1/2}$, since there
are $\delta_P(t)^{-1}$ cosets. For a positive
last-block double coset use the same formula summed
over its Levi cosets. At two use the product of the
two central elements to get strict contraction for
the full $(2,1,1)$ flag.

Thus at each $w\in\Sigma$ a joint system selects two
unramified characters on the final two slots. Their
values on the uniformizer, multiplied by $2^{3/2}$,
are Frobenius roots $\alpha_3,\alpha_4$ in the
normalization of \eqref{rho}. Indeed normalized
Jacquet allocation distributes the cuspidal support,
whose characters give these roots in the semisimple
Weil representation. The two factors from the
half-modulus are $2^2,2^{3/2}$ respectively.
With the normalization of Lemma~\ref{integralops},
\begin{equation}\label{slopes}
 \widetilde U_2=\frac{2^{h_3+h_4}}{\alpha_3\alpha_4},
 \qquad
 \widetilde U_3=\frac{2^{h_4}}{\alpha_4}.
\end{equation}

\begin{lemma}\label{dflag}
For each such system $\rho_\sigma$ has a flag of
dimensions $2,3,4$ at $w$. Its last quotient and
the corresponding first subline at $\bar w$ have
characters
\begin{equation}\label{flags}
 X_w=\eps^{-h_4}\ur(\widetilde U_3^{-1}),
        \qquad Y_{\bar w}=X_w^{-c}\eps^{-3}.
\end{equation}
Here $\ur(z)$ takes geometric Frobenius to $z$.
\end{lemma}

\begin{proof}
Both operators are units by Proposition~\ref{order}.
Thus the two selected slopes are $h_3,h_4$. The
other two sum to $h_1+h_2$ by weak admissibility.
The sum of the two smallest slopes is at most this
and at least this by the Hodge bound. Likewise
the three smallest have sum $h_1+h_2+h_3$.
Since the two Hodge gaps are strict, the two Newton
gaps there are strict too. In particular the remaining
slopes are at most $h_2$.

As in \cite[Lemma 8.6]{OA}, after a finite semistable
extension the low-slope sums are stable under
monodromy, which lowers slopes, and canonical under
descent. Their Hodge numbers with induced filtration
are at least the respective sums of the lowest
Hodge weights and at most their Newton numbers.
The inequalities force equality and weak admissibility
on each sum. This argument with normalized valuations
works after the extension since all embeddings above
the given one have the same Hodge multiset. The
Colmez--Fontaine equivalence and descent give the
desired subrepresentations. The last quotient has
weight $h_4$ and unramified Weil part of Frobenius
value $\alpha_4$. This gives the first character
and polarization gives the second.
\end{proof}

\subsection{Characteristic polynomials}
Fix one representative of each simultaneous
characteristic-zero eigensystem at this stage.
A good split spherical operator acts by a scalar
on each automorphic summand. Hence the good
operator subalgebra is detected by the systems.
Chebotarev gives the characteristic coefficients
of $\rho_\sigma(g)$ simultaneously in this good
subalgebra of $T_i^0$ for all $g\in G$.
Indeed take limits of good split Frobenius classes
in all the finite quotients of $G$. One can use
degree-one primes of $L$, since higher-degree
primes have density zero, and either split
orientation, using the dual and the unit central
operator if necessary. The inverse of the central
operator with unit values belongs to the finite
integral order by compactness, using powers.
The limits belong to the good subalgebra since
it is finite over $\OO$ and closed in a product
of integral lattices. Use every characteristic
coefficient, with no division by factorials.

Define the three comparison representations by
\begin{equation}\label{uxy}
               u=V(-2),\qquad x=\eps^{-1},\qquad y=\eps^{-2}.
\end{equation}
By \eqref{hecke}, Proposition~\ref{order} sends
the characteristic polynomial at $g$ to that of
$(u\otimes C^{m_i})\oplus x\oplus y$ at $g$
modulo the working precision. Here $C$ denotes the
dyadic avatar of the character on $L$ from
Section~\ref{type}. At a good place with residue
size $Q_v$ the bare roots of $f$ receive the factor
$Q_v^{-(2k-1)/2+3/2}=Q_v^{2-k}$, exactly the twist
$k-2$ in $u$. Continuity gives the assertion for all
$g$. This also shows that different representatives
of a single system give isomorphic semisimple
representations.
\section{Inertia at the fixed odd places}\label{inertiasec}

\subsection{The fixed two-dimensional system}

We need both upper bounds on inertia in the moving
systems and a nonzero inertia action in the fixed
representation at one kind of level. For the latter
let $\Pi_0$ be the unitary base change of $f$ to $L$.
It is cuspidal by Section~\ref{type}, conjugate self-dual
by trivial central character and descent, and
cohomological for weight $2k$, including $k=1$.
By the calculation at good split places after
\eqref{uxy} and semisimplicity,
\[
                     u\simeq r_2(\Pi_0)(-1).
\]
Thus \cite[Theorems~1.1 and~1.2]{Ca} give the local
parameter of $u$ at every odd place with the
$|\det|^{-3/2}$ shift, including its monodromy,
and temperedness before that shift. In particular at
every $(3,1)$ control the unramified twist of Steinberg
has nonzero monodromy. Some inertia element acts
nontrivially on $u$ there and at the conjugate place.

\subsection{Separation at the binary controls}

At each split $(2,2)$ control the expanding central
operator is invertible. The last binary block in its
Jacquet allocation is spherical. Denote its monic
quadratic polynomial in cohomological Frobenius
normalization by $A_v(Z)$. Both coefficients are in
$T_i^0$ by the two positive operators, inverting the
unit determinant to pass from inverse roots to roots.
In detail, for the raw central and degree-one
operators $D_v,U_v$ of Lemma~\ref{control} and
roots $\alpha,\beta$, the two parabolic factors
are $Q_v^2,Q_v$ and the degree-one spherical
operator contributes a further $Q_v^{1/2}$. Thus
\[
  D_v=\frac{Q_v^5}{\alpha\beta},\qquad
  U_v=Q_v^3(\alpha^{-1}+\beta^{-1}),\qquad
  A_v(Z)=Z^2-Q_v^2\frac{U_v}{D_v}Z+\frac{Q_v^5}{D_v}.
\]
In particular on the original theta test
$D_v=Q_v^2$ and $U_v=Q_v+Q_v^2$.
Use the Frobenius lift of Section~\ref{controls}.
Let $B_v(Z)$ be the monic quotient on division of
the full polynomial by $A_v(Z)$. The remainder is zero
on eigensystems. Put
\begin{equation}\label{Delta}
 \Delta_v=\prod_{j=-4}^4\op{Res}\nolimits_Z
   \big(A_v(Z),Q_v^{2j} B_v(Q_v^{-j}Z)\big),
                        \qquad \Delta=\prod_v\Delta_v .
\end{equation}
Only $(2,2)$ places enter the product. The powers
of $Q_v$ are units at two.

\begin{lemma}\label{inertia}
The comparison values of $\Delta$ have bounded
valuation. At any characteristic-zero system with
$\Delta_v\ne0$, the primary projection $P_v$ of
Frobenius onto the roots of $A_v$ satisfies
\[
                   (\rho_\sigma(\iota)-1)P_v=0
                         \qquad(\iota\in I_w),
\]
where $w$ is the chosen place corresponding to $v$.
At every $(3,1)$ place and every $\iota\in I_w$,
$\rho_\sigma(\iota)-1$ has rank at most one.
\end{lemma}

\begin{proof}
At comparison the two final roots are $Q_v,Q_v^2$.
In the limit the head roots are those of $u$.
If the local monodromy of the bare system is zero,
purity gives size $Q_v^{3/2}$ at the fixed Frobenius
lift. This also follows by the tempered local parameter
in the unitary normalization, before multiplication by
$Q_v^{3/2}$. If there is monodromy at a binary control,
the selected Frobenius has negative quadratic sign and
both head roots are negative. Thus none of the fixed
limiting resultants vanish. The comparison characters
$C^{m_i}$ converge uniformly to one on the compact
image by the choice in Section~\ref{type}. This proves
the valuation bound.

For the inertia assertion we spell out the segment
argument of \cite[Lemmas~8.7--8.8]{OA}. In the split local
representation, cuspidal segments inside or meeting
the selected pair can involve only characters if
they meet a selected unramified character. A segment
crossing to the head would give a forbidden norm
ratio. Likewise two segments from the separate parts
cannot be linked. By the segment classification and
the geometric lemma \cite{BZ,Zel}, the representation
factors as the irreducible product of its two
unlinked parts. More explicitly all segments using
the selected character support lie in the binary
part, and linked segments would give equal or
adjacent characters across the cut. The Jacquet term
with all of this support in the last two positions
uses the entire binary representation there. Its
spherical invariants exclude a monodromy segment
of length two in that representation.

Here we can use the full odd-place compatibility of
Section~\ref{system}. The selected summand of the
predicted Weil--Deligne representation has trivial
Weil inertia and zero monodromy. Since the chosen
Frobenius lift separates its roots from those of the
other summand, the actual Weil Frobenius primary space
for these roots is the same subspace as for its
semisimple part. Frobenius semisimplification leaves
the finite Weil inertia and monodromy operator intact.
Thus actual inertia acts trivially on this subspace.
In passing from Weil Frobenius to Galois Frobenius
the extra unipotent exponential of monodromy acts
trivially here and preserves the complementary
space. The latter follows from the norm separation,
since monodromy sends each generalized eigenspace
to the corresponding norm-shifted one. On the
complement this exponential does not change the
eigenvalues, by triangularity in the norm strings.
This proves the primary projection assertion.

At a $(3,1)$ parahoric the Weil inertia is trivial
before monodromy by Iwahori invariance. Induce the
unramified Steinberg blocks of the standard module
surjecting onto the local representation. Its
parahoric invariants must be nonzero by exactness.
In the compact double-coset decomposition each
Steinberg factor must have invariants under its
induced partial flag. The finite Weyl sign
representation requires separate flag steps for all
its positions. The last step has size one, so at
most one block can have length two and none can be
longer. Thus the predicted nilpotent operator has
rank at most one and square zero. The bound in
Section~\ref{system} gives this for actual monodromy,
which proves the last assertion by exponentiation.
\end{proof}
\section{Nilpotents at fixed level}\label{ac:sec:orders}

Write $\lambda_i^0$ for the map of Proposition~\ref{order},
using the local factor there. We pass to the reduced order
with a uniform bound on the precision loss. Compare
\cite[Proposition~8.9]{OA}, where the coefficient ring
contains an additional variable.

Write $T_i$ for the image of $T_i^0$ in the product of
its characteristic-zero systems. There is an integer
$D\ge1$, independent of $i$, with
\begin{equation}\label{ac:power}
                   \ker(T_i^0\to T_i)^D=0 .
\end{equation}
Indeed at each of the finitely many controlled split
places, including the two dyadic places, the dimension of
the invariant space in an irreducible smooth representation
is bounded by a constant $c_v$ by Bernstein's uniform
admissibility theorem \cite[p.~37]{Ber}. The groups here
are $\GL_4$ over fixed local fields. One may take invariants
by a smaller fixed compact open for the bound.

On one automorphic summand take local simultaneous triangular
bases for the commuting operators. Their local actions commute
on the invariant spaces by the positive double coset
decompositions of Section~\ref{operators}. Index each flag from $0$ to
at most $c_v-1$. Filter the tensor product by the sum of
indices and on each graded piece use the direct sum of
the resulting characters. The other tensor factors, including
multiplicity spaces, contribute no steps. The good operators
are scalar there. Passing to invariant subspaces, quotients
and a residual factor preserves this length bound and the
semisimplicity on each grade. One can use the same degrees
on the direct sum of all automorphic summands. In particular
on the detected space every character of a nonzero grade
is among the systems defining $T_i$. The kernel lowers the
filtration. Torsion-freeness proves \eqref{ac:power} with
$D=1+\sum_v(c_v-1)$.

If $a$ belongs to the kernel, $(\lambda_i^0 a)^D=0$ in
$\OO/(2^{M_i})$. Thus we obtain homomorphisms
\begin{equation}\label{ac:new}
       \lambda_i:T_i\to\OO/(2^{n_i}),\qquad
                  n_i=\lfloor M_i/D\rfloor\to\infty .
\end{equation}
A fixed fraction of the precision suffices because the
target is a quotient of a discrete valuation ring.

The local character values of \eqref{flags} may already
be taken in the full order. The unramified factor of $X_w$
is a continuous power of the unit $\widetilde U_3^{-1}$.
Indeed the map from the integers to its powers extends
to the profinite completion in a finite integral order,
by reduction modulo each $2^j$. The other factor is
$\eps^{-1-H}$. The comparison sends the unit to one and
$\eps^{H_i}$ tends uniformly to one by the divisibility
in Section~\ref{cs-lift}. For
$Y_{\bar w}$ use $X_w^{-c}\eps^{-3}$.
Consequently the maps \eqref{ac:new} send the values
of $X_w,Y_{\bar w}$ uniformly to the values of $x,y$.
Likewise Section~\ref{flags-sec} and $C^{m_i}\to1$
give uniform convergence on the characteristic coefficients
of all $g\in G$ to those for $u\oplus x\oplus y$.
At binary controls the coefficients of $A_v$ converge to
those of $(Z-Q_v)(Z-Q_v^2)$ by Lemma~\ref{control}.
\subsection*{What the characteristic polynomials leave undetermined}

The congruences give the characteristic polynomials of
$u\oplus x\oplus y$ in the limit. Why does this still leave
work to do? Our aim is a \emph{nonzero} cohomology class. The
characteristic polynomial alone cannot distinguish such a
class from zero.

To see the issue, let $W$ stand for $u$ or $x$ in \eqref{uxy}.
Write an extension of the line $E_y$ by $W$ in a basis adapted
to its subspace. In block form the action is
\[
 \rho(g)=
 \begin{pmatrix}
    W(g)&z(g)y(g)\\
    0&y(g)
 \end{pmatrix}.
\]
Multiplication of two such matrices gives
\[
       z(gh)=z(g)+W(g)z(h)y(g)^{-1}.
\]
Thus $z$ is a cocycle with values in $\Hom(E_y,W)$. Changing
the lift of a basis vector of $E_y$ changes $z$ by a coboundary.
The extension splits precisely when the class of $z$ is zero.
Yet in every case
\[
     \det(Z-\rho(g))=(Z-y(g))\det(Z-W(g)).
\]
For example, on the additive group $\Zt$ the two actions
$t\mapsto\left(\begin{smallmatrix}1&t\\0&1\end{smallmatrix}\right)$
and $t\mapsto I_2$ have identical characteristic polynomials.
The first action fixes only a line, the second the whole plane.

\hdr{The two possibilities}
Part~\ref{extensionpart} retains the action on a cyclic module
before passing to a simple quotient of its kernel. The resulting
extension \eqref{ac:ext} cannot split globally. The idempotent
$\bar e$ of \S\ref{ac:sec:quot} forces any splitting line to
contain a vector generating the whole module. The two choices
of $W$ would give classes in different spaces.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
$W$ & $\Hom(E_y,W)$ & Obstruction to the class\\
\midrule
$x=\eps^{-1}$ & $E(1)$ & The unit calculation in \S\ref{ac:sec:finish}\\
$u=V(-2)$ & $V$ & The one-sided vanishing \eqref{zero}\\
\bottomrule
\end{tabular}
\end{center}
Both obstructions require local information. Local projections
give splitting at the places in $\bs$ in either case. For $W=x$
they give splitting at the other dyadic places as well, and the
inertia argument in \S\ref{ac:sec:inertia} controls the odd places.
This explains the use of local data alongside the characteristic
coefficients throughout the construction.

\clearpage\runningtitle{The extension class}
\clearpage
\part{An extension in the zero space}\label{extensionpart}

\section{A compact ring with one comparison}\label{ac:sec:limit}

We finish the contradiction to \eqref{zero}, following
the specialization idea of \cite[\S9]{OA}. Our
construction specializes one cyclic module. It needs
no single characteristic-zero eigenvector close to
the comparison and uses no multiplicity hypothesis
on a residual character.

In this part use $E=\kp$, the fixed finite extension
chosen in Section~\ref{operators}, with integers $\OO$.
Extend $V$ to $E$ and keep \eqref{uxy}. Both the
absolute irreducibility of $u$ and \eqref{zero}
persist. At the dyadic places $x$ and $y$ differ and
\begin{equation}\label{ac:obs}
  \Hom_{G_z}(y,u)=0\quad (z\in\bs),\qquad
  \Hom_{G_w}(u,x)=0\quad (w\in\Sigma).
\end{equation}
To see this use $V^{G_v}=0$ and $V^\vee(1)\simeq V$.
Indeed
$\Hom(y,u)=V$ and $\Hom(u,x)=V^\vee(1)$, and
Section~\ref{models} applies since the completions are
all $\Qt$.

Choose stable integral lattices in the actual systems and
denote their product representation by $R$. Let $T_0$ be
the closed $\OO$-subalgebra of $\prod_i T_i$ generated by
the sequences of all the characteristic coefficients,
local character values and coefficients of the binary
quadratics above. Let $B_0$ be the closed $T_0$-subalgebra
generated by $R(G)$ in the product of integral matrix
algebras, with scalar action by the systems. Both rings
are compact in the product topology.

There is a continuous map $\lambda:T_0\to\OO$ giving all
indicated limits. For each $j$ the maps \eqref{ac:new} pulled
back by sufficiently late coordinate projections and reduced
modulo $2^j$ agree simultaneously on the generators.
The uniformity in group elements is important here.
These continuous maps therefore agree on the closure.
Compatibility in $j$ gives the assertion.

All reductions of the matrix systems have the same
characteristic polynomials after identifying the residue
fields inside an algebraic closure, for $i$ sufficiently
large. In fact the order $T_i^0$ is the local factor
mapping onto the comparison residue field. Every residual
system factors through that same field, and the comparison
agrees with $u\oplus x\oplus y$ there for all $g$
simultaneously. We discard finitely many stages throughout.
The same construction of $\lambda$ works on any such tail.
\section{Why the matrix algebra is finite}\label{ac:sec:words}

A subgroup of finite index killing the residual comparison
has pro-two matrix image. Indeed all elements in each
finite residual image are unipotent, hence that image is
a two-group. Each congruence kernel is pro-two as well.
The maximal pro-two quotient of the subgroup is topologically
finitely generated. Its quadratic characters form a finite
group by Kummer theory, since the squareclasses unramified
outside the fixed finite set are finite by the unit and
class group theorems. Apply the Frattini criterion and
add coset representatives. Thus $R(G)$ is topologically
generated by finitely many matrices.

We next show that $B_0$ is a finite $T_0$-module
without any assumption on the noetherianity of $T_0$.
Use a finite ordered alphabet of these generators and
inverses. All sufficiently long words contain either a
nonempty fourth power or four consecutive blocks whose
initial triples are strictly decreasing, each block of
length at least three. Otherwise finite branching gives
an infinite avoiding word. Four distinct recurrent triples
would give the four blocks by successive cuts. On a tail
there are thus at most three different triples. The counts
of factors of lengths zero through three start at one
and are nondecreasing. Equality at a consecutive pair forces
unique right extension at that length, hence eventual
periodicity and a fourth power.

Reduce a fourth power by Cayley--Hamilton. For the four
blocks $W_j$ take the coefficient of $t_1t_2t_3t_4$ in
Cayley--Hamilton for $\sum t_jW_j$. All other permutations
are smaller lexicographically. Lower matrix powers give
shorter words. Their scalar coefficients belong to $T_0$,
since a squarefree mixed elementary coefficient on a set
$J$ is
\[
 \sum_{\nu\in\mathfrak S_J}\op{sgn}(\nu)
       \prod_{(j_1\ldots j_s)\ {\rm cycle\ of}\ \nu}
                 \tr(W_{j_1}\cdots W_{j_s}).
\]
This follows by expanding the determinant, or by the
trace logarithm in characteristic zero with cyclic rotations
and cycle permutations cancelling the denominators.
Induction on length and lexicographic order gives a fixed
finite span over $T_0$. It is compact, so contains the closure
$B_0$ of the word algebra.
\section{Specialization and actual systems}\label{ac:sec:points}

Invert two and localize $T_0[1/2]$ at the kernel of
$\lambda:T_0[1/2]\to E$. Denote the result by $(T,\mm)$
and put $B=B_0\otimes_{T_0}T$. The trace on $B$ takes
values in $T$ by \S\ref{ac:sec:words}. We have a surjection
\begin{equation}\label{ac:pi}
 \pi:B\longrightarrow M_2(E)\times E\times E,
       \qquad R(g)\longmapsto (u(g),x(g),y(g))
\end{equation}
with scalar map $\lambda$. Indeed the comparison matrices
span this product by absolute irreducibility and inequivalence.
Every relation transfers by multiplying by each $R(h)$ and
taking traces. The trace pairing on the product in \eqref{ac:pi}
is perfect. This also shows that $\lambda$ on traces is
the trace after $\pi$. For example, if $\sum_j t_jR(g_j)=0$
for $t_j\in T$, the trace of
$\sum_j\lambda(t_j)\pi(R(g_j))\pi(R(h))$ is zero for
every $h$, which proves independence of the lifts.
The map on the span preserves multiplication by the
group law.

All entries in the following argument come from the scalar
and matrix rings before localization, up to denominators.
An identity valid at all actual systems where its finitely
many denominators are nonzero holds in the localized ring.
Multiply the cleared difference by the product of those
denominators to get zero at every system and use the product
embedding. Conversely a finite set of equalities in the
localization holds at some actual system. Clear also the
finitely many denominators witnessing equality, all with
nonzero comparison. Their product is nonzero before
localization and therefore survives at some coordinate.
One may impose simultaneously finitely many scalar
nonvanishings with nonzero comparison by the same argument.

Finally any action of $B$ on a finite-dimensional $E$-space
with scalar map $\lambda$ gives a continuous representation
on $G$. The finite generating list of \S\ref{ac:sec:words}
gives a continuous surjection $T_0^r\to B_0$, which is a
quotient map by compactness. The action on $B_0$ pulled
back to $T_0^r$ is continuous by $\lambda$ and its values
on that list. Compose with the continuous map $R$.
\section{Making the local projections}\label{ac:sec:adj}

For $z\in\bs$ set $S_g=R(g)-Y_z(g)$ for $g\in G_z$,
suppressing the identity matrix on scalars. There are
finitely many $g_j\in G_z$ and $b_j\in B$ with
\[
    A_z=\sum_j b_j S_{g_j},\qquad
                     \pi(A_z)=(I_2,1,0).
\]
Indeed the comparison $u$-matrices have zero common
kernel after subtracting $y$ by \eqref{ac:obs}. Their rows
span the dual of $E^2$. At least one $x$-entry is
nonzero, and \eqref{ac:pi} gives independent left multipliers.

Form the adjugate by the characteristic polynomial, whose
coefficients lie in $T$ by the trace identities in characteristic
zero. Then
\begin{equation}\label{ac:adj}
       e_z=\frac{\ad(A_z)}{\tr(\ad(A_z))},\qquad
             \pi(e_z)=(0,0,1).
\end{equation}
The denominator has comparison one. In fact if the
characteristic coefficients of $A$ are $a_i$ with
alternating signs in the monic polynomial, then
\[
             \ad(A)=a_3 I-a_2 A+a_1 A^2-A^3 .
\] At every actual system
of definition the matrix $A_z$ kills the given common line.
The nonzero trace of its adjugate forces rank three.
The adjugate has that line as image, and dividing by
its trace gives a projector. Thus in $B$
\[
   e_z^2=e_z,\qquad S_g e_z=0\quad(g\in G_z),\qquad
            e_z b e_z=\tr(b e_z)e_z\quad(b\in B).
\]
The argument uses \S\ref{ac:sec:points} separately for each
identity. On actual systems the formula itself works for
the entire local group at once.

At $w\in\Sigma$ use $R(g)-X_w(g)$ with multipliers on the
\emph{right}. The second vanishing in \eqref{ac:obs} gives
the column span. Arrange comparison $(I_2,0,1)$.
The normalized adjugate $q_w$ now satisfies
\[
 q_w^2=q_w,\qquad q_w(R(g)-X_w(g))=0,\qquad
                           \pi(q_w)=(0,1,0).
\]
At an actual system of definition its kernel is exactly
the specified three-space, by the common left eigenvector.
\section{The column cannot be a line}\label{ac:sec:weights}

Fix $z_0\in\bs$ and set $e=e_{z_0}$. We claim
\begin{equation}\label{ac:non}
                      (1-e)Be\ne0 .
\end{equation}
Suppose otherwise. This gives $(1-e)b e=0$ in $B$
for every $b$. By \S\ref{ac:sec:points} take one actual
system at which the image of $e$ is preserved by each
of the finitely many group generators in \S\ref{ac:sec:words},
and by every $e_z$ and $q_w$. Require also
\[
          \tr(e_z e)\ne0,\qquad 1-\tr(q_w e)\ne0
\]
for all indicated places. Both scalars have comparison
one. The line is stable for $G$ by continuity. Each $e_z$
acts on it by one and each $q_w$ by zero, since the trace
of the product with $e$ gives that scalar and these operators
are idempotents. The character $\xi$ of the line therefore
has weights $j_z=2-H$ at $z\in\bs$ and $j_w\le2-H$ at
$w\in\Sigma$. In particular $\sum_{v\mid2}j_v\le-4$.

For sufficiently
large rational primes $\ell$ split completely in $L$, let
$a_j$ be the elementary symmetric functions on the four
geometric Frobenius roots at any place over $\ell$. In the
fixed complex realization,
\begin{equation}\label{ac:est}
 |a_4|=\ell^6,\qquad |a_j|\le
   \ell^{j(j-1)/2}\#\Gr(j,4)(\mathbb F_\ell)\quad(1\le j\le3).
\end{equation}
Indeed the normalized minuscule operator acts by a sum
of that many unitary translates times the indicated power.
The center acts by a unitary scalar before its factor
$\ell^6$. Both split orientations are allowed.

For $\ell$ as in \eqref{ac:est}, apply geometric reciprocity
to the principal idele $\ell$. At each dyadic place a
de Rham character equals $\eps^{-j_v}$ on an open subgroup
of units, by local algebraicity \cite[Ch.~III, \S1.2]{Ser}.
For a unit $a$ of $\Q_2$ we use
$\eps(\op{rec}_{\rm geom}(a))=a$. Odd ramified units have finite image, and the
complex places contribute trivially. Taking complex absolute
values removes roots of unity and yields
\[
       \left|\prod_{v\mid\ell}\xi(\Fr_v)\right|
                   =\ell^{\sum_{v\mid2} j_v}\le\ell^{-4}.
\]

For the size estimate use only the good operators. By \eqref{ac:est} all
three nonconstant intermediate coefficients are
$O(\ell^6)$. A root of modulus at most $\ell^{-1}$ would
give $\ell^6=O(\ell^5)$ by the monic equation. Thus for
large $\ell$ the product of the four root moduli selected
by $\xi$ exceeds $\ell^{-4}$, a contradiction since such
split primes are unbounded.
\section{A simple quotient of the kernel}\label{ac:sec:quot}

Work in $\bar B=B/\mm B$ and write $\bar e$ for the
image of $e$. The kernel of the induced map $\bar\pi$
of \eqref{ac:pi} lies in the Jacobson radical. Indeed each
element $b$ of the kernel has characteristic polynomial
$Z^4$ after scalar reduction, by the traces of its first
four powers. Hence $b^4=0$. The same holds for every left
multiple, so one minus every such multiple is invertible.

Since $eBe=Te$ and $\pi(e)=(0,0,1)$ there is a surjection
of left modules
\[
  \bar B\bar e\longrightarrow E_y,\qquad
                 b\bar e\longmapsto\bar\pi(b)_y .
\]
Its kernel $P$ is $(1-\bar e)\bar B\bar e$. This is nonzero
by \eqref{ac:non} and Nakayama, since $(1-e)Be$ is a direct
summand as a $T$-module of the finite module $B$.
In particular $P$ is a nonzero finite-dimensional
$E$-space. Take any simple quotient $P\to W$. The radical kills $W$,
so $W$ is the standard module for one of the three factors
in \eqref{ac:pi}. As $\bar e P=0$, it is $u$ or $x$.
Quotienting the column by the kernel of $P\to W$ gives
\begin{equation}\label{ac:ext}
        0\longrightarrow W\longrightarrow M
                   \longrightarrow E_y\longrightarrow0 .
\end{equation}

The image $v$ of $\bar e$ generates $M$ and $\bar e M=E v$.
The extension cannot split over $G$. A splitting line would
be stable under $\bar B$, which is spanned by group elements
by \S\ref{ac:sec:words}. Since $\bar e$ acts on the quotient as
one, that line would contain $v$, contradicting generation
of the larger module. Continuity follows from \S\ref{ac:sec:points}.

At every $z\in\bs$ the vector $e_z v$ maps to one in $E_y$
and has local character $y$. If $W=x$, the operator $q_w$
for $w\in\Sigma$ maps $M$ into $W$, acts as one there and
is a local retraction by \S\ref{ac:sec:adj}. Thus \eqref{ac:ext}
splits at all dyadic places in the latter case.
\section{Inertia via two polynomial identities}\label{ac:sec:inertia}

Suppose $W=x$. We show that inertia acts trivially on
$M$ at every odd prime. At a $(3,1)$ control and its
conjugate put $K=R(\iota)-1$ for inertia $\iota$.
For every $b\in B$,
\begin{equation}\label{ac:rank}
                     K b K=\tr(bK)K
\end{equation}
since this holds for a matrix of rank at most one at every
actual system. Indeed for $K=a\otimes d$ the two
sides both equal $d(ba)K$. If $u(\iota)\ne I_2$, choose $b$ so that
$\lambda(\tr(bK))\ne0$ by \eqref{ac:pi} and trace duality.
On $M$, $K$ kills $W$ and has image in $W$, which is
$b$-stable. Thus $KbK=0$ and \eqref{ac:rank} gives $K=0$
on $M$. If $u(\iota)=I_2$, apply this to $\iota_0\iota$
and to $\iota_0$ with $u(\iota_0)\ne I_2$.

For a binary control write $Q=Q_v$, $F$ for the chosen
Frobenius and $A=A_v$. Divide the full Frobenius polynomial
by $A$ in $T[Z]$. The remainder is zero by actual evaluation.
Write $C$ for the quotient in this paragraph. The finitely many resultants of
$A$ with the norm shifts of $C$ of \eqref{Delta}
are units of $T$. Choose a polynomial $P$ which is one
modulo $A$ and zero modulo $C$, using the resultant at shift
zero. On all systems with these resultants nonzero,
$P(R(F))$ is the primary projection for $A$. The two congruences
for $P$ impose the required multiplicities even for
a repeated root. Consequently
in $B$
\begin{equation}\label{ac:binary}
                       (R(\iota)-1)P(R(F))=0 .
\end{equation}
On $M$ the operator $P(R(F))$ is one by Cayley--Hamilton
since $R(F)$ on $M$ has polynomial $(Z-Q)(Z-Q^2)$.

At the conjugate place take the monic quadratics with roots
$Q^3/\alpha$ for the old roots $\alpha$, and the conjugate
lift of $F$. Constant terms are units at comparison.
By polarization the primary projection is the transpose
in dual bases. Using inverse inertia and transposing
\eqref{ac:binary} gives the same identity with reversed order.
The selected roots at comparison are again $Q,Q^2$, proving
triviality there as well.
\section{Eliminating the cyclotomic possibility}\label{ac:sec:finish}

If $W=x$, the extension gives a nonzero class
\[
                   c\in H^1(G,E(1)).
\]
Here $\Hom_E(y,x)=E(1)$. By \S\ref{ac:sec:quot} all its
dyadic localizations vanish. By \S\ref{ac:sec:inertia} it is
unramified at the odd places. The latter localizations
are also zero, since the unramified quotient for $E(1)$
is zero there.

Kummer theory identifies the global space with
$\OO_{L,S}^\times\otimes_{\Z} E$. One can first use the
exact sequence for $2^n$-th powers on the $S$-integers.
The extra term is the $2^n$-torsion in the $S$-class
group, whose inverse limit with transition multiplication
by two is zero. The finitely generated group of $S$-units
contributes its two-adic completion, giving the asserted
space upon scalar extension. Localization commutes with
valuations. Thus all the valuations vanish, so $c$
belongs to
\[
                      \OO_L^\times\otimes_{\Z} E.
\]
Its dimension is one, since $L$ is quartic CM. A generator
of the free unit quotient has nonzero dyadic logarithm
at each split place. Indeed the kernel of the logarithm
on $\Z_2^\times$ is torsion and a field embedding preserves
infinite order. The localization at even one dyadic place
is therefore injective on this line, a contradiction.

This forces $W=u$. Now \eqref{ac:ext} gives a nonzero element
of $H^1(G,\Hom_E(y,u))=H^1(G,V)$. Its restrictions to
$\bs$ are zero.

\needspace{38\baselineskip}
\section{Completion of the argument}\label{completion}

\begin{proof}[Completion of the proofs of Theorems~\ref{ptw} and~\ref{gold}]
The nonzero class just constructed belongs to $\HGr(L,V)$,
with the same set of places and scalar extension allowed in
\S\ref{start}. This contradicts \eqref{zero}. Hence the assumed
vanishing \eqref{vanishing} is impossible. This proves
Proposition~\ref{goal} at the chosen dyadic embedding.

\emph{From the CM sum to the order.}
In weight two the logarithm in \S\ref{logcompare} shows that
the Heegner trace has infinite order. The projected Gross--Zagier
formula gives $L'(f/K,1)\ne0$. This argument uses no period
comparison hypothesis.

In higher weight repeat Proposition~\ref{goal} for every
coefficient embedding, keeping the fields and orientation fixed
as in \S\ref{value}. By Proposition~\ref{aj} each Abel--Jacobi
projection is nonzero. Here we invoke the flag and period
comparison in Theorem~\ref{arch}. It gives $L'(f/K,k)\ne0$.

In both cases the product $L(f,s)L(f_D,s)$ has a simple zero.
The factors have opposite signs, so each has its minimum order.
This proves \eqref{point} under the stated hypotheses.

\emph{From one form to the family.}
Return to the original fixed $f$ and apply \eqref{point} to
each primitive twist, with the comparison hypothesis for those
twists when $k\ge2$. By \eqref{union} and Theorem~\ref{strict},
\[
 B_f(X)\le\sum_{\lambda\mid2}\#\mathcal B_\lambda(X)
       \ll_f \frac{X}{\log\log X}.
\]
The sum is over the finitely many dyadic places of the fixed
Hecke field. Equations \eqref{bookkeeping} and \eqref{eq:balance}
give \eqref{halves}. This proves Theorem~\ref{gold}.
\end{proof}

The count alone does not control the mean. Theorem~\ref{thm:high}
bounds the contribution of large orders independently of the
Selmer argument. In \S\ref{moment-proof} we combine the two estimates
to prove Theorem~\ref{moments}.

\clearpage
\runningtitle{Simple zeros and the mean}
\begingroup
\renewcommand{\F}{\mathcal F}
\newcommand{\sym}{\operatorname{sym}^2}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\abs}[1]{\left| #1\right|}
\newcommand{\av}{\mathcal A_X}
\newcommand{\tfracp}{\tfrac12}
\newcommand{\mellin}[1]{\frac{1}{2\pi\ii}\int_{(#1)}}
\newcommand{\sfq}{\mathrm{sf}}
\newcommand{\bigO}{O}
\newcommand{\PP}{\mathcal P}
\newcommand{\Var}{\operatorname{Var}}
\part{Simple zeros and the mean analytic order}\label{analytic-part}
\section{Two analytic estimates}\label{analytic-setup}

There are two uses for the analytic method in this part. On its
own it gives a positive proportion of simple zeros in every odd
class. Together with the density theorem it gives the mean and
all fixed positive moments. Neither of the next two estimates
uses the Selmer or period arguments of the preceding parts.
We work with the primitive family and height of \S\ref{question}.

\begin{theorem}[Simple zeros in every odd class]\label{thm:odd}
Fix the sign of $D$ and its square class in $\Q_p^\times$ at each of
finitely many primes including those dividing $2N$. Suppose the root
number on this class is $-1$. For all sufficiently large $X$,
\[
 \#\{D\text{ in the class}: X\le |D|\le2X,\ r_D=1\}\gg_{f,\mathrm{class}} X .
\]
\end{theorem}

\noindent
The key estimate is a fractional moment of the late part of the first derivative.
We truncate a fifth root of an inverse Euler product on each prime interval
and then take its fifth power. The $4/5$ power of the absolute value of
any product of removed factors is exactly a fourth power of a polynomial.
This permits an average over integers with no approximation of their
individual Euler products. The derivative supplies one power of the
distance from the end of the sum. After H\"older, the loss on successive
scales is only $9/10$ of a power. The gap between $1$ and $9/10$ is
essential.

\begin{theorem}[Large orders]\label{thm:high}
There are constants $c_f,C_f>0$ such that for all $X\ge2$ and integers $m\ge1$,
\[
 \#\{D\in\D(X):r_D\ge m\}\le C_f X\exp(-c_f m).
\]
\end{theorem}
\noindent
The proof uses a positive combination of completed derivatives of the same
parity in an interval of orders below $m$. This approximates a real shift
exponentially accurately while retaining a high-order zero of the weight
at the end of the sum. It builds on the derivative argument of \cite{mean}. The constants are uniform in
both $m$ and the height. The estimate implies a uniform bound for
$\E_X\exp(\delta r_D)$ whenever $0<\delta<c_f$, by summing a
geometric series. Its precise role in the proof of
Theorem~\ref{moments} is explained in \S\ref{moment-proof}.

\subsection{A progression inside one local class}
For Theorem~\ref{thm:odd}, choose a single $D_0$ in the specified
class, with no nonvanishing requirement. Write $F=f_{D_0}$, of level
$Q$. Let $P$ include all primes specifying the class and all primes
dividing $2NQD_0$. Put
$q_0=8\prod_{p\in P,\ p>2}p$. Then
\[
 \F_X=\{d\in[X,2X]: d\ \text{squarefree},\ d\equiv1\bmod q_0\}
\]
gives primitive twists $F_d=f_{D_0d}$ of level $Qd^2$ with root number
$-1$. Indeed $d$ is a positive local unit square at every prime of $P$
and coprime to $D_0$, so $D_0d$ is fundamental and stays in the class.
The identity of primitive forms follows from the eigenvalues away from
the levels. It suffices to prove a lower bound $\gg X$ for simple
zeros in this progression and then use $X/|D_0|$ in place of $X$.
\section{Mean squares with one extra quadratic symbol}\label{sec:ms}

Fix any newform $F$ of the kind in Section~\ref{analytic-setup}, of level $Q$,
and $P$ containing all primes of $2Q$. In the rest of the argument write
$\LL(s,F)=L(F,s+k-1/2)$, with central point $1/2$.
Its coefficients $\lambda(n)$ are real, multiplicative, and satisfy
$|\lambda(p^a)|\le a+1$. Write $n\perp P$ if $n$ avoids these primes,
$z_m(n)=(m/n)$ on such $n$, and put
\[
 A_W(m,Y,t)=\sum_{n\perp P}\lambda(n)z_m(n)n^{-1/2-\ii t} W(n/Y).
\]
Use a fixed even nonnegative Schwartz function $\Phi$ majorizing $1$
on $[-4,4]$, with $\widehat\Phi$ supported on $[-1,1]$.
One can square a real inverse Fourier transform of a scaled smooth bump
and normalize it. We use the kernel $\exp(-2\pi\ii xy)$.
In the integer model, independent random variables $x_p$ for $p\notin P$
have probabilities $1/p,(1-1/p)/2,(1-1/p)/2$ at $0,1,-1$.
Extend them completely multiplicatively as $x(n)$, with $x(1)=1$.
Denote expectation by $\E_0$. In particular,
\[
 \E_0x(n)=\one_{n=\square}\varphi(n)/n .
\]

\begin{lemma}[Dyadic sums]\label{lem:ms}
For smooth $W$ supported on $[1/2,2]$, some fixed $a$ gives
\begin{equation}\label{eq:dyad}
 \sum_{M\le |m|<2M}^{*}|A_W(m,Y,t)|^2\ll M(2+|t|)^a
\end{equation}
for dyadic $M\ge1$, $Y>0$, $t\in\R$, with a star for signed squarefree
integers. For $l\perp P$, $X\ge1$, and two such weights, let $A_i(m)$
be $A_{W_i}(m,Y_i,0)$ and $A_i(x)$ its model version. Then
\begin{equation}\label{eq:symbol}
 \sum_{m\in\Z}\Phi(m/X)z_m(l) A_1(m) A_2(m)
 = X\widehat\Phi(0)\E_0[x(l)A_1(x)A_2(x)]
   +O(l^{C}\sqrt{Y_1Y_2})
\end{equation}
for a fixed $C$. The constants depend on $F,P,\Phi$ and finitely many
smooth norms of the weights.
\end{lemma}

The proof below gives the fixed-level version of Li's method
\cite{li}. We include the details because both the absence
of logarithmic losses in \eqref{eq:dyad} and the dependence on $l$
matter here.

\subsection{Analytic inputs}
With factors at $P$ omitted, put $Z(s)=\zeta^P(s)$,
$S(s)=L^P(s,\sym F)$ and $R(s)=Z(s)S(s)$.
We use standard holomorphic newform theory, the Ramanujan bound, the
symmetric square theorem and the Rankin--Selberg convolution theorem
\cite{newforms,deligne,sym,rankin}. Outside $P$ the two unitary
parameters have modulus one and product one. In a fixed strip about
the line $\Re s=1$, $S$ is holomorphic and $R,Z$ have only a simple pole at
$1$. In particular $S(1)>0$, by the nonzero positive residues.
The symmetric square may be isobaric. All these functions have polynomial
growth in fixed strips away from their poles.

Their reciprocals and each fixed number of derivatives have polynomial
growth for $\Re s\ge1$, with reciprocal poles interpreted as zeros.
Here is a useful proof. For $H=Z,R$, nonnegativity of the log Euler
coefficients gives
\[
 H(\sigma)^3 |H(\sigma+\ii t)|^4 |H(\sigma+2\ii t)|\ge1\qquad(\sigma>1)
\]
by the nonnegative trigonometric polynomial $3+4\cos y+\cos 2y$.
For $R$ the prime-power numerators are
$(\alpha_p^j+\overline{\alpha_p}^j)^2$.
This excludes zeros on $\Re s=1$ away from $1$. For $|t|\ge1$ it gives
$|H(1+h+\ii t)|\gg h^{3/4}(2+|t|)^{-C}$ for $0<h\le1$.
At $h=(2+|t|)^{-A}$ with $A$ sufficiently large, the lower bound
dominates twice the variation down to $h=0$ by the polynomial derivative
bound. Compact ranges follow by continuity. Differentiate the reciprocal,
and use $1/S=Z/R$ away from $1$. We will also use
\begin{equation}\label{eq:mertens}
 \sum_{\substack{p\le y\\p\notin P}}\frac{\lambda(p)^2}{p}
 =\log\log y+O(1),\qquad
 \sum_{\substack{p\le y\\p\notin P}}\frac{\lambda(p)^2-1}{p}=O(1)
 \qquad(y\ge3).
\end{equation}
Take logarithms at $1+1/\log y$ and use Chebyshev's bound and partial
summation to remove the smoothing, at bounded cost.

For signed squarefree $m$, let $\LL_m^P$ have coefficients
$\lambda(n)z_m(n)$ off $P$ and zero elsewhere. It is the incomplete
$L$-function of a primitive twist. To see its conductor range, factor
$m=b d$ with $|b|$ supported on $P$, $d\perp P$, and $d\equiv1\bmod4$,
choosing the sign of $b$ accordingly. Twist first by $D(b)$ and then by
$d$. The first forms belong to a finite set with levels supported on $P$,
and the last twist multiplies the intermediate level by $d^2$.
Thus $C_m=\sqrt{\mathrm{level}(F_{D(m)})}/(2\pi)\asymp |m|$.
If $P_m(s)$ is the product of the omitted inverse local factors, then
\begin{equation}\label{eq:fe}
 \LL_m^P(1/2+z)=w_m C_m^{-2z}
   \frac{\Gamma(k-z)}{\Gamma(k+z)}
   \frac{P_m(1/2+z)}{P_m(1/2-z)}\,\LL_m^P(1/2-z).
\end{equation}
The quotient of local polynomials is uniformly bounded on
$-3/4\le\Re z\le1/4$. The parameters of the primitive factors have
modulus at most one. This gamma quotient is the only weight change
in the analytic part of the dyadic estimate.

\subsection{The diagonal}
The zero Poisson frequency is exactly the model expectation in
\eqref{eq:symbol}, since the mean over residues of $z_m(l n_1 n_2)$
is $\E_0 x(l n_1 n_2)$. For $l=1$ the unweighted diagonal series is
\begin{equation}\label{eq:diag}
 \sum_{n_1,n_2\perp P}
 \frac{\lambda(n_1)\lambda(n_2)\E_0 x(n_1n_2)}
 {n_1^{1/2+u} n_2^{1/2+v}}
 =R(1+u+v)S(1+2u)S(1+2v)E(u,v).
\end{equation}
For $\Re u,\Re v>0$ this converges absolutely. The remaining product
$E$ is bounded and absolutely convergent for $\Re u,\Re v\ge-1/40$.
Indeed the degree-two terms have coefficients
$(1-1/p)\lambda(p^2)$ on each square and $(1-1/p)\lambda(p)^2$
on the mixed term. Since $\lambda(p^2)=\lambda(p)^2-1$, the stated
factors remove these up to $O(p^{-2+4/40})$, which also bounds the
higher degrees. For $\E_0|A_W(x,Y,t)|^2$ insert Mellin transforms of the
two cutoffs, using arguments $u+\ii t,v-\ii t$ in \eqref{eq:diag}.
From two lines $\Re u=\Re v=\epsilon$ move the $u$ line to $-2\epsilon$
for sufficiently small fixed $\epsilon>0$. The residue at $u=-v$
is $O((2+|t|)^{C_1})$, and the new lines cost
$O(Y^{-\epsilon}(2+|t|)^{C_1})$. The sum is empty for $Y<1/2$.

\subsection{The other frequencies}
Fix a smooth dyadic partition $G$ on $[1/2,2]$ with
$\sum_{j\in\Z}G(y/2^j)=1$ for $y>0$. Suppose that
\eqref{eq:dyad} for $G$ holds with constant $H\ge1$ up to dyadic
$M\le K=4lY_1Y_2/X$ for all $Y,t$.
We claim that the nonzero modes of \eqref{eq:symbol}, allowing also
shifts $t_i$ in $A_i$, cost at most
\begin{equation}\label{eq:dual}
 C_a H l^{C}\sqrt{Y_1Y_2}\,(2+|t_1|+|t_2|)^{a+C_2}
\end{equation}
where $C,C_2$ are independent of $a$.

For $n=l n_1n_2$ the Poisson coefficient is
$X\mathcal G_b(n)\widehat\Phi(bX/n)/n$ at frequency $b$, after pairing
opposite frequencies. Here $\mathcal G_b(n)$ is the Gauss sum with
the phase $1$ for $n\equiv1\bmod4$ and $-\ii$ for $n\equiv3\bmod4$.
The latter pair cancels by evenness. This normalization is multiplicative
in $n$ by quadratic reciprocity. Only $0<|b|\le K$ remains.
Write $b=r h^2$, with signed squarefree $r$ and $h\ge1$.
Keep $|r|\le K$ but sum over all $h$ before separating the lengths.
Insert the Mellin transform of $\widehat\Phi$ on the positive axis at
$s=\sigma+\ii t$, $\sigma=3/5$. For each fixed pair of indices the
$h$ sum is absolutely convergent. The relevant series factors as
\begin{align}
 &\sum_{\substack{n_1,n_2\perp P\\h\ge1}}
 \frac{\lambda(n_1)\lambda(n_2)\mathcal G_{r h^2}(l n_1n_2)}
      {l n_1n_2\,n_1^u n_2^v h^{2s}}
  =\LL_r^P(1/2+u)\LL_r^P(1/2+v)Y_{r,l}(u,v;s),\notag\\
 &Y_{r,l}(u,v;s)=\frac{E_{r,l}(u,v;s)}
             {R(1+u+v)S(1+2u)S(1+2v)}.                   \label{eq:gauss}
\end{align}
We use the identity of coefficients obtained far to the right.
The product $E_{r,l}$ converges absolutely with bound $O(l^{C'})$
on $\Re u,\Re v\ge-1/40$, uniformly in $r,\Im s$.

Here are the local details. For $p\notin P$, put $e=v_p(l)$,
$i=v_p(n_1)$, $j=v_p(n_2)$, $d=v_p(h)$, $b'=e+i+j$ and
$t'=v_p(r)+2d$. The normalized local Gauss sum at exponent $b'=0$
is $1$. For $b'>0$ it is
\[
 \frac{\mathcal G_{r h^2}(p^{b'})}{p^{b'}}=
 \begin{cases}
 1-1/p & b'\le t',\ b'\ \text{even},\\
 -1/p & b'=t'+1,\ b'\ \text{even},\\
 (r/p)/\sqrt p & b'=t'+1,\ b'\ \text{odd},\\
 0 & \text{otherwise}.
 \end{cases}
\]
This follows by summing over lifts of units modulo $p$ and using the
ordinary quadratic Gauss sum (also \cite[Lemma 2.2]{li}).
Terms with $d\ge1$ cost
$\ll\sum_{d\ge1}(2d+4)^4p^{(2d+2)/40-6d/5}\ll p^{-11/10}$.
If $e=0,d=0$ and $p\nmid r$, only total degrees zero and one
occur. Multiplying by the two inverse twisted factors leaves, for
$U=p^{-u}$, $V=p^{-v}$,
\[
 1-p^{-1}\big(\lambda(p^2)(U^2+V^2)+\lambda(p)^2UV\big)
    + O(p^{-11/10}).
\]
When $p\mid r$, degrees zero and two give the same expression
directly. The denominator in \eqref{eq:gauss} removes the quadratic
terms. At $p\mid l$ the restriction $e+i+j\le2d+2$ bounds the full
factor by $O(p^{1/20})$ before and after multiplying by the normalizing
local factors. Their product costs a fixed power of $l$ with no
division by a Gauss sum. At the fixed primes of $P$ only
$(1-p^{-2s})^{-1}$ remains.

Write $c(d_1,d_2)$ for the coefficients of $Y_{r,l}$.
For dyadic $D_i\ge1$, its localized sum satisfies
\begin{equation}\label{eq:corr}
 \abs{\sum c(d_1,d_2)\prod_{i=1}^2 G(d_i/D_i)d_i^{-\ii\theta_i}}
 \ll l^{C'}\frac{(2+|\theta_1|+|\theta_2|)^{C_2}}
 {(1+\log D_1)^2(1+\log D_2)^2}.
\end{equation}
In the two Mellin integrals for the cutoffs, take real parts tending
to zero from the right. The reciprocal bounds above and Cauchy's
estimate for $E_{r,l}$ give polynomial control including two derivatives
in each variable. Integrating twice by parts in each frequency with
$\log D_i\ge1$ proves \eqref{eq:corr}.

For clarity, the exterior factors after Mellin inversion in $bX/n$
are
\[
 X^{1-s}l^s |r|^{-s}(Y_1Y_2)^{s-1/2}\widetilde{\widehat\Phi}(s),
 \qquad
 \widetilde W(s)=\int_0^\infty W(y)y^s\,\dd y/y.
\]
The remaining cutoffs are $V_i(y)=W_i(y)y^{s-1/2}$.
In the coefficient convolution $n_i=d_i b_i$ insert $G(d_i/D_i)$
and, on its support, a partition by $G(b_i/(2^jY_i/D_i))$ with
$-3\le j\le3$. Mellin inversion of $V_i$ on the imaginary axis with
variables $\mu_i$ now gives \eqref{eq:corr} at
$\theta_i=t_i+\mu_i$, multiplied by two sums
$A_G(r,2^{j_i}Y_i/D_i,\theta_i)$ and factors
$\widetilde V_i(\ii\mu_i)Y_i^{\ii\mu_i}$. These partitions can first
be taken finite. The sum over $D_i$ converges by \eqref{eq:corr}.
On $M\le|r|<2M$ restricted to $|r|\le K$ the sum of the absolute products
of the $A_G$ is at most $HM(2+|\theta_1|+|\theta_2|)^a$
by Cauchy--Schwarz. The transforms decay rapidly in $\mu_i+\Im s$
and in $\Im s$, respectively. The remaining size factor is
\[
 X^{1-\sigma}l^\sigma (Y_1Y_2)^{\sigma-1/2}
       \sum_{M\le K} M^{1-\sigma}
 \ll l\sqrt{Y_1Y_2}.
\]
This proves \eqref{eq:dual}, including its claimed independence
of the exponents from $a$. For $K<1$ there are no modes.

\subsection{Closing the bound}
For a fixed finite $M_0$ take the supremum $U_0$ of the left side of
\eqref{eq:dyad} for $G$, divided by $M T^a$, where
$T=2+|t|$, $M\le M_0$, and $Y,t$ are arbitrary. Let $V_0$ be the
supremum with $Y\le cMT^2$ for a constant $c\ge1$ to be fixed.
Both are finite for large $a$. Indeed shifting the Mellin integral of
$G$ to $-3/4$ and using \eqref{eq:fe} and absolute convergence gives
$A_G\ll_{M_0}Y^{-3/4}T^{3/2}$, and $Y<1/2$ is empty.

When $Y>cMT^2$, do the same shift, expand the dual series and partition
it on scales $D=1,2,4,\ldots$ using $G$. For each finite piece move
to either line $b=\pm1/4$. There is no intervening pole. At $z=b+\ii(t+\tau)$, Stirling's
formula and the triangle inequality give the bound
$\ll (2+|t+\tau|)^{-2b}\ll T^{-2b}(2+|\tau|)^{1/2}$.
After extracting $D^b$, the sum uses the cutoff $G(y)y^b$.
Multiplying by this power on the support of $G$ is implemented by
Mellin inversion of a smooth cutoff times $y^b$ on the imaginary axis.
Consequently its shifted norm uses the same $U_0$, or $V_0$ when
$D\le M$, since all such shifts are short at that length.
The contribution of scale $D$ to the norm divided by $\sqrt{M T^a}$
is bounded by
\[
 \ll_a \left(\frac{YD}{M^2T^2}\right)^b
 \begin{cases}
 \sqrt{V_0}& D\le M,\\
 \sqrt{U_0}& D>M .
 \end{cases}
\]
Here $C_m\asymp M$ and the transform of $G$ absorbs the polynomial
shift costs. The smaller of the two bounds sums geometrically over
all $D$. For $D>M$ its sum is $\ll_a c^{-1/4}\sqrt{U_0}$.
Thus fixing $c$ large enough gives $U_0\ll_a V_0$.

Choose $D_*>4$ with $D_*/2>C_2+3$, then
$a>C_1+C_2+D_*+10$ and the corresponding $c$. In the short range put
$J_*=L_*T^{D_*}$, with $L_*$ a sufficiently large constant. Average
over primes $p\in[\sqrt{J_*},\sqrt{2J_*}]$ outside $P$. There are
$\gg\sqrt{J_*}/\log J_*$ such primes. Separating $p\mid n$ and using
the Hecke relation gives
\[
 \abs{A_G(m,Y,t)-A_G(mp^2,Y,t)}
 \le 2p^{-1/2}|A_G(m,Y/p,t)|+p^{-1}|A_G(m,Y/p^2,t)|.
\]
Each inflated integer $mp^2$ occurs once, even when $p\mid m$, by
uniqueness of the signed squarefree part. The shorter sums remain
short. With $X=J_*M$ the original squarefree sum of squares is
therefore at most
\[
 \ll\frac{\log J_*}{\sqrt{J_*}}\sum_{m\in\Z}\Phi(m/X)
               |A_G(m,Y,t)|^2
        + J_*^{-1/2}V_0MT^a .
\]
Here $4Y^2/X\le M$. By the diagonal bound and \eqref{eq:dual} the
sum over all integers is
$\ll_a X T^{C_1}+\max(1,U_0)Y T^{a+C_2}$.
After division by $MT^a$ and taking the short supremum, we get
\[
 V_0\ll_{a,c}\sqrt{L_*}\log(2L_*)+
  \frac{\log(2L_*)}{\sqrt{L_*}}(1+U_0+V_0).
\]
Choose $L_*$ last to absorb the second term, uniformly in $M_0$.
Removing $M_0$ proves \eqref{eq:dyad} for $G$ and proves
\eqref{eq:symbol} by \eqref{eq:dual}. A general $W$ in
\eqref{eq:dyad} follows by a bounded number of smooth dyadic
partitions followed by Mellin inversion of $W$. This finishes
Lemma~\ref{lem:ms}. \hfill$\square$

\paragraph{Using the comparison.}
Suppose $B(m)=\sum_{l\le X^{\eta\Delta},\,l\perp P} b_l z_m(l)$
with $\sum |b_l|\ll X^{2\eta\Delta}$. Suppose $A(m)$ is a sum with
coefficients $\lambda(n)z_m(n)/\sqrt n$ supported on
$n\le X^{1-\Delta}$ with weights uniformly smooth on each dyadic
scale. Summing \eqref{eq:symbol} on the two scales gives
\begin{equation}\label{eq:comparison}
 \frac1X\sum_m\Phi(m/X)|B(m)A(m)|^2
  =\widehat\Phi(0)\E_0|B(x)A(x)|^2+O(X^{-\Delta/2}).
\end{equation}
Indeed, the sum of the square roots of the two lengths in product
is $\ll X^{1-\Delta}$, and $(2C+4)\eta<1/2$ suffices.
Fix such an $\eta<1/100$ throughout. Multiplying the smooth norms
by $K_1$ multiplies the error by $K_1^2$. A polynomial alone of
length $<X$ has exactly its complete-period mean under
$X^{-1}\Phi(m/X)$, times $\widehat\Phi(0)$, by Fourier support.
\section{Removing prime intervals by exact powers}\label{sec:inverse}

In this section $L=\log X$. For a small fixed $0<\delta<1/16$ put
\[
 \delta_j=2^{-j}\delta,\quad T_j=L\delta_j,\quad
 m_j=m_*+j,\quad \beta_j=\gamma\delta_j/m_j,\quad
 y_j=X^{\beta_j}\qquad(j\ge0).
\]
Choose the integer $m_*$ large, and then the constant $\gamma>0$
sufficiently small. Both are fixed independently of $\delta,X$.
We take $X\to\infty$ first with $\delta$ fixed.
Use the disjoint prime intervals $I_i=(y_{i+1},y_i]\setminus P$,
containing only primes. Empty intervals give the factor $1$.
We also allow the independent model $\E_*$ in which at each prime
one can choose either the probabilities for $\E_0$ or
$1/(p+1),p/(2p+2),p/(2p+2)$ at $0,1,-1$, respectively.
The estimates below are uniform in these choices. For a variable $x_p$
define
\[
 D_p(z)=1-\lambda(p)x_p z/\sqrt p+x_p^2 z^2/p,\qquad
 \ell_p(s)=D_p(p^{-s})^{-1}.
\]
The positive inverse factor $D_p(1)$ has a positive fifth root.
Use the analytic branch with constant term one in $|z|<\sqrt3$.
Define
\begin{equation}\label{eq:blocks}
 K_i(z)=\prod_{p\in I_i}D_p(z)^{1/5},\quad
 B_i=\sum_{a=0}^{m_i}[z^a]K_i(z),\quad
 H_j=\prod_{i\ge j} B_i^5,\qquad R_j=\prod_{0\le i<j} B_i^5 .
\end{equation}
All factors are real at integer inputs $x_p=z_d(p)$ and all but finitely
many $B_i$ are $1$. We use
\[
        H_0=R_j H_j,\qquad |R_j|^{4/5}=\prod_{i<j}B_i^4 .
\]
These are identities of values even when a factor vanishes.
No division by a random polynomial is used.

Each $H_j$ is a polynomial in $x(l)$ with
$l\le\prod_{i\ge j}y_i^{5m_i}=X^{10\gamma\delta_j}$.
The analogous bound holds for any subproduct. Its absolute coefficient
at $l$ is at most $\tau_{10}(l)/\sqrt l$, since each binomial
coefficient in absolute value in $(1-z)^{1/5}$ is at most one.
Truncation only deletes monomials. Thus the sum of absolute coefficients
up to length $R$ is $\ll R^2$, by the convergent series for
$\zeta(2)^{10}$. Take $10\gamma<\eta$ with $\eta$ as in
\eqref{eq:comparison}. The powers of four also fit the length bound.

\begin{lemma}[Block approximation]\label{lem:block}
Fix $1<\rho<\sqrt3$. For any fixed finite $q\ge1$,
\[
 \|B_i-K_i(1)\|_{L^q(\E_*)}\ll_q\rho^{-m_i}.
\]
The $L^q$ norms of $B_i$, $K_i(1)$ and
$\prod_{p\in I_i}\ell_p(s)$ for $\Re s\ge0$ are bounded uniformly.
For any of the powers $a=4,5,10$, replacing $B_i^a$ by $K_i(1)^a$
inside a block expectation against up to two such products of
$\ell_p$ costs $O(\rho^{-m_i})$.
\end{lemma}

\begin{proof}
Since $\log y_i/\log y_{i+1}=2m_{i+1}/m_i\le4$,
$\sum_{p\in I_i}1/p\ll1$ even for the last intervals.
For $|z|\le\rho$ each factor of $\E_*|K_i(z)|^q$
is $1+O_{q,\rho}(1/p)$ by the convergent expansion and
$\E_*x_p=0$. The same computation applies to the other full
products, since $|p^{-s}|\le1$. Integrate on the circle $|z|=\rho$
in Cauchy's formula, apply Minkowski and sum a geometric series.
The last assertion follows by factoring the difference of the powers
and using H\"older with fixed exponents.
\end{proof}

\begin{lemma}[Removed factors]\label{lem:removed}
With $q=4/5$, for $y_j\ge3$ we have
\begin{equation}\label{eq:removed}
 \left(\frac1X\sum_{X\le d\le2X}|R_j(d)|^q\right)^{1/q}
    \ll (\beta_0/\beta_j)^{9/10}.
\end{equation}
For $H_0$ in place of $R_j$ the right side can be replaced by
$O((\log y_0)^{9/10})$ when $y_0\ge3$.
\end{lemma}

\begin{proof}
Majorize the sum of the nonnegative fourth powers by $\Phi$.
By Fourier support and the length bound the new average is
$\widehat\Phi(0)\prod_{i<j}\E_0 B_i^4$. The full block expectations
are bounded below by a positive constant, since all the real Euler
factors are positive, with expectations $1+O(1/p)$ locally.
Lemma~\ref{lem:block} therefore costs at most a constant factor on the
whole product. At each prime,
\[
 \E_0 D_p(1)^q=1+\frac{q+\tfrac12 q(q-1)\lambda(p)^2}{p}
                       +O(p^{-3/2}).
\]
Equations \eqref{eq:mertens} give an upper bound
$\ll(\log y_0/\log y_j)^{q(q+1)/2}$ for the product. Taking the
$q$-th root yields $(q+1)/2=9/10$. For the entire product use
the same estimate with a fixed lower prime endpoint.
\end{proof}

\subsection{Two model averages}
For $\Re s,\Re t>0$ write
\begin{align*}
 U_j(s)&=\sum_{n\perp P}\frac{\lambda(n)}{n^{1/2+s}}\E_*[H_j x(n)],\\
 V_j(s,t)&=\sum_{n_1,n_2\perp P}
 \frac{\lambda(n_1)\lambda(n_2)}{n_1^{1/2+s}n_2^{1/2+t}}
 \E_0[H_j^2 x(n_1n_2)] .
\end{align*}
Both series converge absolutely after expectation. Off the finitely
many modified primes, odd total powers vanish, and the local series at
the other primes converge geometrically. For $y_j\ge3$ one has, with
fixed $C$ and $0<\Re s,\Re t\le1/4$,
\begin{align}
 |V_j(s,t)|&\ll
 \frac{1+1/|s+t|}{\log y_j}
   (1+(|s|+|t|)\log y_j)^C,                       \label{eq:V}\\
 |U_j(s)|&\ll (1+|s|\log y_j)^C.                 \label{eq:U}
\end{align}
Moreover $U_j$ extends to $|s|\le c/\log y_j$ with uniformly bounded
modulus for a fixed small $c>0$, and
\begin{equation}\label{eq:nonzero}
 U_j(0)\gg 1,\qquad |U_j(s)-U_j(0)|\ll |s|\log y_j
                         \quad(|s|\le c/(2\log y_j)).
\end{equation}

To check these bounds factor $R(1+s+t)S(1+2s)S(1+2t)$ out of
$V_j$, as in \eqref{eq:diag}, and $S(1+2s)$ out of $U_j$.
At primes above $y_j$ the remaining products converge absolutely
and uniformly for real parts at least $-1/40$ by the same
degree-two cancellation. This also holds for $U_j$ with either
probability law, since $\E_*x_p^2=1+O(1/p)$.
Below $y_j$ first use the full blocks.
The normalized factors for $V_j$ and $U_j$, respectively, are
\begin{align}
 &1+\frac{2+\lambda(p)^2-2\lambda(p)^2(p^{-s}+p^{-t})}{p}
     +O(p^{-3/2}), \label{eq:localV}\\
 &1+\frac{1-\lambda(p)^2 p^{-s}}{p}+O(p^{-3/2}).
                                                    \label{eq:localU}
\end{align}
For example, $D_p(1)^2$ contributes
$(2+\lambda(p)^2)x_p^2/p$ at degree two. Multiplying its linear
term by those of $\ell_p(s)\ell_p(t)$ gives the two mixed terms.
The remaining quadratic terms are precisely those divided out.
These bounds are uniform for $\Re s,\Re t\ge0$.
For $U_j$ the same calculation holds on $|s|\le c/\log y_j$
since $|p^{-s}|\le \exp(c)<\sqrt3$ on the prime range.
Take $c$ sufficiently small that the products at larger primes
also stay in the stated strip.

For detail on truncation, the absolute value of each normalized full
block is bounded by the exponential of the sum of the real parts of
the displayed corrections plus $C'\sum_{p\in I_i}p^{-3/2}$.
Use $|1+z|\le\exp(\Re z+|z|^2/2)$, enlarging $C'$ if needed.
This upper bound is itself bounded above and below by positive
constants. Each block of the dividing inverse Euler factors is bounded.
Lemma~\ref{lem:block} thus changes the \emph{upper bound} by at most
a factor $1+O(\rho^{-m_i})$, even if the complex expectation vanishes.
The lemma on the small disc follows by the identical moment argument
with $|p^{-s}|\le \exp(c)$. The errors are summable in $i$.
At $s=t=0$ the two corrections have numerators $2-3\lambda(p)^2$
and $1-\lambda(p)^2$. Their reciprocal-prime sums are
$-\log\log y_j+O(1)$ and $O(1)$ by \eqref{eq:mertens}.
For $\Re s\ge0$ the cost of moving from zero is controlled by
\[
 \sum_{p\le y_j}\frac{\min(2,|s|\log p)}{p}
 \ll 1+\log(1+|s|\log y_j).
\]
This follows by partial summation with Chebyshev's bound, splitting
at $\log p=1/|s|$. On the small disc use $O(|s|\log p)$ in the numerator.
The polynomial bounds for the fixed $R,S$ now give
\eqref{eq:V} and \eqref{eq:U}.

At zero each unnormalized full block for $U_j$ equals exactly one
because $D_p(1)\ell_p(0)=1$. Take $m_*$ so large that the errors of
Lemma~\ref{lem:block} have sum less than $1/2$. The remaining factor is
\[
 S(1)
 \prod_{\substack{p\le y_j\\p\notin P}} S_p(1)^{-1}
 \prod_{\substack{p>y_j\\p\notin P}}
                   \frac{\E_*\ell_p(0)}{S_p(1)} .
\]
It is bounded above and below by positive constants by
\eqref{eq:mertens}, positivity, and the absolutely convergent correction
at large primes. Here $S_p$ denotes the local symmetric square factor.
Cauchy's estimate on the small disc proves \eqref{eq:nonzero}.
\section{A positive proportion of simple zeros}\label{sec:odd}

We work on $\F_X$ of Section~\ref{sec:local} with $w(F)=-1$.
For any function of $d$, write
$\av g=X^{-1}\sum_{d\in\F_X}g(d)$.
The measure is unweighted, with total mass bounded independently of $X$.

\subsection{An exact derivative formula}
Let $P_F(s)$ be the product of the inverse local Euler factors of $F$
at $P$. For $d\in\F_X$ they are the same for $F_d$. Put
$C=\sqrt Q/(2\pi)$ and
\[
 g_d(z)=(Cd)^z\frac{\Gamma(k+z)}{\Gamma(k)}\,
      \frac{P_F(1/2+z)P_F(1/2-z)}{P_F(1/2)}
      \LL(1/2+z,F_d).
\]
Here $P_F(1/2)>0$, and $g_d$ is entire and odd. The two local factors
make it possible to work exclusively with $n\perp P$.
Define
\[
 A(z)=\e^{z^2}\frac{\Gamma(k+z)P_F(1/2-z)}
                            {\Gamma(k)P_F(1/2)},\qquad
 V(t)=\mellin{2} A(z)\e^{tz}\frac{\dd z}{z^2}.
\]
Moving the contour of $\e^{z^2}g_d(z)/z^2$ to $-2$ gives twice the
original integral as residue. Expanding on the right yields
\begin{equation}\label{eq:oddformula}
 S_d:=\frac{g_d'(0)}{2L}
 =\sum_{n\perp P}\frac{\lambda(n) z_d(n)}{\sqrt n}\,
                 L^{-1}V(\log(Cd/n)).
\end{equation}
In particular $S_d\ne0$ exactly for a simple zero. Since $A(0)=1$,
shifting the weight integral to $-1/2$ gives
$V(t)=t+A'(0)+O(\exp(-t/2))$ for $t\ge0$.
For $t\le0$ we have $V(t)\ll_B\exp(Bt)$ for every fixed $B>0$.
These estimates hold after any fixed number of differentiations
of the remainder, by Gaussian decay.

Fix a smooth function $\chi$ with values in $[0,1]$, zero for $v\le1$
and one for $v\ge2$. For $u=\log n/L$ write
\begin{align*}
 \psi_0(u)&=\chi((1-u)/\delta),\\
 \psi_j(u)&=\chi((1-u)/\delta_j)-\chi((1-u)/\delta_{j-1})
                                  \qquad(j\ge1).
\end{align*}
For Fourier integration multiply them by a common smooth factor
equal to one for $u\ge0$ and zero for $u\le-1$.
For $j\ge1$ the support has $\delta_j\le1-u\le4\delta_j$.
Take $J$ largest with $T_J\ge L^{1/40}$. Then
$\log y_J=\gamma T_J/m_J\to\infty$.
Define
\[
 A_j(d)=\sum_{n\perp P}\frac{\lambda(n)z_d(n)}{\sqrt n}
                                      (1-u)\psi_j(u),\qquad
 B_j'(d)=\sum_{n\perp P}\frac{\lambda(n)z_d(n)}{\sqrt n}
                                      \psi_j(u)/L .
\]
The prime on $B_j'$ distinguishes this sum from the block polynomial
$B_j$. With $b_d'=\log(Cd/X)+A'(0)=O(1)$,
\begin{equation}\label{eq:split}
 S_d=\sum_{j=0}^J(A_j(d)+b_d' B_j'(d))+\mathcal E_d,\qquad
       (\av|\mathcal E|^2)^{1/2}\ll T_J^2/L .
\end{equation}
To see this, put $t=\log(X/n)$ and $x=d/X$.
The weight of the error times $L$ is
\[
 V(t+\log(Cx))-(t+\log(Cx)+A'(0))\chi(t/T_J).
\]
On the dyadic $n$ scales with $-O(1)\le t\le 2T_J+O(1)$ its
smooth norms in the scaled variable and in $1\le x\le2$ cost $O(T_J)$
and there are $O(T_J)$ such scales. Above and below this range the
bounds form summable geometric tails. Apply \eqref{eq:dyad} and
Minkowski. For a weight depending on $x$ take its value at $x=1$
plus the integral of its $x$ derivative up to $d/X$, using the
triangle inequality in norm and dropping the indicator after taking
absolute values. This justifies \eqref{eq:split} with the true conductor.

\subsection{Early and late mean squares}
For $0\le j\le J$ the lengths are $\le X^{1-\delta_j}$, and
\eqref{eq:comparison} applies with $H_j$. All the weights are uniformly
smooth on dyadic scales since $T_j\ge L^{1/40}$.
For $j=0$ we claim
\begin{equation}\label{eq:earlynorm}
 \frac1X\sum_{X\le d\le2X}|H_0(d)A_0(d)|^2\ll1/\delta,\qquad
 \frac1X\sum_{X\le d\le2X}|H_0(d) B_0'(d)|^2=o_\delta(1).
\end{equation}
The subscript $\delta$ on $o$ indicates a limit as $X\to\infty$ with
$\delta$ fixed. For $j\ge1$ we claim
\begin{equation}\label{eq:latenorm}
 \frac1X\sum_{X\le d\le2X}|H_j(d)|^2(|A_j(d)|^2+|B_j'(d)|^2)
 \ll \delta_j^2 m_j(1+\log(1/\delta_j)).
\end{equation}
These three upper bounds include \emph{all} integers in the interval.

For a weight $a(u)$ let $g(u)=\e^u a(u)$ and
$\widehat g(\theta)=\int_\R g(u)\exp(\ii\theta u)\dd u$.
Inverting the weight in the model mean square gives the double
integral of $V_j((1+\ii\theta)/L,(1+\ii\tau)/L)$ against
$\widehat g(\theta)\widehat g(\tau)\dd\theta\dd\tau/(2\pi)^2$ for
these real weights. The absolute convergence after expectation noted
above justifies both interchanges. At $j=0$, $a=(1-u)\psi_0$ gives
\[
 |\widehat g(\theta)|\ll_M
    (1+|\theta|)^{-2}(1+\delta|\theta|)^{-M}.
\]
Indeed the second derivative has bounded $L^1$ norm, and the
$(M+2)$-nd has $L^1$ norm $O_M(\delta^{-M})$.
In \eqref{eq:V} use $1+1/|s+t|\ll L$ and
$\log y_0=\beta_0L\asymp\delta L$. Choosing $M>C+2$ proves
the first bound of \eqref{eq:earlynorm}. For $\psi_0/L$ every
fixed Fourier seminorm is $O_\delta(1/L)$, giving the second.

For $j\ge1$, both weights have amplitude $O(\delta_j)$ on an
interval of width $O(\delta_j)$, with derivatives of order $a$
bounded by $O_a(\delta_j^{1-a})$. Hence
$|\widehat g(\theta)|\ll_M\delta_j^2(1+\delta_j|\theta|)^{-M}$.
Change variables to $\alpha=\delta_j\theta$, $\beta=\delta_j\tau$.
The growth factor in \eqref{eq:V} is absorbed in the decay as
$\beta_j\le\delta_j$. The pole term after this change is bounded by
$O(T_j/(2\delta_j+|\alpha+\beta|))$. Integrating, first near
$\alpha+\beta=0$ and then outside $|\alpha+\beta|\le1$, gives
\[
 \ll \frac{\delta_j^2}{\log y_j}
                (1+T_j(1+\log(1/\delta_j))).
\]
This proves \eqref{eq:latenorm} because $\log y_j=\gamma T_j/m_j$.
In each case the error in \eqref{eq:comparison} is $\ll\exp(-T_j/2)$,
negligible uniformly. The factor $\delta_j$ in the width of the pole
integral is important here.

\subsection{A lower first moment on squarefree twists}
Choose a nonnegative $W\in C_c^\infty((1,2))$ with integral one.
We show that for all sufficiently small fixed $\delta$ and then all
sufficiently large $X$,
\begin{equation}\label{eq:first}
       \av[W(d/X)H_0(d)A_0(d)]\gg 1
\end{equation}
with a lower constant independent of $\delta$.
First keep $d\equiv1\bmod q_0$ and impose $p^2\nmid d$ only at
$p\notin P$ up to a fixed $Z_0$. Call $P'$ that finite set.
On expanding, every term has period dividing
$q_0\prod_{p\in P'}p^2$ times $ln$, where $l\le X^{\eta\delta}$ is
a multiplier index and $n\le X^{1-\delta}$.
The ratio of this period to $X$ is $O_{Z_0}(X^{-(1-\eta)\delta})$.
For a bounded periodic input, Poisson summation in each residue gives
its period mean against $W(d/X)/X$ up to any fixed positive power of
that ratio. One may take the power depending on $\delta$ because the
sum of the absolute coefficients is polynomial in $X$.
The main term is therefore
\[
 q_0^{-1}\prod_{p\in P'}(1-p^{-2})\,\E_*[H_0(x)A_0(x)] +o_{\delta,Z_0}(1),
\]
with the second probability law exactly at $p\in P'$.
This follows by the Chinese remainder theorem, including the
possibility $p\mid n l$.

With $g(u)=\e^u(1-u)\psi_0(u)$, the model first moment equals
\[
 \frac{1}{2\pi}\int_\R \widehat g(\theta)
                  U_0((1+\ii\theta)/L)\,\dd\theta .
\]
Replace $U_0$ by $U_0(0)$. The error is $o(1)$ as $\delta\to0$
uniformly for large $X$ and the chosen local laws. In fact the integrands
of the difference are dominated by $O((1+|\theta|)^{-2})$ by
\eqref{eq:U} and the early Fourier bound, and on fixed compact sets the
difference of the $U_0$ values is $O(\delta(1+|\theta|))$ by
\eqref{eq:nonzero}. The result after replacement is $U_0(0)$ because
$g(0)=1$. The lower bound is uniform by \eqref{eq:nonzero}.
Among $X\le d\le2X$, at most $O(X/Z_0+\sqrt X)$ integers have a
square divisor $p^2$ with $p>Z_0$. By Cauchy--Schwarz and
\eqref{eq:earlynorm} their contribution costs
$O(\delta^{-1/2}(Z_0^{-1/2}+X^{-1/4}))$.
Choose $\delta$ first, $Z_0$ sufficiently large depending on $\delta$,
and finally $X$. This proves \eqref{eq:first}.

\subsection{Interpolation at the derivative}
Set $p_0=4/7$ and $q=4/5$, so $1/p_0=1/2+1/q$.
Use $\|Y\|_p=(\av|Y|^p)^{1/p}$ even for $0<p<1$.
H\"older gives the product inequality with these exponents by applying
it to the $p_0$-th powers. On $\F_X$ put
\[
 E_d=H_0(d) A_0(d),\qquad B_d=H_0(d)S_d-E_d .
\]
By \eqref{eq:first}, boundedness of $W$ and \eqref{eq:earlynorm},
\[
 \av |E|\gg1,\qquad \av |E|^2\ll1/\delta.
\]
Interpolating the integrals at $p_0,2$ to exponent one gives
\begin{equation}\label{eq:earlylower}
 \av|E|^{p_0}\gg\delta^{1-p_0}.
\end{equation}
Indeed $\av|E|\le
(\av|E|^{p_0})^{1/(2-p_0)}
(\av|E|^2)^{(1-p_0)/(2-p_0)}$.

We bound $B$ using \eqref{eq:split}. Its early $B_0'$ term is
$o_\delta(1)$ in $p_0$ by \eqref{eq:earlynorm}. The terminal error
satisfies, by \eqref{eq:removed} for $H_0$,
\[
 \|H_0\mathcal E\|_{p_0}
 \le \|H_0\|_q\|\mathcal E\|_2
 \ll L^{9/10}T_J^2/L\ll L^{-1/20}.
\]
For $1\le j\le J$, \eqref{eq:removed} and \eqref{eq:latenorm} yield
\begin{align*}
 \|H_0(A_j+b_d' B_j')\|_{p_0}
 &\ll (\beta_0/\beta_j)^{9/10}\delta_j
                 \sqrt{m_j(1+\log(1/\delta_j))}\\
 &\ll\delta\,2^{-j/10}(1+j)^2\sqrt{1+\log(1/\delta)}.
\end{align*}
The $p_0$-th powers add as upper bounds because
$|u+v|^{p_0}\le |u|^{p_0}+|v|^{p_0}$. Thus
\begin{equation}\label{eq:lateupper}
 \av|B|^{p_0}\ll
  \delta^{p_0}(1+\log(1/\delta))^{p_0/2}+o_\delta(1).
\end{equation}
Since $p_0>1/2$, the right side can be made less than half the
lower bound in \eqref{eq:earlylower}. Fix such a $\delta$.
Wherever $S_d=0$ we have $E_d=-B_d$. Consequently,
\[
 \delta^{1-p_0}\ll\av\big[\one_{S_d\ne0}|E_d|^{p_0}\big]
 \le (\av\one_{S_d\ne0})^{1-p_0/2}(\av|E|^2)^{p_0/2}.
\]
This forces $\av\one_{S_d\ne0}\gg\delta>0$ and proves
Theorem~\ref{thm:odd}. No sign of the first derivative was assumed.
\hfill$\square$
\section{An exponential bound for large orders}\label{sec:tail}

We now use the same arithmetic comparison for a different purpose.
The estimate here is uniform in the rank threshold. A single high
derivative has a power weight approximating an exponential with
a relative error of order the reciprocal of its degree, as in
\cite{mean}. We use a range of derivatives, with the Taylor coefficients
of an exponential. Keeping both a lower and an upper degree cutoff
gives exponential accuracy and retains vanishing at the end of the sum.

\subsection{Reduction and a polynomial test}
Take $P$ containing the primes dividing $2N$. As in the proof of
\eqref{eq:fe}, to bound nonnegative sums over all twists it suffices
to work for a finite set of forms $F$ of levels $Q$ supported on $P$,
with signed squarefree $d\perp P$, $d\equiv1\bmod4$,
$X\le |d|\le2X$. For each split $b d$ there are at most
$2^{1+\#P}$ choices of $b$. Partition further by the values of
$\chi_d$ at $P$ and the root number $\varepsilon=w(F_d)$.
The local polynomial $P_*(s)$ omitting $P$ for $F_d$ is fixed on
each part. Replace $Cd$ by $C|d|$ and $P_F$ by $P_*$ in $g_d$ in
Section~\ref{sec:odd}, so $g_d(-z)=\varepsilon g_d(z)$.
Write
\[
  P_*(1/2-z)/P_*(1/2)=\sum_a c_a a^z,\qquad
  C=\sqrt Q/(2\pi).
\]
This is a fixed finite sum with $\sum c_a=1$.

Let $h$ be an integer with $h_0\le h\le L/16$, $L=\log X$,
where the fixed lower threshold $h_0$ may be increased finitely many
times. Define
\[
 B(t)=2\e^{-2h}
 \sum_{\substack{h\le b\le4h\\(-1)^b=\varepsilon}}
                  \frac{(2h)^b}{b!}\,t_+^b,\qquad t_+=\max(t,0).
\]
Set $x=|d|/X$ and
\[
 W_x(u)=\sum_a c_a\int_0^\infty
       B\left(1-u+\frac{\log(Cxav)}{L}\right)
                     v^{k-1}\e^{-v}\frac{\dd v}{\Gamma(k)}.
\]
If $r(F_d)>4h$, then
\begin{equation}\label{eq:forcedzero}
 \mathcal S_x(d):=\sum_{n\perp P}
        \frac{\lambda(n)z_d(n)}{\sqrt n}\,W_x(\log n/L)=0 .
\end{equation}
Indeed for each retained $b$ the integral of $g_d(z)z^{-b-1}$
on $\Re z=2$, divided by $2\pi\ii$, is $g_d^{(b)}(0)/(2 b!)$.
This follows by shifting to $-2$ and using parity. Insert the series
and the gamma integral on the right-hand line. Mellin inversion of
$T^z/z^{b+1}$ gives $(\log T)_+^b/b!$, so the sum with
that power weight is $g_d^{(b)}(0)/(2 L^b)$ after normalization.
Absolute convergence holds on the original line for $b\ge1$,
and the shifted contour is legitimate by entireness and Stirling's
formula. The leading order is unchanged by the nonzero completing
factors at zero.

\subsection{Weight estimates}
Put $s=2h/L$, and
\[
 a_x=(Cx)^s\frac{\Gamma(k+s)}{\Gamma(k)}
               \frac{P_*(1/2-s)}{P_*(1/2)}.
\]
This is bounded above and below by positive constants for
$1\le x\le2$, $0\le s\le1/8$. In the next bounds, $D$ is any
previously fixed order of differentiation in $u,x$. Constants in
bounds for derivatives up to $D$ may depend on $D$, and $h_0>D+2$.
The estimates include the functions themselves.
\begin{align}
 |\partial^{\le D}(W_x(u)-a_x\e^{-2hu})|
 &\ll_D (1+h)^D
    \big(\e^{-(1-\log 2)h-hu}
        +\e^{-(4\log 2-2)h-4hu}\big),              \label{eq:weightdiff}\\
 |\partial^{\le D}W_x(u)|&\ll_D
 (1+h)^D\e^{-2hu}(1+\e^{L(u-1)})^{-2}.             \label{eq:weightfull}
\end{align}
Here $\partial^{\le D}$ denotes any mixed partial of total order
at most $D$. To see \eqref{eq:weightdiff}, for $t\ge0$ the full parity
sum is $\e^{-2h}(\e^{2ht}+\varepsilon\e^{-2ht})$. Majorize the
omitted terms below $h$ by inserting $2^{h-b}$ and those above
$4h$ by inserting $2^{b-4h}$. The errors after $i$ derivatives are
at most
\[
 \ll_i (1+h)^i\e^{-2h}
              \left(2^h\e^{ht}+2^{-4h}\e^{4ht}\right).
\]
The reflected term is covered. For $t<0$ the polynomial is zero
and the same bound covers the exponential reference alone.
Substitute the argument of $B$ and integrate, using bounded gamma
moments up to $4h/L$. For \eqref{eq:weightfull} use the full positive
exponential sum as majorant. On its contributing range
$v\ge\e^{L(u-1)}/(Cxa)$, the gamma tail supplies the last factor.

A bound near $u=1$ will be useful for $h\le L^{1/2}$.
For $L^{-1/4}\le b\le1$ and $1-u\le b$ we have
\begin{equation}\label{eq:smallend}
 |\partial^{\le D}W_x(u)|\ll_D
 ((1+h)/b)^D b^h (1+\e^{L(u-1)})^{-2}.
\end{equation}
Indeed the positive part in the weight to an exponent $r-i$,
$h\le r\le4h$ and $0\le i\le D$, is at most
$b^{h-i}\max(1,Cxav)^{4h/(bL)}$. The latter exponent is bounded.
The differentiated coefficients of the sum cost $\ll_D (1+h)^D$
by summing the exponential series, and the gamma tail works as before.

\subsection{Short polynomials at several shifts}
In this section reset $\delta_j=2^{-j}/8$ and use the partition
$\psi_j$ of Section~\ref{sec:odd} on $u\ge0$.
For $h\le L^{1/2}$ take $J$ largest with $\delta_J\ge L^{-1/4}$.
For $h>L^{1/2}$ take $J=0$. Set
\[
 s_j=2h(j+1)2^j/L,\qquad \omega_j=\eta\delta_j,\qquad
 Y_j=X^{\omega_j}.
\]
For large $X$ all $s_j\le1/8$ (when $J\ge1$ use
$O(L^{-1/4}\log L)$). We have $s_0=s$ and
$s_j\log Y_j=\eta h(j+1)/4$.

In the integer model use the finite Euler product
\[
  U(z)=\prod_{\substack{p\le Q'\\p\notin P}}D_p(p^{-z})^{-1},
              \qquad Q'\ge X.
\]
Here $Q'$ is any finite cutoff. For either sign $\sigma=\pm1$ let
$a_\sigma(n)$ be the coefficients of $U(z)^\sigma$ at
$x(n)n^{-1/2-z}$, so $|a_\sigma(n)|\le\tau(n)$.
In particular $a_+(n)=\lambda(n)$ on the relevant indices below $Q'$.
Let $\varphi_0$ be smooth, equal to one on $(-\infty,1/2]$ and zero
on $[1,\infty)$, taking values in $[0,1]$. Define
\[
 M_j^\sigma=\sum_{n\perp P}
  a_\sigma(n)x(n)n^{-1/2-s_j}\,
                \varphi_0\left(\frac{\log n}{\log Y_j}\right).
\]
The superscript indicates the chosen polynomial. In particular $M_j^-$
is a polynomial of length $Y_j$ with coefficient sum $\ll Y_j^2$.
On integers substitute $z_d$ for $x(\cdot)$.

For fixed $q\ge1$ and $\Re z,\Re w>0$ we have
\begin{equation}\label{eq:ratio}
 \norm{U(z)/U(w)}_{L^q(\E_0)}
 \ll_q\left(1+\frac{|z|+|w|}{\min(\Re z,\Re w)}\right)^{C_q}.
\end{equation}
Indeed in a single factor of the $q$-th moment the term linear
in $x_p$ averages to zero. At order $1/p$ the bounded polynomial
in $p^{-z},p^{-w}$ and their conjugates vanishes on the diagonal
$z=w$, with every monomial of degree two. Thus for
$a=\min(\Re z,\Re w)$ and $b=|z|+|w|$ the correction to $1$ is
\[
 \ll_q p^{-1-2a}\min(1,b\log p)+O_q(p^{-3/2}).
\]
The Taylor expansion is uniform by the local parameter bounds.
Sum over $\log p\le 1/b$, $1/b<\log p\le1/a$, and $\log p>1/a$,
using Chebyshev and partial summation, to get
$O_q(1+\log(1+b/a))$. This proves \eqref{eq:ratio}.

In particular we have the following \emph{relative} approximation
in the full model, for both signs and each fixed finite $q\ge1$,
\begin{equation}\label{eq:rel}
 \norm{M_j^\sigma U(s_j)^{-\sigma}-1}_{L^q(\E_0)}
             \ll_q \exp(-c h(j+1)).
\end{equation}
For its proof put $A=s_j\log Y_j$ and
$g(v)=\e^{-v/2}(1-\varphi_0(v/A))$. We may assume $A\ge1$.
All fixed derivative $L^1$ norms of $g$ are $\ll \exp(-A/4)$.
Fourier inversion at $v=s_j\log n$ expresses the discarded tail
divided by $U(s_j)^\sigma$ as
\[
 \frac1{2\pi}\int_\R \widehat g(\theta)
       \left(\frac{U(s_j/2+\ii\theta s_j)}{U(s_j)}\right)^\sigma
                 \dd\theta .
\]
Minkowski and \eqref{eq:ratio} give \eqref{eq:rel}.
All products have finite prime cutoff, so their expansions at positive
real shift converge absolutely, including for inverse products.
There is no limit in the prime cutoff in these identities.

By H\"older, \eqref{eq:ratio} and \eqref{eq:rel} imply
\begin{align}
 \norm{M_j^- M_j^+-1}_{L^2(\E_0)}&\ll \exp(-c h(j+1)),\notag\\
 \norm{M_0^- M_j^+}_{L^2(\E_0)}&\ll (2^j(j+1))^C,\qquad
 \norm{M_0^-}_{L^2(\E_0)}\ll L^C .                         \label{eq:pair}
\end{align}
For the last estimate use \eqref{eq:rel} and
$\E_0 |U(s)^{-1}|^4\ll\exp(C\sum_p p^{-1-2s})\ll L^C$.
Only products of short polynomials occur on the left of
\eqref{eq:pair} and the line preceding it. Even after squaring,
their lengths are at most $Y_0^4<X$, so these mean squares transfer
exactly under $X^{-1}\Phi(d/X)$ up to $\widehat\Phi(0)$.
Consequently, for any sufficiently small fixed $\alpha>0$,
outside $O(X\exp(-c_\alpha h))$ signed integers in the dyadic range,
\begin{equation}\label{eq:good}
 |M_j^- M_j^+|\ge\tfrac12,\qquad
 |M_0^- M_j^+|\le \exp(\alpha h(j+1))\quad(1\le j\le J),
 \qquad |M_0^-|\le L^{C'}\exp(\alpha h).
\end{equation}
Here $C'$ is fixed and large enough. This is Chebyshev's inequality
summed over $j$, with $h_0$ large enough to absorb the exponential
growth in $j$ in \eqref{eq:pair}.

\subsection{Combining the estimates}
Write $\mathcal S_{j,x}$ for the sum in \eqref{eq:forcedzero}
with weight $W_x\psi_j$, and $\mathcal S_{*,x}$ for the remaining
weight $W_x(1-\chi((1-u)/\delta_J))$.
We first prove
\begin{align}
 \norm{M_0^-\mathcal S_{0,x}-a_x}_{L^2(\E_0)}
   &\ll\e^{-c h},                                           \label{eq:mainexp}\\
 \norm{M_j^-\mathcal S_{j,x}}_{L^2(\E_0)}
   &\ll ((1+h)/\delta_j)^C (4\delta_j)^h\quad(1\le j\le J).
                                                           \label{eq:lateexp}
\end{align}
The same statements hold for one $x$ derivative of the expressions
inside the norms. All constants are uniform for $1\le x\le2$.

For the first estimate subtract $a_xU(s)$. Let $\xi(y)$ be a smooth
cutoff equal to one for $y\ge0$ and vanishing for $y\le-1$.
Use $\psi_0(u)=1$ for $u<0$ in the following formula, with the cutoff
applied to the entire difference. Set
\[
 g_x(y)=\xi(y)\e^{y/4}
 \left(W_x(y/(2h))\psi_0(y/(2h))-a_x\e^{-y}\right).
\]
By \eqref{eq:weightdiff} all required fixed derivatives have
$L^1$ norm $\ll\exp(-c h)$. Indeed the first error decays as
$\exp(-y/4)$ for $y\ge0$, the second faster, and on the region where
$\psi_0\ne1$ the subtracted exponential starts at $y\ge3h/2$.
Polynomial factors in $h$ are absorbed by decreasing $c$.
Fourier inversion gives
\[
 \mathcal S_{0,x}-a_x U(s)=\frac1{2\pi}
       \int_\R\widehat g_x(\theta)U(s/4+\ii\theta s)\,\dd\theta .
\]
Indeed at each index $y=s\log n$, and the finite Euler product includes
every index of the short sum. Multiply by $M_0^-$ and use
\eqref{eq:ratio} and \eqref{eq:rel} with $q=4$.
The shifted product has $L^2$ norm $\ll (1+|\theta|)^C$ after
multiplication. Integrating gives \eqref{eq:mainexp}, using
\eqref{eq:rel} once more for $a_xU(s)$.

For the later pieces, use $g_x(u)=\e^u W_x(u)\psi_j(u)$,
supported where $\delta_j\le1-u\le4\delta_j$.
By \eqref{eq:smallend} all needed fixed Fourier decay seminorms are
$\ll((1+h)/\delta_j)^C(4\delta_j)^h$. The inverted product now has
argument $(1+\ii\theta)/L$, and its $L^2$ norm after multiplying by
$M_j^-$ is bounded by a fixed power of $(1+h)(1+|\theta|)/\delta_j$
by \eqref{eq:ratio} and \eqref{eq:rel}. This proves
\eqref{eq:lateexp}. In both estimates, choose the moment exponents
and thus the required Fourier decay first, then fix the derivative
orders, then $h_0$. No derivative order grows with $h$.

Apply \eqref{eq:comparison} at gap $\delta_j$.
The constant and linear terms in the first squared difference
transfer exactly by length and Fourier support. For the rest the
squared error is $\ll (1+h+\delta_j^{-1})^C\exp(-\delta_j L/2)$
by the weight estimates. For the first piece this is
$\ll\exp(-c h)$ since $h\le L/16$. For $j\ge1$, $\delta_j L\ge L^{3/4}$
and $h(j+1)\ll L^{1/2}\log L$. These errors are therefore harmless.
Apply the same comparison to the $x$ derivative and integrate in $x$
as for \eqref{eq:split}. Thus the two norm bounds hold, up to decreasing
$c$ in \eqref{eq:mainexp}, for the integer sums divided by $X$
in mean square, with $x=|d|/X$. We restrict to the specified
admissible subset by nonnegativity.

For the terminal weight use \eqref{eq:dyad} without a multiplier.
For $h\le L^{1/2}$ use \eqref{eq:smallend} with $b=2\delta_J$.
For $h>L^{1/2}$ use \eqref{eq:weightfull} with $u\ge3/4$.
There are $O(L)$ dyadic scales up to $X$, and above it the factor
$(1+n/X)^{-2}$ is summable in those scales. The variable $x$ is
handled as before. This gives
\[
 \left(\frac1X\sum_d |\mathcal S_{*,|d|/X}(d)|^2\right)^{1/2}
 \ll L^{C''}
 \begin{cases}
 (4L^{-1/4})^h,& h\le L^{1/2},\\
 \exp(-3h/2),& h>L^{1/2}.
 \end{cases}
\]
For every fixed $A$ this is $\ll_A L^{-A}\exp(-h)$ after increasing
$h_0$ and the lower bound on $X$.

Take $\alpha=(\log 2)/16$ in \eqref{eq:good}.
Since $4\delta_j=2^{-j-1}$, Chebyshev applied to the three bounds
gives, outside $O(X\exp(-c h))$ twists,
\[
 |M_0^- \mathcal S_{0,x}|\ge\tfrac12\inf a_x,\quad
 |M_j^- \mathcal S_{j,x}|\le\exp(-4\alpha h(j+1)),\quad
 |M_0^-\mathcal S_{*,x}|\le\exp(-\alpha h).
\]
For the last inequality first apply the terminal estimate with
$A>C'+1$ and then the last bound in \eqref{eq:good}.
For the middle one take $h_0$ large enough to absorb the fixed
polynomial and sum the geometric probabilities over $j$.
On the same set, \eqref{eq:good} implies
\[
 \sum_{j=1}^J |M_0^-\mathcal S_{j,x}|
        \le 2\sum_{j\ge1}\exp(-3\alpha h(j+1)).
\]
For $h_0$ sufficiently large, the main term dominates. This contradicts
\eqref{eq:forcedzero} for every rank exceeding $4h$ there.

Finally $r(F_d)\ll_F\log(3X)$ by Jensen's formula. For example,
on $-1\le\Re s\le5$ the primitive $\LL(s,F_d)$ is
$\ll_F X^3(2+|\Im s|)^4$ by the functional equation on the left,
absolute convergence on the right and the strip principle. The
gamma quotient on the left grows as $(2+|\Im s|)^3$ in every fixed
weight. At $s=2$ the Euler product gives a fixed positive lower
bound on the modulus. Use radii $2$ and $5/2$ about $2$.
For $m$ large take $h=\min(\lfloor(m-1)/4\rfloor,\lfloor L/16\rfloor)$.
In the nonempty range this is $\gg_F m$ once $m,X$ are sufficiently
large. Increase the constant to cover small $m,X$.
Summing the dyadic upper bounds, and undoing the finite reduction,
proves Theorem~\ref{thm:high}. \hfill$\square$
\endgroup

\clearpage
\runningtitle{Algebraic independence of central derivatives}
\begingroup
\renewcommand{\F}{\mathbb F}
\newcommand{\W}{\mathcal W}
\newcommand{\DD}{\mathcal D}
\renewcommand{\tr}{\operatorname{tr}}
\renewcommand{\B}{\mathsf B}
\newcommand{\SSS}{\mathcal S}
\newcommand{\G}{G_{\Q}}
\renewcommand{\GL}{\mathrm{GL}}
\newcommand{\Mat}{\mathrm{M}}
\newcommand{\qt}{\Q_2}
\newcommand{\zt}{\Z_2}
\newcommand{\ft}{\F_2}
\newcommand{\tK}{\widetilde K}
\newcommand{\T}{\mathcal T}
\renewcommand{\QQ}{\overline{\Q}}
\newcommand{\Bc}{\overline{\Q}_2}
\newcommand{\PP}{\mathcal P}
\renewcommand{\AJ}{\operatorname{AJ}_2}
\renewcommand{\im}{\operatorname{im}}
\newcommand{\Div}{\operatorname{Div}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\LC}{\mathcal L}
\part{Algebraic independence of central derivatives}\label{independence-part}
\section{A stronger conclusion for the negative sign}\label{ind:scope}

The preceding parts concern how often a derivative is nonzero.
We now ask which algebraic relations these derivatives can satisfy.
This question makes sense for a finite list of forms of different
weights and levels, even without taking a density.

For a normalised primitive holomorphic newform $g$ of weight
$2k\ge2$ and trivial character write $A_g$ for its Hecke field.
Use the central system of \S\ref{reduction} and put
\[
 Z(g,\lambda)=
 \ker\!\left(\Hf(\Q,V_{g,\lambda})\longrightarrow
                    H^1(\Q_2,V_{g,\lambda})\right)
 \qquad(\lambda\mid 2).
\]
The coefficient field $\PP$ for the polynomial relations is defined
in \S\ref{ind:coeff}. Its generators include pure periods, logarithms of
positive rational numbers and convergent multiple zeta values.

\begin{theorem}[Conditional derivative theorem]\label{ind:thm}
In \emph{every} weight assume the flag and period comparison
of \S\ref{ind:coeff}, including for the coefficient systems and the
tensor products used to test polynomial relations. For each $g$
assume one of the following.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $Z(g,\lambda)=0$ for every $\lambda\mid2$. It suffices to
know this for one place in weight two, or in higher weight if
one also assumes the rationality of the orbit spans of fixed
Betti rows in \S\ref{ind:rationality}.
\item $2k=2$ and $\ord_{s=1} L(g,s)=1$.
\end{enumerate}

Adjoin all coefficient conjugates of these forms. Every form in
the resulting set has the minimum order allowed by its sign.
The numbers
\[
                     L'(g,k)\qquad (w(g)=-1)
\]
indexed by its \emph{distinct} negative-sign forms are algebraically
independent over $\PP$, with $2k$ the weight of each $g$.
\end{theorem}

Case \textup{(i)} uses the strict count and CM argument of
Parts~\ref{density-part}--\ref{extensionpart}. When all dyadic
places are supplied, no orbit rationality hypothesis is needed.
Case \textup{(ii)} bypasses the strict count and theta congruences
but still requires comparison for the polynomial relation.

\begin{corollary}[Primitive twists]\label{ind:cor}
Fix $f$ as in Theorem~\ref{gold} and assume the comparison of
\S\ref{ind:coeff}. Discard the union in \eqref{union}, of size
$O_f(X/\log\log X)$. The remaining twists have minimum order.
The central derivatives of the distinct negative-sign forms among
them are algebraically independent over $\PP$. In particular
\eqref{trdeg-intro} holds without the rationality assumption of
\S\ref{ind:rationality}.

In weight two, or in higher weight with that extra assumption,
it suffices to discard $\mathcal B_\lambda(X)$ for any one
$\lambda\mid2$ of $A_f$.
\end{corollary}

\hdr{Reading the argument}
First we construct a derivation by retaining the part of a
normalised Galois action that lowers weight by exactly one. A
commutator of two such derivations fixes the coefficient periods
infinitesimally. On the height systems it moves a bottom coordinate.
Hecke projection isolates these movements one at a time. The
polynomial argument in \S\ref{ind:polynomial} then uses a single
rational row for the entire polynomial relation. It is enough to
work with finite lists, because a polynomial involves only
finitely many variables.

For instance, suppose the relation in the resulting coordinates
were $y_1^2+a y_1 y_2+b=0$ with $a,b\in\PP$. Differentiating twice
in the first coordinate would give $2=0$. The difficulty is to
justify passing from a relation between complex numbers to its
formal derivative. The row argument does this without applying
a field automorphism to any period.
\section{The coefficient field and the comparison input}\label{ind:coeff}

Use systems with a compatible presentation over a
number field at a point in the sense of
\cite[\S\S5.3, 8.1]{O}. Write $\CCP$ for comparison
\emph{from} algebraic de Rham \emph{to} Betti coordinates.
Use entries in algebraic de Rham and rational Betti bases.

\hdr{The field}
Generate $\PP$ over $\QQ$ by these entries for systems
with the following additional properties.
\begin{enumerate}
\item The dyadic realization has a finite increasing,
integer-indexed filtration, exhaustive and separated,
stable over some finite extension. For all but finitely
many places the representation is unramified and every
geometric Frobenius eigenvalue on $\gr_w$ is algebraic
of complex absolute value $(\#\kappa)^{w/2}$ at every
embedding, with $\kappa$ the residue field.
\item No three consecutive integers support nonzero
graded pieces.
\end{enumerate}
These properties are preserved on further finite
extension. We use them on the individual generators.
Their tensor products can have many consecutive weights.

This includes smooth projective cohomology over number
fields by purity \cite{deligne}, in all degrees taken separately.
It includes the Tate period $\T=2\pi\ii$, and
$\log p$ from $H^1(\Gm,\{1,p\})$ of weights zero and
two. The critical values and norms used below are treated in
\S\ref{ind:critical}. We verify the multiple zeta example in
\S\ref{ind:zeta}. No independence of
the generators is required.

\hdr{The comparison input}
In every weight we assume flag and period comparison for all
finite systems used here, including the coefficient systems and
their tensor products with the height systems. We use
Lemma~\ref{row} of \S\ref{rowsec}, deduced
there from \cite[Theorems 5.2 and 5.5]{O}. For a
compatibly presented system and rational Betti rows
$e,h$, suppose that in Betti coordinates
\begin{equation}\label{ind:span}
         h\in\Span_{\qt}\{e\rho(g):g\in G_L\}
\end{equation}
for every further finite extension $L$. For every
algebraic de Rham vector $\xi$ one then has
\[
                     e\CCP\xi=0\ \Longrightarrow\
                     h\CCP\xi=0 .
\]
The system to which we apply this rule is a final
direct sum of tensor products, with the coefficient
systems included. The restriction on consecutive grades applies
only to the generators of the coefficient field.

\section{Lowering the weight by one}\label{ind:operation}

Work over $\Bc$. Fix finitely many filtered systems
having the Frobenius property in \S\ref{ind:coeff}, now
allowing all integer weights. Use also their sums,
tensors and exterior powers with the induced filtrations.
For a common open Galois subgroup $\Gamma$ preserving the filtrations
choose one geometric Frobenius power $s\in\Gamma$ at
a good prime. We can take a power of a rational
Frobenius after working in a finite Galois extension.
On the graded pieces of weight $w$ all absolute values
are $p^{bw/2}$ with the same $p,b$ for every system.

On any of the spaces let $P_w$ project to the primary
spaces of $s$ of weight $w$. These projectors split
the filtration and are polynomials in $\rho(s)$, even
when there are nontrivial Jordan blocks. This follows
from the relatively prime primary factors. On a tensor
product the splitting is by total weight, by triangularizing
each factor. Projection to an exterior power preserves
this splitting.

For $g\in\Gamma$ put
\begin{align*}
  A_g&=\rho(g)\sum_w P_w\rho(g^{-1})P_w,\\
  D_g&=\sum_w P_{w-1} A_g P_w,\qquad
  B_{g,t}=D_gD_t-D_tD_g .
\end{align*}
\begin{lemma}\label{ind:der}
On each final space $D_g$ and $B_{g,t}$ belong to
$\Span_{\Bc}\rho(\Gamma)$. Both satisfy the product
rule on tensor products. On each individual coefficient
system of \S\ref{ind:coeff}, $B_{g,t}=0$.
\end{lemma}
\begin{proof}
The linear span is a unital algebra, so it contains the
displayed expressions on the final space itself. The
diagonal blocks of $\rho(g^{-1})$ are the inverses of
those of $\rho(g)$. Diagonal blocks on a tensor use
only diagonal blocks on its factors, since each factor
preserves the filtration. Thus $A_g$ acts by tensor
product and has identity diagonal. A drop of one in
total weight uses a drop of one in a single factor, so
\[
 D_g|_{U\otimes V}=D_g|_U\otimes 1+1\otimes D_g|_V .
\]
The two cross terms cancel in the commutator. On a
coefficient system each ordered product is zero since
it would require three consecutive weights.
\end{proof}
\section{A finite list of CM classes}\label{ind:classes}

Choose a finite nonempty list $g_i$ as in Theorem~\ref{ind:thm},
one per coefficient orbit, of levels $N_i$ and weights
$2k_i$. For each $i$ we require a negative odd fundamental
discriminant $\Delta_i<-4$, split at $2\prod_i N_i$,
with the $\Delta_i$ pairwise coprime. Fix an orientation
of the level ideal and write $K_i=\Q(\sqrt{\Delta_i})$.
Temporarily omit $i$.

Take the conductor-one CM orbit $C$ in \S\ref{cycles} in
higher weight. In weight two take the divisor on $X_0(N)$
given by the sum of the CM points, subtracting one
copy of $\infty$ per point. In both cases $C$ is
defined over $K$. We need a nonzero projected dyadic
Abel--Jacobi class at one embedding of $A_g$ in $\Bc$,
or at all embeddings for the argument without fixed-row rationality.
In weight two we use the Kummer class of the divisor.

\hdr{Strict vanishing}
For (i) take the split condition also at the earlier
discriminant primes. As in the proof of Corollary~\ref{fields},
choose $\Delta$ in this positive-density class
and then a second discriminant as there. Require the
three auxiliary strict spaces to vanish at the chosen
place. This uses Theorem~\ref{strict}, applied to $g$ and,
once $\Delta$ is fixed, also to $g_\Delta$. For the
all-place variant take a finite union of exceptional
sets. Once the fields have been chosen, the rest of the proof
of Corollary~\ref{fields} works one place at a time. It gives
the two lines and the one-sided vanishing \eqref{zero} at the
requested places. This is the premise needed for the CM argument.

Use Proposition~\ref{goal}, which is proved in \S\S\ref{strategy}--\ref{completion},
at each requested place. Its CM sum is nonzero for
the indicated orientation. One may keep the embedding
of $K$ selecting that orientation while varying the
coefficient embedding, since $A_g$ is totally real.
In higher weight Proposition~\ref{aj} gives the required
class. In weight two \S\ref{logcompare} gives a point of infinite
order on the newform quotient from $C$. The rational
isotypical component of $[C]$ therefore survives.
We explain below why it gives every embedding.

\hdr{Analytic rank one in weight two}
For (ii), choose $\Delta$ with all the indicated local
conditions and $L(g_\Delta,1)\ne0$. Indeed prescribe
the imaginary sign and trivial characters at all
the indicated finite primes. These conditions occur
by counting squarefree progressions. The root number
of each twist in that class is positive by \eqref{eq:sign} since
$w(g)=-1$. Apply Friedberg--Hoffstein \cite[Theorem B]{FH} in the form of \cite[Theorem
1.5]{SW} to the self-dual representation. The theorem
gives infinitely many choices.

Thus $L'(g/K,1)=L'(g,1)L(g_\Delta,1)\ne0$. For both
weight-two cases we use the identity
\begin{equation}\label{ind:cst}
 \frac{\sqrt{|\Delta|}}{8\pi^2}
             \frac{L'(g/K,1)}{(g,g)}
                  =\widehat h_K(P_g[C]).
\end{equation}
This is \cite[Theorem 1.1]{CST} with conductor one,
trivial character, unit index one, and zero common
level primes. The $L$-function is the product of the
two primitive $L$-functions. The height is on the
Jacobian over $K$, with $P_g$ the orthogonal Hecke
projector. Equation \eqref{ind:cst} also applies to each
conjugate, with its own projector.

\hdr{All the curve projections}
In either weight-two case the sum of the projectors
over the orbit gives a nonzero rational projection of
$[C]$ in $\Jac(X_0(N))(K)\otimes\Q$. In (ii) this
follows already from \eqref{ind:cst}. The space cut out
by this sum is a vector space over the Hecke field.
A nonzero vector has nonzero image under every
coefficient embedding. The Kummer map is injective
after tensoring the Mordell--Weil group with $\qt$,
by finite generation and the Kummer sequences. It
commutes with the Hecke action. The target uses
$H=H^1(X_0(N))(1)$ by the identification of the
Tate module of the Jacobian with this cohomology.
These facts give all the asserted projections, without
a nonvanishing hypothesis on any conjugate derivative.

For either weight the good Hecke system occurs just once
at level $N$. We now describe the height coordinates on
this common footing.

\section{Hecke coordinates of the derivative}\label{ind:coordinates}

Continue with one $g$. Write $H$ for the indicated
curve system in weight two and the parabolic system
of \S\ref{cycles} in higher weight. It has weight $-1$, dimension
$2d$ and a perfect alternating pairing into $\Q(1)$.
The good $T_m$ are self-adjoint. Put $A=A_g$ and
write $\tau$ for its embeddings, using a fixed
identification of $\QQ$ with the algebraic numbers
inside $\Bc$ on the dyadic side. Define
\begin{equation}\label{ind:beta}
 \beta_\tau=\frac{(2k-2)!\sqrt{|\Delta|}}{2^{4k-1}\pi^{2k}}
                 \frac{L'(g^\tau/K,k)}{(g^\tau,g^\tau)} .
\end{equation}

Choose a common polynomial of the form
\[
             P_\tau=\sum_m \tau(b_m)T_m,\quad b_m\in A
\]
for the individual orthogonal projectors. As in \S\ref{projection}, separate the chosen form from the
finitely many other systems using linear factors at
distinct good primes, normalizing each at the chosen
form. In higher weight include a further factor
$T_\ell/a_\ell(g)$, with $\ell$ inert in $K$ and
$a_\ell(g)\ne0$. Existence follows as in \S\ref{projection} from
the absence of the corresponding self-twist by
ramification at $\Delta$. The indices may thus be
taken squarefree, and in higher weight disjointness
of fibres in \S\ref{cycles} applies. Average the coefficients
over the subgroup fixing $A$ in a normal field of
definition. The projector is unchanged. Taking
conjugates in this polynomial gives each $P_\tau$.

Let $c$ denote complex conjugation. For $\sigma=\pm1$
put $Z_\sigma=C+\sigma cC$. Take
$W_{\sigma m}=T_mZ_\sigma$ in higher weight.
Use the real archimedean pairings of \S\S\ref{green}--\ref{pairs} and set
\[
                R_m=\sum_{\sigma=\pm1}
                             h_\infty(Z_\sigma,W_{\sigma m}).
\]
In weight two we move the second divisor as detailed below.
In both cases we have
\begin{equation}\label{ind:linear}
       \sum_m \tau(b_m)R_m=b\beta_\tau+\ell_\tau,\qquad
       b\in\QQ^\times,\quad
       \ell_\tau\in\sum_{p\ \mathrm{prime}}\QQ\log p .
\end{equation}

\hdr{Why the same polynomial works}
For $k\ge2$, the two signs cancel the cross terms
and give $R_m=4h_\infty(C,T_m C)$. In \S\S\ref{green}--\ref{analytic}
this pairing agrees up to a common nonzero rational
scale and prime logarithms with $a_m(\Phi)$ for the
analytic kernel $\Phi$ of \cite{GZ}. The first coefficient
of $P_\tau\Phi$ is $\beta_\tau$, by the scalar identity
of \S\ref{analytic} and the normalisation of the newform. Applying
the polynomial now gives \eqref{ind:linear}. No field
automorphism acts on an analytic value.

For $k=1$ choose $W_{\sigma m}$ a divisor defined
over $K$ with rational coefficients representing
$T_m[Z_\sigma]$, disjoint from the union of the
supports of $C,cC$, with $cW_{\sigma m}=\sigma W_{\sigma m}$.
Indeed first move away from that finite set by
approximation in the function field over $K$, prescribing
the valuations of a rational function to cancel all
multiplicities there. Then apply $(1+\sigma c)/2$.
The excluded set is stable under $c$. The class is
unchanged by this projection.

Use
\[
             h_\infty(Z,W)=\Re\int_{\gamma_W}\eta_Z ,
       \qquad \partial\gamma_W=W,
\]
where $\eta_Z$ has residue divisor $Z$, only simple
poles and purely imaginary periods. By
\cite[\S4.1, (4.1)--(4.4)]{BJS}, the global pairing
of $[Z]$ and $[W]$ over $K$ is twice this quantity
plus a rational combination of $\log p$. There is a
single complex place, and the other terms are rational
intersection numbers times logarithms of residue norms.
The associated quadratic form uses twice the canonical
principal polarization without degree normalisation.
Its ratio to the Jacobian N\'eron--Tate convention in
\eqref{ind:cst} is a fixed positive rational number, since
using twice the polarization doubles the height and
the degree of $K$ is two.

Sum the global pairings over $\sigma$. Polarization
and conjugation invariance give four times the pairing
of $[C],T_m[C]$. Summing with $\tau(b_m)$ projects in
the second coordinate. Self-adjointness for the Jacobian
polarization and idempotence project also in the first.
The coefficients are real, so \eqref{ind:cst} proves
\eqref{ind:linear} with a common nonzero scalar.

\section{A relative system on the curve}\label{ind:curves}

The systems with three weights in the higher-weight
case are those of \S\ref{pairs}. We give their curve version,
including the comparison with the real integral.
Work with $X=X_0(N)$, and let $A_0$ contain the first
supports and $A_1$ the moved supports. Use disjoint
nonempty finite reduced sets stable over $\Q$,
enlarging them by closed points if necessary.
Put $U=X\setminus A_0$. We have
\begin{align*}
0\longrightarrow H\longrightarrow H^1(U)(1)
 &\longrightarrow H^0(A_0)^0\longrightarrow 0,\\
0\longrightarrow (H^0(A_1)/\Q)(1)
 &\longrightarrow H^1(U,A_1)(1)
  \longrightarrow H^1(U)(1)\longrightarrow 0.
\end{align*}
The superscript $0$ denotes the kernel of summation.
The constants in the second sequence come from
connectedness. These formulas follow by localization
and the relative sequence.

Let $E_\sigma$ be the Artin line trivial over $K$
with $c$ acting by $\sigma$. Pull back along the map
$E_\sigma\to H^0(A_0)^0$ specified by $Z_\sigma$,
and on the relative group push out by evaluation
against $W_{\sigma m}$ to $E_\sigma(1)$. Both maps
are defined with these signs because the divisors
are defined over $K$ and are eigenvectors for $c$.
We use the pullback and pushout even for a zero map.
Write $M_{\sigma m}$ for the result. Its three grades are
\[
       E_\sigma,\qquad H,\qquad E_\sigma(1),
       \qquad\text{of weights }0,-1,-2 .
\]
The upper extension does not depend on $m$.

\hdr{The adjacent classes}
Over $K$ the upper class is the Kummer class of
$[Z_\sigma]$, up to a fixed sign. Here is a direct
check. Clear denominators and take a divisor $Z$
of degree zero supported on $A_0$. For each $a\ge1$
choose a compatible $2^a$-division point represented
geometrically by a divisor $D_a$, and choose $f_a$ satisfying
\[
                         \Div(f_a)=Z-2^a D_a.
\]

The Kummer class of $f_a$ is unramified on $U$
and its residues on $A_0$ lift $Z$ modulo $2^a$.
These lifts are compatible because
$D_a-2D_{a+1}$ is principal and geometric constants
are divisible. For $g\in G_K$, the class of
$g(f_a)/f_a$ on $X$ is the $2^a$-torsion class
represented up to sign by $g D_a-D_a$, since its
divisor is $-2^a(g D_a-D_a)$. Thus the boundary
of the residue lift gives the asserted cocycle.

The lower extension is the one from $(X,A_1)$ by
pulling back along $H\subset H^1(U)(1)$ and pushing
out as above. Indeed restriction induces the identity
on the common left end and the indicated inclusion on
the right. By Poincar\'e duality this extension before
pushout is dual, with Tate twist, to the residue sequence
at $A_1$. Under the alternating pairing it therefore
gives the Kummer class of $[W_{\sigma m}]$, up to a
fixed sign. This is $T_m$ applied to the class for
$Z_\sigma$. The signs of the two identifications may
depend on the convention for the boundary and the
pairing. Their ratio is the same for all $m,\sigma$.

\hdr{The integral on the curve}
Use the fibre product $M_\sigma$ of the $M_{\sigma m}$
over their common upper extension. This retains one
bottom line for each $m$. Choose the Betti orientations
given by the residue and evaluation maps. In the
relative de Rham complex a logarithmic differential
$\eta$ with residues $Z_\sigma$ represents a filtered
lift with zero degree-zero component at $A_1$. Indeed
$F^1$ of the untwisted relative complex has just the
logarithmic one-forms, and the pullback to the finite
set is zero. Take the top coordinate one, also when $Z_\sigma=0$.
The residues agree with this prescription because
integration around a positive meridian divides by $\T$
after the Tate twist. In the
twisted comparison its periods on cycles are
\[
                  \frac{1}{\T}\int_\gamma \eta .
\]
The same expression on a path chain with boundary
$W_{\sigma m}$ gives a bottom coordinate, up to the
common choice of boundary sign. In fact integration
over that chain on the relative group restricts to the
evaluation used for the pushout on the left end. It
descends to the pushout with that normalisation.

\section{A common denominator for the height coordinates}\label{ind:den}

For all $k$ we now have the systems $M_\sigma$ with
grades $E_\sigma,H,\bigoplus_m E_\sigma(1)$ and the two
identifications of adjacent classes. In higher weight
these assertions and the archimedean interpretation are
the inputs of \S\ref{pairs} and \S\ref{denominator}. In either case the systems
are compatibly presented. In weight two use the two
smooth pairs above, the point classes and evaluation
maps, and the kernels and quotients in all realizations.
One can take these presentations over $K$ while keeping
the Galois action over $\Q$ for the signed extensions.

Use a rational Betti splitting respecting the involution
$J$ of real conjugation as in \S\ref{denominator}. It acts by $\sigma$
on top and $-\sigma$ on the bottoms. The compared
$F^0$ maps isomorphically to the top and the middle
$J=-\sigma$ coordinates. Indeed the middle $F^0$
and its conjugate under $J$ are complementary, as its
types are $(k-1,-k)$ and $(-k,k-1)$. The bottoms have
$F^0=0$. Denote by $t_{\sigma m}$ the bottom
coordinates of the unique vector mapping to $(1,0)$.
Its complex conjugate equals $\sigma J$ applied to that
vector by uniqueness in the conjugate filtration.
In particular it is real modulo the bottoms, and the
$t_{\sigma m}$ are purely imaginary.

In weight two, a filtered lift with top one is represented
as in \S\ref{ind:curves} by a differential with residues
$Z_\sigma$. Reality modulo the bottoms says precisely that
all its absolute periods divided by $\T$ are real.
Thus the differential for $(1,0)$ is $\eta_{Z_\sigma}$.
The bottom coordinate given by the chain can differ
from our split coordinate by a rational row on the upper
extension. Its evaluation on this vector is real, so
taking the real part after multiplication by $\T$ kills
the difference. This proves
\[
                R_m=\kappa\T(t_{+m}+t_{-m})
                         \qquad(\kappa\in\Q^\times)
\]
with $\kappa$ independent of $m$. This includes zero
divisors by the use of the actual maps above.
For $k\ge2$ the same formula is \S\ref{denominator} applied to the
individual pairings.

Take
\[
 W=\bigwedge^{d+1}M_+\otimes\bigwedge^{d+1}M_-,
 \qquad \omega=\omega_+\otimes\omega_-,
 \quad 0\ne\omega_\sigma\in\bigwedge^{d+1} F^0_{\dR}M_\sigma
\]
with algebraic $\omega_\sigma$. Write $D_\sigma^0$
for the determinant row on the corresponding exterior
power formed of the top, followed by the coordinates
on $H^{J=-\sigma}$. Let $N_{\sigma m}$ replace the first
row by the bottom coordinate $m$. Form the rational rows
\[
   Z^0=D_+^0\otimes D_-^0,\qquad
   N_m=N_{+m}\otimes D_-^0+D_+^0\otimes N_{-m}.
\]
The isomorphism above and Cramer's rule give
\[
        \delta=Z^0\CCP\omega\ne0,\qquad
             \frac{N_m\CCP\omega}{\delta}
                                      =\frac{R_m}{\kappa\T}.
\]
Choose a rational basis $c_1,\ldots,c_r$ of $A$. Put
\begin{equation}\label{ind:rat}
    Y_j=\sum_m\tr_{A/\Q}(c_j b_m)N_m,\qquad
                   y_j=Y_j\CCP\omega/\delta.
\end{equation}
Thus $Y_j$ is rational. By \eqref{ind:linear},
\begin{equation}\label{ind:invert}
    y_j=\frac{b}{\kappa\T}\sum_\tau \tau(c_j)\beta_\tau
                                  +\ell'_j,\qquad\ell'_j\in\PP .
\end{equation}
The embedding matrix is invertible by separability.

Restore $i$. We will show that all $y_{ij}$ are
algebraically independent over $\PP$. This implies the
same assertion for the $\beta_{i,\tau}$ by \eqref{ind:invert}.
In particular each is nonzero, even for a list with
both root numbers. From here on the calculations of
the height and the normalisation play no further role.
We only need their common denominator and the equality
of operators
\begin{equation}\label{ind:keep}
   \sum_m\tr_{A/\Q}(c_j b_m)T_m
                      =\sum_\tau \tau(c_j)P_\tau .
\end{equation}
It is this equality that removes all oldform constituents
from the upcoming computation, including the ones
shared by different entries.
\section{Separating the Hecke constituents}\label{ind:first}

Use any finite list of coefficient systems in
\S\ref{ind:coeff}. Given any further finite extension $L$ of
a common number field of presentation, use an open
normal subgroup $\Gamma$ of $\G$ contained in $G_L$ and
in all the $G_{K_i}$. Take $s$ as in \S\ref{ind:operation}.
On the signed factors write the first subdiagonal as
\[
       D_g(a,x,(y_m)_m)
                 =(0,a v_\sigma(g),(r_{\sigma m}(g)x)_m).
\]
Here $g\in\Gamma$. The formula is in the splitting by $s$.
Changing to the original Betti splitting with identity
diagonal preserves both adjacent blocks. It can add
a top-to-bottom term, which will cancel below.

On the upper extensions use this same splitting for
the full $G_\Q$ and divide each column by the action
on its top. The normalised columns form a cocycle
\[
 v:\G\longrightarrow
       X=\bigoplus_i \left(H_{i,2}\oplus
                       (H_{i,2}\otimes\chi_{\Delta_i})\right),
 \qquad v(gt)=v(g)+r(g)v(t),\quad v(s)=0
\]
where $r$ is the action on $X$ and $H_{i,2}$ is the
dyadic middle over $\Bc$. On $\Gamma$ these are exactly
the columns of the $D_g$. For the rows, suppressing $i$,
\begin{equation}\label{ind:row}
        r_{\sigma m}(g)x
                =\epsilon\langle T_m v_\sigma(g),x\rangle
                        \qquad(\epsilon=\pm1).
\end{equation}
Indeed the normalised rows and the right hand side
give the same cohomology class by the two adjacent
identifications. Both vanish at $s$. A coboundary
relating them would therefore be given by an $s$-fixed
vector in $\Hom(H_2,\Bc(1))$, of weight $-1$. It must
be zero. The value of $\epsilon$ is common for a given
form, with fixed orientations.

As in \S\ref{tracesec} let $V_\Gamma$ be the span of $v(\Gamma)$.
The cocycle equation makes it $\Gamma$-stable. For
$a\in\G$ use $b=a s a^{-1}\in\Gamma$ to get
\[
            (1-r(b))v(a)=v(b)\in V_\Gamma .
\]

The operator on the left is invertible by weight
$-1$. It is injective and hence surjective on
$V_\Gamma$. Therefore $V_\Gamma$ contains $v(\G)$
and is $\G$-stable, again by the cocycle equation.
No assertion of irreducibility on $\Gamma$ is needed.

\hdr{Isolating a column}
Project $X$ just to the sum of the selected systems
and their twists
\[
            \bigoplus_{i,\tau}\big(
               V_{i,\tau}\oplus(V_{i,\tau}\otimes\chi_{\Delta_i})\big).
\]
These systems
are simple and pairwise nonisomorphic over $\G$.
Different weights are distinguished by the two
Hodge--Tate indices of the central representation.
At the same weight use good eigenvalues and strong
multiplicity one. Twisted systems are separated from
the other entries by ramification at an odd prime
of their own $\Delta_i$, and within the same twist
one may untwist. We use the irreducibility and
multiplicity-one facts of \S\ref{models} and \S\ref{cycles}, with the
ordinary modular-curve version in weight two.

For each $i$ choose a dyadic embedding $\tau$ supplied
by \S\ref{ind:classes}. At least one of the two constituents
there has nonzero projection of $V_\Gamma$. Otherwise
both upper cocycles on these projections would vanish
even over $G_{K_i}$, contradicting the nonzero class
since $Z_++Z_-=2C$. The projection of $V_\Gamma$ to
the selected sum contains this entire constituent with
zeros on the others, by simplicity and multiplicity one.
This proves the same assertion for every $\tau$ when
all projections are supplied. The argument allows
arbitrary components of a lift outside the selected sum.

\hdr{Computing the action}
On each signed system $B_{g,t}$ acts from top to
bottom only. By \eqref{ind:row} its scalar at bottom $m$
is
\begin{equation}\label{ind:bracket}
      2\epsilon\langle T_m v_\sigma(g),v_\sigma(t)\rangle .
\end{equation}
Self-adjointness and alternation give the factor two.
A change of splitting with identity diagonal leaves
the whole operator unchanged. On determinant rows
the product rule gives zero on $D_\sigma^0$, and on
$N_{\sigma m}$ gives \eqref{ind:bracket} times $D_\sigma^0$.
Only the bottom row can contribute.

\begin{lemma}\label{ind:directions}
For each supplied $(i,\tau)$ there is a linear
combination $B$ over $\Bc$ of the $B_{g,t}$ acting
by the product rule such that
\[
 Z_l^0 B=0,\qquad
 Y_{lj} B=\begin{cases}
              \tau(c_{ij}) Z_i^0 & l=i,\\
              0& l\ne i .
            \end{cases}
\]
It acts as zero on every coefficient factor. On the final
tensor construction its action is in the linear span
of the single group acting on that construction.
\end{lemma}
\begin{proof}
In the isolated constituent choose two vectors with
$2\epsilon$ times their pairing equal to one. This is
possible by perfectness on the orthogonal Hecke
summand. Lift both vectors to $V_\Gamma$ over the
selected sum, and expand the two lifts in the $v(g)$.
Take the corresponding bilinear combination of
$B_{g,t}$. On $N_m$ the contributions from both
signs add. In $Y_{lj}$ the pairing now uses
\eqref{ind:keep}, which removes the unselected components
of both lifts, using orthogonality on the second
argument. This gives exactly the formula. The
remaining assertions follow from Lemma~\ref{ind:der}.
\end{proof}

\hdr{Why we take only one subdiagonal}
On weights $0,-2,-4$, let two normalised matrices be
$1+E_{21}$ and $1+E_{32}$ in descending weight order.
Their commutator can detect $E_{31}$. The first
subdiagonals both vanish in weight degree $-1$.
With weights $0,-1,-2$ the same two
entries give a nonzero commutator even in the new
test. The coefficient restriction is used at precisely
this point.

\section{All the directions from one place}\label{ind:one}

\subsection{Rationality of the orbit of a fixed row}\label{ind:rationality}

Here is the extra input used if a higher-weight class is known
to survive at only one coefficient embedding. For a compatibly
presented system $U$ used below and a rational Betti row $e$,
assume that after a fixed finite extension, for every further
finite extension $L$, the space
\[
       S_e(L)=\Span_{\qt}\{e\rho(g):g\in G_L\}
\]
is defined over $\Q$ in the Betti marking. Thus it is obtained
from a rational subspace by scalar extension. We use no
uniform bound as $e$ varies.

This is the fixed-vector assertion of \cite[Theorem 6.1]{O}
applied to the dual, under its Hodge comparison hypothesis
for a suitable Tate twist. To see the specialisation, clear
the denominators of $e$ in a Betti lattice of the dual.
The resulting constant sequence has low height. The orbit
on the dual uses $\rho(g^{-1})$, which gives the same span.
A Tate twist scales each orbit vector by a nonzero scalar
and does not affect the span in Tate coordinates. One may
first enlarge the ground field until the dimension of this
span is minimal among finite extensions. Further restriction
then preserves the span by inclusion and equality of dimensions.
One application of the fixed-vector assertion after any
required additional enlargement therefore suffices.

\subsection{Descent of the permitted directions}

On the tensor of the $W_i$, let $Z=\bigotimes_i Z_i^0$
and $E_{ij}$ denote replacement of the $i$th factor
by $Y_{ij}$. For $v=\bigotimes_i\omega_i$ we have
\[
          z=Z\CCP v=\prod_i\delta_i\ne0,\qquad
                         E_{ij}\CCP v=z y_{ij}.
\]

Take any finite direct sum $U$ of tensor powers of this
system with coefficient factors in \S\ref{ind:coeff}, and
fix a rational row $e$ on $U$ built from $Z,E_{ij}$
and rational rows on those factors. Use any fixed
rational bases of the coefficient row spaces. Take
\[
             S_e=\Span_{\qt}\{e\rho(g):g\in G_L\} .
\]
On formal tensor words in our rows consider the
derivation $\partial_{ij}$ replacing $E_{ij}$ by $Z$
and killing the other letters. It acts separately in
each direct summand. Denote evaluation of the words
as actual rows by $\pi$.

\begin{lemma}\label{ind:stable}
Let $R=\pi^{-1}(S_e)$ in the space of formal rows
over $\qt$. Then $R$ is stable under all $\partial_{ij}$,
after a fixed extension and over every further $L$,
using \S\ref{ind:rationality} when only one
coefficient embedding is supplied for a higher-weight
entry. With every embedding, no such theorem is needed.
\end{lemma}
\begin{proof}
After extension to $\Bc$, $R$ is stable under
\[
                   \sum_j\tau(c_{ij})\partial_{ij}
\]
for each supplied $(i,\tau)$. Indeed by
Lemma~\ref{ind:directions} the image of a formal row
under this operation evaluates to its actual row
multiplied by $B$. The space $S_e$ extended to
$\Bc$ is stable under the group algebra, including
the algebra for $\Gamma$. Preimages commute with
field extension by linear algebra.

When needed, apply the input in \S\ref{ind:rationality} to the fixed
rational row $e$ on the final system. It gives a
rational form of $S_e$ in Betti coordinates for all
the indicated $L$, hence also of its formal preimage.
Testing stability on a rational basis against rational
equations now tests algebraic equalities in $\tau(A_i)$.
They hold with $\tau$ replaced by every embedding of
$A_i$. In either case we have all the combinations,
so invert the embedding matrix and descend the rational
operators to $\qt$.
\end{proof}

We did not assume that the row letters were independent.
Nor was a different field automorphism applied to any
of the periods. The descent concerned linear maps on
the formal preimage of a single orbit span.

\section{Testing a polynomial}\label{ind:polynomial}

Suppose there is a nontrivial polynomial relation
among the $y_{ij}$ over $\PP$. Clear denominators in
the coefficients. Write the result as
\[
           \sum_\nu a_\nu y^\nu=0,\qquad
           s=\max\{|\nu|:a_\nu\ne0\}\ge1,
\]
discarding all terms with zero coefficient in $\C$.
Each $a_\nu$ is a sum of products of comparison entries
on coefficient factors with algebraic scalars. It is
therefore a rational row evaluated on a compared
algebraic vector on sums of tensors, by putting all
scalars in the vector. This includes constant terms
via the unit object. Choose rational $t_{ij}$ with
\[
                        \sum_{|\nu|=s}a_\nu t^\nu\ne0 .
\]
This is possible since rational tuples are Zariski dense.

For each term take $s$ copies of the tensor with
row letters $Z,E_{ij}$, using $\nu_{ij}$ copies of
$E_{ij}$ and $s-|\nu|$ copies of $Z$ in fixed order.
Tensor with the coefficient row and take the direct
sum over the terms. Write $u$ for this formal row,
$e=\pi u$ for its evaluation, and $\xi$ for the
direct sum of $v^{\otimes s}$ times the indicated
algebraic coefficient vectors. Then
\[
                     e\CCP\xi=z^s\sum_\nu a_\nu y^\nu=0 .
\]
Use $\partial=\sum t_{ij}\partial_{ij}$. Since
$u\in R$, Lemma~\ref{ind:stable} gives \eqref{ind:span} for
\[
                        h=\pi(\partial^s u/s!)
\]
over every further extension, with a fixed initial
extension allowed. This row is rational. Only terms
of degree $s$ survive. Each replacement order contributes
equally, so
\[
                 h\CCP\xi=z^s\sum_{|\nu|=s}a_\nu t^\nu\ne0 .
\]
This contradicts the rational row implication. Thus
all $y_{ij}$ and consequently all $\beta_{i,\tau}$
are algebraically independent over $\PP$.
\section{The critical factors as periods}\label{ind:critical}

We check that the normalising factors for the higher-weight
derivatives lie in $\PP$. Write $T=2\pi\ii$. For arbitrary $k\ge2$ and cyclic
level $N$, take a sufficiently divisible full level $M\ge3$,
the local system $\mathcal V=\operatorname{Sym}^{n}R^1\pi_*\Q$
of the universal elliptic curve on $Y(M)$ with $n=2k-2$,
and use the image of compactly supported cohomology in
ordinary cohomology in degree one. Pass to cyclic-level
invariants, with all determinant components. These are
the untwisted systems in \S\ref{cycles}, realised by
\cite[Theorem 1.2.1]{Sch}. Their dyadic realizations
are semisimple sums of the cusp representations at
level $N$, with multiplicities. Passing between these
systems and the indicated Tate twists is harmless since
$T\in\PP$.

\begin{lemma}\label{ind:normalizers}
For a normalised primitive holomorphic form $g$ of weight
$2k\ge4$ and trivial character,
\[
                         L(g,k),\quad (g,g)\ \in\PP .
\]
\end{lemma}

\begin{proof}
We recall the period calculation to specify the role of
compact supports. Put $h=n+1$. The holomorphic form on
the Kuga--Sato variety has expression on the open family
\begin{equation}\label{ind:form}
               T^h g(z)\dd z\wedge\dd u_1\wedge\cdots
                                             \wedge\dd u_n
\end{equation}
up to a nonzero algebraic scalar. Here the elliptic
coordinate has periods $1,z$. The normalisation follows
at the Tate object, since the base logarithmic differential
is $T\dd z$ and each multiplicative elliptic differential
is $T\dd u$ modulo base differentials. The expansion of $g$
is algebraic. The cusp condition gives the holomorphic
top form and its algebraic de Rham class on the signed
summand, as in \S\S\ref{cycle}, \ref{cycles}. For the parabolic
and compactly supported period maps see also \cite[\S4.10]{Ka}.

Pair \eqref{ind:form} with its complex conjugate and integrate on
the compact variety. Its value lies in $\PP$. Indeed the
cup and fundamental class are rational on Betti cohomology,
and conjugation of periods is induced by the conjugate
algebraic form and the topological conjugation map. The
rational model uses all components. Over the open curve
integration on each elliptic fibre contributes $-2\ii\Im z$
for $\dd u\wedge\dd\bar u$, and the omitted divisors have
measure zero. The result is a nonzero algebraic multiple of
\[
                  (2\pi)^{2h}\int_{\Gamma_0(N)\backslash\mathbb H}
                        |g(z)|^2(\Im z)^n\dd x\dd y
                   =(2\pi)^{2h}(g,g),
\]
with finite level and ordering factors absorbed in that
multiple. This gives the second assertion.

For the first, let $\eta_g$ be the $\mathcal V_\C$-valued
one-form obtained on the base from \eqref{ind:form}, normalised
as written. It is rapidly decreasing at each cusp in flat
coordinates, since its entries are products of a cusp form
and polynomials of bounded degree in the cusp coordinate on
the upper half-plane. It gives a class $\widetilde\eta_g$
in $H^1_c$. More explicitly take the primitive tending to
zero at each cusp by integrating from that cusp. This
primitive is equivariant under the cusp stabilizer since the
zero limit is invariant. Multiply each primitive by a
cutoff supported at that end and equal to one near the cusp.
Subtract the differential of each product. This leaves a
compactly supported form whose class is independent of the
cutoffs and maps to the given parabolic period. These choices
commute on cohomology with the Hecke correspondence, since
the corresponding pullbacks and finite traces of the
decaying primitives again have limit zero. In particular
$\widetilde\eta_g$ is a $T_p$-eigenvector with eigenvalue
$a_p(g)$ at $p\equiv1\bmod M$.

Here the lift can be obtained by an algebraic linear map from
the parabolic space. The kernel of
$H_c^1(Y(M),\mathcal V)\to H^1(Y(M),\mathcal V)$
is an image of the spaces of flat sections at the ends.
Take any prime $p\equiv1\bmod M$. On these sections
$T_p$ acts by $1+p^{n+1}$. In fact, in coordinates adapted
to a cusp, the horizontal and vertical periods are $1,z$ and
the cusp monodromy adds a multiple of the first to the second.
Its invariant covector is the second dual coordinate, and
the invariant symmetric tensors are generated by its $n$-th
power. Of the degree-$p$ isogenies, the one with map
$u\mapsto pu$ and base $pz$ pulls this covector back with
factor one. The $p$ maps $u\mapsto u$ with bases
$(z+j)/p$ each contribute factor $p$ on the covector.
Use representatives $j$ divisible by $M$. All these maps
preserve the marked cusp since $p\equiv1\bmod M$. This
also works after changing the adapted basis at the cusp.
Summing gives the claimed scalar.

Since $|a_p(g)|\le2p^{(n+1)/2}<1+p^{n+1}$,
apply
\[
             \frac{T_p-(1+p^{n+1})}{a_p(g)-(1+p^{n+1})}
\]
to any rational linear lifting map from the parabolic
space to compact supports. The composite is defined over
$\Qb$, is independent of the initial map, and sends the
parabolic period of $g$ to $\widetilde\eta_g$. This works
also on cyclic-level invariants, by exactness of the
finite averaging projection.

Pair this compactly supported class with the path from $0$
to $\ii\infty$ carrying $k-1$ copies of each of the two
elliptic cycles, symmetrized over $\Q$. It is a locally
finite homology class with dual coefficients on the open
curve. Its evaluation is a rational linear functional on
compactly supported cohomology. The subtracted exact
forms give zero along this path by the limits of the
primitives. Hence the evaluation is
\[
      T^h \int_0^{\ii\infty} g(z)z^{k-1}\dd z
               =T^h\,\frac{\ii^k\Gamma(k)}{(2\pi)^k}L(g,k)
\]
with the cycles normalised to use their average.
The Mellin identity follows first in the half-plane of
absolute convergence of the Dirichlet series and then by
continuation, using cusp decay at both ends. The prefactor
is in $\PP^\times$ and the left side is a linear combination
over $\Qb$ of parabolic comparison entries. This proves
the lemma.
\end{proof}
\section{Returning to primitive twists}\label{ind:end}

\begin{proof}[Proof of Theorem~\ref{ind:thm}]
By nonvanishing of each \eqref{ind:beta}, the product
$L(g^\tau,s)L(g^\tau_\Delta,s)$ has order one at
$k$. Indeed the signs are opposite by \eqref{eq:sign} since
$\Delta$ is negative and split at $2N$, so there is
a forced zero. Thus both orders are minimal. The
root number of $g^\tau$ agrees with that of $g$ by
the rational Fricke correspondence and eigenvalue
$\pm1$ with the usual weight normalisation.

If $w(g)=-1$ we have
\[
    L'(g^\tau/K,k)=L'(g^\tau,k)L(g^\tau_\Delta,k).
\]
All normalising scalars in \eqref{ind:beta}, and
$L(g^\tau_\Delta,k)$, lie in $\PP^\times$. For $k\ge2$
this is Lemma~\ref{ind:normalizers}.
It uses the holomorphic Kuga--Sato class, the
intersection product for the norm, and a compactly
supported lift of the parabolic class for the
Mellin integral. Those parabolic systems have one
weight. For $k=1$ use the regular algebraic differential
$2\pi\ii\,g(z)\,dz$ on the modular curve. Pairing it
with its conjugate computes the norm up to a nonzero
algebraic scalar times $(2\pi)^2$. The conjugate is
again obtained by comparison and rational topological
conjugation. At the twist level, the integral from
$0$ to $\ii\infty$ of the analogous differential is
$-L(g^\tau_\Delta,1)$ by Mellin continuation. This is
a period relative to the two cusps, of weights zero
and one. If the endpoints coincide use an absolute
cycle. In every case multiplying by the normalising factors
preserves independence.

Any polynomial relation among the derivatives involves
only finitely many forms. Take representatives of the
relevant coefficient orbits satisfying (i) or (ii)
and apply the finite result. This proves the theorem.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{ind:cor}]
By \S\ref{reduction} all twists have the same Hecke field and
the central systems are $V_{D,\lambda}$. By Theorem~\ref{strict}
the union in \eqref{union} has size $O_f(X/\log\log X)$.
Where the one-place criterion applies, we may discard just
$\mathcal B_\lambda(X)$. Apply Theorem~\ref{ind:thm} to the rest.

By strong multiplicity one, two labels give the same primitive
form exactly when the quotient of their characters is a self-twist
of $f$. Such labels count separately in the density theorem but
yield the same derivative, with the relation $X_1-X_2=0$.

For \eqref{trdeg-intro}, write $M=\#\mathcal F_f^-(X)$ and let
$B$ be the number of discarded discriminants in the all-place
version. Removing $B$ labels can remove at most $B$ distinct
forms. Each remaining form supplies one member of an
algebraically independent set in $K_f(X)$. Conversely $M$
elements generate that field over $\PP$. Hence
\[
 M-B\le\operatorname{trdeg}_{\PP}K_f(X)\le M.
\]
If $f$ has no nontrivial quadratic self-twist, every label
is distinct and \eqref{eq:balance} gives
$M=3X/\pi^2+O_f(\sqrt X)$, as asserted.
\end{proof}
\addtocontents{toc}{\protect\setcounter{tocdepth}{2}}
\subsection{The leading term when a form has a self-twist}\label{ind:self-twists}

We can compute the number of distinct forms even when some labels
coincide. Let $H_f$ be the group of quadratic self-twists of $f$,
including the identity. Write $A*D$ for the fundamental discriminant
of the primitive character inducing $\chi_A\chi_D$. We identify
characters with their fundamental discriminants. A self-twist is
unramified outside the level, since twisting an unramified local
representation by a ramified character makes it ramified.
In particular $H_f$ is finite.

Take $P$ to be the primes dividing $2N$. As in \S\ref{simultaneous}
let $u$ record the square classes there and let $\mu(u)$ denote
their product mass. For $A\in H_f$ put
\[
 q_A(u)=\frac{|A*D|}{|D|},\qquad
 \eta_f=\frac{1}{|H_f|}\sum_u\mu(u)\max_{A\in H_f}q_A(u)^{-1}.
\]
Indeed, the absolute discriminant equals the conductor of the
primitive character. Outside $P$ multiplication by $\chi_A$ leaves
the conductor exponent unchanged. At each prime in $P$ both
exponents are determined by the local class of $D$ and the fixed
character $\chi_A$. This proves that the ratio depends only on $u$.

\begin{corollary}[Distinct forms]\label{ind:distinct}
For every fixed $f$ one has
\[
 \#\mathcal F_f^-(X)=\frac{3\eta_f}{\pi^2}X+O_f(\sqrt X).
\]
Under the hypotheses giving \eqref{trdeg-intro}, it follows that
\[
 \operatorname{trdeg}_{\PP}K_f(X)
      =\frac{3\eta_f}{\pi^2}X+O_f\!\left(\frac{X}{\log\log X}\right).
\]
\end{corollary}
\begin{proof}
The action of $H_f$ on all discriminants is free. Its orbits
are precisely the fibres of $D\mapsto f_D$, so the root number
is constant on each orbit. Count every label in a negative-sign
orbit which meets the height cutoff, even the labels above it.
For a given $u$ the orbit meets the cutoff exactly when
\[
     |D|\le X\max_{A\in H_f}q_A(u)^{-1}.
\]
Exactly one real sign gives negative root number at $u$.
By \S\ref{sec:local} this sign and tuple have count
$3\mu(u)Y/\pi^2+O_f(\sqrt Y)$ up to height $Y$. Substitute
the displayed cutoff, sum over $u$ and divide by $|H_f|$.
The second estimate follows from the first by \eqref{trdeg-intro}.
\end{proof}

\hdr{Example at level 32}
Let $f$ correspond to the elliptic curve $y^2=x^3-x$
\cite{curve32}. Its twist by $-1$ has the same equation, so
$-4\in H_f$. The only other possible nontrivial characters
unramified away from two have discriminants $8$ and $-8$.
Both have value $-1$ at five, whereas $a_5=-2$ from the eight
points over $\mathbb F_5$. Thus $H_f=\{1,-4\}$.

For the squarefree parameter $d$ of \S\ref{sec:local}, this
involution replaces $d$ by $-d$. It can therefore change the
height even though it leaves the primitive form unchanged.
For example $5$ and $-20$ represent the same form. If
$5\le X<20$, dividing the number of labels in this orbit below
the cutoff by two would give half a form.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Squarefree parameter & Mass & $q_{-4}(u)$ & $\max(1,q_{-4}(u)^{-1})$\\
\midrule
$d\equiv1\bmod4$ & $2/3$ & $4$ & $1$\\
$d\equiv3\bmod4$ & $1/6$ & $1/4$ & $4$\\
$d$ even & $1/6$ & $1$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
Consequently
\[
  \eta_f=\frac12\left(\frac23+\frac46+\frac16\right)=\frac34.
\]
The number of distinct negative-sign forms is
$9X/(4\pi^2)+O(\sqrt X)$. The same leading term for the
transcendence degree is conditional on the derivative theorem
and the exceptional count.

As a finite check, take $X=100$ and include both root numbers.
A positive squarefree integer $m$ indexes the pair $d=\pm m$.
For odd $m$ the heights are $m$ and $4m$. For even $m$ both
heights are $4m$. There are $41$ odd squarefree $m\le100$,
of which $11$ are at most $25$, and $5$ even squarefree
$m\le25$. Thus $41+11+2\cdot5=62$ labels give $41+5=46$
distinct forms.
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\section{Multiple zeta values in the coefficient field}\label{ind:zeta}

We finish the check that convergent multiple zeta values
belong to $\PP$. This example is independent of all the
newform arguments. A boundary with crossings requires
a presentation check for \cite{O}. The suspension in
\cite[\S3.4]{OAzeta} treats components given by equations
on products of open curves. We use its argument for
line bundles, so component divisors need not be principal.

\begin{lemma}\label{ind:susp}
Let $X$ be smooth quasi-projective over a number
field and $D$ a simple normal crossing divisor with
$b$ components defined over that field. Then
$H^n(X,D)(-b)$ has a compatible presentation as
a direct summand of the ordinary cohomology of a
smooth quasi-projective variety.
\end{lemma}
\begin{proof}
Write $L_i=\mathcal O_X(D_i)$ and let $s_i$ denote
the defining sections. In the total space of the
direct sum of $\mathcal O_X\oplus L_i$ over all $i$
form the closed subvariety $Y$ given by
\[
                     u_i v_i=s_i,\qquad v_i\in L_i .
\]
This is smooth since a row with $u_i=v_i=0$ uses
the independent differential of the corresponding
local equation, while every other row has its own
nonzero fibre differential. It is quasi-projective.
Let $e_i$ replace $(u_i,v_i)$ by $(1,s_i)$ and put
$\epsilon=\prod_i(1-e_i^*)$. These retractions commute.
Put $Y_D=Y\times_X D$ and $Y^\circ=\{\prod u_i\ne0\}$.
We claim that the natural arrows
\[
 \epsilon H^*(Y)\ \longleftarrow\ \epsilon H^*(Y,Y_D)
          \ \longrightarrow\
 \epsilon H^*(Y^\circ,Y^\circ\cap Y_D)
\]
are isomorphisms.

Check on Betti cohomology. On the inverse image
of any nonempty intersection of components, choose
an imposed $s_i=0$. Contract $u_i,v_i$ to zero
simultaneously, then move $u_i$ to one. This gives
a homotopy of $e_i$ to the identity there. Thus
$\epsilon$ kills the cohomology on every intersection
and hence on $Y_D$ by the closed-cover spectral
sequence and idempotence. This proves the first arrow.

For the second, compare the derived direct images
of the relative complexes on $X$. Off $D$ the two
pairs coincide. At a point of $D$, trivialize the
bundles and take a small polydisc using the vanishing
$s_i$ as some of the coordinates. In their factors
send $(u_i,v_i,s_i)$ to $(a u_i,a v_i,a^2s_i)$
for $a$ decreasing from one to zero. In the remaining
factors keep $u_j$ fixed and put $v_j=s_j/u_j$ at
the new base point. The homotopy preserves $Y_D$
and ends inside it. On $Y^\circ$ make the same base
contraction keeping every $u_i$ fixed and recalculating
every $v_i$. Both relative complexes have zero stalk
cohomology there. This gives the second arrow.

The open pair is $(X,D)\times\Gm^b$. The projector
retains $H^1$ on each torus. K\"unneth therefore gives
\[
                 \epsilon H^{n+b}(Y)=H^n(X,D)(-b).
\]
The isomorphisms use algebraic maps of pairs and
external products, so respect the Hodge, de Rham and
dyadic realizations by comparison. The crossing pair
only enters this identification. The presentation
itself uses the algebraic projector on smooth $Y$.
\end{proof}

For each convergent multiple zeta value use
\cite[(14), Theorem 4.1]{GM}. There $X$ is
$\overline{\mathcal M}_{0,n+3}$ with the polar
components removed and $D$ is the remaining part
of the designated integration boundary. These are
subcollections of the simple normal crossing boundary.
The framed relative group is mixed Tate and the
period is the required value. Its dyadic filtration
has only even weights, since its graded pieces are
Tate. Lemma~\ref{ind:susp} and the Tate twists thus put
the value in $\PP$. This uses no independence theorem
for multiple zeta values.
\endgroup
\par\bigskip
\needspace{6\baselineskip}
\noindent\textbf{Use of artificial intelligence.}
AI systems were used extensively in developing the arguments,
drafting the text and checking it in separate sessions. Those
checks share a model family. They do not constitute independent
peer review or formal verification.

\clearpage
\runningtitle{References}
\phantomsection

\end{document}